\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,inner=32mm,outer=32mm,top=31mm,bottom=31mm,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,mathrsfs,mathtools,lmodern,microtype}
\usepackage{tikz,needspace,booktabs,xurl}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Abelian surfaces over Q and the Clifford-Sen differential},
 pdfauthor={Boyang Hu},
 pdfsubject={Modularity and local-global compatibility for abelian surfaces over Q},
 pdfkeywords={abelian surfaces, Siegel modular forms, Galois representations, Sen theory},
 bookmarksdepth=4}
\newcommand{\stage}[1]{\par\addvspace{.75\baselineskip}\Needspace{3.7\baselineskip}%
  \noindent{\bfseries #1.}\enspace\ignorespaces}
\newcommand{\proofpart}[2]{\par\addvspace{1.15\baselineskip}%
  \Needspace{5.5\baselineskip}\pdfbookmark[4]{#2}{#1}%
  \phantomsection\label{proof:#1}\noindent{\scshape #2}\par
  \nobreak\smallskip\nobreak\noindent\ignorespaces}
\newcommand{\partheading}{Abelian surfaces over $\mathbf Q$}
\newcommand{\running}[1]{%
  \markboth{\scshape \partheading}{\scshape #1}}
\newcommand{\partrow}[2]{\par\addvspace{4pt}%
  \noindent{\scshape\hyperlink{part#1.0}{Part #1\enspace #2}}\par\nobreak}
\newcommand{\partmark}[2]{\clearpage
  \renewcommand{\partheading}{Part #1\enspace #2}%
  \running{#2}%
  \pdfbookmark[0]{#1. #2}{part#1}%
  \addtocontents{toc}{\protect\partrow{#1}{#2}}%
  \noindent{\large\scshape Part #1\quad #2}\par
  \vspace{3pt}{\hrule height .6pt}\medskip}
\tikzset{box/.style={draw=black,rounded corners=2pt,fill=white,
   inner sep=5pt,align=center,font=\small},
   arr/.style={-{Stealth[length=1.8mm]},black,semithick},
   lbl/.style={font=\footnotesize,text=black,fill=white,inner sep=2pt,align=center}}
\newcommand{\resultbookmark}[3]{%
  \bookmark[level=#1,dest=theorem.\thetheorem]{#2 \thetheorem. #3}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\tikzset{focus/.style={box,line width=.9pt},
         smallbox/.style={box,font=\footnotesize,inner sep=4pt},
         note/.style={align=center,font=\footnotesize,text=black,inner sep=1pt}}
\theoremstyle{definition}
\newtheorem*{definition*}{Definition}

\newtheorem*{remark*}{Remark}

\numberwithin{equation}{section}
\begin{document}
\title[Abelian surfaces over $\mathbf Q$ and the Clifford--Sen differential]%
{Abelian surfaces over $\mathbf Q$\\and the Clifford--Sen differential}
\author{Boyang Hu}
\date{20 December 2026}
\begin{abstract}
We propose a proof of modularity for every abelian surface
$A/\mathbf Q$, with matching Frobenius-semisimplified Weil--Deligne
parameters at all finite places. The associated isobaric representation
of $\mathrm{GL}_4$ is cuspidal precisely when
$\operatorname{End}_{\mathbf Q}A=\mathbf Z$. In this case we obtain
a paramodular newform of scalar weight two and level equal to the
conductor of $A$.

Our $2$--$3$ switch over totally real fields starts with residual
modularity at $2$. Ordinary lifting for an auxiliary surface and a
comparison of supports at $3$ yield nonzero generalized Hecke
eigenspaces. At both primes we form a Clifford differential from
the shifted Sen operators indexed by embeddings. A calculation on
the flag variety shows that its nonzero homology forces classicality.
We descend the $\mathrm{GL}_4$ representation to $\mathbf Q$ through
a solvable normal closure.
\end{abstract}
\maketitle

\section{Modularity at a singular weight}\label{sec:overview}
\running{Modularity at a singular weight}

Let $A$ be an abelian surface over $\mathbf Q$. At a good prime $v$
the four roots of its Frobenius polynomial have absolute value
$\sqrt{Nv}$. The modularity problem asks for a single automorphic
representation whose local parameters give these roots as $v$
varies. At a bad prime we ask for more. Even the full action of
the Weil group up to semisimplification can leave the monodromy
operator undetermined.

Our starting point is the list of Hodge--Tate numbers of $H^1(A)$,
\[
                         0,\quad 0,\quad 1,\quad 1 .
\]
At regular weights one can use the gaps between successive numbers
to recognize classical forms in a range of slopes. Here two gaps
have closed. We shall first construct a space on which the limiting
Hecke eigenvalues occur. We then ask what would happen to the Galois
action on that space if every coherent class with those eigenvalues
disappeared. The answer will contradict a calculation of the homology
of a single differential.

\begin{theorem}\label{thm:main}
\resultbookmark{2}{Theorem}{Modularity of abelian surfaces over Q}
Let $A/\mathbf Q$ be an abelian surface and
$D=\operatorname{End}_{\mathbf Q}^0 A$.
There is a unique unitary isobaric representation $\Pi^u$ of
$\mathrm{GL}_4(\mathbf A_{\mathbf Q})$ with the following
parameters in the normalization $\Pi=\Pi^u|\det|^{-1/2}$.
For every finite place $v$, every prime $\ell$ and every
$\iota_\ell:\overline{\mathbf Q}_\ell\simeq\mathbf C$,
\[
 \operatorname{rec}_v(\Pi_v)\simeq
 \iota_\ell \operatorname{WD}_v\!
 \left(H^1_{\mathrm{\acute et}}(A_{\overline{\mathbf Q}},
 \overline{\mathbf Q}_\ell)\right)^{F\text{-}\mathrm{ss}} .
\]
This includes inertia and monodromy. At $v\mid\ell$ use
potentially semistable periods. At a place of good reduction
the arithmetic Euler polynomial is
$\det(1-T\mathrm{Fr}_v\mid H^1)$ for geometric Frobenius,
read on those periods if $v\mid\ell$. The real parameter is
$(\operatorname{Ind}_{W_{\mathbf C}}^{W_{\mathbf R}}z^{-1})^{\oplus2}$.

The representation $\Pi^u$ is cuspidal if and only if
$D=\mathbf Q$. In this case it is the unitary spin transfer of a
general-type holomorphic cuspidal representation of
$\mathrm{GSp}_4(\mathbf A_{\mathbf Q})$ of scalar weight $(2,2)$
and centre $|\cdot|^2$, with the displayed spin parameters
at all finite places after arithmetic normalization. This
applies in particular if
$\operatorname{End}_{\overline{\mathbf Q}} A=\mathbf Z$.

\Needspace{5\baselineskip}
For $D\ne\mathbf Q$ the two unitary summands have weight two.
\begin{enumerate}
\item For $\mathbf Q\times\mathbf Q$ or a real quadratic field they
are distinct with trivial centres. If they have $t$ common finite
discrete-series places, the number of holomorphic cuspidal
representations of this weight and centre with the stated spin
parameters is zero for $t=0$ and $2^{t-1}$ otherwise.
\item For an imaginary quadratic field they are distinct and dual,
with inverse nontrivial centres. For $M_2(\mathbf Q)$ they are equal
with trivial centre. In neither case is there such a holomorphic
cuspidal representation.
\end{enumerate}
\end{theorem}

We use geometric Frobenius, the unitary local correspondence and
$\operatorname{HT}(\varepsilon_\ell)=-1$ for the cyclotomic character.
In particular the twist taking the spin transfer of the
$\mathrm{GSp}_4$ representation with centre $|\cdot|^2$ to the
arithmetic representation $\Pi$ is $|\det|^{-3/2}$.

The comparison at the bad primes determines the level in the
revised paramodular conjecture of Brumer and Kramer
\cite[Def.~8.1 and Conj.~8.2]{BKpara}.

\begin{corollary}[From abelian surfaces to paramodular newforms]\label{cor:paramodular}
\resultbookmark{2}{Corollary}{From abelian surfaces to paramodular newforms}
Let $A/\mathbf Q$ be an abelian surface of conductor $N$ with
$\operatorname{End}_{\mathbf Q}A=\mathbf Z$. Up to scaling there is
a unique holomorphic Siegel cusp eigenform $f$ of genus two and
scalar weight two, new at paramodular level $N$, whose spin Euler
factors in arithmetic normalization satisfy
\[
          L_p(s,f,\mathrm{spin})=L_p(s,A)
                  \qquad\text{for every prime }p .
\]
The Hecke eigenvalues of $f$ are rational, and $f$ is orthogonal
to the Gritsenko lifts. The map $A\mapsto [f]$ induces an injection
on $\mathbf Q$-isogeny classes.
\end{corollary}

\begin{proof}
We apply the argument of \cite[Lem.~10.3.1]{BCGP21} to the
general-type packet of Theorem~\ref{thm:main}. For the local
calculation we twist by $|\nu|^{-1}$, where $\nu$ is the
similitude. This makes the central character trivial without
changing the vectors fixed by any compact subgroup. At each
prime $p$ the unique paramodular member of the local packet
is the generic one. Its space of newvectors is a line and its
minimal level exponent equals the conductor exponent of its spin
parameter \cite[Prop.~7.5.1(1)--(3)]{BCGP25}.

Write $(r_p,\mathcal N_p)$ for the Weil--Deligne parameter of
$H^1(A)$ at $p$. Unramified twists and Frobenius semisimplification
preserve inertia and monodromy. By Theorem~\ref{thm:main} the
minimal exponent is therefore
\[
       \operatorname{Swan}(r_p)+4-\dim(\ker\mathcal N_p)^{I_p}
                    =v_p(N).
\]
In the original packet choose the generic member at each finite
place and the holomorphic member at infinity. Their tensor product
occurs with multiplicity one by \cite[Thm.~2.9.3]{BCGP21}.
The local newvectors and the scalar lowest weight line give $f$
with the stated Euler factors. General type places $f$ in the
orthogonal complement of the Gritsenko lifts, which are of
Saito--Kurokawa type \cite[\S10.3]{BCGP21}.

The good Euler factors determine the transfer by strong multiplicity
one on $\mathrm{GL}_4$. They thus determine the packet and, at
level $N$, the line spanned by $f$. By \eqref{eq:pospoly} the
spherical Hecke eigenvalues at the good primes are rational.
The space of cusp forms of this weight and level has a rational
model given by sections of the square of the Hodge line bundle
vanishing at the boundary. The Hecke correspondences act over
$\mathbf Q$. Hence the good eigenvalues cut out a rational line,
on which the Hecke operators at primes dividing $N$ also act by
rational scalars. Finally, the good Euler factors determine the
$\mathbf Q$-isogeny class of $A$ by Faltings' theorem \cite{Faltings}.
\end{proof}

\subsection{Recognizing the system at the limiting weight}

In the classification of Boxer, Calegari, Gee and Pilloni
\cite[Thm.~10.2.1]{BCGP25}, the two types requiring our main argument
are $\mathrm A$ and $\mathrm B[C_2]$. Their geometric endomorphism
algebras are $\mathbf Q$, $\mathbf Q\times\mathbf Q$ or a real
quadratic field, with rational invariants $\mathbf Q$. We work over
a totally real field $L$ whose normal closure preserves these
invariants. The final section handles the remaining types and the
count of holomorphic members.

For the moment let $X$ be a surface over a totally real field $F$
with just one place over $p$. A \emph{system} consists of simultaneous
Hecke eigenvalues. At $p$ we include the operators specified by our
choice of ordering or parabolic. A \emph{regular system} comes from
an algebraic automorphic representation with distinct Hodge--Tate
numbers at each embedding. The lists we use have the form
\[
                -a_i,\quad -b_i,\quad 1+b_i,\quad 1+a_i
                  \qquad (a_i>b_i\geq 0).
\]
We are interested in their limit at $a_i=b_i=0$.

\begin{definition*}[Window and primary summand]
Choose a strictly positive translation at $p$. A \emph{window} is
the part of the locally analytic complex in a bounded range of
finite slopes for this translation, chosen to contain the prescribed
slopes. After shrinking weight space as in \S\ref{sec:window} we
can separate clusters for other commuting operators as well.
In the cohomology of one fibre the \emph{primary summand} is the
simultaneous generalized eigenspace for our system, with all its
nilpotent actions.
\end{definition*}

At one fixed tame level we will establish three assertions, in order.
\begin{enumerate}
\item Regular systems approach the prescribed values and their Galois
representations converge in suitable bases.
\item A specified projection of the primary summand at the origin
of the window is nonzero.
\item The same good-place values occur in the coherent cohomology
of the canonical extension of the scalar Hilbert--Siegel bundle.
\end{enumerate}
Corollary~\ref{cor:early-nonzero} gives the first implication by
testing spectra at regular weights. The next theorem gives the second.
Once we have a coherent class, its degree is immaterial for
Lemma~\ref{lem:coherent}, which recovers a cuspidal representation
under the image hypotheses we verify for the target.

\stage{First application of the criterion}
Take the auxiliary surface $B/H$ of
Proposition~\ref{prop:independent-aux} and $p=2$. At the unique place
over $2$ the linear Frobenius obtained after one circuit of the
residue embeddings has two distinct unit roots $\alpha,\beta$.
We call this linear Frobenius the \emph{return}. At any sufficiently
small tame level fix the central character $|\cdot|_f^2$ on
the finite idèles.
Suppose that at the origin the window has nonzero cohomology with
the good Frobenius polynomials of $B$ at almost all places and
with ordered translation values
\[
                     (U_1,U_2)=(\alpha,\alpha\beta).
\]
The criterion produces a coherent class of compact weight one
at that level with the same good-place values and central character.
It applies to the entire primary summand in this example.

\stage{What changes at $3$}
After the local preparation in \S\ref{sec:fields}, the return
can have two, one or no slopes equal to zero. We write O (ordinary),
P (partially ordinary) and S (supersingular), respectively.
In P and S we use the trace
$\beta+q/\beta$ of the middle pair, where $q$ is the residue
cardinality.
This makes sense even when the two roots coincide. We also select a
summand using one element $g$ of the arithmetic Galois group. For
certain products of eigenvalues of the twisted conjugates at $g$,
let $e$ retain the full generalized eigenspaces. The rule in
\S\ref{sec:early-extreme} uses only these products, so it is available
before we identify the arithmetic action on the summand.

\begin{theorem}[From a window to a coherent class]
\label{thm:window-exit}
\resultbookmark{3}{Theorem}{From a window to a coherent class}
Take $(X,F,p)=(A_L,L,3)$ with the choices of \S\ref{sec:fields},
including any preliminary twist, or take $(X,F)=(B,H)$ as in
Proposition~\ref{prop:independent-aux} with $p=2$ or $3$.
Let $d=[F:\mathbf Q]$, let $q$ be the residue cardinality at the
unique place above $p$ and choose the return roots $\alpha,\beta$
as there. At any sufficiently small fixed tame level form the window
of \S\ref{sec:window} with central character $|\cdot|_f^2$ on the
finite idèles and individual good-place polynomials
\eqref{eq:pospoly} of $X$.
Use the row corresponding to its slopes.
\[
\begin{array}{c|c|c|c}
 & \text{weight coordinates}&\text{operators}&\text{values}\\\hline
 \mathrm O &(a_i,b_i)_{i=1}^d & U_1,U_2 &\alpha,\alpha\beta\\
 \mathrm P,\mathrm S &(a_i)_{i=1}^d,\ b=0&U,T&
                              \alpha,\alpha(\beta+q/\beta).
\end{array}
\]
In O the unit roots may coincide in the scalar case. In P and S
retain the entire generalized middle cluster. Apply the projection
$e$ of \S\ref{sec:early-extreme} to the primary summand in the
cohomology at the origin. In O one may take $e=1$.

If the image is nonzero, the cohomology of the canonical extension
of the scalar Hilbert--Siegel bundle of compact weight one at this
same tame level contains a nonzero class with the prescribed
central character and good-place values, as in
Lemma~\ref{lem:coherent}.
\end{theorem}

\subsection{Two applications and their order}

Theorem~\ref{thm:window-exit} is conditional on a nonvanishing
statement. For $A_L$ this is Theorem~\ref{thm:original-window}
on p.~\pageref{thm:original-window}. To prove it we first apply
the criterion to a surface whose conjugates have independent
connected derived images. The arrows on the left of the diagram
describe the change of prime for this surface. The two columns
meet over a common extension, where the two surfaces can be
compared modulo $3$.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\pdfbookmark[3]{Diagram. The two applications of the criterion}{diagram-criterion}
\phantomsection\label{map:criterion}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box,text width=5.4cm] (b) at (0,0) {Independent conjugates of $B/H$\\ordinary at $2$ and $3$};
\node[box,text width=5.4cm] (a) at (7.05,0) {The surface $A_L$\\local data at $3$};
\node[box,text width=5.4cm] (bc) at (0,-1.95) {Coherent system of $B$\\with full level at $3$};
\node[box,text width=5.4cm] (bp) at (0,-3.9) {Regular ordinary source at $3$\\over $H$};
\node[box,text width=5.4cm] (up) at (7.05,-3.9) {Definite unitary comparison\\over a common extension};
\node[box,text width=5.4cm] (seq) at (7.05,-5.85) {Regular systems over $L$\\at one tame level};
\node[box,text width=5.4cm] (win) at (0,-5.85) {Nonzero projected summand\\for $A_L$ at $3$};
\node[box,text width=5.4cm] (ac) at (0,-7.8) {Coherent system of $A_L$\\and cuspidal transfer over $L$};
\node[box,text width=5.4cm] (out) at (7.05,-7.8) {Specified descent to $\mathbf Q$\\and local parameters};
\draw[arr] (b)--node[lbl]{dyadic window and Theorem~\ref{thm:window-exit}}(bc);
\draw[arr] (bc)--node[lbl]{reverse cell argument at $3$}(bp);
\draw[arr] (bp)--(up);
\draw[arr] (a)--node[lbl]{local conditions and\\residual marking}(up);
\draw[arr] (up)--node[lbl]{support and specialization}(seq);
\draw[arr] (seq)--(win);
\draw[arr] (win)--node[lbl]{Theorem~\ref{thm:window-exit} at $3$ and Lemma~\ref{lem:coherent}}(ac);
\draw[arr] (ac)--(out);
\end{tikzpicture}

\small\itshape Theorem~\ref{thm:window-exit} is first applied to $B/H$ at $2$, then to $A_L$ at $3$.
\end{minipage}
\end{center}

The two applications require different amounts of information
about the arithmetic action. For $B/H$, independence lets us act
in a single tensor position. All the conjugates of $A_L$ come from
one surface over $\mathbf Q$. We must vary the level at carefully
chosen primes to separate the positions in this case. In particular
\S\ref{sec:switch} can be read using just the independent case of
the comparison, before any of the constructions of
\S\S\ref{sec:definite}--\ref{sec:original}.

\subsection{What the differential detects}

First consider an endomorphism $N$ of a two-dimensional space with
$Nf=e$ and $Ne=0$. Its kernel equals its image. On the direct sum
of the two one-dimensional constituents of this module the induced
operator is zero, so the entire space contributes to homology.
The characteristic polynomial in both cases is $X^2$. We will
encounter this distinction precisely where the Hodge--Tate numbers
coincide.

Choose a place above $p$ of the normal closure $F^*$ of $F$ and put
$\Sigma_F=\operatorname{Hom}(F,F^*)$. For the original Siegel coefficient
write $H_+$ for the generalized eigenspace of the total arithmetic
Sen operator at $-2d$ in degree $3d$. At the central weight the
infinitesimal operator in direction $i\in \Sigma_F$ acts on $H_+$ as
$-2+S_i$, where the $S_i$ commute and $S_i^2=0$.

Order $\Sigma_F$ and give $U_{\rm cl}$ a basis indexed by its subsets.
On the vector for $J\subset \Sigma_F$, the involution $c_i$ toggles
membership of $i$ with sign $(-1)^{\#\{j\in J:j<i\}}$.
These involutions anticommute in distinct directions. They turn
the $d$ square-zero operators into one differential on
$U_{\rm cl}\otimes H_+$,
\[
 Q=\sum_{i\in \Sigma_F}c_i\otimes S_i,\qquad
 Q^2=\sum_i 1\otimes S_i^2+
       \sum_{i<j}c_ic_j\otimes(S_iS_j-S_jS_i)=0.
\]
For a single embedding and $S_1=N$, the invertibility of $c_1$
gives exactly the distinction above. To calculate the homology
we must therefore retain the extensions in the primary summand.

\stage{Recovering one operator from the sum}
The Galois action initially gives only $\sum_i S_i$. With two
embeddings, vary the first weight by $z$ and keep the second fixed.
On a free module over $E[z]/(z^3)$ the two shifted operators $X,Y$
then satisfy
\[
 X^2=zX,\qquad Y^2=0,\qquad XY=YX .
\]
Writing $T=X+Y$, we find
\[
 T^2=zX+2XY,\qquad T^3=z^2X+3zXY,\qquad
 3zT^2-2T^3=z^2X .
\]
Suppose two constructions give the same $T$ over this ring.
Multiplication by $z^2$ kills the difference of their first
operators. On a free module the annihilator of $z^2$ consists
of multiples of $z$, so the two operators agree at $z=0$.
The sum now determines the second operator there as well.

For $d$ embeddings we work modulo $z^{2d-1}$ in each weight
direction (Lemma~\ref{lem:sen-transport}). The isomorphisms
intertwining the sums must all induce the same map at the
origin. Otherwise the resulting identities would concern
different identifications of $H_+$. In
\S\S\ref{sec:moving}--\ref{sec:tensor} we construct a single
comparison over the whole base and then restrict it.

\subsection{Two computations of the same homology}

Write $H(Q)=\ker Q/\operatorname{im}Q$. We will show that
$H(Q)$ contains a nonzero class and that the absence of the
coherent system would force $H(Q)$ to vanish. The two
computations take place in different models of the same
Hecke summand.

\stage{Producing a cycle}
Theorem~\ref{thm:finite-summand} recovers a tensor action from
matrices of the form $e\,w\,e$, where $w$ is an entire word in
arithmetic operators. For instance the difference between
$e\,w_1w_2\,e$ and $e\,w_1e w_2\,e$ is $e\,w_1(1-e)w_2\,e$. This term
can carry part of the extension we want to detect.

After the individual Sen operators have been recovered, the
relevant tensor factors have rank two. The calculation of
Proposition~\ref{prop:sen-defect} reduces to finding bases
$e_i,f_i$ in which the arithmetic operators take the form
\[
 N_i e_i=0,\qquad N_i f_i=t_i e_i,\qquad t_i\in\mathfrak p .
\]
Every vector in the component indexed by
$e_1\otimes\cdots\otimes e_d$ is a cycle. Only a term with
exactly one $f_i$ can contribute to this component of a
boundary, and its contribution is divisible by $t_i$.
Choose a coefficient in the multiplicity module with nonzero
image modulo $\mathfrak p$. The resulting cycle survives.

A repeated root may prevent us from choosing the first line
in a family at the given point. We set the weights to zero and
retain the auxiliary variables. Lemma~\ref{lem:actual-cut} supplies
a prime on the support where the required bases exist after a
flat extension. Why is a cycle there enough? If $Q$ were exact
at the original point, we could lift a contracting homotopy
from the residue field to the free family. The homotopy identity
would have an invertible endomorphism on the right, so exactness
would persist in the family and after the flat extension. This
contradicts the cycle just constructed.

\stage{Testing for a coherent class}
On the flag variety we replace the complex in each direction
by one with a subcomplex $A'$ and quotient $T$ on which the
shifted operator factors as
\[
                C\twoheadrightarrow T
                   \xrightarrow{\ \sigma\ } A'\hookrightarrow C .
\]
This factorization makes the square zero on cochains. The cone of
$\sigma$ compares with the smooth coefficient $\omega$, up to
terms of shifted weights which our eigenvalues exclude. Taking the
cone of the entire composite would leave an extra $A'$ in the
source and an extra $T$ in the target.

Take a finite array of copies of the resulting complex. Between
successive columns put the signed sum of the individual operators.
Proposition~\ref{prop:wall-detection} computes the same total degree
in two ways.
\begin{enumerate}
\item By columns, the internal cohomology occupies just one row.
At a middle column we read off $H(Q)$.
\item By diagonals, the interior terms are products of the local
cones of $\sigma$. They vanish if the smooth system is absent.
We take enough columns to put the incomplete end diagonals
outside the degree under consideration.
\end{enumerate}
Absence of a coherent class would thus imply $H(Q)=0$.

This explains the order of the argument. In Part~II we choose a
finite projective model, remove boundary contributions by two
spherical tests and isolate the row of degree $3d$ by the extreme
Sen values. Only then can we recover the matrices on this row and
make the two calculations of Part~III.

\subsection{Changing the coefficient prime}

We now turn to the nonvanishing hypothesis. The two fields in
the first row above $\mathbf Q$ in the following diagram serve
different purposes. The completion of $L$ at $3$ gives the local
data for $A$. Its normal closure $M$ is solvable and preserves
the required image, so we can descend through $M$ in
\S\ref{sec:descent}. We choose $H$ to construct a surface which
allows us to begin at $2$ and continue at $3$.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\pdfbookmark[3]{Diagram. The fields of the two surfaces}{diagram-fields}
\phantomsection\label{map:fields}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box] (q) at (0,0) {$\mathbf Q$};
\node[box] (l) at (-2.5,1.1) {$L$};
\node[box] (h) at (2.5,1.1) {$H$};
\node[box] (m) at (-2.5,2.45) {$M$};
\node[box] (hs) at (2.5,2.45) {$H^*$};
\node[box] (t) at (0,3.6) {$T\supset MH^*$};
\node[box] (f) at (0,4.9) {$K_{\rm CM}=TJ_0$};
\draw[black,semithick] (q)--(l)--(m)--(t)--(hs)--(h)--(q);
\draw[black,semithick] (t)--node[lbl,right]{CM quadratic}(f);
\node[left=3mm of l,font=\small] {$A_L$};
\node[right=3mm of h,font=\small] {$B/H$};
\node[left=3mm of m,font=\small] {normal closure};
\node[right=3mm of hs,font=\small] {normal closure};
\end{tikzpicture}

\small\itshape Lines denote inclusions, with the larger field above.
The factor $J_0$ is imaginary quadratic.
\end{minipage}
\end{center}

At $3$ we want $B[3]$ to have prescribed symplectic structure.
The degree of a polarization of $A$ may be divisible by $3$,
in which case the pairing on the given lattice can become
degenerate modulo $3$. We choose a stable lattice with perfect
pairing whose reduction $W_{\rm res}$ realizes the
semisimplification of $A[3]$. Proposition~\ref{prop:independent-aux}
identifies $B[3]$ over $H$ with $W_{\rm res}$. At $2$ it gives
$B[2]$ an image to which residual modularity applies.

Starting at $2$, ordinary lifting gives regular systems tending
to the data of $B$. Theorem~\ref{thm:window-exit} then gives a
coherent class with full level at $3$. Its algebraic Hecke data
can be read at $3$. We use the cell calculation in the reverse
direction here. If the ordinary window at $3$ vanished, the
smooth class would vanish too. Specializing the resulting
nonzero window at separated weights gives the regular ordinary
systems of Proposition~\ref{prop:two-to-three}.

\subsection{From the auxiliary surface to the original level}

The field $K_{\rm CM}$ in the diagram is where we compare
representations on a definite unitary group. Our source $x'$
comes from the ordinary forms just constructed. Our target $x$
is the restriction of the representation of $A$ with the common
twist. To obtain forms over $L$ we vary the auxiliary level
and follow the support of the resulting module in four steps.

\begin{enumerate}
\item \emph{Find a common specialization.}
In \S\ref{sec:axes} we join each of two integral points to
the same arc in the special fibre. When the interchange is
cyclotomic we must first replace $x$ by a nearby point
(Lemma~\ref{lem:replacement}). The Gram determinant of the trace
pairing is nonzero at the generic point of the arc, allowing
us to recover matrices from traces.
\item \emph{Select a component of the support.}
The local conditions of \S\ref{sec:labels} specify which
components to use. In \S\ref{sec:matched} we pass from trivial
to tame type and back. A dimension argument at each passage
puts a whole component in the support. We can keep the ordering
in O, and in P a middle block of rank two suffices.
\item \emph{Recover a first line in S.}
The supersingular target can lack a stable plane of the kind
used at the source. We keep all four characters on the compact
tower. A tangent calculation at a crossing and a comparison at
transverse filtrations put the required first character on the
support. At this stage we have vectors in a window.
\item \emph{Produce regular points over $L$.}
A finite map near the centre lets us prescribe regular weights
and remove the auxiliary levels. At these weights we prove the
highest-weight relations on actual vectors. Regular descent
then gives systems at one tame level over $L$, to which we can
apply Corollary~\ref{cor:early-nonzero}.
\end{enumerate}

The auxiliary places in this construction carry support from
$x'$ to regular points. In the calculation of $H(Q)$ they let
us act on a single tensor position in a space already known
to be nonzero. The two constructions each end with an augmentation
returning to the level from which that construction started.

\subsection{Terminology and conventions}

\begin{definition*}[Operators at a fixed level]
An embedding $i$ specifies both a weight direction and a Sen
operator. A \emph{spherical test} cuts out a system using polynomials
in unramified Hecke operators at good auxiliary places. In
\S\ref{sec:two-tests} the same two places serve for the classical
boundary and for opens of the flag variety.
\end{definition*}

\begin{definition*}[Extreme parts and compression]
In each degree the \emph{positive} and \emph{negative extreme parts}
are the generalized eigenspaces of the total arithmetic Sen operator
for $-2d$ and $-3d$, respectively. The projector $e$ of
\S\ref{sec:early-extreme} uses the spectrum of the group element $g$.
Proposition~\ref{prop:fixed-ends} compares the relevant ranks without
identifying the projectors. The \emph{compression} of a word $w$
is the action of $e\,w\,e$ on the image of $e$. We call the two
occurrences of $e$ the \emph{end projections}.
\end{definition*}

\begin{definition*}[Changing the level]
The \emph{old} data are those present before adding the auxiliary
primes under consideration. An \emph{old local condition} is a
locus in the deformation space at such a place, with any retained
character and frame coordinates. A \emph{batch} consists of moving
primes introduced together, their number fixed from stage to stage.
\end{definition*}

\Needspace{6\baselineskip}
\begin{definition*}[Marks and probes]
A \emph{mark} in \S\ref{sec:marks} records a choice of Frobenius
and tame inertia generator at a new place in the group at that
stage. A \emph{probe} is a sequence of degree-one places with a
prescribed Frobenius limit of simple spectrum. At each stage we
change level at just that place of $L$ above its rational prime.
Its inertia then singles out one tensor position in
\S\ref{sec:tensor}.
\end{definition*}

\Needspace{6\baselineskip}
\begin{definition*}[Integral points and the arc]
An \emph{axis} in \S\ref{sec:axes} is either of our integral
points viewed as a map from the spectrum of the coefficient
valuation ring. The common \emph{arc} maps
$\operatorname{Spec}\mathbb F[[t]]$ to the special fibre through the
residual point, with $\mathbb F$ the residue field. At the generic point
the trace Gram determinant is nonzero.
\end{definition*}

\Needspace{7\baselineskip}
\begin{definition*}[Crossing and middle shift]
At the \emph{crossing} in \S\ref{sec:saturation} the flag
of the two planes has induced order $(1,2,1,2)$. We seek
characters specifying $(1,1,2,2)$ on the same filtered
module. The \emph{middle shift} exchanges the filtration
numbers of the second and third characters at one embedding,
leaving the smooth parameters fixed. The simple-root
derivative acts in one direction. Lifting a vector through
it gives the reverse implication for occurrence.
\end{definition*}

\stage{Local choices}
The field to be avoided when forming a normal closure is specified
in \S\ref{sec:realization}. The first Hom and its orthogonal
quotient are defined in \S\ref{sec:incidence}. For the conventions
on multicone degrees see \S\ref{subsec:flag-open}, and for the real
field $T_0$ before the last cyclic extension see \S\ref{sec:axes}.

\stage{Cohomology and signs}
Full cohomology is distinguished from its cuspidal or compactly
supported variants. For coherent cohomology we specify canonical
or subcanonical extension. We reserve \emph{ordinary} for slopes
and the corresponding projections. Our signs are
$\Theta(\varepsilon)=1$ and $\operatorname{HT}(\varepsilon)=-1$.

\subsection{The inputs from Boxer, Calegari, Gee and Pilloni}

We use the numbering of \cite{BCGP25} in the 241-page revision
of 28 October 2026 on Vincent Pilloni's website at Universit\'e
Paris-Saclay. The \hyperlink{bcgp-guide}{concordance} compares
its numbering with that of the archived preprint. In particular
the distinction affects the local result used in \S\ref{sec:descent}.
\begin{center}\small
\begin{tabular}{@{}p{.24\linewidth}p{.69\linewidth}@{}}
\toprule
Part of \cite{BCGP25} & Use here\\
\midrule
\S\S3--4 & The coefficient functors, the calculation on flag
cells and the comparison of the two local charts in
\S\S\ref{sec:two-tests}, \ref{sec:concentration} and \ref{sec:wall}.\\[3pt]
\S\S5, 8 & The residual dyadic input and the ordinary deformation
ring used for $B$ in \S\ref{sec:switch}.\\[3pt]
\S7 & The regular-weight descent and level argument used in
Lemma~\ref{lem:regular-descent}.\\[3pt]
Theorem 10.2.1 & The division into Galois types and the
complementary modularity cases of \S\ref{sec:descent}.\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\pdfbookmark[1]{Notation}{notguide}
\stage{Notation used across sections}
The last column gives the section where we construct each object.
The field $F$ is totally real, $F^*$ denotes its normal closure,
and we put $M=L^*$. The definite comparison takes place over
the CM field $K_{\rm CM}=TJ_0$. The first group of symbols specifies
the input to Theorem~\ref{thm:window-exit}.
\begin{center}
\small
\begin{tabular}{@{}p{.20\linewidth}p{.64\linewidth}r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
\multicolumn{3}{@{}l}{\emph{The system at a fixed level}}\\[4pt]
$V_\ell(X),P_v$ & First \'etale cohomology and its good
Frobenius polynomial & \ref{sec:coherent}\\[4pt]
$\xi,\chi$ & Action on the geometric endomorphisms of $A$,
and the mod-three cyclotomic character & \ref{sec:fields}\\[4pt]
$F^*,\Sigma_F,d$ & Normal closure, embeddings $F\hookrightarrow F^*$
and their number & \ref{sec:early-extreme}\\[4pt]
$\Phi,\alpha,\beta$ & Linear return and the chosen roots at
the coefficient place & \ref{sec:fields}\\[4pt]
$I,I^+$ & Iwahori at $p$ and its pro-$p$ Iwahori subgroup
& \ref{subsec:fixed-weight}\\[4pt]
$U_1,U_2$ & Ordered arithmetic translations in O, with $U_1=U$
& \ref{sec:window}\\[4pt]
$U,T$ & First translation and the operator recording the
unordered middle pair in P and S & \ref{sec:window}\\[4pt]
$g,e$ & Separating arithmetic element and its selected
spectral projection & \ref{sec:early-extreme}\\[4pt]
\midrule
\multicolumn{3}{@{}l}{\emph{Arithmetic and geometry at the limiting weight}}\\[4pt]
$Y$ & Auxiliary variables retained after setting the weight
coordinates to zero & \ref{sec:moving}\\[4pt]
$W,\mathcal V$ & Completed weight ring and original
projected module & \ref{sec:concentration}\\[4pt]
$H_+$ & Positive Sen part in degree $3d$ at the original
point & \ref{sec:sen}\\[4pt]
$\mathscr C,\mathscr D$ & Central image on the lifted module
and the multiplicity module & \ref{sec:tensor}\\[4pt]
$S_i,N_i$ & Shifted geometric operator and the rank-two
arithmetic matrix to which it is compared & \ref{sec:sen}\\[4pt]
$U_{\rm cl},c_i,Q$ & Space indexed by subsets, signed toggles
and the differential $\sum_i c_i\otimes S_i$ & \ref{sec:sen}\\[4pt]
$A'_i,T_i,K_i$ & Subcomplex, quotient and cone of the induced
arrow from quotient to subcomplex & \ref{sec:wall}\\[4pt]
\midrule
\multicolumn{3}{@{}l}{\emph{The construction of regular points}}\\[4pt]
$W_{\rm res}$ & Residual symplectic module used to prescribe
the three-torsion of $B$ & \ref{sec:marking}\\[4pt]
$L,M,H,H^*$ & Base of the target, its normal closure, base of
the auxiliary surface and its normal closure & \ref{sec:fields}\\[4pt]
$T,K_{\rm CM}$ & Common real extension and the CM extension
$TJ_0$ used for the unitary group & \ref{sec:definite}\\[4pt]
$x',x$ & Automorphic source and restricted, twisted target
on the definite side & \ref{sec:definite}\\[4pt]
$\mathscr R_{\det},\mathcal B$ & Determinant source and ring with
actual matrices & \ref{sec:matched}\\[4pt]
$\Sigma_4$ & Support in four characters on the compact tower
& \ref{sec:saturation}\\[4pt]
$\mathbb D_{\rm wt},\mathscr X$ & Weight disc and chosen component over $L$
in the construction of regular points & \ref{sec:original}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\pdfbookmark[0]{Contents and reading guide}{contentsguide}
\setcounter{tocdepth}{1}
\begingroup
\linespread{.98}\small
\tableofcontents
\endgroup
\par\removelastskip\bigskip
\noindent\centerline{\scshape Where to enter the proof}\par
\stage{The classicality criterion}
Read Theorem~\ref{thm:window-exit} alongside its proof on
p.~\pageref{proof:criterion}. The cycle of Proposition~\ref{prop:sen-defect}
and the two filtrations of Proposition~\ref{prop:wall-detection}
concern the same differential by Lemma~\ref{lem:sen-transport}.

\stage{The two boundary calculations}
For the multiplicity bound $4^d$ read
\S\S\ref{subsec:cuspidal-injection}--\ref{subsec:regular-packet}.
For concentration, follow Proposition~\ref{prop:open-boundary}
on flag opens to Lemma~\ref{lem:cell-boundary} on cells and the
degree table on p.~\pageref{tab:cell-degrees}.

\stage{The nonzero input}
Start with Theorem~\ref{thm:original-window} and the diagram on
p.~\pageref{map:construction}. It connects Propositions~\ref{prop:two-to-three},
\ref{prop:unitary-source}, \ref{prop:arc} and \ref{prop:matched}.
For the relative lifting argument see the square on
p.~\pageref{map:extension}. Only S requires Proposition~\ref{prop:saturation}.

\stage{The automorphic conclusions}
Lemma~\ref{lem:coherent} passes from a coherent class to a cuspidal
representation. Proposition~\ref{prop:places} treats the bad places
and Proposition~\ref{prop:descent} selects the descent to $\mathbf Q$.
For the conclusion of Theorem~\ref{thm:main} see p.~\pageref{proof:modularity},
and for the paramodular level see Corollary~\ref{cor:paramodular}.

\partmark{I}{The automorphic criterion and its local data}
\section{What a coherent class determines}
\label{sec:coherent}
\running{From coherent cohomology to a cuspidal transfer}

The conclusion of \S\ref{sec:wall} will give us a nonzero class
without specifying its degree. We shall use just two invariants
of this class, its Hecke eigenvalues at the good places and its
infinitesimal character at infinity. Together they determine a
cuspidal transfer (Lemma~\ref{lem:coherent}). We can then choose
the holomorphic member of the packet independently of the original
degree (Lemma~\ref{lem:packet}). To complete the passage from a
class to a representation, Proposition~\ref{prop:places} recovers
monodromy at the bad places.

\subsection{The spherical polynomial and the real character}

Reciprocity takes a uniformizer to geometric Frobenius. For an
abelian surface $X/F$ and a good place $v\nmid\ell$ write
\[
 V_\ell(X)=H^1_{\mathrm{\acute et}}
 (X_{\overline F},\overline{\mathbf Q}_\ell),\qquad
 P_v(X;Z)=\det(Z-\mathrm{Fr}_v\mid V_\ell(X)).
\]
$P_v$ is monic in $Z$. Its reciprocal polynomial is the Euler
polynomial in Theorem~\ref{thm:main}. Denote the similitude by
$\nu$ and use a superscript $u$ for unitary normalization.
At infinity put
$I_1=\operatorname{Ind}_{W_{\mathbf C}}^{W_{\mathbf R}}(z/|z|)$.

At a spherical place write $K_v=\mathrm{GSp}_4(\mathcal O_v)$,
$q=Nv$ and $[t]$ for the sum over $K_vtK_v/K_v$. Pair the
first basis vector with the last. For any uniformizer $\varpi$
the three operators we need are
\[
 \begin{aligned}
  T_0&=[\varpi\,1_4],\qquad
  T_1=[\operatorname{diag}(1,1,\varpi,\varpi)],\\
  T_2&=[\operatorname{diag}(\varpi,1,\varpi^2,\varpi)] .
 \end{aligned}
\]
The double cosets are independent of the uniformizer. For spin
roots scaled by $q^{3/2}$, the split Satake calculation of
\cite[\S1.8.28]{BCGP25} gives elementary symmetric functions
$T_1$, $qT_2+(q^3+q)T_0$ in degrees one and two. The diagonals
above are Weyl conjugate to the representatives there. The
pairwise product of reciprocal partners is $z=q^3T_0$, so the
last two functions are $zT_1$ and $z^2$. Our choice of centre
sets $T_0=q^{-2}$, giving $z=q$.

\begin{lemma}[Coherent occurrence]\label{lem:coherent}
\resultbookmark{3}{Lemma}{Coherent occurrence}
Suppose $F$ is totally real. Assume that $V_\ell(X)$ is absolutely
irreducible for one $\ell$ and that its image on every open subgroup
contains an element with four distinct eigenvalues.
At some neat finite level suppose the cohomology of the canonical
extension of the scalar Hilbert--Siegel bundle, in some degree, has a
nonzero generalized Hecke summand satisfying the following conditions.
\begin{enumerate}
\item At each real place the compact weight is $k=1$ or $2$.
On the finite idèles the central character is $|\cdot|_f^2$.
\item Outside a finite set, at each individual place of $F$ the
positive spherical operators have residual polynomial
\begin{equation}\label{eq:pospoly}
 Z^4-T_1Z^3+\{qT_2+(q^3+q)T_0\}Z^2-qT_1Z+q^2
 =P_v(X;Z),\qquad T_0=q^{-2},\quad q=Nv .
\end{equation}
\end{enumerate}
Then there is a unitary cuspidal representation $\Pi_F^u$ of
$\mathrm{GL}_4(\mathbf A_F)$ of symplectic type with multiplier one,
with real parameters $I_1\oplus I_1$, and with Satake roots the roots of
$P_v(X;Z)$ divided by $\sqrt q$ at almost all $v$.
\end{lemma}

\begin{proof}
\stage{Keeping every good-place eigenvalue}
We pass to complex coefficients at the fixed level. The bundle,
the toroidal compactification and the Hecke correspondences have
algebraic models. For each correspondence choose common refinements.
Proper coherent base change and GAGA then identify the action after
extension of scalars.

Only finitely many operators are needed to span the image of the
good Hecke algebra on this cohomology. Take the primary decomposition
for them over $\overline{\mathbf Q}$. Rationality of
\eqref{eq:pospoly} specifies the same summand over the original
coefficient field and over $\mathbf C$. In particular the latter
summand is nonzero and has the required values even at the places
omitted from the spanning set. This argument takes place entirely
on the fibre.

\stage{Removing the centre}
We want to apply the automorphic description of coherent
cohomology to $G=\operatorname{Res}_{F/\mathbf Q}\mathrm{PGSp}_4$.
Since $\nu(z)=z^2$ on scalars, the twist by $|\nu|_f^{-1}$
cancels this central character on the finite idèles. The spin polynomial before
unitarization uses $|\nu|^{-3/2}$ \cite[\S\S2.4, 2.7]{BCGP21}.
The twist thus leaves the roots of $P_v$ divided by $\sqrt q$.
At infinity extend the scalar compact type by $\det^k\nu^{-k}$,
using the dual convention for the bundle. This extension is
trivial on scalars.

Take the image of the level in the adjoint group, pulling back
to a smaller neat level if necessary. The centre of the covering
similitude group is an induced torus, so rational and local elements
of the quotient lift. On the open variety any two lifts of a point
differ by a scalar once we lift its rational identification and
level element. Hence the fibres are orbits of the finite idelic
centre. Its action factors through a quotient of a ray class group,
since rational scalars and central level units act trivially.
The twisted character projector is averaging over this finite
quotient, giving the adjoint bundle component by component.

This description extends over a cusp. There the canonical bundle
extension comes by pullback from the base of the torus embedding
\cite[Def.~1.5]{Su}. Changing the translation lattice by finite
index with the fan fixed gives a finite monomial map. Its
invariants pick out the monomials in the smaller character lattice.
The projection formula and exactness of finite invariants give the
same pullback and trace comparison as on the interior. Common
smooth refinements preserve cohomology \cite[Prop.~1.7]{Su}.
At spherical places integral compact elements lift modulo integral
scalars, so the good Hecke sums have the same coset counts.

\stage{Why the degree can be left open}
The trivial centre of $G$ satisfies the split-centre condition of
\cite[\S1.1]{Su}. We may therefore compute with all automorphic
forms $\mathcal A(G)^K$ at this level by \cite[Thm.~5.7]{Su}.
Let $K_o$ stabilize the base point and write
$\mathfrak q=\mathfrak k+\mathfrak p^-$ with
$\mathfrak p^-$ the antiholomorphic tangent space. Induction
of the relative Chevalley--Eilenberg resolution computes the
cohomology as relative $\operatorname{Ext}$ from
\[
             U(\mathfrak g)\otimes_{U(\mathfrak q)}\det^k
                     \quad\text{to}\quad\mathcal A(G)^K .
\]
The two actions of the infinitesimal centre agree in every
$\operatorname{Ext}$ degree. On the first argument the positive
system containing $\mathfrak p^-$ with compact positive root
$e_1-e_2$ has half-sum $(-1,-2)$. Adding $(k,k)$ gives
$(0,-1)$ or $(1,0)$, in the same Weyl orbit. The four spin weights
$(\pm e_1\pm e_2)/2$ consequently give the same list in both cases,
\begin{equation}\label{eq:fourreal}
                 -1/2,\ -1/2,\ 1/2,\ 1/2 .
\end{equation}

\stage{An eigenform with these invariants}
Project to the resulting generalized infinitesimal character.
All other characters contribute zero by the equality of the two
central actions. A cocycle for our nonzero class has function values
in finitely many compact types killed by a fixed power of the central
ideal. Harish-Chandra finiteness \cite[\S4.3(i)]{BJ} makes their span
under the Hecke operators and the infinitesimal centre finite
dimensional.

The primary projector on this span commutes with passage to
cohomology. It must therefore be nonzero on some function value.
The commuting operators on its image have a simultaneous eigenvector
$f$, an automorphic form with both exact characters. The argument
will only use these characters, so $f$ need not itself represent
the given class.

\stage{A nonzero constant term would give a cuspidal Levi representation}
Suppose $f$ fails to be cuspidal. Pull it back to the similitude
group and take a proper parabolic $P=MN$ minimal among those
with nonzero constant term. For a compact translate $k'$ which
is trivial at the good places we may arrange that
\[
                   F_0(m)=\delta_P(m)^{-1/2} f_P(mk')
\]
is nonzero. Minimality makes $F_0$ cuspidal on $M$.

To use the finite data and \eqref{eq:fourreal} on the same Levi
blocks we check the effect of $\delta_P^{-1/2}$ in both calculations.
At a good place integration in $nak$ coordinates gives the spherical
transform
\[
              h\longmapsto
                 \delta_P(a)^{-1/2}\int_{N_v}h(na)\,dn .
\]
At infinity project $z$ in the infinitesimal centre to $z_M$ using
the PBW order $\mathfrak n,\mathfrak m,\bar{\mathfrak n}$. The
parabolic grading puts the discarded terms in
$\mathfrak n U(\mathfrak g)$. Left differentiation reverses products,
so these terms kill a left $N$-invariant function. Right and left
central differentiation agree. Writing $\rho_P=\tfrac12 d\log\delta_P$,
the normalization replaces $Y$ by $Y+\rho_P(Y)$ for $Y\in\mathfrak m$.
With $\bar{\mathfrak n}$ positive this takes the shift
$\rho_M-\rho_P$ to $\rho_M$. Thus the two sets of characters are
related by the same dual Levi embedding.

We must still isolate a character of the adelic centre of $M$.
The Levi infinitesimal centre is finite over the image of the
full centre by the inclusion of the Weyl-invariant rings. In
particular the enveloping algebra of the real central Lie algebra
generates a finite-dimensional space from $F_0$. In a basis of
this space the derivatives have constant matrices. Along each
one-parameter group the corresponding matrix exponential therefore
gives the translates. This handles the real identity component.
The remaining quotient by this component, rational points and
open central level is finite since the centre is a product of
restrictions of scalars of $\mathbf G_m$.

Choose an adelic central eigencharacter and an infinitesimal
one in this finite-dimensional space. Both eigencharacters
from the full group are preserved. Finiteness at the fixed
compact types and level now gives a simultaneous eigenvector for
the Levi spherical operators. Remove the real norm powers from
the central character, take a nonzero projection in the cuspidal
spectrum and restore those powers. This gives the required
cuspidal Levi representation.

\stage{Two incompatible spectra}
The spin representations on the two maximal dual Levis have
the forms
\[
       (a,B,\nu/a),\qquad (B,\nu B^{-t}).
\]
At multiplier one any proper Levi therefore supplies either a
character summand or two blocks $B\oplus B^\vee$ of dimension two.
The determinant of each block has absolute value one at every
good place by the Weil bounds for $X$ in unitary normalization.
Its real norm exponent is zero. For a character summand the
archimedean exponent would then be purely imaginary, contrary
to \eqref{eq:fourreal}.

For $B$ the two exponents in \eqref{eq:fourreal} are real and
their sum has real part zero. Thus $\det B$ has zero differential
at every real place and factors through a ray class group.
At good Frobenius elements in the kernel of this finite character
the roots of $B$ are $\lambda,\lambda^{-1}$, the same multiset
as for $B^\vee$. The full polynomial is
\[
                    \big((Z-\lambda)(Z-\lambda^{-1})\big)^2 .
\]
Undoing the common scalar normalization preserves the vanishing
of its discriminant. Chebotarev and continuity force this
vanishing for $V_\ell(X)$ on an open subgroup, contrary to
our simple-spectrum hypothesis. This proves cuspidality.

\stage{The transfer and its archimedean parameter}
We now use the discrete spectrum description of
\cite[\S2.9]{BCGP21}. For its trace formula input see
\cite[\S1.6]{BCGP25} and, for the twisted weighted fundamental
lemma singled out there, \cite[\S1.14, pp.~14--15]{HD}.
One may specify the local test functions separately at a finite
set including the places above $2$ and $3$. The weighted
fundamental lemma enters at the hyperspecial factors outside
this set. Proposition~\ref{prop:places} will compare parameters
also at the places in the set.

Choose an irreducible cuspidal constituent with the characters
of $f$ and twist by $|\nu|$. For $k_v=l_v=2$, any type other
than general type would give a reducible Galois system with
the arithmetic good-place polynomials of $X$ by
\cite[Lem.~2.9.1]{BCGP21}. Chebotarev and Brauer--Nesbitt would
contradict absolute irreducibility. The general-type transfer
of \cite[\S2.9]{BCGP21} gives, after unitarization, a cuspidal
symplectic representation.

For a unitary cuspidal representation of $\mathrm{GL}_4$ the
real parts of the Langlands exponents have absolute value at most
$9/22$ by \cite[Def.~1, Thm.~1]{BB}. A one-dimensional Weil
summand would have real part $\pm1/2$ by \eqref{eq:fourreal}.
Each two-dimensional summand has infinitesimal exponents
$s\pm n/2$ with $n\ge1$. The only available pair is
$-1/2,1/2$, so $s=0$ and $n=1$. This gives $I_1\oplus I_1$.
\end{proof}

\subsection{Choosing the holomorphic member}

We know the infinitesimal character of the original form. The
transfer now lets us prescribe a lowest compact type. We allow
a finite order multiplier to cover the later descent argument.

\begin{lemma}[Packet and realization]\label{lem:packet}
\resultbookmark{3}{Lemma}{Packet and realization}
Let $\Sigma$ be a unitary cuspidal representation of
$\mathrm{GL}_4(\mathbf A_F)$ with real parameters $I_1\oplus I_1$,
where $F$ is totally real. Suppose that
$L^S(s,\Sigma,\wedge^2\otimes\eta^{-1})$ has a pole at one for a
finite order character $\eta$ trivial at infinity. There is a holomorphic
cuspidal member on $\mathrm{GSp}_4$ of weight $(2,2)$, centre
$\eta|\cdot|^2$, with unitary spin transfer $\Sigma$.
For each sufficiently large rational prime $\ell$ there is a continuous
semisimple four-dimensional representation $R_\ell$ of $G_F$ such that
for $v\nmid\ell$
\[
 \iota_\ell\operatorname{WD}_v(R_\ell)^{\mathrm{ss}}
 \simeq \operatorname{rec}_v(\Sigma_v|\det|^{-1/2})^{\mathrm{ss}} .
\]
Here $\mathrm{ss}$ remembers the semisimple Weil action and
forgets the monodromy operator.
\end{lemma}

\begin{proof}
For the general-type packet theorem we first check algebraicity.
Arrange the entries of \eqref{eq:fourreal} in decreasing order
and subtract the half-sum for $\mathrm{GL}_4$.
\[
 (\tfrac12,\tfrac12,-\tfrac12,-\tfrac12)
       -(\tfrac32,\tfrac12,-\tfrac12,-\tfrac32)=(-1,0,0,1).
\]
Thus $\Sigma$ is C-algebraic even at this singular infinitesimal
character. We can choose the local members of the cuspidal packet
by \cite[Thm.~2.9.3]{BCGP21}, taking them spherical almost
everywhere.

At a real place the alternating form on $I_1\oplus I_1$ amounts
to a nonsingular symmetric form on its multiplicity space, unique
up to isometry. The two characters of $W_{\mathbf C}$ in $I_1$
give two lines exchanged by $j$. Since $j^2$ acts by $-1$,
the determinant of $j$ is $+1$, giving the required similitude
on each plane. Take the holomorphic limit of
\cite[(3.2)--(3.5)]{Mok} with $(w;m_1,m_2)=(0;1,0)$.

Twisting by $|\nu|$ gives $(-2;1,0)$ in Mok's convention and
$(2;1,0)$ in \cite[\S2.6]{BCGP21}, which uses the opposite sign
for $w$. Both yield $|a|^2$ at a real scalar $a$ and lowest
compact type $(m_1+1,m_2+2)=(2,2)$.

For all sufficiently large $\ell$ the places over $\ell$ are
spherical, giving Hypothesis~4.2 of \cite{Mok}. Apply Theorems~4.6
and~4.11 and equations (4.9) and (4.17) there. The factor
$|\nu|^{-3/2}$ of the Galois realization combines with the
$|\nu|$ just introduced to give $|\det|^{-1/2}$ on the transfer.
\end{proof}

\subsection{The missing monodromy operator}

For $H^1$ of a surface, only three absolute values of Frobenius
roots can occur in a pure local parameter. The two outer ones
force a very particular shape for the monodromy operator.

\begin{proposition}[All finite places]\label{prop:places}
\resultbookmark{3}{Proposition}{All finite places}
Suppose $\Sigma$ in Lemma~\ref{lem:packet} has multiplier one and
matches the unitary good roots of $X/F$ almost everywhere.
Then for every finite $v$, every $\ell$ and every comparison isomorphism,
\begin{equation}\label{eq:allwd}
 \operatorname{rec}_v(\Sigma_v|\det|^{-1/2})
 \simeq \iota_\ell\operatorname{WD}_v(V_\ell(X))^{F\text{-}\mathrm{ss}} .
\end{equation}
This is an isomorphism including inertia, monodromy and the symplectic
form of multiplier $|\cdot|^{-1}$. The local member at any prescribed
good finite place may be taken spherical.
\end{proposition}

\begin{proof}
Choose two distinct coefficient primes as in Lemma~\ref{lem:packet}.
At almost all places $R_\ell$ and $V_\ell(X)$ have the same
polynomials. For each prime, semisimplicity \cite{Faltings} and
Chebotarev identify these representations. Given any finite place
$v$, at least one of the two primes is prime to $v$. Use it in
Lemma~\ref{lem:packet}. This identifies the semisimple Weil
actions at $v$, including inertia. We can now compare the two
monodromy operators on a common space.

\stage{The two outer weights}
In unitary normalization let $W_j$ be the part with Frobenius
roots of absolute value $q^j$. A power of Frobenius centralizes
finite inertia, so the $W_j$ are Weil submodules. The geometric
parameter is pure of weight zero in this normalization
\cite[Prop.~2.8.1]{BCGP21}. Semistable reduction gives
\[
 \begin{array}{c|ccc}
      &\text{lattice}&\text{abelian}&\text{toric}\\ \hline
 \text{unnormalized weight}&0&1&2\\
 j\text{ after unitary normalization}&-1/2&0&1/2
 \end{array}
\]
Monodromy lowers weight by two and hence has square zero.
Its only possible nonzero component joins the last column to
the first. Purity makes this an isomorphism with the Weil twist
\[
              N:\ |\cdot|\otimes W_{1/2}\xrightarrow{\ \sim\ }W_{-1/2}.
\]

Consider a tempered segment of length $r$ in the automorphic
parameter. Its endpoints differ in exponent by $r-1$, whereas
the available exponents span an interval of length one. This
bounds $r$ by two. The real shift of its centre has absolute
value at most $9/22$ even at ramified places
\cite[Def.~1, Thm.~1]{BB}. Since $9/22<1/2$, a length-one
segment must be at zero. Every constituent at either extreme
therefore belongs to a length-two segment joining the extremes.

We have obtained two isomorphisms $N_X,N_\Sigma$ on the displayed
component. The Weil automorphism $N_\Sigma N_X^{-1}$ of
$W_{-1/2}$, extended by the identity on the other summands,
intertwines the two monodromies. This works with arbitrary
multiplicities. Undo the unitary normalization to obtain
\eqref{eq:allwd} for the chosen prime. Strict compatibility
\cite[\S2.8, Prop.~2.8.1]{BCGP21} gives the assertion for all
primes and comparison isomorphisms, including $v\mid\ell$ by
potentially semistable comparison.

\stage{The symplectic form}
On this common parameter write the two alternating forms as $b$
and $b'(x,y)=b(Dx,y)$. The operator $D$ is self-adjoint for $b$
by alternation. The multipliers agree, so $D$ commutes with the
Weil action. Since $N$ is skew-adjoint for both forms, $DN=ND$.

There is a square root $R$ of $D$ polynomial in $D$. On a
primary component write $D=\lambda(1+U)$ with $U$ nilpotent.
Choose a square root of the nonzero scalar $\lambda$, use the
finite binomial expansion of $(1+U)^{1/2}$ and combine the
polynomials with the primary projectors. Then $R$ is self-adjoint,
commutes with the whole parameter and satisfies
$b(Rx,Ry)=b(Dx,y)=b'(x,y)$. This gives the isometry.
At a good place the parameter is unramified with zero monodromy,
so \cite[Thm.~2.9.3]{BCGP21} allows the spherical member.
\end{proof}

\section{Choosing the fields and the two surfaces}\label{sec:fields}
\running{Fields and marked surfaces}

To apply Lemma~\ref{lem:coherent} over $L$ and descend through
its normal closure, we have to control what happens to the image
of $A$ under restriction. At the same time the completion of $L$
at $3$ must give suitable translation eigenvalues. We first
determine the image to preserve, then solve the local problem and
realize the resulting extension globally. The auxiliary surface
$B/H$ will be related to $A$ by a marking at $3$.

Write $G_K=\operatorname{Gal}(\overline K/K)$,
$\varepsilon=\varepsilon_p$ with $\operatorname{HT}(\varepsilon)=-1$,
and $\chi=\bar\varepsilon_3$. Fix a polarization over $\mathbf Q$,
of arbitrary degree. In the two cases we are treating,
\[
 C=\operatorname{End}^0_{\overline{\mathbf Q}}(A)
 \in\{\mathbf Q,\mathbf Q^2,\text{a real quadratic field}\},\qquad
 C^{G_{\mathbf Q}}=\mathbf Q .
\]
Write $\xi$ for the action on $C$, taking $\xi=1$ for $C=\mathbf Q$.

\stage{The connected derived image}
Pass to an extension where the algebraic image on $V_p(A)$ is
connected and all geometric endomorphisms are defined. Work over
$\overline{\mathbf Q}_p$. By \cite{Faltings} the group is reductive
with commutant $C\otimes\overline{\mathbf Q}_p$. Both assertions
persist after further finite extension. We claim that the derived
group is $\mathrm{Sp}_4$ for $C=\mathbf Q$ and
$\mathrm{SL}_2^2$ on two orthogonal symplectic planes otherwise.

For $C=\mathbf Q$ the centre acts by scalars. The derived Lie
algebra thus acts irreducibly and has rank at most two inside
$\mathfrak{sp}_4$. Among simple groups of rank two, $G_2$ is
too large, $C_2$ gives equality by dimension, and the $A_2$
dimensions $(a+1)(b+1)(a+b+2)/2$ for $a,b\ge0$ omit four.
Two simple factors would have to act through the tensor product
of their two-dimensional standard modules. The tensor product of
the alternating forms is symmetric, and irreducibility makes it
the unique invariant form up to scalar.

This leaves $\operatorname{Sym}^3$ of $\mathrm{SL}_2$ as the
only possible proper image. Including the scalar direction, a
semisimple Lie algebra element then has eigenvalues
\[
               z+3t,\quad z+t,\quad z-t,\quad z-3t .
\]
They are either all equal ($t=0$) or pairwise distinct. At a place
over $p$ the representation is Hodge--Tate. The local Lie algebra
lies in the global algebraic Lie algebra and contains the Sen
operator after scalar extension \cite{Sen73},
\cite[Rem.~1.4(ii)]{BergerColmez}. Its two eigenvalues each have
multiplicity two, excluding both lists. The proof also applies
over a number field to any auxiliary surface with geometric
endomorphism ring $\mathbf Z$.

For the other $C$, positivity makes Rosati the identity on $C$.
The two self-adjoint idempotents cut out orthogonal nondegenerate
planes. The commutant forces the planes to be irreducible and
inequivalent. The connected derived image therefore projects
onto $\mathrm{SL}_2$ on each. By simplicity a proper Lie
subalgebra surjecting onto both factors would be the graph of an
automorphism of $\mathfrak{sl}_2$. This would identify the
standard modules for the derived group. The connected centre
acts by two scalar characters whose squares both equal the
similitude. Their ratio has finite image, hence is trivial on
this centre. The identification would extend to the connected
group, contrary to the commutant calculation.

In the two-plane case we see exactly what to preserve. A subgroup
whose closure contains this connected image and an element
interchanging the two planes acts absolutely irreducibly.
The only proper nonzero subspaces stable under the derived group
are the two planes, and neither survives the interchange.

\subsection{Choosing a return at three}

Changing a lift of Frobenius will let us choose the local field
without first prescribing its defining polynomial. We use the
linear Frobenius on a single unramified factor after one circuit
of the residue embeddings, the \emph{return} of \S\ref{sec:overview}.

Let $I$ be inertia at $3$ and $I^0$ the kernel of the finite Weil
inertia action on $V_5(A)$. The finite and unipotent parts commute,
so $I^0$ consists of the elements acting unipotently. Their action
by conjugation on $C$ is at once unipotent and of finite order,
hence trivial. Grothendieck's criterion gives $I^0$ as the
semistable inertia kernel. Strict compatibility
\cite[Prop.~2.8.1]{BCGP21} gives the same kernel on potentially
semistable periods. Put $J=I/I^0$.

For each lift $s$ of arithmetic Frobenius take the field $k_s$
defined by
\[
              G_{k_s}=I^0\overline{\langle s\rangle}.
\]
The procyclic factor maps isomorphically onto $\widehat{\mathbf Z}$.
The extension is therefore totally ramified of degree $|J|$.
Choose a common finite Galois extension containing all the $k_s$
and defining all endomorphisms. On the semistable module let $s$
act by semilinear descent and denote linear inertia by $R$.
The return and its variation are
\[
       C_s=s^{-1}\varphi,\qquad
       C_{is}=R(s^{-1}is)^{-1}C_s\quad(i\in I).
\]
In $s^{-1}\varphi$ the two coefficient actions cancel. In a basis
descended to $k_s$ we obtain the $\mathbf Q_3$-matrix of $\varphi$
over $k_s$. Its conjugation on $C$ is $\xi(s)$. Thus multiplying
$s$ by inertia changes the return by an explicit linear factor.

\stage{Eigenspaces before Frobenius semisimplification}
At a repeated root we need the eigenspace of $C_s$ itself.
The comparison of \cite[Prop.~2.8.1]{BCGP21} gives the Frobenius
semisimplification. To prove semisimplicity of the original
matrix, take the Raynaud extension $\widetilde A$ over $k_s$.
Write $T_A$ for its torus of rank $t$, $A_{\rm good}$ for
its abelian part of good reduction and $Y_A$ for the period
lattice. On covariant Tate modules the sequences of
\cite[(2.3), Prop.~2.14, Ex.~4.1]{Gunton} give
\[
 \begin{aligned}
   0&\to T_3(T_A)\to T_3(\widetilde A)\to
                         T_3(A_{\rm good})\to 0,\\
   0&\to T_3(\widetilde A)\to T_3(A)\to
                         Y_A\otimes\mathbf Z_3\to 0 .
 \end{aligned}
\]
Dualize over $\mathbf Q_3$ and apply exactness of semistable
periods to the resulting filtration of $H^1$. The outer pieces
are lattices with finite unramified action, the last twisted by
$\varepsilon^{-1}$. The middle piece is crystalline cohomology
of the abelian special fibre. Frobenius is central in the
semisimple rational endomorphism algebra over the residue field.
It satisfies a separable polynomial there and hence on crystalline
cohomology. The three spectra have distinct weights $0,1,2$.
The product of the three minimal polynomials is therefore
square-free and kills $C_s$.

\stage{Which root to keep}
As in Proposition~\ref{prop:places}, purity makes the monodromy
map from weight two to weight zero an isomorphism up to twist.
Thus $\operatorname{rank}N=t$. The multiplicity of slope zero
equals $t$ plus the $3$-rank of $A_{\rm good}$. An interior slope
with reduced denominator $b>2$ and its distinct complement would
each require at least $b$ dimensions by the isocrystal denominator
bound. This leaves only slope $1/2$ in the interior. Duality gives
\[
\begin{array}{c|c|c}
\text{case}&\text{slopes}&\text{dimension of the slope-zero part}\\ \hline
\mathrm O\ \text{(ordinary)}&0,0,1,1&2\\
\mathrm P\ \text{(partially ordinary)}&0,\tfrac12,\tfrac12,1&1\\
\mathrm S\ \text{(supersingular)}&\tfrac12,\tfrac12,\tfrac12,\tfrac12&0 .
\end{array}
\]
When $\xi_3\ne1$ take $\xi(s)=-1$, modifying $s$ by inertia
if necessary. Over $k_s$ the character is then unramified and
nontrivial. The return interchanges the planes, so in every
return-stable space split by the idempotents the two pieces
have the same dimension. The slope-zero space has this property,
excluding P. In particular when $\xi_3=\chi_3$ the extension
$k_s(\mu_3)/k_s$ is unramified quadratic. We write $k,q,\Phi$
for the eventual completion, its residue cardinality and its
linear return.

In O and P the slope-zero space supplies an unramified Galois
subrepresentation. To see this, $N$ lowers slopes by one and
so vanishes on this space. The induced Hodge numbers are
nonnegative and weak admissibility bounds their sum by the
Newton number zero. They all vanish, giving admissibility with
filtration concentrated in degree zero.

In P the subrepresentation is a line. Write $\alpha$ for its
root. The orthogonal quotient has filtration numbers $0,1$ and
two slopes $1/2$. Monodromy vanishes there for lack of a target,
so the quotient is crystalline even when the full representation
has nonzero monodromy. For $t=1$ we split the torus by an
unramified quadratic extension if necessary, giving $\alpha=1$.

\stage{The scalar exception in O}
In O call the slope-zero space the front plane. Use a return
with distinct unit roots $\alpha,\beta$ whenever possible.
In particular an interchanging return gives $\beta=-\alpha$.
Suppose then that every return has equal unit roots.
Semisimplicity makes each $C_s$ scalar on this plane, and
the formula for $C_{is}$ makes finite inertia scalar there
as well. These scalars commute with $\varphi$, hence belong
to $\mathbf Q_3$. Being of finite order they are signs.
The pairing gives the inverse sign on the quotient, which
is the same sign. Semisimplicity of finite inertia gives this
action on the entire module.

The unique nontrivial quadratic inertia character at $3$
is the restriction of $\chi$. Twisting $A$ by $\chi$ if needed
therefore gives semistability over $\mathbf Q_3$. The equal
unit roots have the same weight, forcing $t=0$ or $2$.
In the toric case twist if necessary by the character of
$\mathbf Q(\sqrt{-1})$ to make both roots one. In this scalar
case $\xi_3=1$ and we take $L=\mathbf Q$. We undo the twists
via $\nu$ and $\det$ on the two automorphic groups as in
Proposition~\ref{prop:descent}. They preserve the positive real
type and twist the full Weil--Deligne representation.

\Needspace{9\baselineskip}
In S no unit root specifies a line. We replace the slope-zero
condition by transversality to the Hodge filtration. Since the
line will vary in \S\ref{sec:incidence}, we require transversality
for every line in a whole eigenspace.

\begin{lemma}[A transverse first eigenspace]\label{lem:front-plane}
\resultbookmark{3}{Lemma}{A transverse first eigenspace}
In S one can take $k=k_s$ giving good reduction and a root $\alpha$
such that
\[
 \ker(\Phi-\alpha)\cap\operatorname{Fil}^1_\tau=0
          \qquad(\tau:k\hookrightarrow\overline{\mathbf Q}_3).
\]
If $\xi_3\ne1$, every root of every interchanging return works.
\end{lemma}
\begin{proof}
Here $t=0$, so $A$ has good reduction over $k_s$.
We first treat returns interchanging the two planes. In
the absence of interchange we will vary $s$ and use weak
admissibility.

\stage{Interchange and the Hodge filtration}
For an interchanging return the Lagrangian filtration is a
sum of one line in each plane. An eigenvector in the filtration
has two nonzero projections, and the return interchanges their
lines. It would therefore preserve the filtration. This inclusion
can be checked at a single embedding since it is defined over $k_s$.

Let $u$ be the third-power Frobenius of the special fibre $A_0$.
We show that preservation of the filtration would lift $u$ to a
rational endomorphism. On $A_0\times A_0^\vee$ pull the normalized
Poincar\'e bundle back by $u\times1$. Its crystalline Chern class
comes from the cross term of a class lifting to characteristic zero
by applying $u^*\otimes1$. Preservation of the filtration keeps
the class in $\operatorname{Fil}^1$. By the Berthelot--Ogus
criterion \cite[Thms.~4.26, 4.29]{MPNS} a $3$-power of the
bundle lifts to the formal model. Algebraize and normalize
along both axes. The Picard functor and biduality now give an
endomorphism specializing to the corresponding multiple of $u$.
This contradicts commutativity of the geometric endomorphism
algebra $C$, since $u^*$ interchanges its idempotents.
Thus every root of an interchanging return works.

\stage{Finding two eigenlines in one filtration plane}
In the remaining case assume for a contradiction that every
return fails the assertion. Fix the geometric filtration plane
$D$ in the common comparison space. In a basis descended to
$k_s$ the plane is defined over $k_s$ and $C_s$ has entries in
$\mathbf Q_3$. For a root $a$ failing the test at $\tau$, extend
$\tau$ to an automorphism $\sigma$ of $\overline{\mathbf Q}_3$.
Applying $\sigma^{-1}$ to the nonzero intersection gives
\[
           D\cap\ker(C_s-\sigma^{-1}a)\ne0.
\]
Thus each $\mathbf Q_3$-orbit of roots gives an eigenvector
in the same $D$, even if the original intersections occurred
at different embeddings.

Choose $s$ acting nontrivially on $\mathbf Q_3(\sqrt{-3})$,
so $k_s$ omits $\mu_3$. We claim that $D$ contains two
independent eigenvectors and hence $C_sD=D$.
\begin{enumerate}
\item With four distinct roots in at least two orbits we can
use two different orbits. In the single-orbit case no root $a$
belongs to $k_s$. The number $a^2/3$ is a root of unity by the slopes
at $3$, integrality of $a$ and $3/a$, and the archimedean
absolute values. The only roots of unity in $k_s$ are $\pm1$,
so membership would give $a^2=\pm3$ despite $a$ having degree
four. Conjugating the eigenline over $k_s$ gives a second
one in $D$.
\item A repeated root gives a repeated irreducible factor
over $\mathbf Q$ in the quartic of the special fibre over
$\mathbf F_3$. No root is rational since its $3$-adic valuation
is $1/2$. Hence the quartic is a square. When $a\ne3/a$ the
quadratic is $X^2-bX+3$ with roots $a,3/a$. The slopes force
$3\mid b$ and $|b|\le2\sqrt3$ leaves $b=0,3,-3$. The discriminants
$-12,-3,-3$ all give the local splitting field
$\mathbf Q_3(\sqrt{-3})$. Again conjugation over $k_s$ gives
a second line.
\item If $a=3/a$ the polynomial is $(X^2-3)^2$. The two roots
are each self-paired, since their product with one another
is $-3$ and the similitude is $3$. Their eigenspaces are
orthogonal nondegenerate planes. If $D$ meets one in a line,
its projection onto that plane is orthogonal to this line
and hence contained in it. The projection has nonzero kernel,
so $D$ meets the other plane too.
\end{enumerate}

\stage{The common subspace}
For any $i\in I$ take $0\ne v\in D$ with $C_{is}v=\lambda v$,
using the orbit argument for the return $C_{is}$. We obtain
\[
        C_s v=\lambda R(s^{-1}is)v
                   \in D\cap R(s^{-1}is)D.
\]
The left side belongs to $D$ by the claim and is nonzero.
It follows by translation that the planes $R(i)D$ meet pairwise.

All these planes contain a common nonzero subspace $P_0$, their
intersection. To see this when two planes are distinct, write $l$
for their common line. They span $l^\perp$. A third plane missing
$l$ would meet them in two different lines and be contained in
$l^\perp$. It would give a two-dimensional isotropic subspace
of the symplectic plane $l^\perp/l$.

The return normalizes linear inertia and preserves $D$, hence
also $P_0$. For descent, write a semilinear automorphism of
the common Galois extension as $is^a$. In our descended basis
$s$ acts only on coefficients, so the automorphism acts as
$R(i)\sigma$ for a coefficient automorphism $\sigma$.
Semilinear descent preserves $D$ and normalizes inertia, hence
permutes the planes $R(j)D$. The linear factor $R(i)$ also
permutes them. Cancelling it proves the assertion for every
$\sigma$ over $\mathbf Q_3$. Thus $P_0$ descends to a
$\mathbf Q_3$-rational Frobenius subspace. Its Hodge number is
$\dim P_0$ because $P_0\subset D$, and its Newton number is
$\dim P_0/2$. This violates weak admissibility.
\end{proof}

In P and S denote the remaining roots by $\beta,q/\beta,q/\alpha$.
We leave the choice of a line in a repeated first eigenspace open.
Except in scalar O we can add totally ramified quadratic steps
to obtain $d=[k:\mathbf Q_3]\ge2$ in O and $d\ge3$ in P and S.
The return is unchanged, and each filtration test pulls back to
the embeddings extending the one at which it was made.

\subsection{Realizing the local extension globally}\label{sec:realization}

We need to prescribe $k$ as the sole completion above $3$ without
shrinking the global image. This can be enforced by disjointness
from one finite extension.

\begin{definition*}[Avoidance field]
An \emph{avoidance field} $D_0$ is a finite Galois extension
of $\mathbf Q$ from which we require the new normal closure $M$
to be linearly disjoint. Equivalently $G_M$ must map onto
$\operatorname{Gal}(D_0/\mathbf Q)$.
\end{definition*}

For a finite list of compact $3$-adic representations and finite
characters, write $\mathcal J$ for the joint image. Take an open
normal finitely generated pro-three subgroup $U$. Include in $D_0$
the field cut out by $\mathcal J/\operatorname{Frat}(U)$. If the
restricted image $\mathcal J'$ maps onto this quotient, then
$\mathcal J'\cap U$ maps onto the Frattini quotient of $U$.
Consequently $\mathcal J'$ contains $U$ and maps onto $\mathcal J/U$,
as required. We do this for $V_3(A),\varepsilon_3,\xi$ and the
marking constructed below.

There is a further condition on the normal closure. In
\S\ref{sec:two-tests} we shall choose two spherical test primes
by prescribing the cycle type of Frobenius on the embeddings of
$L$. We arrange that cycle type at the same time as the local
extension.

\begin{lemma}[Realizing the local field]\label{lem:realization}
\resultbookmark{3}{Lemma}{Realizing the local field}
There is a totally real $L$ of degree $d$, with sole completion
$k$ above 3, whose normal closure $M$ is solvable and disjoint from
$D_0$. Prescribed rational primes away from 3 can be split completely.
The permutation group on the embeddings of $L$ contains an element
with cycles of equal length and odd cycle count.
\end{lemma}
\begin{proof}
We first give the approximation argument that lets us solve
successive lifting problems with local conditions. We will then
determine the possible kernels and use extra ramification in
single conjugate fields to control their compositum.

\stage{Prescribing cohomology classes}
Let $B$ be a finite Galois module over a number field $F$,
$B'=\operatorname{Hom}(B,\mu_\infty)$ and $\Delta$ the image
on $B'$. Suppose restriction to the cyclic subgroups of $\Delta$
detects every nonzero class in $H^1(\Delta,B')$. Then a class
in $H^1(F,B)$ can be prescribed locally at any finite set.

Enlarge the set to $S$ containing the archimedean and ramified
places and all places dividing $|B|$. Permit ramification also
at a finite set $T$ disjoint from $S$. In Poitou--Tate duality
for $S\cup T$ \cite[I, Thm.~4.10]{Milne}, project localization
to $S$ and use the Tate modification in degree one at infinity.
A functional on the projection extends by zero at $T$, so the
annihilator comes from dual classes locally zero at $T$.
In particular these classes lie in the fixed finite group
$H^1(G_{F,S},B')$.

A class remaining as $T$ ranges over all such sets is locally
trivial outside $S$. Choose a finite quotient recording its
cocycle and the action. By Chebotarev the restriction to each
cyclic subgroup is a coboundary. On the action kernel these
coboundaries vanish identically, so the cocycle comes from
$\Delta$. The cyclic detection hypothesis kills its class.
Finiteness now gives one $T$ with zero annihilator. This proves
surjectivity.

\stage{The possible primitive extensions}
Refine the tower for $k_s$ into primitive steps. Reduction on a
stable lattice is faithful on the wild $3$-part of finite
$5$-adic inertia since the congruence kernel is pro-five.
Of the numbers $5^j-1$ for $1\le j\le4$ only those for
$j=2,4$ are divisible by three, each just once. Thus
$v_3(|\mathrm{GL}_4(\mathbf F_5)|)=2$. The wild image $P_3$
in $J$ is abelian of order at most nine.

For a prime $l$ dividing the tame cyclic quotient take an element
of order $l$ in $J$. Its faithful inertia matrix has a primitive
$l$-th root as an eigenvalue. Rationality of the characteristic
polynomial \cite[Prop.~2.8.1]{BCGP21} implies $l-1\le4$.
Removing the wild prime leaves $2,5$. The nontrivial characters
of $P_3$ in the representation detect $P_3$ and occur in at most
two inverse pairs. Conjugation can interchange the pairs and invert
their members, so its image lies in $C_2\wr S_2$. Since $I^0$
is normal and fixes $k_s$, we can use these bounds on the
subquotients in the primitive steps.

Let $G$ be the solvable group of the normal closure in one such
step. A minimal normal subgroup $U_1$ is elementary abelian in
some characteristic $l$. Its orbits form a block system, hence
it is transitive. In a faithful permutation action an abelian
transitive subgroup acts regularly and is its own centralizer.
Thus a point stabilizer $H$ acts faithfully on $U_1$. A proper
nonzero invariant subgroup would give blocks by its cosets.
We have $G=U_1\rtimes H$ with $H$ acting irreducibly. Any
normal subgroup intersecting $U_1$ trivially centralizes $U_1$
and is therefore trivial.

Inertia is transitive by total ramification.
\begin{itemize}
\item For $l\ne3$ the wild image is trivial, since otherwise it
would contain $U_1$. Cyclic tame inertia forces $U_1=C_l$ with
$l=2$ or $5$, and $H$ is cyclic of order dividing four.
\item For $l=3$ tame inertia alone cannot be transitive.
Wild inertia contains $U_1$. Its image in $H$ is a normal
$3$-group with nonzero fixed space on $U_1$. This space is
$H$-stable, so irreducibility and faithfulness force the image
to be trivial. Thus wild inertia equals $U_1$, a subquotient
of $P_3$, and $H$ is a subquotient of $C_2\wr S_2$.
\end{itemize}

Build $H$ by split extensions with cyclic kernels of order two
or four, using $D_8=C_4\rtimes C_2$ with inversion, and finally
adjoin $U_1$. Relative to a section a lift amounts to a cocycle.
The dual action for the cyclic kernels and for $C_5$ is cyclic,
while the dual action for $U_1$ in characteristic three has
order prime to three and hence vanishing first cohomology.
Our prescription principle thus applies at every step. The
extra quadratic steps are handled separately.

\stage{Placing inertia in one coordinate}
Over the current totally real field $F$ require the full local
solution at its unique place above $3$, and trivial solutions at
infinity and at the places to be split. Suppose we have already
built a global map to one of the quotients of $G$. Conjugate
each desired local lift so that its projection is this map locally.
The difference from the section lift is then a cocycle in the
kernel with the action through the projection. Prescribing its
cohomology class realizes the desired local solution up to kernel
conjugacy. At the next step the conjugating element itself lifts.

For each generator of a kernel choose a fresh rational prime
split in the normal closure $\widetilde F$, in $D_0$, in the
normal closure of the partial solution and in the required roots
of unity. At one place of $F$ above it prescribe that generator
as tame inertia, and at the others prescribe triviality. In all
later steps lift these choices by the section. Induction on the
kernels shows that the chosen inertia elements normally generate
$G$.

Over $\widetilde F D_0$ the conjugates of the resulting extension
have compositum with group contained in a product of copies of
$G$. Splitting of the fresh primes and the use of just one place
above each prime put the prescribed inertia elements in individual
coordinates. Each projection of the group of the compositum is
normal in $G$ and contains the prescribed inertia elements, hence
is onto. Conjugating the elements in a single coordinate by lifts
of this projection generates the entire copy of $G$ there.
We obtain the full product. Since the product is already full
over $\widetilde F D_0$, adjoining $D_0$ to $\widetilde F$ has
caused no loss, proving disjointness by induction. Passing to the
field fixed by $H$ gives a single completion of the required
degree by the full local decomposition group.

\stage{Controlling the cycles}
Start with the one cycle on a singleton. In a primitive step,
over an old cycle of length $a$ the return on the new fibre
is the product of the permutations on its edges. The full
product just proved lets us correct the last edge on each old
cycle independently. Make each return a nonzero translation
of $U_1$. It has order $l$, so one old cycle gives $|U_1|/l$
cycles, all of length $al$. The number $|U_1|/l$ is odd, since
the only even case is $U_1=C_2$. This proves both requirements
on the cycle type.
\end{proof}

For our choice of $D_0$ we obtain $\operatorname{End}^0_M A=\mathbf Q$.
The derived group persists on the cyclotomic kernel by commutators.
If $\xi\ne1,\chi$, so does the interchange, since $\chi$ is the
only nontrivial quadratic quotient of the $3$-adic cyclotomic image.

\stage{Local containments and two distinguished primes}
We record two variants for later use. To require containment of
finitely many local extensions in a solvable totally real normal
field, take their local normal closures. Work through a composition
series with prime cyclic factors at one prime at a time, imposing
splitting at the others. The dual action for a prime cyclic kernel
is cyclic. The single-place inertia prescriptions keep the normal
closure disjoint from the given normal field.

For a field with a unique place over $2$ and a unique place over
$3$, first use a cyclic tower for the prescribed local normal
closure at $2$. At each step take the unramified extension of
the same degree at $3$. Both places then remain single. Form
the compositum of the resulting completion at $3$ with the
prescribed local normal extension there. Its Galois group over
the completion is still solvable. Run a cyclic tower for it
with unramified steps of the same degrees at $2$. In this
variant we use the resulting field before normal closure.

\subsection{A symplectic marking and independent conjugates}\label{sec:marking}

The marking we want on $B[3]$ must be perfect as a symplectic
pairing and semisimple as a Galois module. We arrange these
requirements successively, starting from $T_3 A$ with our
chosen polarization.

\stage{A self-dual lattice}
Use an elementary-divisor symplectic basis and let $a_i$ be the
pairing exponent of a basis vector, the same for both members
of a pair. Adjoin $\sqrt3$ to the coefficient field if necessary
and rescale each vector by $3^{-a_i/2}$. The new lattice has
perfect pairing. To check stability, an entry $g_{ij}$ in the
original basis becomes $3^{a_i-a_j}g_{ij}$ in the pairing dual.
The new entry $3^{(a_i-a_j)/2}g_{ij}$ has valuation the average of
the two nonnegative valuations.

\stage{A semisimple reduction}
Choose a maximal stable isotropic flag with simple steps in
the reduction and complete it by orthogonals. In the middle
quotient the radical of a simple submodule is either the whole
submodule or zero. The first possibility would extend the
isotropic flag. The second splits off an orthogonal summand.
Repeating proves semisimplicity of the middle.

Lift an adapted symplectic basis. Conjugate by a diagonal matrix
of rational powers of $3$, with strictly decreasing exponents
on successive blocks and opposite exponents on paired blocks.
Take their total spread smaller than the valuation of the current
uniformizer. All strictly upper blocks acquire positive valuation.
The lower blocks, already divisible by the uniformizer, retain
positive valuation. Exactly the diagonal blocks survive.

Only totally ramified coefficient extensions were used, so the
resulting symplectic module $W_{\rm res}$ is over $\mathbf F_3$
and has multiplier $\chi$. Brauer--Nesbitt identifies the underlying
module with $A[3]^{\rm ss}$. We impose the pairing on this new
module without requiring an identification of pairings with $A[3]$.

The next proposition prescribes this marking at $3$, a starting
point for residual modularity at $2$ and enough independence of
the conjugates to compute the tensor action at $2$.

\begin{proposition}[The auxiliary Jacobian]\label{prop:independent-aux}
\resultbookmark{3}{Proposition}{The auxiliary Jacobian}
There is a totally real $H$ with a unique place above each of
$2,3$, normal closure $H^*$ solvable and disjoint from $MD_0$,
and a principally polarized Jacobian $B/H$ such that
\begin{enumerate}
\item $B[3]\simeq W_{\rm res}|_{G_H}$ symplectically, $B$ has good ordinary
reduction at 2 and 3, and at either place its two unit roots
remain distinct after every common positive power;
\item the mod-2 image is $S_5(b)$ and real conjugations are double
transpositions;
\item for every coefficient prime the conjugates over $H^*$ have
joint connected derived group $\mathrm{Sp}_4^{[H:\mathbf Q]}$.
\end{enumerate}
\end{proposition}
\begin{proof}
\stage{Ordinary reductions which survive base change}
At each of $2,3$ start with a product of two elliptic curves.
Over $\mathbf F_4$, with $\omega^2+\omega+1=0$, use
$y^2+xy=x^3+ax^2+b$. Over $\mathbf F_3$ take
$y^2=x^3+ax^2+2$. The last column records the field generated
by a Frobenius root.
\[
\begin{array}{c|c|r|r|c}
 \text{field}&(a,b)&\#E&\operatorname{tr}(\Phi)&
       \text{quadratic field}\\ \hline
 \mathbf F_4&(0,\omega)&4&1&\mathbf Q(\sqrt{-15})\\
 \mathbf F_4&(\omega,1)&2&3&\mathbf Q(\sqrt{-7})\\
 \mathbf F_3&(1,2)&3&1&\mathbf Q(\sqrt{-11})\\
 \mathbf F_3&(2,2)&2&2&\mathbf Q(\sqrt{-2})
\end{array}
\]
For $x\ne0$ in the first two rows divide by $x^2$ and test
whether $x+a+b/x^2$ has absolute trace zero. Since $x^3=1$,
this amounts to testing $(1+b)x+a$. One nonzero $x$ passes
in the first row and none in the second. Add the point with
$x=0$ and the point at infinity. In the last two rows evaluate
the cubic at $0,1,-1$.

Each trace is prime to the residue characteristic. The unit
root remains distinct from its positive-slope conjugate after
every positive power, so that power still generates the same
quadratic field. The fields in each pair differ, proving the
desired separation for all common powers.

Lift the products to good integral models. Apply the two-prime
construction with avoidance field $MD_0$ to obtain $H$. Include
locally the field trivializing the marking, the fields of the
lifts, their full $2$- and $3$-torsion and, at $3$, their
$4$-torsion. We can thus impose the ordinary reductions at
the unique places over $2$ and $3$.

\stage{Which marking descends}
Take the odd theta cover of the symplectic level-three moduli
space twisted by $W_{\rm res}^\vee$ as in
\cite[Def.~10.2.2, Prop.~10.2.3, Lem.~10.2.4]{BCGP21}.
The $\rho$ of that reference is $W_{\rm res}^\vee$, of
multiplier $\chi^{-1}$. It is its dual that prescribes the
points of order three. The cover is rational over $H$.

The action on the parameter variety factors through a projective
group. To keep track of the linear marking, fix over a splitting
field a symplectic identification of the standard level module
with $W_{\rm res}$. Use the resulting linear change-of-marking
cocycle in the descent condition for a point. This gives an
isomorphism from each conjugate polarized surface taking its
conjugate marking to the prescribed one and respecting the
odd theta characteristic. Such an isomorphism is unique. An
automorphism fixing the polarization and full level three lies
in both a finite group and the torsion-free principal
$3$-congruence subgroup.

Consequently the isomorphisms satisfy the cocycle identity.
Effective descent gives the surface with its specified linear
marking. A quadratic twist of the linear cocycle can leave
the parameter variety unchanged, but it would change this
descent datum.

\stage{Local conditions on the parameter}
At each of $2,3$ the required and the product three-torsion
modules are constant, so choose a symplectic identification.
Rationality of full two-torsion gives an odd theta characteristic
over the product. To fix the polarized special fibre use residue
neighbourhoods in fine integral moduli of level three at $2$
and level four at $3$. The three-torsion marking at $3$ is
additional data on the generic fibre. There the extra level
and theta maps are \'etale. Local inverse branches through the
chosen points therefore give open conditions on the twisted
parameter space.

At each real place use a quintic with one real root. Every
anti-symplectic involution has perfectly paired eigenspaces.
Dual bases in them identify any two such involutions by a
symplectic change of basis, giving the real marking. Finally
we can move the product points within these open sets into
both the Jacobian locus and the domain of the rational
parametrization. The level spaces are smooth in characteristic
zero, and a proper closed subset of this geometrically integral
threefold has empty interior in local analytic coordinates.

\stage{The ordering cover}
We need independent mod-two images even after passing to $H^*$.
First check geometric connectedness in \cite[Def.~10.2.2]{BCGP21}.
Over $\mathbf C$ the chosen level-three component is uniformized
by Siegel upper half-space with group
$\Gamma(3)\subset\mathrm{Sp}_4(\mathbf Z)$. For any nonzero
$v\in\mathbf F_2^4$, lift $v$ integrally and cube the corresponding
symplectic transvection. The cube belongs to $\Gamma(3)$ and
reduces to $T_v(x)=x+\langle x,v\rangle v$.

The six odd quadratic refinements in symplectic coordinates are
\[
 q_b(x)=x_1x_3+x_2x_4+\langle b,x\rangle,\qquad
                      b_1b_3+b_2b_4=1 .
\]
Now $q_b(T_vx)=q_b(x)+(1+q_b(v))\langle x,v\rangle$.
Taking $v$ as the first basis vector, we have $q_b(v)=0$
precisely for $b_3=0$, $b_2=b_4=1$ and $b_1$ free. The
transvection exchanges this pair and fixes the other four.
The sum of the exchanged forms is $\langle\,\cdot\,,v\rangle$,
so distinct $v$ give distinct transpositions. We obtain all
fifteen and hence $S_6$ with level three fixed.

The connected smooth ordering cover remains geometrically
irreducible on the nonempty Jacobian open. Distinguishing one
odd theta characteristic leaves a geometrically connected
$S_5$-cover ordering the other five branch points. Twisting
preserves this geometric description.

\stage{Specializing the conjugates together}
Restrict scalars of the parameter space to $\mathbf Q$.
Over $H^*$ we have a separate coordinate for each embedding
of $H$. The conjugate ordering covers vary in independent
coordinates, so their product is geometrically connected
with group $S_5^{[H:\mathbf Q]}$. Compose this cover with
the constant extension of the rational base to $H^*$.
The resulting cover over $\mathbf Q$ has degree
\[
                  [H^*:\mathbf Q]\,120^{[H:\mathbf Q]} .
\]
Hilbert irreducibility with weak approximation on the rational
base gives a field fibre preserving the chosen local opens.
It contains $H^*$, so its degree over $H^*$ is exactly
$120^{[H:\mathbf Q]}$. Thus $G_{H^*}$ has the full product
as image.

Under \cite[\S8.1]{BCGP25} the permutation representation on
branch points gives the action on the trace-zero subspace of
$\mathbf F_2^6$ modulo the constant vector. The subgroup fixing
the distinguished point is $S_5(b)$. At infinity the four
nonreal roots occur in two conjugate pairs, giving a double
transposition.

\stage{Independence in characteristic zero}
We have $\operatorname{End}_{\overline H}B=\mathbf Z$ by
\cite[Lem.~8.1.4]{BCGP25}. Hence each connected derived factor
is $\mathrm{Sp}_4$. A proper subdirect Lie algebra of a product
of these simple Lie algebras would identify two factors. To
see this, add the factors one at a time until the projection
first fails to be the full product. The kernel of projection
to the earlier factors is an ideal in the last simple factor,
so it must be zero. The last projection is then a surjection
from a direct sum onto a simple Lie algebra and factors through
one summand.

The corresponding standard representations would agree on the
derived group. Their common multiplier identifies the connected
central characters as at the start of the section. On an open
normal subgroup the two representations would therefore be
isomorphic and absolutely irreducible. Their intertwining space
is a line on which the full group acts by a character. The
alternating forms give its square equal to one. At coefficient
prime $2$ reduction kills this character, forcing the two
semisimplifications to agree, contrary to the independent
faithful $S_5(b)$ factors. At any other coefficient prime the
same quadratic twist would identify the twisted good polynomials.
Chebotarev and Brauer--Nesbitt at $2$ give the same contradiction.
\end{proof}

We have now chosen the return roots for both surfaces. The
eigenvalues alone still leave a choice at a multiple root.
We next keep track of that choice while the representation
varies.

\section{Forgetting a line at a multiple root}\label{sec:incidence}
\running{Forgetting a line at a multiple root}

There are two ways for the first root to leave the line
undetermined. In S its eigenspace may have dimension greater
than one. In scalar O inertia picks out a plane but leaves
every line in it available. We keep the choice of line on a
proper space over the local parameters, then calculate the
image and the open set on which the line can be recovered.

The distinction between the space and its image will be used
twice. In \S\ref{subsec:actual-cut} the image must meet the
support of a finite module. In \S\ref{sec:saturation} we need
to lift an unflagged crystalline point to a transverse flag
before varying its characters.

\stage{Framed deformations}
Fix the multiplier $\mu=\varepsilon^{-1}$ and a Galois frame.
Work at a characteristic-zero point, allowing a finite extension
of its coefficient field $E$. The completion of the integral
framed space here classifies continuous deformations to finite
local Artin $E$-algebras with their vector-space topology.

For the integral realization put the constant matrices in a
stable lattice. Their differences from the deformed matrices
form a compact set in the nilpotent ideal. Enclose these
differences in a bounded lattice. Together with the integral
constant matrices it generates an order finite over $\mathcal O_E$,
since words with sufficiently many nilpotent factors vanish.
Reduction in this order gives the compatible integral points.
This argument also accommodates extra frames and characters.

\subsection{The supersingular incidence}

A bar over a number in a character position denotes the
unramified parameter of $k^\times$ taking that value at a
uniformizer. This parameter need not come from a Galois character.

\begin{definition*}[The first Hom]
Given $V$ and a first character $\delta$, the \emph{first Hom}
is $\operatorname{Hom}(W(\delta),W(V))$ in $B$-pairs, or the
corresponding Hom of relative Robba modules in a family. On
the saturated locus a nonzero map up to scalar specifies its
image line $\mathcal L$. Put
$\mathcal D=\mathcal L^\perp/\mathcal L$.
\end{definition*}

\begin{lemma}[The first line]\label{lem:line-incidence}
\resultbookmark{3}{Lemma}{The first line}
In case S let $f=[k:\mathbf Q_3]$, and choose $\alpha$ as in
Lemma~\ref{lem:front-plane}. Write $P=\ker(\Phi-\alpha)$ on one
unramified factor. Consider the germ in the product of framed
representations, a full first character $\delta$ of $k^\times$,
and a scalar $z$, at the given representation, $\bar\alpha$ and
$\beta+q/\beta$. Here $\beta,q/\beta$ are the two remaining roots
after removing $\alpha,q/\alpha$. Over this germ there is a
proper incidence parametrizing
\begin{enumerate}
\item a saturated line $W(\delta)$ in the $B$-pair of the representation,
\item a crystalline orthogonal quotient $\mathcal D$ with filtration
numbers $0,1$ at each embedding and return trace $z$.
\end{enumerate}
The incidence is smooth of dimension $10+5f$ along its fibre
$\mathbf P(P)$. With frames on the graded pieces it is smooth over
their parameters. Forgetting the line has geometrically integral
completed image of that same dimension. Over the locus of a
one-dimensional first Hom it is an isomorphism onto the image.
The crystalline incidence with total filtration numbers $0,0,1,1$
and $\delta$ unramified is smooth of codimension $2f$ along the
fibre. In this incidence the first Hom is generically one-dimensional.
\end{lemma}

\begin{proof}
First we make the two conditions into equations. The issue for
the first is saturation throughout the fibre, and for the second
it is the behaviour of periods when the two middle roots coincide.

\stage{A projective family of first lines}
Use the dictionaries for crystalline and rank-one $B$-pairs
\cite[Thms.~2.5, 2.7, Prop.~2.16 and Cor.~2.21]{NakB} and the relative Herr complex
\cite[Thms.~2.2.17, 4.4.2, 4.4.3, 4.4.5, Construction~6.2.4]{KPX}.
On affinoids we take the relative Robba modules attached to
the representation and to $\delta$. On Artin quotients we can
equivalently use $B$-pairs with coefficient action. Write
$P^0\to P^1\to P^2$ for a finite projective model computing
the first Hom in degree zero. Impose on a line in $P^0$ the
equation that its image in $P^1$ vanish. The resulting projective
incidence takes the kernel \emph{after} each base change, even
where the original kernel fails to commute with base change.

At the centre the source has filtration pure of degree zero.
The Hom is $P$, so constant base change gives the scheme fibre
$\mathbf P(P)$. Lemma~\ref{lem:front-plane} gives filtration
concentrated in degree zero on every one of these lines. They
are all saturated by \cite[Lem.~2.22]{NakB}.

\stage{A single annulus tests saturation}
Choose a radius $r$ for the source, target and map on one
parameter chart. To have a subbundle we need the entries in
local bases to generate the unit ideal, or the dual map to
be surjective. In the convention of
\cite[\S2.2, Prop.~2.2.7, Lem.~2.2.9]{KPX} we can test this on
the first of the closed bands covering the Robba region,
\[
       [r/p^{n+1},r/p^n],\qquad n=0,1,\ldots\,.
\]
Up to the two linearized Frobenius isomorphisms, the matrix on
the next band is the Frobenius pullback of its predecessor.
The ring map is finite faithfully flat of rank $p$. In a central
fibre a nonzero cokernel of the dual map on the first band
would persist on every subsequent band. Yet a splitting over
the Robba ring in this fibre is defined on a tail. Thus the
first band works even when the initial radii witnessing saturation
depend on the line.

On each affinoid chart the closed support of the cokernel
misses the central fibre, since a nonempty affinoid there would
have a point over a finite extension. The closed band and
parameter chart have compact Berkovich spaces, so projection
gives a closed set missing the fibre. A finite cover and
properness of the incidence let us shrink the base once.
Frobenius propagates surjectivity throughout the bands.
The original line map now has vector bundle cokernel, giving
a finite projective module by \cite[Prop.~2.2.7]{KPX} via its
Frobenius isomorphisms. This subbundle persists under arbitrary
base change.

We can form $\mathcal D$. Its determinant is $W(\mu)$ by the
pairing. At the centre the Lagrangian filtration plane gives
filtration numbers $0,1$ on the quotient.

\stage{Representing the middle pair by one algebra}
On a chart with coefficient algebra $A$ use
\[
          B=A[y]/(y^2-zy+q),\qquad C=m_y .
\]
Here $C$ is multiplication by $y$ in the basis $1,y$.
This basis still exists at a double root. The following
test applies even to a non-\'etale $\mathcal D$. Put
\[
 H=\operatorname{Hom}\big(W(\bar\beta)\otimes V_{C/\beta},
                              \mathcal D\big),
\]
where $V_D$ denotes the unramified representation with geometric
Frobenius $D$. The two eigenvalues of $C/\beta$ are units
at the centre. Choose a stable lattice and a positive power
close to the identity. It stays close after shrinking, so
the binomial series interpolates its powers and defines
$V_{C/\beta}$ locally.

Suppose first that $\mathcal D$ is crystalline of the required
type. In period coordinates $u\in H$ maps $B$ to the return
module with $uC=\Phi_{\mathcal D}u$. The source filtration
vanishes in positive degrees, so there is no further constraint.
For any vector $v$ we may set
\[
       u(1)=v,\qquad u(y)=\Phi_{\mathcal D}v .
\]
Cayley--Hamilton gives the relation $y^2-zy+q=0$. Thus
evaluation at $1$ identifies $H$ with the return module,
including over Artin coefficients. In particular $H$ has
rank two over every point of the central fibre.

Conversely choose a nonvanishing minor of the first Herr
differential of corank two in its source. Eliminate the
invertible block and set the remaining block to zero.
On this closed locus $H$ is locally free of rank two with
arbitrary base change. Write $F_{\rm mid}$ for precomposition
by $C$ and impose $\operatorname{tr}F_{\rm mid}=z$ and
$\det F_{\rm mid}=q$. Make $H$ a $B$-module via $y=F_{\rm mid}$.
Since $(F_{\rm mid}u)(b)=u(Cb)$, evaluation factors through
$H\otimes_B B$. In this tensor product
\[
          (1\otimes C)(u\otimes1)=u\otimes y
                            =(F_{\rm mid}u)\otimes1 .
\]
Therefore the unramified action corresponds to $F_{\rm mid}/\beta$
under $H\otimes_B B\simeq H$, and evaluation gives
\[
       W(\bar\beta)\otimes V_{F_{\rm mid}/\beta}
                    \longrightarrow\mathcal D .
\]

\stage{Recovering the filtration over an Artin ring}
The determinant Hom is constant of rank one. Both determinant
periods have return $q$ and their filtration indices are $0$
and $1$. Evaluation at $1\in B$ along the central fibre shows
that the determinant is the standard inclusion
$W(\bar q)\to W(\mu)$ times a unit. In adapted de Rham bases
the inclusion is multiplication by $t$.

At any point of the fibre the two indices $0,1$ give rank one
modulo $t$. The resulting unit entry stays a unit over every
local Artin thickening. Clearing its row and column leaves
$t$ times a unit by the determinant calculation, so the normal
form is $\operatorname{diag}(1,t)$.
The map is an isomorphism on $B_e$-parts and after inverting $t$.
Thus the enlargement of the positive lattice specifies a direct
summand line modulo $t$. In a crystalline trivialization normalize
one coordinate of the line to one. Its other coordinate is
invariant and descends by $\mathbf C_p^{G_k}=k$ coefficientwise.
Over the different embeddings these lines give exactly the
filtrations for a crystalline module of return $F_{\rm mid}$.
This proves the converse on Artin points. The equations are
independent of the nearby period basis and glue around the fibre.

\stage{Lifting the flag}
We first lift the graded objects, retaining their frames.
For the remaining lifts the Lie algebra of the unipotent
radical of the line parabolic has successive quotients
\[
       \operatorname{Hom}(\mathcal D,W(\bar\alpha)),\qquad
                           W(\varepsilon\bar\alpha^2)
\]
at a point of the fibre. The crystalline returns in their
Tate duals both have slope $-1$. An invariant would give a
period fixed by the return, impossible at this slope.
Duality \cite[Thm.~2.8(3)]{NakB} gives $H^2=0$ for the two
quotients and hence for the radical.

Here is the lifting calculation for a square-zero small
extension. Take adapted symplectic bases over the Robba ring
and use the mapping fibre of $\varphi-1$ on continuous
$\Gamma_k$-cochains \cite[Rem.~2.1.21, proof of Lem.~2.3.5]{KPX}.
Lift the strict radical logarithms coefficientwise and
exponentiate, a polynomial of degree at most two. The lifted
semilinear matrices have two left errors, $a_{s,t}$ in the
group law and $b_s$ in $\varphi R_s=R_s\varphi$. Both take
values in the radical Lie module tensored with the small kernel.
Associativity and compatibility with $\varphi$ give
\[
 da=0,\qquad (\varphi-1)a=db .
\]
This is the degree-two cocycle condition in the mapping fibre.
Left corrections $(c,h)$ add $(dc,(\varphi-1)c-dh)$, so the
vanishing of $H^2$ lets us remove both errors. Basis changes
give exactly the degree-zero differential.

The continuous cochains used here, including the corrections,
can be taken in a single Robba radius for each compact family.
Otherwise, writing $b$ for a member of the family, we could
choose negative indices $-n_j\to-\infty$ with
\[
             \sup_b|b_{-n_j}|\exp(n_j/j)>j .
\]
The seminorm $b\mapsto\sup_j|b_{-n_j}|\exp(n_j/j)$ is
continuous on each fixed radius, where the exponential bound
dominates the weights for large $j$. This contradicts its
unboundedness on the compact family. Shrinking the annulus
gives uniform negative tails and slightly larger outer radii
control the positive tails, giving continuity in a common radius.

\stage{Dimension and the crystalline subspace}
Forgetting coefficients makes each lift of the whole module
a successive extension of \'etale objects, hence \'etale.
The Galois frame contributes ten parameters. For the radical
Euler characteristic gives $h^1-h^0=3f$, so its contribution
already allows for infinitesimal automorphisms. With the graded
frames removed we get
\[
\begin{array}{l|r}
\text{datum} &\text{contribution}\\ \hline
\text{first character, forgetting its frame} &(1+f)-1\\
\text{middle return and filtrations, forgetting their frame} &(3+f)-3\\
\text{radical lifts modulo automorphisms} &3f\\
\text{Galois frame} &10\\ \hline
\text{total} &10+5f
\end{array}
\]

For the crystalline incidence use a frame on the return periods
as well. The return varies in a fixed multiplier coset of
dimension ten, the Lagrangian filtrations in dimension $3f$.
A line in the four-space contributes three dimensions, cancelled
by the three smooth parabolic conditions for the return to
preserve it. The eigenvalue gives the uniformizer value of the
unramified $\delta$, after which $z$ is forced. Adding the
Galois frame cancels forgetting the period frame even in the
presence of extra endomorphisms. The resulting dimension and
codimension are
\[
         (10+3f)+3-3+10-10=10+3f,
         \qquad (10+5f)-(10+3f)=2f .
\]

These period parameters work over Artin thickenings. Weak
admissibility follows by successive extension after forgetting
coefficients. For each $\tau$ the map from the direct summand
period line into the quotient by $\operatorname{Fil}^1_\tau$
has nonzero reduction, hence a unit coordinate. Its induced
filtration remains concentrated in degree zero. Periods commute
with reduction here by \cite[Lem.~2.19]{NakB}, so the line is
still injective on reduction. Together these are the conditions
of \cite[Lem.~2.23]{NakB} for a saturated inclusion with flat
quotient.

To see closedness, take the period module on the framed
crystalline quotient. We specify once how we use
\cite[Thm.~6.1, Def.~6.3, Thms.~6.4, 6.6]{WE}. We give
filtration indices on covariant periods, whereas the functor
there takes equivariant homomorphisms \emph{from} its argument.
For indices in $[0,h]$ use $V^\vee$. More generally if
$0\le n+b\le h$ for all indices $n$, use $V^\vee\varepsilon^b$.
The periods of $V\varepsilon^{-b}$ have indices $n+b$ and
return $q^b\Phi$ because $\varphi(t)=pt$. Divide by $q^b$
when converting the return back. Here we take $b=0$, $h=1$
and trivial inertia type. Pull the equations and return module
back by the dual-frame map. The criterion on finite local Artin
algebras tests the completed germs. Since the period parameters
can be recovered functorially from their images, the tangent
map is injective, giving a closed embedding of completions.

\stage{Separating the roots}
Choose a symplectic eigenbasis through the given line. Hold
the filtrations fixed and multiply the two reciprocal pairs by
\[
        (1+t,(1+t)^{-1}),\qquad (1+ct,(1+ct)^{-1})
\]
with $c\ne0,1,-1$. The four logarithmic derivatives at zero
are $1,-1,c,-c$. Thus every coincidence splits at the generic
point, even for a self-paired root. Apply the first Hom
calculation on every truncation of this formal curve. Taking
the inverse limit before inverting $t$ gives a generic kernel
of rank one.

\stage{The image after forgetting the line}
Over a sufficiently small affinoid base $A$ the first kernel
equation defines a projective $A$-scheme. Relative GAGA
\cite[Ex.~3.2.6]{ConradGA} algebraizes the coherent ideal
for the middle quotient on this scheme and identifies global
functions. Write $Z$ for the resulting projective scheme.
The image is defined by
\[
                      \ker(A\longrightarrow H^0(Z,\mathcal O_Z)).
\]
Flat completion at the given point preserves this kernel and
computes $H^0(Z_{\widehat A},\mathcal O)$ by base change on a
finite affine cover and its overlaps. We can thus use exactly
the infinitesimal calculations above on $Z_{\widehat A}$.

By properness every component meets the closed fibre.
Regularity of the completions there prevents two components
from meeting there. Geometric connectedness of the fibre gives
a single component. The same properness argument excludes a
nonreduced locus, and applies after every finite coefficient
extension. Where the first kernel has rank one, a corank-one
minor recovers the line even with nilpotent coefficients.
Our curve shows that this open set is nonempty. The map is
therefore birational onto its image, which is geometrically
integral and has the stated dimension by the dimension formula.
\end{proof}

\Needspace{9\baselineskip}
\begin{remark*}[Ordering the middle roots in S]
The image $D^*$ of Lemma~\ref{lem:line-incidence} gives a local
choice needed well before the global support calculation. Adjoin
one middle root by
\begin{equation}\label{eq:ordered-middle}
                 y^2-zy+q=0,\qquad y=\beta
                       \quad\text{at the chosen centre}.
\end{equation}
After finite extension choose a geometric component through
the specified point, give it the reduced structure, normalize
and choose a germ over the centre. Its data are $(V,\delta,z,y)$,
with the first line already forgotten.

Each choice is finite and dominant over the germ of $D^*$.
The quadratic algebra is free of rank two over the integral
base, so every minimal prime contracts to zero. Excellence gives
finite normalization. Clear denominators in a generic basis to
embed the resulting finite torsion-free module in a finite free
one. The embedding persists on completion and the base remains
geometrically integral. Every nonzero factor over a point of
the central fibre is therefore torsion-free and faithful.
The dimension is $10+5f$ even at $\beta^2=q$, where the cover
need not be \'etale.

We use this local choice in the lower bound
\eqref{eq:original-lower} and Lemma~\ref{lem:replacement}.
It will take the argument of \S\ref{sec:saturation} to place
the data on an automorphic support.
\end{remark*}

\subsection{The line in an ordinary plane}
In O the two unit roots may coincide over $\mathbf Q_3$.
Here inertia already determines a plane. We must understand
the extensions of its dual twist by that plane as the line
moves in it. In the toric case the extensions impose three
equations. We will also need a deformation which separates
the two roots without moving the weights.
\begin{lemma}[Scalar ordinary fibre]\label{lem:scalar-incidence}
\resultbookmark{3}{Lemma}{Scalar ordinary fibre}
In case O over $\mathbf Q_3$ with equal unit roots $\alpha$, the
germ of the framed ordinary locus retaining the two ordered complete
characters has geometrically integral completion of dimension
sixteen. Through the point it has a formal curve on which both unit
weights vanish, the front plane is unramified, and the uniformizer
values are generically distinct.
\end{lemma}
\begin{proof}
\stage{Coordinates along the fibre}
Start with the proper full flag incidence. At the centre an
inertia element of nontrivial cyclotomic value has two coprime
spectral factors. The projector for the first factor recovers
the front plane over every local Artin thickening. There are
three parameters for its Lagrangian chart. In a symplectic
frame adapted to the plane, it remains to give a representation
$U$ of dimension two with a line, and an extension coordinate
\[
             z\in Z^1(G_{\mathbf Q_3},(\operatorname{Sym}^2U)(1)).
\]
Framing keeps track of the splitting of the underlying vector
spaces, so $z$ is a cocycle, including its coboundary coordinates.

Fix the line temporarily and divide out the common unramified
character of $U$ at the centre. Choose $s_0,s_1$ lifting a
uniformizer and a free unit generator under reciprocity.
Their matrices are upper triangular near the identity. The
triangular Lie algebra at this point is trivial as a Galois
module, hence its $H^2$ vanishes by local duality. Evaluation
at $s_0,s_1$ is an isomorphism on tangent spaces by local
class field theory, entry by entry. Formal smoothness therefore
makes the six entries coordinates. Varying the line adds a
seventh parameter.

If $\alpha^2\ne1$, local duality gives $H^2=0$ for the
extension module as well. The Euler characteristic formula
gives six parameters for $z$, bringing the dimension to
$3+6+1+6=16$. With inertia held trivial on $U$, the diagonal
values at $s_0$ can vary independently and $z$ lifts along any
such variation.

\stage{Equations when \(\alpha^2=1\)}
At the centre the coefficient module for $z$ is $E(1)^3$.
Its local cohomology has dimensions
\[
       h^0=0,\qquad h^1=6,\qquad h^2=3,\qquad
       \dim B^1=3-h^0=3 .
\]
We obtain nine variables and three equations as follows. In
each degree split the continuous cochains into boundaries,
representatives of cohomology and a complement to the cycles.
At the centre the last summand maps isomorphically to the
boundaries in the next degree. Over an Artin quotient the
change in the differential raises the order in the maximal
ideal. The isomorphism blocks still have inverses, given by
finite geometric series. Eliminate these blocks in the complex.
For a degree-one cycle the free coordinates left to specify
belong to $B^1\oplus H^1$ and the equations take values in
$H^2$. This procedure commutes with truncation. On the slice
where $U$ stays constant the differential is unchanged, so the
equations vanish on the entire nine-dimensional space.

Pair the symmetric matrix of Kummer classes with the additive
characters dual to $s_0,s_1$, obtaining $B_0,B_1$. Reciprocity
identifies $B_0$ up to sign with the valuation matrix. We need
one nondegeneracy assertion, namely that $B_0$ is invertible.
Neither $1$ nor $-1$ can be a weight-one root from good
reduction, so the toric rank is two. Remove the unramified
sign and tensor with $\varepsilon$. The central extension becomes
\[
           0\longrightarrow E(1)^2\longrightarrow V'
                       \longrightarrow E^2\longrightarrow0
\]
with unchanged Kummer matrix. A nonzero $v$ in the kernel of
$B_0$ would pull this extension back along $1\mapsto v$ to
one with two unit Kummer classes. These are crystalline
\cite[Prop.~2.9]{BKintro}. The resulting three-dimensional
crystalline subrepresentation of $V'$ would have periods in
$\ker N$, which has dimension two since the twists preserve
the rank of monodromy.

\stage{Elimination and the quadratic term}
At any point of the constant slice the first obstruction to
varying $U$ is the cup product of the infinitesimal action
with the extension class. In terms of the two infinitesimal
matrices $A_i$ this is
\[
                       \sum_{i=0}^1 (A_i B_i+B_i A_i^t).
\]
Let $\ell$ annihilate the line. Write $A_i=x_i I+X_i$ with
$\ell X_i=0$, so $x_i$ acts on the quotient by the line.
The $X_0$ terms fill the plane of symmetric matrices $S$
satisfying $\ell S\ell^t=0$, each exactly once. In coordinates
with the line first, multiplication by $B_0$ permutes the
space of matrices with zero second row. Symmetrization then
acts by
\[
          \begin{pmatrix}a&b\\0&0\end{pmatrix}
          \longmapsto
          \begin{pmatrix}2a&b\\b&0\end{pmatrix}.
\]
We may therefore solve two equations for $X_0$. Up to an
invertible factor the remaining differential along the slice is
\[
                        2\sum_i x_i\ell B_i\ell^t .
\]
This formula holds everywhere on the slice near the point,
since contraction by $\ell,\ell^t$ kills all corrections from
$X_0B_0+B_0X_0^t$.

If either coefficient is nonzero the incidence is smooth
there. If both vanish, fix the line and use the bottom right
entries of $B_0,B_1$ as two coordinates. They vary freely
because the two additive characters form a basis of
$H^1(G_{\mathbf Q_3},E)$ and local duality identifies its dual
with $H^1(G_{\mathbf Q_3},E(1))$. Differentiating the formula
above in these coordinates gives an invertible mixed block $D$
against $x_0,x_1$. The equation vanishes on the constant slice,
so its Hessian in the four directions has the form
\[
                \begin{pmatrix} * & D\\ D^t & 0\end{pmatrix}.
\]
This minor is invertible. The quadratic initial form thus has
rank at least four over the algebraic closure, whereas a product
of linear forms has rank at most two. A factorization in the
completed regular ambient ring would factor that initial form.
This proves geometric integrality and gives dimension
$3+6+1+9-3=16$.

\stage{Splitting the roots with unramified front plane}
We have already constructed the required curve when
$\alpha^2\ne1$. When $\alpha^2=1$, pass to a finite extension
of coefficients and choose a hyperbolic basis for $B_0$.
Keep inertia trivial on $U$ and multiply its Frobenius by
\[
                     \operatorname{diag}(1+t,(1+t)^{-1}).
\]
The action on the three symmetric coordinates changes by
$(1+t)^2,1,(1+t)^{-2}$, respectively. We retain the
off-diagonal extension. For the diagonal entries the first
obstruction pairs with the unramified additive character.
Both valuations are zero in the hyperbolic basis.

Suppose the extension lifts through order $m\ge1$. Adding a
cocycle to the coefficient of $t^m$ preserves that lift through
order $m-1$ and the cocycle equation through order $m$. In
degree $m+1$ it changes the obstruction by cup product with the
linear coefficient of $(1+t)^{\pm2}$, namely $\pm2$ times the
unramified additive character. Pairing with this nonzero class
surjects onto $H^2(E(1))$ by local duality. Correct each
diagonal entry and lift one more order. Each coefficient
stabilizes, giving a formal curve through the given extension.
Both unit weights remain zero. Only the front plane has been
required to be unramified, so the argument also applies to
the noncrystalline toric extension.

Finally the closed fibre is a projective line. Connectedness
and local geometric integrality along it give a single
geometrically integral image by the properness argument of
Lemma~\ref{lem:line-incidence}. On our curve the two roots
are generically distinct. There the first ordered root recovers
the line, giving birationality and hence dimension sixteen
for the image.
\end{proof}

\stage{The two images}
For the later specialization we record precisely which data
survive projection and on which open set the flag returns.
\begin{center}\small
\begin{tabular}{@{}p{.21\linewidth}p{.34\linewidth}p{.36\linewidth}@{}}
\toprule
& S & Scalar O\\ \midrule
Data retained & First character and middle return trace
& Two ordered complete characters\\[4pt]
Condition on the cut & Fixed crystalline type and unramified
first character & Unramified front plane and fixed unit weights\\[4pt]
Recovering the line & First Hom has rank one
& Two front roots are distinct\\
\bottomrule
\end{tabular}
\end{center}
The curves prove that these open sets are nonempty in the
local spaces. To use either recovery on an arithmetic module
we must meet the open set on its support. We do this in
Lemma~\ref{lem:actual-cut}.

\partmark{II}{The limiting Hecke eigenspace}
\section{A complex over weight space at fixed level}\label{sec:window}
\running{A complex over weight space}
The passage from a regular weight to the weight of a surface
requires more than specialization of Hecke eigenvalues. For
instance, to distinguish two infinitesimal Galois actions we
will need the fibre over $E[\delta]/(\delta^2)$. We build one
complex over a neighbourhood of the surface weight, with its
actions, and recover the classical systems from some of its
fibres. This is the window in Theorem~\ref{thm:window-exit}.

Take $F=L$ at $p=3$ or $F=H$ at $p=2,3$. Write $d=[F:\mathbf Q]$,
$k=F_v$ at the unique place $v\mid p$, and
$q=|\mathcal O_k/\varpi|$. Our coefficient field $E$ contains
the images of all $\tau_i:k\hookrightarrow E$. In every degree
we take the whole primary summand of a generalized system,
specifying the individual good polynomials \eqref{eq:pospoly}
as well as the compact types and translations at $p$.

We first put the geometric and local actions on the same
cochains (Lemma~\ref{lem:central-tower}). We can then select a
finite projective complex by slopes (Lemma~\ref{lem:fixed-window}).
The inequalities on the weight enter only in the comparison
with algebraic coefficients (Lemma~\ref{lem:large-eval}). The
one inequality lost at the surface weight will determine the
differential studied in Part III.

\subsection{Three groups acting on the tower}
The geometry, the integral model for cochains and the local
operators use the same adjoint symmetric domain. They differ
in their treatment of the multiplier. Put
$G=\operatorname{Res}_{F/\mathbf Q}\mathrm{GSp}_4$,
$G^b=G\times_{\operatorname{Res}\mathbf G_m}\mathbf G_m$ by $\nu$,
$\bar G=\operatorname{Res}_{F/\mathbf Q}\mathrm{PGSp}_4$.
We use the Siegel data with reflex field $\mathbf Q$.
\[
\begin{array}{cl}
 \text{group}&\text{data used below}\\ \hline
 G^b&\text{Shimura varieties with a common rational multiplier}\\
 \bar G&\text{integral cochains at varying depth at }p\\
 G&\text{individual local double cosets}
\end{array}
\]
Fix a product level $K^p$ with neat adjoint image. A fixed
auxiliary principal level keeps all effective stabilizers
trivial. In descending to the adjoint group we must restore
both the multiplier class of the component and the multiplier
character of the action.
\begin{lemma}[The copies and the two twists]\label{lem:central-tower}
\resultbookmark{3}{Lemma}{The copies and the two twists}
After fixing the centre, take all the $G^b$ copies indexed by
\[
 F_+^\times\backslash\mathbf A_{F,f}^\times/
 \big(\mathbf A_f^\times(\mathbf A_{F,f}^\times)^2\nu(K^p)\big)
\]
and impose the finite identifications described below. Their
rational completed complexes agree with the adjoint tower, with
the actions adjusted as follows.
\[
 \chi_1(g)=|\nu(g)|_{F,f}N_{k/\mathbf Q_p}(\nu(g_p))
 \quad\text{on right translations},\qquad
 \varepsilon_p^{-d}\quad\text{on Galois}.
\]
For a double coset away from $p$ also multiply by
$[K^p\cap gK^p Z^p g^{-1}:K^p\cap gK^p g^{-1}]$, where $Z^p$
is the centre of $G(\mathbf A_f^p)$. This index is one at
spherical levels and the auxiliary
Iwahori levels containing central units.
\end{lemma}
\begin{proof}
\stage{Components}
Work on the positive symmetric domain. The induced centre
allows lifts of adjoint representatives to $G$. For a lift
$g$ the class of $\nu(g)$ in the displayed quotient is
well defined. The rational action on the left contributes
$F_+^\times$, the right level contributes $\nu(K^p)$, and a
change of central lift contributes a square. The remaining
factor $\mathbf A_f^\times$ allows motion by $G^b$.

The narrow ray class group gives finiteness. By weak
approximation modulo squares choose representatives
$c_i\in G(\mathbf A_f)$ with $c_{i,p}=1$. For the class $i$
we can write
\[
 g=\gamma h c_i z k',\qquad
 \gamma\in G(\mathbf Q)^+,\quad h\in G^b(\mathbf A_f),
 \quad z\text{ scalar},\quad k'\in K^p .
\]
Choose $\gamma,z,k'$ by the multiplier equation and solve for
$h$. Its multiplier then lies in $\mathbf A_f^\times$.

Fix a sufficiently small group $C_0$ of rational principal
scalar units at $p$, also at $2$. For deep principal
$J'\subset\mathrm{Sp}_4(k)$ the product $C_0\times J'$ is
open in $G^b(\mathbf Q_p)$ and $J'$ maps isomorphically to an
open $\bar J'$. Put $K_i^p=G^b(\mathbf A_f^p)\cap c_iK^pc_i^{-1}$.
The factorization proves that the maps
\[
 \operatorname{Sh}_{G^b,K_i^p C_0J'}\longrightarrow
 \operatorname{Sh}_{\bar G,\bar K^p\bar J'},\qquad
 [X,h]\longmapsto [X,\bar h\bar c_i]
\]
cover the target by disjoint open and closed images.

\stage{A fixed finite quotient}
Within the $i$-th copy, equality in the adjoint quotient
amounts to the following transformations, given by rational
inner conjugation and right translation.
\[
 [X,h]\longmapsto[\gamma_a X,\gamma_a h c_i k' c_i^{-1}z],
 \qquad \nu(\gamma_a)=a\in F_+^\times,\quad
 az^2\nu(k')=t\in\mathbf A_f^\times .
\]
We show that a single finite effective group suffices as
$J'$ shrinks.

First absorb a positive rational factor on the left to make
$t$ a finite unit. Since $\nu(k')$ is a unit, $(a)$ is the
square of a fractional ideal. Its square root represents a
class killed by two. For each such class only a unit modulo
squares remains to be chosen, giving finitely many $a$ up to
squares. Replacing $(a,\gamma_a,z)$ by $(ab^2,b\gamma_a,z/b)$
for $b\in F^\times$ leaves the map unchanged.

For fixed $a$ the valuations of $z$ are prescribed. Away from
$p$ we identify choices modulo central level units. At $p$
the ratios lie in
\[
 \{u\in\mathcal O_k^\times:u^2\in\mathbf Z_p^\times\}/C_0 .
\]
This group is finite. On sufficiently small principal units
squaring is locally invertible onto its image, so the condition
on the square leaves only the rational direction locally.
The remaining changes in $k'$ are absorbed by $K_i^p$.

Finally a transformation fixing a point has scalar rational
part modulo left $G^b(\mathbf Q)^+$ by adjoint neatness. The
central test left over uses just $C_0$ at $p$ and forces the
transformation to act identically. This kernel is independent
of $J'$. Consequently the effective action is free at every
depth and the quotient squares between depths are Cartesian.

\stage{Fixing the centre on cochains}
Pullback from the fixed-$C_0$ tower gives functions constant
in the central variable after removal of the prescribed
character. At finite coefficient precision the terms in that
variable are coinduced, so constants compute derived invariants.
For locally analytic germs use a logarithmic coordinate. The
Lie differential is differentiation in this coordinate, which
is surjective on germs by termwise integration on a smaller
ball. Its kernel consists of locally constant functions in
this variable. Smooth $C_0$-invariants again give constants.

For the finite identifications, pullback followed by trace
acts by the degree downstairs and the reverse composite by
the group sum upstairs. These formulas pass through the
Cartesian squares. We complete at the fixed away level before
inverting the common degree and taking the summand. This also
works when $p$ divides the degree.

\stage{Right translations}
On the $i$-th copy multiply the pullback by $\chi_1(hc_i)$
before removing the compact centre, deepening the centre
first at finite precision. The product formula kills the
factor on positive rational points. If $g$ changes the copy,
factor $c_i g=\gamma h_0 c_j z k'$ as above. Multiplicativity
and the fixed central character leave the factor $\chi_1(g)$,
just as within one copy.

Away from $p$ each adjoint right coset lifts with the
multiplicity obtained by enlarging its stabilizer from
$K^p\cap gK^pg^{-1}$ to $K^p\cap gK^pZ^pg^{-1}$. This is
the asserted index. Taking multipliers shows that a scalar
between integral representatives is a unit, so the index is
one if central units belong to the level.

At $p$ the symplectic and adjoint root groups agree and the
root sums correspond term by term. On deep intersections any
ambiguity in the symplectic lift is a sign. Requiring both
traces sufficiently close to four rules out the negative
sign even at $2$. Extending the compact torus types now
involves only the finite square-class quotient.

\stage{Galois action}
For $\nu(h)=t\in\mathbf A_f^\times$ the factor varying on a
copy is
\[
 |\nu(h)|_{F,f} N_{k/\mathbf Q_p}(\nu(h_p))
       = (|t|_f t_p)^d .
\]
The multiplier Shimura morphism has identity cocharacter.
Geometric reciprocity acts on the unitized $p$-component
of a point by $\varepsilon_p$, with value $l^{-1}$ at a
geometric Frobenius for $l\ne p$. Taking the $d$-th power
and pulling back by the inverse on cochains gives the twist
$\varepsilon_p^{-d}$.

All the action comparisons commute with coefficient reduction
on the finite diagrams. The corrected smooth centre is
$|\cdot|_f^2$. Removing the algebraic multiplier at each
embedding allows the coefficients to descend to $\bar G$.
\end{proof}

\subsection{Translations and their eigenvalues}
We fix the translation sums on cochains once and for all.
At integral points their eigenvalues can be computed from
smooth Jacquet characters. Only the compact character will
need analytic continuation in the weight.

Write the diagonal torus as $(x,y,\nu/y,\nu/x)$ and take
$x/y,\nu/x^2$ as simple positive roots. Thus the positive
Siegel radical is lower triangular and the positive Levi
root is upper triangular. The weight at $\tau_i$ is
\[
 \lambda_i=(1-a_i+b_i,1-a_i-b_i;2),\qquad
 x^{1-a_i+b_i}y^{1-a_i-b_i}\nu^{a_i}.
\]
Take the product through the embeddings on units. We work
near an integral base weight, retaining its finite character
and varying the exponents by logarithm and exponential.
For algebraic comparison the compact character, including
its torsion part, must coincide with the algebraic one.
Choose a small principal subgroup where logarithm and
exponential are inverse. Require each exponent increment to
be divisible by the index of this subgroup, by the torsion
exponent of $\mathcal O_k^\times$ and by a sufficiently high
power of $p$. Raising a unit to the index brings it into
the subgroup, so the agreement holds on all units even at
$p=2$. On a sufficiently small disc these congruences still
allow arbitrarily large weight gaps and an analytically
dense set of integral weights.

\stage{The ordered operators in O}
At integral weights write $L_a(z)=\prod_i\tau_i(z)^{a_i}$.
For $m_k=N_{k/\mathbf Q_p}\varpi$ set
\[
 t_1=\operatorname{diag}(1,1,\varpi,\varpi),\quad
 t_2=\operatorname{diag}(\varpi,1,\varpi^2,\varpi),\qquad
 U=U_1=[t_1],\quad U_2=(q/m_k)[t_2].
\]
Brackets are arithmetic double coset sums with the corrections
of Lemma~\ref{lem:central-tower}. For the Borel in O, a smooth
Jacquet pair ordered as $x_1,x_2$ gives the following values
of $U_1,U_2$.
\begin{equation}\label{eq:arithmetic-pair}
             L_a(\varpi)x_1,\qquad
             L_{a+b}(\varpi)x_1x_2 .
\end{equation}
To check the factors first pass from the adjoint algebraic
weight $\lambda_{i,\rm ad}=\nu^{-1}\lambda_i$ to the weight
on $G$. On a local torus element $s$ at $p$,
\[
 \chi_1(s)\prod_i\tau_i\!\left(\lambda_{i,\rm ad}(s)\right)
    =|\nu(s)|_k\prod_i\tau_i\!\left(\lambda_i(s)\right).
\]
On units we recover the desired character. On a translation
the absolute value accounts for the change of smooth central
normalization.

For the smooth sums use the upper Borel coordinates of
\cite[proof of Prop.~2.4.12]{BCGP21}. The substitution
$(x,y)\mapsto(\nu/y,\nu/x)$ takes $t_1,t_2$ to the two
elements $\beta_{v,1},\beta_{v,2}$ there. The inverse square
roots of the moduli are $q^{3/2},q^2$. With this normalization
the three factors are
\[
\begin{array}{c|ccc}
 &\text{smooth sum}&\text{algebraic factor}&
      \text{scalar in } U_j\\ \hline
 t_1 &x_1 & L_a(\varpi) &1\\
 t_2 &q^{-1}x_1x_2 &m_k L_{a+b}(\varpi)&q/m_k
\end{array}
\]
For example at $t_2$ the algebraic exponent at $i$ is
$(1-a_i+b_i)+2a_i=1+a_i+b_i$. Multiplying across the row
cancels both $m_k$ and $q$, as in \eqref{eq:arithmetic-pair}.
This computation avoids interpolating a variable power of
$\varpi$.

\begin{remark*}[Choosing an order in a primary space]
Take an unramified parameter with spin roots
$x_1,x_2,q/x_2,q/x_1$ and no ratio $q^{\pm1}$. To see that this
order occurs even when roots coincide, take upper Borel
inducing characters with values
\[
       \chi_1(\varpi)=x_1x_2/q,\qquad
       \chi_2(\varpi)=x_1/x_2,\qquad
       \sigma(\varpi)=q^{-1/2}/x_1 .
\]
Here $\chi_1,\chi_2$ denote the two inducing characters
locally. Multiplication by $q^{3/2}$ takes
$\chi_1\chi_2\sigma,\chi_1\sigma,\chi_2\sigma,\sigma$ to the
prescribed roots. The values of $\chi_1,\chi_2$ and
$\chi_1\chi_2^{\pm1}$ are root ratios. Hence
\cite[Prop.~2.4.6]{BCGP21} gives the irreducible principal
series with these parameters and zero monodromy.

All eight Weyl translates occur with multiplicity in the
normalized Jacquet module by \cite[Props.~2.4.3--4]{BCGP21}.
Exactness of compact torus invariants preserves them all
since they are unramified. In particular the chosen order
gives a composition factor on the Iwahori space for the smooth
sums $x_1,x_1x_2/q$. The commuting operators on this finite
space therefore have a nonzero simultaneous primary part,
which contains an eigenvector. This works at $x_2^2=q$.
The stronger splitting into eight eigenlines in
\cite[Prop.~2.4.12]{BCGP21} uses distinct roots.
\end{remark*}

\stage{The middle pair in P and S}
Here we keep the first root and the sum of the two middle
roots. To see the operator for that sum we need the full Levi
Iwahori. Set $b_i=0$ and take the Siegel radical. On the
Levi block $A_0$ the compact character is
$\prod_i\tau_i(\det A_0)^{1-a_i}\tau_i(\nu)^{a_i}$.
Choose $s$ of multiplier one with upper block
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
Put
\[
 S_M=[s],\quad B=(q/m_k)[s t_2],\quad
 T=S_MB+BS_M+(1-q)B .
\]
The relevant identities are
\begin{equation}\label{eq:levi-rel}
 (S_M+1)(S_M-q)=0,\quad U_2=S_MB,\quad B^2=U^2,\quad
 U_2^2-TU_2+qU^2=0 .
\end{equation}
For $S_M$ a step on the finite projective line goes to any
of the $q$ other lines. A two-step path admits $q$ choices
of intermediate line for equal endpoints and $q-1$ for
different endpoints. This gives the first relation.

For the products choose Levi representatives first and then
representatives of the integral radical modulo its conjugate
subgroup. The element $s t_2$ normalizes the Levi Iwahori.
Multiplication on the left by $S_M$ carries the radical
quotient by $s$ and supplies the $q$ upper-root representatives
for $[t_2]$, hence $S_MB=U_2$. For $B^2$ the two radical
quotients concatenate. Since $(s t_2)^2=-\varpi t_1^2$,
the scalar $-\varpi$ contributes $(m_k/q)^2$, cancelling
the prefactor $(q/m_k)^2$. Thus $B^2=U^2$. The same choice
of representatives gives commutation of $U$ with $S_M,B$.

It follows that $T$ commutes with $B$ by centrality of $B^2$,
and with $S_M$ by $S_M^2+(1-q)S_M=q$. The quadratic relation
is obtained by expanding a single product.
\[
\begin{aligned}
 TU_2
 &= U_2^2+B S_M^2 B+(1-q)B S_M B\\
 &= U_2^2+qB^2=U_2^2+qU^2 .
\end{aligned}
\]

\stage{Specialization at colliding middle roots}
Where $U$ is invertible, put $R=U_2/U$. Dividing by $U^2$ gives
\[
             R^2-(T/U)R+q=0 .
\]
The integral-weight values for our system are
\[
               U=L_a(\varpi)x_1,\qquad T/U=x_2+q/x_2 .
\]
At this character the polynomial factors as
$(X-x_2)(X-q/x_2)$. If the two roots agree we have a single
primary space in which $R$ can still act nonsemisimply. For
example, take $x_2^2=q$ and $z=2x_2/(q+1)$. The matrices
\[
       S_M=\begin{pmatrix}q&0\\0&-1\end{pmatrix},\qquad
       B/U=\begin{pmatrix}z&1\\1-z^2&-z\end{pmatrix}
\]
satisfy \eqref{eq:levi-rel}. The product $R=S_M(B/U)$ has
trace $2x_2$ and determinant $q$, with upper right entry $q$.
Although $T/U=2x_2$ is scalar, $R-x_2$ is a nonzero
square-zero operator. Working with $(U,T)$ keeps this entire
space, and both primary parts when the roots separate.
At the surface the system in O specifies
$(U_1,U_2)=(\alpha,\alpha\beta)$, while P and S specify
$(U,T)=(\alpha,\alpha(\beta+q/\beta))$.

The required middle slopes in P and S lie in $(0,1)$ for
$v_q(q)=1$. Since the product is $q$, a root of valuation
at most zero has partner of valuation at least one. The
valuation of the sum would then be the smaller one. Conversely,
two roots of positive valuation have sum of positive valuation.
We can therefore impose the single open condition $|T/U|<1$.
It includes $T=0$, so only $U$ is inverted.

\subsection{A finite complex for a neighbourhood of the weight}\label{subsec:fixed-weight}
Return to completed geometric cochains with the finite
identifications of Lemma~\ref{lem:central-tower}. We use the
following order of operations.
\begin{enumerate}
\item Take derived locally analytic vectors for the action of
the tower.
\item Form the right Lie cochains for the Borel or the Siegel
parabolic, twisting by the inverse weight.
\item Take the smooth compact type $M_0N_0$, where $M_0$ is
the compact torus or the Levi Iwahori and $N_0$ is the integral
positive radical.
\end{enumerate}
Write $I=\bar N_1 M_0 N_0$ for the Iwahori, with $\bar N_1$
the opposite radical at Iwahori depth. Its pro-$p$ Iwahori
subgroup $I^+$ is the kernel of reduction to the residue
torus. We shall keep the full $I$-action even when we
describe the cochains on $I^+$.
In the finite-slope functor of \cite[4.6.50--53]{BCGP25}
first bound the slope of one strictly positive translation.
This excludes the eigenvalue zero and allows slope zero.
Then restrict the other commuting operators to the prescribed
primary parts. We need a chain model for this operation that
also computes each infinitesimal fibre.
\begin{lemma}[A perfect complex over weight space]\label{lem:fixed-window}
\resultbookmark{3}{Lemma}{A perfect complex over weight space}
Near a fixed integral weight a window containing the prescribed
values is computed by a bounded complex of finite projectives on
a closed weight polydisc. It specializes to the actual window at
the points and with all finite Artin coefficient modules, compatibly
with the Hecke, arithmetic and translation actions. Primary
summands separated at the centre extend after shrinking. Neither
existence nor concentration of their cohomology is assumed.
\end{lemma}
\begin{proof}
We will choose a radius of analyticity by using the contracting
action of the translation, and then a common gap in its spectrum
in all degrees. Both choices are made on the terms of the
complex, before passing to cohomology.

\stage{The cochains at fixed level}
We spell out the input from Lemmas~\ref{lem:measure-chain}
and~\ref{lem:measure-eval} when there are no auxiliary places
or variables. Lift the cells of a finite Borel--Serre model
at level $I$ to all deeper normal levels. Each cell gives
one copy of the functions on the finite deck group. Taking
the union over levels at fixed precision, then completing
and inverting $p$, gives in degree $i$
\[
    C(I,E)^{n_i}\big|_{I^+}
        \simeq C(I^+,E)^{[I:I^+]n_i},
\]
where $n_i$ counts cells at level $I$. We understand the
finite summands of Lemma~\ref{lem:central-tower} throughout.
The compact dual of the integral model is free over
$\mathcal O[[I^+]]$ before these projections.

On the relevant intersection groups the differentials, the
operators in any fixed finite list and their homotopies are
matrices of bounded measures. At a common sufficiently fine
depth they act by bounded maps on the analytic balls used
below. The proof in \S\ref{sec:measure} constructs these maps
directly from the cells and the group action. No slope
decomposition is needed for that construction.

\stage{Removing the parabolic coordinates}
Admissibility gives termwise computation of the
locally analytic vectors
\cite[Prop.~4.48]{RJRC} and \cite[Prop.~2.3.1]{RCSh}.
On $\bar N_1\times M_0\times N_0$, remove the weight in the last
two coordinates. The twisted Lie complex becomes the de Rham
complex along these coordinates.

On germs the primitive of $\sum a_n x^n$ in one coordinate
is $\sum a_n x^{n+1}/(n+1)$. On a smaller ball geometric
decay absorbs the denominators. Successively integrating gives
acyclicity in positive degrees. The natural comparison is the
inclusion of the degree-zero kernel. It commutes with
restrictions, conjugations and traces, independently of the
primitives. Smooth compact invariants are exact by finite
averaging. We are left with analytic functions on $\bar N_1$
extended to $I$ by right weight covariance. For a character over
an Artin algebra use its ring-linear dual to cancel the twist.
All divisions in the integration are by scalars in $E$, so the
argument applies after tensoring with any finite module over
the algebra.

\stage{One radius and one contracting translation}
Let $R$ be the algebra of the weight polydisc. The complex
$B_j^\bullet(R)$ uses finite sums of Tate algebras on balls of
radius $p^{-j}$ in the original integral lattice of $\bar N_1$,
rescaled to the unit ball. We measure depth by powers of $p$
also for ramified $k$. Choose $j$ sufficiently large and then
shrink the weight disc so the compact characters and their
inverses are integral analytic in these charts.

The rescaled Gauss norm is equivalent to the orbit-map norm
for the deep opposite subgroup. Evaluation at representatives
of the balls bounds the Gauss norm by the orbit norm. For
the reverse bound, triangular elimination in extending by
covariance has only unit denominators. The estimates are
uniform over the compact group. Integrating the orbit map
against each bounded measure bounds the output in this
norm. This is the fixed-level estimate of
Lemma~\ref{lem:measure-eval} for differentials and
compact-equivariant maps.

In the Borel case choose $t$ with $x=1,y=p^{-l},\nu=p^l$,
$l>0$, so both simple roots have value $p^l$. Its eigenvalues
are determined by $t_1,t_2$, the compact torus and the centre.
In the Siegel case take $x=y=1,\nu=p^l$, using only $t_1$ and
units. With an integral representative $S_t$ equivariant on
$I\cap t^{-1}It$, write
\[
       X=\sum_{u\in N_0/tN_0t^{-1}}uS_t .
\]
For $h$ deep in the opposite subgroup decompose
$u^{-1}hu=\bar n d_0 n$. Take $j$ large enough that
$t^{-1}nt\in N_0$. Equivariance and the compact type give
\[
       h u S_t v=\lambda(d_0)\,u S_t((t^{-1}\bar n t)v).
\]
Conjugation sends $\bar n$ at least one depth deeper than
$h$ in the rescaled charts. Consequently a vector given at
depth $j+1$ has image analytic at depth $j$. Denote the
resulting map by $a_j$ and restriction by $r_j$. We have
\[
 B_j^\bullet(R)\ \xrightarrow{\,r_j\,}\ B_{j+1}^\bullet(R)
       \ \xrightarrow{\,a_j\,}\ B_j^\bullet(R),\qquad
 a_jr_j=X_j,\quad r_ja_j=X_{j+1},
\]
where $X_j$ denotes the action at depth $j$. On the smaller
balls, truncation of the restricted series approximates $r_j$
in operator norm by finite-rank maps. Thus $X_j$ is completely
continuous. The uniform character bounds give analytic
dependence in operator norm.

The remaining finite set of translation generators only has
to preserve depth. For Siegel, $s$ permutes integral coordinates,
$s t_2$ has nonnegative contraction on the opposite radical,
and the Levi factors obtained by conjugating deep elements
belong to $M_0$. The same argument bounds the homotopies
defined on the intersection subgroups. Away operators and
each Galois element commute with the compact group. We may
therefore use representatives and their commutation homotopies
on the fixed ball model.

\stage{A spectral gap in every degree}
Take $c$ strictly above the prescribed $v_p(X)$ and outside
the spectra of slopes in the finitely many terms at the centre.
In each term the decomposition of \cite[Rem.~4.6.53]{BCGP25}
gives a finite-dimensional subspace $P$ and a closed complement
$Q$. Use the same coordinates at nearby weights $w$, writing
\[
 X(0)=\begin{pmatrix} A&0\\0&D\end{pmatrix},\qquad
 X(w)=\begin{pmatrix} A'&B'\\ C'&D'\end{pmatrix}.
\]
The block $A$ is invertible and our choice gives strict bounds
\[
 r(A^{-1})<p^c,\qquad r(D)<p^{-c}.
\]
To continue $P$ solve for an invariant graph $(v,uv)$. The
equation $C'+D'u=u(A'+B'u)$ takes the form
\[
 uA-Du=C'+(D'-D)u-u(A'-A)-uB'u .
\]
The map on the left has bounded inverse
\[
 v\longmapsto\sum_{n\ge0}D^n v A^{-n-1}.
\]
The product of the spectral radii is less than one, so the
series converges in norm, and telescoping checks the inverse.
Shrink the disc until $C',D'-D,A'-A,B'$ are small enough
that composition of the right side with this inverse gives a
strict contraction on a small closed ball. Its fixed point
defines the graph over $P$. The equation over $Q$ uses the
linear map $v\mapsto Av-vD$ and the same argument. The two
small graphs are complementary. Testing sufficiently high
fixed powers preserves both strict spectral bounds.

\stage{Why the cut respects products}
Write $A_w,D_w$ for the diagonal actions in the new splitting.
A block $u$ of the differential from the finite summand to the
complement satisfies $uA_w-D_wu=0$, with the blocks taken in
successive degrees. The inverse just constructed forces $u=0$.
The reverse block vanishes in the same way, so the finite
summands form a complex of finite projectives.

If a chain map commutes with $X$ up to homotopy, its mixed
block $f$ instead satisfies
\[
 f A_w-D_w f=\partial h
\]
in the Hom complex. Both diagonal actions are chain maps,
so the inverse series commutes with the Hom differential
$\partial$. Applying it gives $f=\partial h'$ with convergent
$h'$. On compressing a product, each term which passes through
the complement and back is therefore null-homotopic. This
proves the identities for the compressed actions in the
homotopy category. The series and the splittings commute with
restriction of the disc and specialization.

\stage{Returning to analytic germs}
We compare first in one variable $Z$, acting by $X$. The
diagonal resolution of a complex $D^\bullet$ presents it as
the cofiber of
\[
 E[Z]\otimes_E D^\bullet
 \xrightarrow{\,Z\otimes1-1\otimes X\,}
 E[Z]\otimes_E D^\bullet .
\]
After forgetting $Z$ this resolution splits. On monomials
use the quotient $\sum_{a=0}^{n-1} Z^{n-1-a}X^a$ of
$Z^n-X^n$ by $Z-X$. Thus an underlying comparison with
one specified homotopy for commutation with $X$ induces a
map of cofibers, an equivalence whenever the underlying
comparison is one.

Use solid scalar extension as in \cite[\S4.6.50]{BCGP25}.
Extension to an affinoid algebra replaces $E[Z]$ in the two
free terms by that algebra. For $B_j^\bullet$ at a fixed
weight the resulting series are the usual Banach-valued ones.
The ball spaces are Banach, hence flat for this tensor product
\cite[Lem.~3.13, Prop.~3.20, Lem.~3.21]{RJRC}. Monomial bases
compute the completed tensor product. The same calculation
works on the finite copies used for Artin coefficients.

Restrict to $p^{-c}\le |Z|\le R_0$ with $R_0$ finite and
sufficiently large. On the complement, $Z-X$ has inverse
$\sum_{n\ge0} Z^{-n-1}X^n$. Its cofiber thus vanishes. On
the finite summand the resolution recovers that summand,
as is also seen fibrewise by filtering by point modules.
The two factorizations of $X$ through adjacent depths give,
on this summand,
\[
  r_j^{-1}=X_j^{-1}a_j=a_j X_{j+1}^{-1}.
\]
Restriction is therefore an isomorphism here. Taking the
filtered union over depths recovers exactly this finite
complex on germs, with its finite-dimensional topology at
a fixed weight.

\stage{Several variables}
We now use the commuting action on the original tower. For
any positive translation $s'$ choose $a$ sufficiently large
that $t^a(s')^{-1}$ is positive. The corresponding two
operators have invertible product on the summand just
constructed. Hence all positive translations are invertible
there.

To restrict the other variables, extend coefficients and filter
the bounded finite-dimensional cohomology by point modules.
For each point take the Koszul resolution on the differences
between the coordinates and their values. Off that point
some difference is locally a unit and restriction gives zero.
At an included point it gives back the point module. The
triangles of the filtration retain all extensions within the
chosen primary parts. We can also use powers of primitive
coordinates by taking the inverse image of a cluster, since
the coordinate algebra is finite free over the algebra of
powers.

Associativity of derived scalar extension identifies this
successive calculation with the simultaneous operation.
The multivariable action here comes from the tower. Pairwise
homotopies on the ball model suffice to compress products,
but by themselves would give no such multivariable action.

\stage{Continuing a primary part}
Cancel pairs connected by unit entries in the differential
at the centre, shrinking the disc so each pivot stays
invertible. The new central differential vanishes. The
terms there are the cohomology groups, on which finitely
many commuting operators distinguish the primary factors.
Choose a linear combination separating the desired factors
from the rest and take a chain representative. Over a smaller
disc lift the coprime factors of its characteristic polynomial.
B\'ezout gives termwise projectors commuting with the
differential. Coprimality also makes the difference operator
on the mixed blocks invertible, so the preceding Hom complex
argument applies.

Finally one can select a spectral cluster of a single Galois
element $g$, using its commutation with the Hecke actions.
Other Galois elements need not act on this last summand.
\end{proof}

\subsection{Algebraic fibres}
Analytic highest vectors satisfy the positive-root equations
and the weight condition. To come from an algebraic module
they must satisfy additional equations for the lowering
operators. The fixed slope bound forces these last equations
as the simple-root gaps increase.
\begin{lemma}[Evaluation at separated weights]\label{lem:large-eval}
\resultbookmark{3}{Lemma}{Evaluation at separated weights}
For integral weights with the prescribed compact character and
all $a_i-b_i,2b_i+1$ sufficiently large
in the Borel case, or all $a_i$ sufficiently large in the Siegel
case, evaluation on a highest vector identifies the window in
both directions with the corresponding generalized summand at
finite Iwahori level with dual algebraic coefficients. The bounds
depend only on the cut and $t$. The operators are those above.
\end{lemma}
\begin{proof}
\stage{The estimate for one root}
For a simple root $\gamma$ whose relation is missing set
\[
 D_\gamma=X_{-\gamma}^{m},\qquad
 m=\langle\lambda+\rho,\gamma^\vee\rangle .
\]
The Borel exponents are $2b_i+1$ and $a_i-b_i$. In the
Siegel model the Levi equation is already imposed, leaving
the exponent $a_i$.

Let $v$ be a highest vector in a cochain term. Intersection
equivariance makes $S_t v$ highest of the same weight. For
the exponent $m$ above the singular-vector relation makes
$D_\gamma S_t v$ highest for the positive roots as well.
Consequently the positive brackets in commuting $D_\gamma$
through a representative $u$ in the sum cancel on $S_t v$,
giving $(\operatorname{Ad}(u^{-1})D_\gamma)S_t v=D_\gamma S_t v$.
Moving past $S_t$ contributes $\gamma(t)^m$, whence
\[
 D_\gamma Xv=\gamma(t)^m X_{\rm rep}D_\gamma v.
\]
Here $X_{\rm rep}$ denotes the same sum on continuous
functions, so that a possible change of compact type under
$D_\gamma$ causes no restriction. The integral model gives
$\|X_{\rm rep}\|\le1$.

For a generalized vector with $(X-\eta)^h v=0$ we get
\[
  (\gamma(t)^m X_{\rm rep}-\eta)^h D_\gamma v=0.
\]
Since $v_p(\eta)\le c$, the condition $m v_p(\gamma(t))>c$
implies
\[
 \big\|\eta^{-1}\gamma(t)^m X_{\rm rep}\big\|
 \le p^{\,c-m v_p(\gamma(t))}<1 .
\]
Factoring out $-\eta$ and using the geometric series gives
$D_\gamma v=0$ for every $h$. Taking the bounds for all
missing roots uses only $c$ and $t$.

\stage{Inverse to evaluation}
The highest-weight presentation of $V_\lambda$ now gives
a unique Lie-equivariant map taking its chosen highest vector
to $v$. Conversely every such map produces a vector satisfying
these relations. With the corresponding compact type the
source of evaluation is
\[
 \operatorname{Hom}_{\mathfrak g}
 (V_\lambda,C^{\bullet,\mathrm{la}})
      =(C^\bullet\otimes V_\lambda^\vee)_{\rm sm},
\]
for the continuous tower model $C^\bullet$. Under the
identification of a map with a tensor, the Lie condition says
that the derivatives for the diagonal action vanish. An
analytic orbit with this property is locally constant.
Conversely, moving the algebraic factor to the other side
makes the function component of a smooth tensor analytic.
Thus every smooth generalized vector evaluates at some ball
depth. Moving the algebraic factor at the translation gives
the normalization of \eqref{eq:arithmetic-pair}. Inverting
restriction on the finite-slope part returns the vector to
our chosen depth.

\stage{Finite level}
Modulo a power of a uniformizer one can remove the diagonal
action pointwise after tensoring with an algebraic lattice.
The terms stay coinduced. Cartan--Leray identifies the
invariants of a small open subgroup with the corresponding
finite-level local system. Taking the inverse limit of the
finite free cellular terms and inverting $p$ yields, as
the open varies, the smooth direct limit above with its
\'etale pullbacks, traces and Galois action.

Write $I_{\bar N,j}=N_0M_0\bar N_j$ for the subgroup
in which only the opposite depth changes. The containment
$t^{-1}\bar N_{j'}t\subset\bar N_j$ gives
\[
 I_{\bar N,j'}\cap t I_{\bar N,j}t^{-1}=(tN_0t^{-1})M_0\bar N_{j'}.
\]
Hence summing over $N_0/tN_0t^{-1}$ takes invariants at
depth $j$ to invariants at depth $j'$. Strict positivity
gains at least one depth at a time down to Iwahori level,
which it then preserves. Every smooth vector starts at a
finite depth. On any nonzero primary part $X$ has a polynomial
inverse, so a vector already lies at Iwahori level if a power
of $X$ takes it there. The termwise argument passes to
cohomology by exactness of filtered unions and primary
decomposition on finite-dimensional spaces.

\stage{Passage to the smooth Jacquet module}
On smooth cohomology averaging gives a surjection from
$N_0$-invariants to $N$-coinvariants. Its kernel is locally
killed by $X$ since $t^{-h}N_0t^h$ exhausts $N$. Thus every
nonzero primary part injects. If $P(X)w=0$ downstairs with
$P(0)\ne0$, lift $w$ to $v$. Then $P(X)v$ is in the kernel,
so $X^hP(X)v=0$ for some $h$. Split $v$ by the coprime
factors $X^h$ and $P(X)$. Its $P$-part still lifts $w$.
This proves surjectivity also on generalized eigenspaces.
\end{proof}

\subsection{The derivative left at the wall}
When $b_i=0$ the exponent $2b_i+1$ stays equal to one
however large $a_i$ becomes. The slope argument may therefore
leave a single derivative. Its kernel imposes exactly the
Levi relation. We keep this derivative as a map of complexes
so we can study its effect in cohomology.

At $\tau_i$ one application of the Levi lowering operator
takes $b_i=0$ to $b_i=-1$. The commutation formula in
Lemma~\ref{lem:large-eval} twists the outer translation
action by the simple root. On rescaled balls this derivative
is bounded with a fixed denominator and varies analytically
in the other weights. Denote the two Borel systems by $0$
and $1$ respectively and Siegel induction at $b_i=0$ by
$\mathsf P$. The resulting dual triangle is
\begin{equation}\label{eq:wall-triangle}
                 \mathsf P\longrightarrow 0\longrightarrow 1
                         \longrightarrow\mathsf P[1] .
\end{equation}
Here $0$ is the name of the first Borel system. The arrow
into it imposes the Levi relation, and the arrow out of it
is the derivative.

To check exactness on cochain terms factor the opposite Borel
radical at Iwahori depth into the opposite Siegel radical
followed by the lower Levi root. In its coordinate
$z\in\varpi\mathcal O_k$, right multiplication by that root
translates $z$ while fixing the Siegel factor. By separability
the change from coordinates of $z$ in a $\mathbf Q_p$-basis
to $\tau_i(z)$ is invertible over $E$. Shrinking balls by a
fixed amount realizes both changes on germs.

Up to a nonzero scalar the arrow from $0$ to $1$ is now
$\partial/\partial\tau_i(z)$, with transformation law given
by the singular-vector calculation. Integrate in this variable
with all others as parameters. The primitive converges after
shrinking and extends by the original compact covariance.
Thus on germs the arrow is onto and its kernel consists of
functions independent of this variable on small balls. We
need the freedom to shrink here. The same primitive preserves
kernels already imposed at other embeddings. Only scalars in
$E$ are used, so arbitrary finite Artin modules are allowed.

Imposing these kernels one at a time, or using their two-term
resolutions, defines the mixed systems without having to
specify a parabolic subgroup at a single geometric embedding.
Derived scalar extension carries the triangles to the windows
with the indicated translation twists.

After all embeddings the kernel, with the Levi character
removed, is locally constant in $z$. Its vectors are fixed by
a deep lower Levi subgroup and already satisfy the torus and
upper-root conditions. Since $t_2$ contracts the upper root by
$\varpi$, the depth argument of Lemma~\ref{lem:large-eval}
in the Levi recovers the full Levi Iwahori on the invertible
part. The extra upper-root sum is precisely the one in $S_MB$,
with the same Siegel radical representatives. Conversely on
the Siegel $(U,T)$ cluster the relation \eqref{eq:levi-rel}
gives
\[
                  U_2^{-1}=\frac{T-U_2}{qU^2}.
\]
Thus the iterated kernel gives the Siegel model even at a
double middle root.\par

\section{Integral cochains at auxiliary level}\label{sec:measure}
\running{Integral cochains at auxiliary level}
The complex of \S\ref{sec:window} has a second use. We
will vary the level away from $p$ and compare each new
complex with the original one by setting the auxiliary
parameters to zero (\S\ref{sec:moving}). Later the inertia
at these same places will distinguish Galois actions
(\S\ref{sec:tensor}). We need to know the cochains and their
operations both before and after this specialization.

Lemma~\ref{lem:measure-chain} constructs the integral model
and computes its augmentation. Lemma~\ref{lem:measure-eval}
evaluates its algebraic and analytic realizations modulo
every power of the auxiliary ideal. Even before the matrices
are determined we can bound the spectrum of an arithmetic
element (\S\ref{sec:weak-spectrum}) and use that bound to
prove nonvanishing (\S\ref{sec:early-extreme}).

\subsection{The regular local system}
Use the adjoint tower of Lemma~\ref{lem:central-tower} with
its twists restored, including a single $\varepsilon^{-d}$
in the arithmetic action. Keep the neat auxiliary place fixed.

The two descriptions of a cochain term in
\S\ref{subsec:fixed-weight} serve different purposes here.
We lift cells at Iwahori level $I$ to retain the full action.
We count the lifts at pro-$p$ Iwahori level $I^+$ to get
free modules over its completed group ring on the compact
dual side. Impose the compact conditions first inside $I^+$,
which contains the integral positive unipotent subgroup.
Then project to the required type for $I/I^+$. The quotient
has order prime to $p$, so the projection is integral even
at $2$. In Siegel coordinates this restores the full Levi
Iwahori.

\stage{Auxiliary parameters}
At stage $N$ choose $m$ split places of norms $q\equiv1\bmod p^N$.
Replace each auxiliary Iwahori by the kernel $I_1$ of the map
to the two $p$-primary factors of its residue torus modulo
the centre. Their product over the places is the deck group
$\Delta_N$, trivial for $m=0$.

As the places change there are no transition maps between
these levels. The comparison is instead made at fixed
precision over a common power series ring. For coefficient
integers $\mathcal O$ with uniformizer $\pi$ put
\[
 S=\mathcal O[[Y]],\qquad
 S_N=\mathcal O[\Delta_N][[\text{frame variables}]],\qquad
 \mathfrak m=(\pi,Y).
\]
Map $2m$ coordinates to generators of the cyclic factors
minus one, choosing generators separately at each stage.
The remaining coordinates are frame variables adjoined by
scalar extension. A factor of order $p^a$ gives the relation
\[
               (1+Y_i)^{p^a}-1=0,\qquad a\ge N .
\]
This has zero constant term. For fixed $b$ every term of
degree at least $b$ lies in $\mathfrak m^b$. For $0<j<b$,
the identity $j\binom{p^a}{j}=p^a\binom{p^a-1}{j-1}$ shows
that its coefficient tends to zero as $N$ grows. Thus the
kernel of $S\to S_N$ lies in $(Y)$ and eventually lies in
$\mathfrak m^b$ for each $b$.
\begin{lemma}[Integral representatives and augmentation]\label{lem:measure-chain}
\resultbookmark{3}{Lemma}{Integral representatives and augmentation}
There are bounded integral cochain models whose compact dual terms
$P_N^{-i}$ are finite free over $S_N[[I^+]]$, in a common range of
degrees but without a common rank bound. Each arithmetic element,
away-from-$p$ correspondence, and translation at $p$ has integral
chain representatives, in the last case on the appropriate
intersection groups. The relations of these operations hold up to
integral homotopy, with the deck action retained. Derived diamond
augmentation is the actual Iwahori cochain model, also for the
positive sums at the auxiliary places.
\end{lemma}
\begin{proof}
\stage{Terms and actions}
At the level with $I$ at $p$ and the auxiliary Iwahoris
away from $p$ choose a finite Borel--Serre cell model. Lift
cells compatibly to the covers for cofinal $I_\circ\subset I^+$
normal in $I$ and for the new auxiliary kernels. By adjoint
neatness each cell lifts to a torsor under
$(I/I_\circ)\times\Delta_N$, even for a disconnected cover.
This gives the actual $I$-action on the terms.

Count cells instead over the intermediate level with $I^+$
and the auxiliary Iwahoris. If the number in a degree is
$r_N$, the corresponding torsors have group
$(I^+/I_\circ)\times\Delta_N$. With $A_l=\mathcal O/\pi^l$ the
union of cochains over $I_\circ$ is
\[
               C^{\rm lc}(I^+\times\Delta_N,A_l)^{r_N}.
\]
Reduction in $l$ is termwise surjective. Inverse limit
followed by compact duality gives copies of the completed
group ring. Adjoin the frames to obtain the stated free
modules. The cell dimension bounds the degree range uniformly,
though the number of cells may grow. This is the construction
in \cite[proof of Thm.~6.1.6]{RCSh} with the finite regular
local system retained.

The cells compute the terms. We obtain the maps from
finite \'etale direct image and \'etale--Betti comparison
with this local system and its right action. The canonical
models supply the arithmetic action in the derived category,
where pullback, trace, coefficient change and composition are
natural.

\stage{Lifting maps and homotopies through the precisions}
Work on the open intersection group for a correspondence,
conjugating on one side as necessary. At precision $l$ each
term is a finite sum of coinductions from the trivial group,
hence injective in smooth modules since $A_l$ is self-injective.
Thus the Hom complex computes derived Hom. Evaluation at the
identity identifies entries with measures in completed group
rings over $A_l$. The matrix spaces are compact, with continuous
differential, so the null-homotopic maps form a closed subspace.

On a finite set of precisions choose a representative at the
largest one and reduce it to the others. Compactness now gives
a compatible choice at all precisions. For a zero class the
same argument with $dh+hd=f$ gives compatible homotopies.

To see that this procedure determines maps of the inverse
system, resolve its index diagram by vertices and consecutive
arrows. The mapping complex is the fibre of the difference
between the two maps from the product of level Hom complexes
to the product for consecutive levels. Flatness identifies
derived reduction of the source with termwise reduction.
Writing $H_l$ for degree $-1$ Hom at precision $l$, the only
possible ambiguity is the $\lim^1$ given by the cokernel of
\[
 \prod_l H_l\longrightarrow\prod_l H_l,\qquad
       (a_l)_l\longmapsto (a_l-\rho_l(a_{l+1}))_l .
\]
Here $\rho_l$ denotes reduction. The closed-image argument
makes each $H_l$ compact Hausdorff. For any right side
$(b_l)$ solve the first $L$ equations backwards starting
with $a_{L+1}=0$. Their solution sets form a nested family
of nonempty closed subsets of the compact product. A point
of the intersection solves all the equations, proving
$\lim^1=0$ without any assumption on the images of the
individual $\rho_l$.

\stage{Products of translations}
A representative for a translation $s$ at $p$ can be chosen
to satisfy
\[
 S_s h=(shs^{-1}) S_s,\qquad h\in I\cap s^{-1}Is .
\]
This uses coinduction on the full open intersection in $I$,
possible because we started with cells at $I$. It preserves
the covariance on the finite torus quotient.

For a product let $g_1,\ldots,g_b$ be its successive
representatives including compact factors in the coset sums.
Write $w_0=1$ and $w_a=g_1\cdots g_a$. The group fixing
the entire path is
\[
                H=\bigcap_{a=0}^b w_a I w_a^{-1}.
\]
Restrict the output to $H$ and the input to $w_b^{-1}Hw_b$.
At the $a$-th vertex the corresponding group is
$w_a^{-1}Hw_a\subset I$, so each intermediate map is
equivariant. Composition of pullbacks identifies the product
with the endpoint map up to an $H$-equivariant homotopy
by coinduction on this open subgroup. If the endpoint is
expressed with compact factors on either side, translate its
representative accordingly.

Sum the translates of one homotopy on each orbit of paths.
Equivariance makes the summands independent of the chosen
translating elements. At a weight take the $M_0N_0$-orbit
with stabilizer $H\cap M_0N_0$ and include the prescribed
character. Each representative at $p$ belongs to the parabolic
and preserves the Levi character on the intersection under
conjugation. The character factors therefore cancel when
changing representatives. Any smaller domain uses restriction
of this sum, since taking trace again would multiply by an
extra index. This also accommodates arithmetic elements that
vary with $N$.

\stage{Integral augmentation}
Before adjoining frames, $\Delta_N$-invariants are functions
constant along the deck coordinate. Coinduction computes
derived invariants this way, and on compact duals we take
termwise coinvariants. On one regular module the norm takes
the coinvariant generator to $\sum_{\delta\in\Delta_N}[\delta]$,
a generator of the invariants. This is an integral isomorphism
even when $p$ divides the deck order. Cartan--Leray identifies
the resulting maps at the lower level.

There is also an index to check for an auxiliary positive
torus element $a$. Write the auxiliary Iwahori as
$I'=I_1T(\mathcal O_v)$. Conjugation by $a$ fixes the
torus and preserves diagonal reduction on the intersection.
Hence
\[
 I_1\cap aI'a^{-1}=I_1\cap aI_1a^{-1},\qquad
 I_1/(I_1\cap aI_1a^{-1})\simeq I'/(I'\cap aI'a^{-1}).
\]
The same representatives compute both sums. The positive
sums commute with diamonds and keep their normalization on
descent.
\end{proof}

\subsection{Evaluation with all auxiliary parameters retained}
The ranks of the matrices just constructed can vary with
$N$. To compare them keep each rank at its own level and
first fix the precision. Choose a nonprincipal ultrafilter
$\mathcal U$ on the stages. For a sequence $r=(r_N)$ define
\[
 B_r=B_r^+[1/\pi],\qquad
 B_r^+=\varprojlim_b\prod\nolimits_{\mathcal U}
                               (\mathcal O/\pi^b)^{r_N}.
\]
At each precision equality means agreement on a set in
$\mathcal U$. Equivalently, $B_r$ is the quotient of the
bounded product with its supremum norm by sequences tending
to zero along $\mathcal U$.

For this description choose a representative at each precision
of a compatible family. At stage $N$ take the largest precision
at most $N$ through which these representatives agree under
reduction, and lift the resulting vector integrally. For
every fixed $b$ the first $b$ representatives agree on a
set in $\mathcal U$. Thus our vector sequence represents the
family, and only sequences tending to zero in this sense
represent zero. If $r_N=r_0$ is constant, the ultrafilter
selects a unique element of the finite set
$(\mathcal O/\pi^b)^{r_0}$ at every $b$. Compatibility gives
$B_r^+=\mathcal O^{r_0}$ and $B_r=E^{r_0}$.

We will use the same matrices on analytic functions of
variable weight and on algebraic coefficients of a fixed
weight. Later we will compare traces coefficient by coefficient
in $Y$, which requires the following precision in both models.
\begin{lemma}[Evaluation modulo every auxiliary power]\label{lem:measure-eval}
\resultbookmark{3}{Lemma}{Evaluation modulo every auxiliary power}
On a small weight polydisc and any sufficiently small $Y$-polydisc,
the integral matrices above give a bounded complex $K(W,Y)$ of
Banach spaces with operator-norm analytic differentials, positive
sums, arithmetic operations and homotopies. It uses a fixed
sufficiently fine opposite-unipotent ball partition. At fixed
algebraic weight $\kappa$ the actual algebraic coefficient complexes
have a compatible matrix realization, with a highest weight map
\[
       f_j:K_\kappa^{\rm alg}/(Y)^j\longrightarrow
                                   K(\kappa,Y)/(Y)^j
\]
at every $j$, intertwining the normalized operations. At the
fixed old level this is usual highest weight evaluation.
\end{lemma}
\begin{proof}
\stage{A common depth for continuous functions}
Start with $C(I^+,B_r)$. Functions constant on a fixed finite
coset partition are a finite product of copies of $B_r$.
This description commutes with the construction at each
precision. Completing over partitions selects exactly those
classes of bounded sequences which, for every accuracy, can
be approximated at a common locally constant depth.

Each group-ring entry acts by a bounded measure, with the
transpose and inversion dictated by compact duality. For an
intersection subgroup use the finite decomposition into its
cosets. The nonarchimedean triangle inequality bounds every
integral row by one independently of the rank. Equivariance
on a fixed open subgroup carries any common input depth to a
common output depth. Composition is checked on a simultaneous
refinement of the finitely many partitions.

\stage{Recovering the power series}
Lift entries from $S_N$ to $S$ and apply the construction
to each coefficient. On a closed $Y$-polydisc of radius
$\rho<1$, a difference in $\mathfrak m^b$ has norm at most
\[
                         \max(\rho,|\pi|)^b.
\]
Eventually the entire kernel of $S\to S_N$ satisfies this
bound for each $b$. It follows that the limit is independent
of the lifts and that the relations and homotopies pass to
it. Even a relation at $Y=0$ given only modulo $p^N$ at
stage $N$ becomes exact there. Values of $Y$ are substituted
in the series after taking the limit. Such a value need not
be a character of any individual $\Delta_N$.

\stage{A common analytic radius}
In the coordinates $I=\bar N_1M_0N_0$ of \S\ref{sec:window}
impose the compact character first on the intersection with
$I^+$, then on the finite quotient. Restriction to $\bar N_1$
gives Tate series with coefficients in $B_r$ on finitely many
balls. The analogue of a common locally constant depth is
a common degree of truncation for the Gauss tail at each
precision. This follows by first taking the finitely many
coefficients below the bound and then completing.

On small integral balls each denominator in an Iwahori
substitution is a constant unit times one plus a strictly
small series. The substitutions and the compact character
and its inverse are jointly analytic on finitely many
parameter balls. Applied to a monomial they have uniform
tail bounds, including in the compact group variable.
Integration against a row of bounded measures preserves
these bounds. Polynomial density gives stability on all
vectors. Weight occurs only in the character and its
weight expansion has uniformly small tails on the unit
ball of inputs. This gives analyticity in operator norm.

\stage{Translation on the chosen balls}
Let $a$ run through the fixed translation representatives,
including the Levi representatives of \S\ref{sec:window}.
Let $I(b)$ be the kernel of reduction in $I$ modulo
$\varpi p^b$. It is normal, and $\bar N_1\cap I(b)$ is the
opposite ball at the identity of relative depth $b$. For
$h$ in this ball and $u\in M_0N_0$ a compact representative,
factor
\[
                      u^{-1}hu=\bar n m n .
\]
Triangular elimination commutes with reduction. The identity
reduces to a product with each factor one, so all three factors
belong to $I(b)$ and are integral power series in the rescaled
coordinates of $h$.

Choose $b$ large enough that $a^{-1}I(b)a\subset I$ for
every $a$ in the list. We have $a^{-1}na\in N_0$ and
$a^{-1}ma\in M_0$. The latter has the character of $m$,
by torus commutation for Borel and invariance of the block
determinant and multiplier for Siegel. Intersection
equivariance now gives
\[
 \begin{aligned}
 h u S_a v
   &=uS_a\big((a^{-1}\bar n a)(a^{-1}ma)(a^{-1}na)v\big)\\
   &=\lambda(m)u S_a\big((a^{-1}\bar n a)v\big).
 \end{aligned}
\]
The input $a^{-1}\bar n a$ stays at the chosen depth.
A power of a strictly positive generator improves it by
one depth in powers of $p$. Integral Levi representatives
give bounded substitutions. For $s t_2$ the length-zero
Levi representative normalizes the Levi Iwahori and its
opposite contraction exponents are nonnegative. Also
$q/m_k$ is a unit.

\stage{The same bounds for homotopies}
Triangular decomposition compares the orbit-map and
opposite-ball Gauss norms independently of the ranks.
For the finitely many basic relations there are only finitely
many paths at $p$. Enlarge $b$ to put $I(b)$ in all their
stabilizers $H$. For an endpoint $u'a'k'$ with
$u',k'\in M_0N_0$, absorb $k'$ on the input side and
include $a'$ in the list of translations. After removing
$u'$ on the left, the three factors of $u'^{-1}hu'$ lie
in $I(b)\subset u'^{-1}Hu'$ by normality. This justifies
all three applications of covariance for the homotopy on
its actual domain. Compact Levi factors preserve the
opposite lattice, so the endpoint still has nonnegative
contraction exponents.

Identities built by composition now work at the same depth.
At the fixed old level the extra depth of a strict translation
implies complete continuity by truncation in monomial degree.
When the level varies even a fixed degree may have unbounded
coefficient rank. We use only boundedness in that case.

\stage{An algebraic fibre and its diamond convention}
Fix an $I$-stable lattice $V_\kappa^\circ$ in the adjoint
algebraic highest-weight module. At the chosen depth put
$I_{\bar N,l}=\bar N_l M_0N_0$ and
$I_{\bar N,l}^+=I^+\cap I_{\bar N,l}$.
At a test weight removing $\chi_1$ leaves exactly the
character $\lambda_{\rm ad}$ on compact elements including
torsion. The algebraic model therefore uses
\[
 \operatorname{Hom}^{\rm cts}_{S_N[[I_{\bar N,l}^+]]}
 \big(P_N^{-i}, S_N\otimes V_\kappa^{\circ,\vee}\big)
                  ^{I_{\bar N,l}/I_{\bar N,l}^+}.
\]
A map $F$ transforms as $F\mapsto h F(h^{-1}\,\cdot\,)$.
The target already has the dual algebraic action, so these
invariants impose the full compact condition. The quotient
is $I/I^+$ since $M_0$ contains the diagonal units. Restriction
from $I^+$ to $I_{\bar N,l}^+$ gives finite free $S_N$-modules before
invariants. Averaging yields projectives, which are free
over the local ring $S_N$.

To identify these spaces with cochains, pair the regular
group ring with its dual by taking the coefficient of $1$.
The inverse sends a functional $f$ to
\[
                  x\longmapsto
         \sum_{\delta\in\Delta_N}\delta f(\delta^{-1}x).
\]
For a compact dual variable $x$ and cochain $c$ the convention
is $(d x)(c)=x(d^{-1}c)$. Substituting $f(x)=x(c)$ gives
\[
        F_c(x)=\sum_{\delta\in\Delta_N}\delta\,x(\delta c),
             \qquad F_{dc}=d^{-1}F_c .
\]
Thus right translation by $d$ acts in the compact dual
coordinates as $d^{-1}$. We name the $Y$-variables with this
involution in both models, so the diamond value paired with
an ordered Frobenius root in a trace formula is the eigenvalue
of right translation. Extraction of the coefficient of $1$
inverts the comparison integrally. At a diamond character
untwist the diagonal action pointwise on the coinduced terms
modulo $\pi^b$. Cartan--Leray gives the actual finite-level
cochains. Take the inverse limit and invert $p$. Denominators
at $p$ now depend only on the fixed weight and generators.

\stage{Comparison through order \(j-1\)}
Consider a matrix in
\begin{equation}\label{eq:matrix-category}
 \varprojlim_b\prod\nolimits_{\mathcal U}
       \operatorname{Mat}_{u_N\times r_N}(S_N/\mathfrak m^b).
\end{equation}
Read its coefficients in lifts to $S$ on the set of stages
where $\ker(S\to S_N)\subset\mathfrak m^b$. A change of
lift in $\mathfrak m^b$ cannot change the coefficient of
$Y^\alpha$ modulo $\pi^a$ once $b\ge a+|\alpha|$. Thus
$b=a+j$ suffices simultaneously modulo $(Y)^j$. For example
$b=a+2$ retains constants and linear terms, since the
ambiguity in a linear term lies in $(\pi^{b-1})$.

In a product the coefficient of $Y_i$ is the sum of a
constant times a linear coefficient and a linear coefficient
times a constant. Every fixed multi-index likewise has
finitely many decompositions. The uniform row bound controls
each matrix product even when its inner rank grows. This
defines the maps on the $B$ spaces modulo $(Y)^j$ and proves
compatibility with composition, also after clearing a fixed
denominator.

For the algebraic Hom spaces this agrees with the measure
action. In coset bases the finitely many continuous coefficient
functions factor at each precision through one finite
quotient. On the opposite balls the highest-weight matrix
coefficients have uniform Gauss tails. Evaluation on a highest
vector thus gives the chain map $f_j$.

For the translation scalar write $F:V_\kappa\to C_N$ and
$s\star F(w)=S_sF(s^{-1}w)$. The relevant unipotents fix
the highest vector, on which $s^{-1}$ acts by
$\lambda_{\rm ad}(s)^{-1}$. Consequently
\[
  \operatorname{ev}\big((\textstyle\sum_u us\star)F\big)
   =\lambda_{\rm ad}(s)^{-1}\sum_u uS_s\operatorname{ev}(F).
\]
Use the Levi character here in Siegel type. The same
evaluation on the intersection groups respects the homotopies.
Restoring the central twist gives the normalizations of
Lemma~\ref{lem:large-eval}. Powers of a uniformizer are
evaluated only at $\kappa$. The coefficient calculation works
for all $j$ and commutes with reduction between them.
\end{proof}

\subsection{Spectra before identifying the action}\label{sec:weak-spectrum}
A spherical system does not specify the number of times
a constituent occurs in a window. We can nevertheless
constrain the eigenvalues of any single arithmetic element.
This form of arithmetic support, which we call \emph{weak
support}, is unchanged by repetitions and extensions. We
first establish it at completely split primes, where the
tensor product in the statement is visible in the local
polynomial.
\begin{lemma}[The spectrum of one arithmetic element]\label{lem:weak-spectrum}
\resultbookmark{3}{Lemma}{The spectrum of one arithmetic element}
Suppose the good spherical system of a window is given outside a
finite set by a continuous four-dimensional representation $r$ of
$G_F$, of multiplier $\varepsilon^{-1}$. Write $F^*$ for the normal
closure. On every degree $V$ of the full generalized summand,
including the mixed walls, the arithmetic action is continuous and
\[
 \operatorname{Spec}(\gamma\mid V)
 \ \subseteq\
 \operatorname{Spec}\left(\bigotimes_{i:F\hookrightarrow F^*}
                 (r^i(\gamma)\varepsilon(\gamma)^{-2})\right)
            \qquad(\gamma\in G_{F^*}).
\]
The same inclusion holds on finite-level cohomology with
the algebraic coefficients of Lemma~\ref{lem:measure-eval},
at a system with the indicated good polynomials, without
a slope bound. Both conclusions are inclusions of sets.
\end{lemma}

\begin{proof}
\stage{The split polynomial}
The common similitude datum is of Hodge type by restriction
of scalars with the trace polarization. Its adjoint datum
is the one we use, so the tower is of abelian type. Triviality
of the centre gives the component condition, also at $p=2$,
and acceptability in \cite[Lem.~5.3.2, Def.~5.3.3]{IgII}
at each neat level.

Choose a good rational prime $l\ne p$ completely split in
$F^*$. Apply \cite[Thm.~5.5.7, Prop.~5.6.3]{IgII} with local
prime $l$, coefficient prime $p$ and the constant integral
lattice. The square roots in all Satake normalizations fit in
one finite coefficient extension by finiteness of local square
classes.

There is one dual factor $\operatorname{Spin}_5=\mathrm{Sp}_4$
for each $v\mid l$. In each factor the orbit of the minuscule
geometric Siegel cocharacter consists of the four weights
of the standard representation and is stable under duality.
In the product these choices are independent. Thus, as $z_v$
ranges through the normalized adjoint spin parameters, the
polynomial for geometric Frobenius on full cohomology before
correction has roots
\[
                         l^{3d/2}\prod_{v\mid l}z_v .
\]
The factor $l^{3d/2}$ removes the Tate normalization for
dimension $3d$ in the cited proposition.

\stage{Integral spherical coefficients}
We need the action even when the index of an Iwahori is
divisible by $p$. For the hyperspecial group $K_l$ put
$\mathcal I_l=\mathrm{c\!-\!Ind}_{K_l}^{\bar G(\mathbf Q_l)}\mathcal O$.
Compute derived $K_l$-invariants by derived Hom from
$\mathcal I_l$, starting modulo powers of $\pi$. By naturality
a central action on the second argument agrees on cohomology
with precomposition by the same centre on $\mathcal I_l$.
This is the description of
\cite[Props.~5.3.6, 5.5.5, Thm.~5.5.7]{IgII}.

By \cite[(5.5.1)]{IgII} the coefficients can be evaluated
in the Bernstein centre of smooth $\mathcal O$-representations.
The endomorphisms of $\mathcal I_l$ give the integral spherical
algebra up to passage to the opposite ring. Its double coset
basis is free, so we can identify an element after inverting
$p$. In characteristic zero averaging splits the compact
induction off the Iwahori induction. The evaluation on
unramified principal series in \cite[Lem.~9.16, Prop.~9.19]{IgI}
therefore gives the stated dual torus values. They determine
the Satake transform and hence the integral element uniquely.
Averaging was used only for this identification. The action
on torsion cohomology follows from the integral naturality
calculation.

\stage{The two corrections}
Lemma~\ref{lem:central-tower} acts once on the translation
defining each positive polynomial \eqref{eq:pospoly}, giving
$x_v=l^{3/2}l^{-1}z_v=\sqrt l\,z_v$. It acts once on the
whole arithmetic representation by $\varepsilon^{-d}$,
contributing $l^d$ at geometric Frobenius. Together they give
\[
 l^{d} l^{3d/2}\prod_{v\mid l}z_v
      =l^{2d}\prod_{v\mid l}x_v
      =\prod_{v\mid l}(l^2 x_v).
\]
This accounts for $\varepsilon^{-2}$ at every tensor position.
A prime over $l$ in $F^*$ has residue degree one and its
conjugates yield the individual Frobenius elements in $r^i$.

\stage{Finite level with algebraic coefficients}
This case will be needed without a uniform slope bound at
the changing auxiliary levels. At a fixed weight take a
stable lattice in the dual algebraic representation of the
adjoint group. Its continuous action at $p$ comes from the
level away from $l$ on a finite free lattice. It is thus a
standard local system for the adjoint group with local prime
$l$ in \cite[5.5.6, Thm.~5.5.7, Prop.~5.6.3]{IgII}. A finite
compact twist at $p$ is allowed for the same reason. Use the
actual auxiliary level, taking diamond eigenspaces after
inverting $p$.

The polynomial at $l$ and its spherical action are unchanged.
Filter a generalized system by powers of the spherical maximal
ideal. The graded pieces see scalar coefficients, so the
preceding computation bounds the root set at split Frobenius
elements. Finite-level \'etale cohomology already gives
continuity in this case. The density argument at the end of
the proof will give the assertion for all elements.

\stage{The completed action}
Let $u$ be the polynomial with spherical coefficients
evaluated at Frobenius before the corrections. Work first
modulo $\pi^h$ with geometric \'etale cochains on the diagram
of sufficiently small $p$-levels, projections and translations.
A joint injective resolution computes sections at each
vertex because evaluation there has an exact left adjoint,
the sum of inverse images along the outgoing arrows.

Pullback and filtered colimit over the levels give a smooth
group complex. Cartesian base change for pullback and finite
\'etale trace gives the away correspondences, and the Galois
action is defined on the same diagram. Take the derived
inverse limit over $h$ and invert $p$. By the \'etale limit
theorem for affine transitions and finite-coefficient
pro-\'etale comparison, as in
\cite[Def.~6.1.1, Cor.~6.1.7]{RCSh}, this gives the geometric
completed complex of \cite[\S4.4]{BCGP25}. With solid
coefficients the same comparison is tested on extremally
disconnected profinite sets, using finite clopen partitions
at finite level.

\stage{A uniform exponent for the relation}
The passage from finite-level cohomology to this complex
costs two squarings and a factor given by the number of
degrees. For the first squaring, reduction of the integral
complex $C_K$ at a level $K$ gives
\[
 0\longrightarrow H^a(C_K)/\pi^h
 \longrightarrow H^a(C_K\otimes^{\mathbf L}\mathcal O/\pi^h)
 \longrightarrow H^{a+1}(C_K)[\pi^h]\longrightarrow0 .
\]
The relation kills the outer terms. Thus $u$ carries the
middle term into the left one and $u^2$ kills it. This bound
is independent of $K,h$ and survives the filtered colimit.

For the second squaring use the Milnor sequence for completion.
Its outer terms are a $\lim^1$ in degree $a-1$ and a limit in
degree $a$, both killed by $u^2$. Hence $u^4$ kills all
completed cohomology. Products here are exact by compact
projective tests. The extra degree from $\lim^1$ gives the
interval $[0,6d+1]$.

Now let $C$ denote the completed complex. The composite
of $u^4$ on $\tau_{\le a}C$ with projection to $H^a(C)[-a]$
is zero, since maps to this top degree are detected on
$H^a$. By the truncation triangle the endomorphism factors
through $\tau_{\le a-1}C$. Naturality lets us repeat with
the next lower truncation. After $6d+2$ steps we have
\[
                         u^{4(6d+2)}=0
\]
in the equivariant derived category. Forgetting equivariance
was needed only to detect zero in the heart. The identity
of derived maps survives Lemma~\ref{lem:fixed-window} and
the mixed triangles \eqref{eq:wall-triangle}. Taking a power
does not enlarge the root set. The spherical nilpotents
give the same set bound by the maximal-ideal filtration
used at finite level.

\stage{Continuity of the action on a window}
To take limits of Frobenius classes we need continuity on
the final finite-dimensional cohomology. We first detect
homotopy classes on finite quotients. For the compact $I^+$
of Lemma~\ref{lem:measure-chain}, the integral equivariant
representatives are compact matrices of measures. Reduction
modulo $\pi^h$ and invariants under an open normal $I_\circ$
give matrices over $(\mathcal O/\pi^h)[I^+/I_\circ]$. If a homotopy
exists at every quotient, a common refinement solves any
finite list of its equations. Compactness then gives a
single homotopy upstairs.

At such a finite quotient compute the geometric complex as
the stalk of derived direct image to the base field with
the regular finite local system. We obtain discrete continuous
Galois modules with deck action. Termwise projectivity gives
a quasi-isomorphism from the bounded finite free deck complex
to this representative. An open subgroup fixes the images
of all its generators, so acts identically in the derived
category of deck modules. This proves local constancy of the
finite homotopy class. Cartan--Leray identifies it with the
one on the invariant model.

For $\gamma'\to\gamma$ take any integral representatives.
Each subnet admits a further convergent subnet by compactness.
Its limit represents $\gamma$ by the finite quotient test.
On a fixed analytic vector we obtain convergence in Banach
norm. Approximate its continuous Banach-valued orbit map
uniformly by a locally constant function. Integrals of that
function converge on a finite quotient and the bounded
measures control the error.

For a mixed coefficient take the same representative on
the entire finite diagram. On restriction to $I^+$ the Lie
complexes use the inclusion of the kernel on germs from
\S\ref{sec:window}. Tensor the two-term resolutions of
\eqref{eq:wall-triangle} over the embeddings. The result
is a finite total complex of Borel models whose derivatives
commute with the compact-equivariant representatives and
their homotopies. A common strict translation, with the
outer twists included, commutes with every arrow.

Compression to the finite window requires convergence on
only finitely many vectors followed by bounded projections.
Every convergent subnet of representatives thus gives the
same matrix on cohomology, the matrix of $\gamma$. This
proves continuity.

\stage{Density}
Primes of $F^*$ of residue degree greater than one have
density zero. Chebotarev therefore gives density of Frobenius
classes at good degree-one primes, whose rational primes
split completely since $F^*/\mathbf Q$ is normal. Continuity
on both sides now extends the spectral inclusion to every
$\gamma\in G_{F^*}$.
\end{proof}

\subsection{Selecting a nonzero part before interpolation}\label{sec:early-extreme}
We know which eigenvalues are possible and have no control
yet over their multiplicities. The way to get a dimension
from this information is to choose a subset meeting every
possible Weyl orbit in the same proportion. Multiplicity is
constant on each orbit, so it cancels from the answer.

The selection will be made by a single arithmetic element
at the limiting weight. The count has to be made at regular
weights, since different conjugates may coincide at the
limit. We begin with a uniformity result that lets us use
the same element for both purposes.

Let $F$ be totally real, $F^*$ its normal closure, $\Gamma=G_{F^*}$,
$\Sigma_F=\operatorname{Hom}(F,F^*)$ and $d=|\Sigma_F|$. Fix lifts of the elements
of $\Sigma_F$ to $G_{\mathbf Q}$.  Superscript $i$ denotes the resulting
conjugate representation on $\Gamma$.
Use the convention that the cyclotomic character $\varepsilon$
has Hodge--Tate number $-1$.
In this subsection the central four-dimensional representation $r$
is symplectic of multiplier $\varepsilon^{-1}$, and is absolutely
irreducible on $\Gamma$.  Its connected derived group is either
$\mathrm{Sp}_4$ or $\mathrm{SL}_2\times\mathrm{SL}_2$ on two
orthogonal symplectic planes. We distinguish two cases.
\begin{enumerate}
\item $r$ is restricted from $\mathbf Q$, and all the conjugates
are identified with the same representation of $\Gamma$.
\item the conjugates on $\Gamma$ have joint derived group
$\mathrm{Sp}_4^d$.
\end{enumerate}
We may extend scalars to the algebraic closure for the
representation theory. Any fixed finite set of projectors
requires only a finite coefficient extension.
\begin{lemma}[Controlling all group elements]\label{lem:uniform-words}
\resultbookmark{3}{Lemma}{Controlling all group elements}
Let $r_j$ be continuous semisimple representations of $G_F$ of
fixed rank $n$, unramified outside one finite set, such that their
Frobenius characteristic polynomials converge coefficientwise to
those of $r$, at each prime outside this set. Suppose the fields
generated locally over $\mathbf Q_p$ by the good coefficients have
bounded degree. If $r$ is absolutely irreducible, the $r_j$ are
eventually absolutely irreducible and, in suitable bases, converge
uniformly on $G_F$ to $r$.
\end{lemma}

\begin{proof}
\stage{Realization over a common field}
The good coefficients lie in one finite extension of
$\mathbf Q_p$ by finiteness of local extensions of bounded
degree in a fixed algebraic closure. Continuity and Chebotarev
give the same conclusion for characteristic coefficients of
all group elements. To find a common field for the matrices
we also need to bound the splitting fields of the algebras
generated by the group.

For a semisimple $\rho$ let $A_\rho$ be the span of the
group matrices over the algebraic closure. It is a product
of matrix algebras. On each factor the trace pairing is
the matrix trace pairing times the positive multiplicity
of that factor in $\rho$, hence nondegenerate in characteristic
zero. Choose a basis $\rho(h_1),\ldots,\rho(h_t)$ from the
group and put $G_{ab}=\operatorname{tr}\rho(h_ah_b)$. The
coordinates of $\rho(h)=\sum_a x_a(h)\rho(h_a)$ satisfy
\[
              \sum_a G_{ba}x_a(h)=\operatorname{tr}\rho(h_bh)
                              \qquad (1\le b\le t).
\]
Inverting $G$ puts all coordinates in the trace field.
Taking $h=h_i h_j$ gives the multiplication table over it.

The resulting form of $A_\rho$ has dimension at most $n^2$.
Its centre splits in bounded degree. Each central simple
factor then splits over a maximal separable subfield of degree
at most $n$. Their compositum has bounded degree in terms of
$n$ and realizes the module with the prescribed multiplicities.
The coordinate formula gives continuity. Enlarging the common
local field once more we may choose stable lattices for all
$r_j$ and for $r$.

\stage{Uniform trace convergence}
At a fixed precision these lattices give finite quotients of
bounded order, unramified outside the fixed finite set. Local
finiteness bounds the discriminants and Hermite--Minkowski
leaves only finitely many extensions. In the Galois group
of their compositum choose a good Frobenius for each conjugacy
class. Eventual agreement of traces to this precision on
that finite list gives agreement on all of $G_F$. This works
at every precision.

\stage{A basis of the representation}
Choose $n^2$ group words giving a basis of the full matrix
algebra for $r$ by absolute irreducibility. Their trace
Gram determinant stays nonzero for large $j$, so $r_j$ is
absolutely irreducible too. With these words as basis, the
Gram inverses stay bounded and the displayed equations give
uniform convergence of coordinates and convergence of the
multiplication tables.

To pass from these $n^2$ coordinates to $n$ vectors, transport
the coordinates of $E_{11}$ into each algebra. Traces of powers
computed in the converging tables show that its characteristic
polynomial tends to $X^{n-1}(X-1)$. Projection to the root
near $1$ gives a rank-one idempotent $p_j$ tending to
$E_{11}$ in the common coordinates. The left ideal $A_{r_j}p_j$
is a copy of the standard module. Transport the $E_{a1}$
and multiply on the right by $p_j$. These $n$ elements
remain independent and form a basis of the ideal. Left
multiplication in these bases depends continuously on the
table and linearly on the group coordinates, giving uniform
convergence as asserted.
\end{proof}

\stage{A choice made at the limit}
Choose $g\in\Gamma$ in an arbitrarily small open subgroup
with four distinct roots in every $r^i(g)$. In each reciprocal
pair, of product $\varepsilon(g)^{-1}$, mark one root. Make
the same choice in coincident factors. Call a root of
\[
             T(g)=\bigotimes_{i\in \Sigma_F}
                       (r^i(g)\varepsilon(g)^{-2})
\]
\emph{selected} if every factor comes from the marked half.
We require separation between selected and unselected products
and allow collisions within either list.

For two copies of the same factor, denote the marked weights
additively by $u,v$ on the derived torus. The selected sums
are $2u,u+v,2v$ with $u+v$ counted twice. A linear functional
taking value $1$ on both $u,v$ gives $2$ on all these sums
and at most zero on any sum involving an opposite weight.
Thus we can separate the lists without distinguishing the
two copies of $u+v$.

Use the same functional on repeated factors and one such
functional on each independent derived torus. The selected
products are precisely those maximizing the sum. Characters
on opposite lists are distinct, so we can avoid the finitely
many equalities of values between the lists and the root
collisions in each individual factor. Zariski density on the
chosen small subgroup supplies $g$. Denote by $e$ the full
spectral projection onto the selected values, retaining their
generalized spaces.

\begin{lemma}[The proportion of selected weights]\label{lem:early-extreme}
\resultbookmark{3}{Lemma}{The proportion of selected weights}
Suppose $r_j$ are symplectic of the same multiplier, with the
convergence of Lemma~\ref{lem:uniform-words}. In the first situation
assume, at one fixed embedding of $F^*$ into $\overline{\mathbf Q}_p$,
that the labelled Hodge--Tate multisets of the $r_j^i$ are pairwise
distinct for each sufficiently large $j$. In the second situation
this assumption is unnecessary. Put
$T_j=\bigotimes_i(r_j^i\varepsilon^{-2})$.
Let $V_j\ne0$ be finite-dimensional continuous $\Gamma$-modules
such that for every $\gamma\in\Gamma$,
\[
             \operatorname{Spec} V_j(\gamma)
              \ \subseteq\ \operatorname{Spec} T_j(\gamma).
\]
Only inclusion of sets is required. Then for all large $j$ the
spectral projection at the clusters tending to the selected values
of $g$ has rank $2^{-d}\dim V_j$.
\end{lemma}

\begin{proof}
\stage{Independence on a fixed open subgroup}
\phantomsection\label{arg:commutator-minor}%
Choose the preceding $g$ in an open subgroup of $\Gamma$
on which the limiting tuple lies in a ball where logarithm
and exponential are inverse. We may go deeper at $2$.
Lemma~\ref{lem:uniform-words} puts all sufficiently late
tuples in this same ball on the whole subgroup.
Let $G_j$ be the Zariski closure
of the tuple $(r_j^i)_i$. Even though the component groups
can vary, this fixed open subgroup maps to $G_j^\circ$.

In fact, for the matrix $A$ of any such element consider the
disc $t\mapsto\exp(t\log A)$. At nonnegative integers the
values $A^t$ satisfy the equations of $G_j$. Those integers
have an accumulation point, so the entire disc satisfies
the equations. It joins $1$ to $A$ in the identity component.
Its tangent at zero puts $\log A$ in the algebraic Lie algebra.
For commutators we can apply this argument within the connected
derived group.

The Gram test on $\Gamma$ preserves absolute irreducibility
in each position. In particular $G_j$ is reductive. We can
bound the dimension of its derived group using finitely many
elements chosen at the limit.

Take the span of the logarithms of commutators in the small
subgroup at the limit. It is stable under conjugation by
that subgroup, hence by the identity component of the
limiting algebraic image. It is therefore an ideal in the
derived Lie algebra. If its projection to a simple factor
vanished, all small commutators would be trivial in that
factor by injectivity of logarithm, contradicting Zariski
density there. The span is consequently the full derived
Lie algebra.

In the independent case this gives $10d$ commutators whose
logarithms are linearly independent in
$\bigoplus_{i\in\Sigma_F}\mathfrak{sp}_4$. A nonzero minor
of their matrix entries stays nonzero for all large $j$ by
uniform convergence. Since the logarithms at $j$ lie in
the derived Lie algebra of $G_j$, that algebra is already
the full product. This argument uses no separation of
Hodge--Tate numbers and will apply again in
Lemma~\ref{lem:independent-tensor}.

When the limiting copies agree, the same argument in each
position gives a minor of size at least six, since
$\dim(\mathfrak{sl}_2\oplus\mathfrak{sl}_2)=6$. These minors
remain nonzero, but they provide no independence between
positions. We now prove it using the distinct Hodge--Tate
multisets.

\stage{Possible actions on four dimensions}
The derived image $\mathfrak h_i\subseteq\mathfrak{sp}_4$
is semisimple of dimension at least six and rank at most
two. Suppose it acts irreducibly. The dimension excludes
rank one. Among $A_2,B_2,G_2$ only $B_2$ has an irreducible
module of dimension four by the Weyl dimension formula. The
tensor of the two standard $A_1$ modules carries a symmetric
invariant form. This leaves $\mathfrak{sp}_4$.

In the reducible case $\Gamma$ permutes the isotypic spaces
transitively by irreducibility for $\Gamma$. Lines or repeated
copies of a two-dimensional module would give dimension at
most three for the image. There are thus two inequivalent
planes and the dimension bound forces the full
$\mathfrak{sl}_2\oplus\mathfrak{sl}_2$. There is no invariant
pairing between the planes, so they are orthogonal and
nondegenerate. An element of $\Gamma$ interchanges them.

\stage{Independence across embeddings}
In the decomposition of the joint derived Lie algebra into
simple ideals, exactly one ideal maps onto each simple target.
Its map is an isomorphism, since the images are commuting
ideals and together fill the target. Any dependence across
positions would therefore require a common ideal.

A common $\mathfrak{sp}_4$ identifies the standard modules.
Suppose a common $\mathfrak{sl}_2$ supplies one plane at
$i$ and one at $i'$. Conjugate it by an element of $\Gamma$
interchanging the planes at $i$. The conjugate ideal is
different because the two targets at $i$ have distinct
sources. It still acts at $i'$ and cannot supply the original
plane there, so it supplies the complementary plane too.
In both cases the four-dimensional modules agree on the
connected derived group.

On each nondegenerate summand the connected centre acts by
a scalar whose square is the common multiplier. Such characters
have ratios of order at most two and so coincide on this
centre. We obtain agreement on $G_j^\circ$, hence on an
open subgroup of $\Gamma$. At the given $p$-adic embedding
the Hodge--Tate multisets persist under finite extension.
Their assumed distinctness rules out this agreement.

Thus the positions are independent at the regular points.
The roots of $g$ in each position stay distinct. At a
two-plane position the reciprocal pairs are precisely the
pairs on the two planes. Separation at the limit still
selects one root of each pair.

\stage{Counting orbit by orbit}
Pass to the semisimplification of $V_j$ and form its joint
algebraic image with the tuple. The spectral inclusion is a
closed condition. Equivalently the characteristic polynomial
on $V_j$ divides that on $T_j$ raised to $\dim V_j$. The
remainder coefficients are polynomial functions of the
entries, since the common multiplier determines
$\varepsilon^{-2}$. On the kernel of projection to the tuple
every eigenvalue on $V_j$ is one. This kernel is a normal
unipotent subgroup of a reductive group and is trivial.
The semisimple action thus factors algebraically through
the tuple.

In a maximal torus of $G_j^\circ$ containing the tuple of
$g$, every weight of $V_j$ must occur in $T_j$. Otherwise
the coincidences of that weight with the finitely many tensor
weights would cover the torus by finitely many proper
character kernels.

A Weyl orbit contains all four standard weights in a full
symplectic position, and the two weights on a specified plane
in a two-plane position. Independence lets us multiply the
counts. If $a$ of the positions are full, the result is
\[
\begin{array}{c|cc}
 &\text{all weights}&\text{selected weights}\\ \hline
 \text{one orbit}&4^a\,2^{d-a}&2^a\,1^{d-a}.
\end{array}
\]
The ratio is $2^{-d}$ for each orbit. Multiplicities are
constant on orbits, so summing leaves the ratio unchanged.
No selected value at $g$ can coincide with an unselected
one. Generalized multiplicities are additive in extensions,
which gives the same rank on $V_j$.
\end{proof}

\stage{Returning to the limiting weight}
We have used the nearby systems to count the selected roots.
We use the perfect complex to retain nonvanishing at the
centre, where cohomology need not be flat.
\begin{corollary}[Specialization of the projected summand]\label{cor:early-nonzero}
\resultbookmark{3}{Corollary}{Specialization of the projected summand}
Suppose a bounded complex of finite projectives on a weight
neighbourhood carries the commuting spectral operators and the action
of $g$ up to homotopy, with specialization to the actual cohomology
at every weight used. Suppose that at weights tending to the centre
there are generalized eigenspaces $V_j$ as above and that
the eigenvalue of each fixed operator on $V_j$ tends to its
prescribed value. Then the centre has a nonzero joint
generalized summand for the prescribed values and $e$.
\end{corollary}

\begin{proof}
Only finitely many systems occur on the finite-dimensional
central cohomology. The prescribed systems also form a finite
list, one for each selected value of $g$. If the lists are
disjoint, for each pair across them choose one distinguishing
operator, allowing $g$ among the choices. A linear combination
$D$ of this finite collection separates the lists as soon as
its coefficients avoid finitely many proper hyperplanes.
Extend the coefficient field if necessary. For each prescribed
value $\lambda$ of $D$ the operator $D-\lambda$ is then
invertible on all central cohomology groups.

Cancel all unit pairs in the differential at the centre and
shrink the neighbourhood so these cancellations persist.
The remaining differentials specialize to zero. A chain
representative of $D-\lambda$ is therefore invertible termwise
at the centre. Its finitely many determinants stay nonzero
for nearby weights and nearby values of $\lambda$.

By Lemma~\ref{lem:early-extreme} every sufficiently late
$V_j$ has a nonzero selected part. Pass to a subsequence
with one limiting selected value of $g$. The corresponding
$D$-eigenvalues approach a prescribed $\lambda$, contradicting
the termwise invertibility just proved.
\end{proof}

\section{Two spherical tests for the boundary}\label{sec:two-tests}
\running{Two spherical tests for the boundary}
The window of \S\ref{sec:window} is built from full cohomology.
We need to know how much of it can come from the boundary.
A single pair of spherical tests will answer this question in
two settings.
\begin{itemize}
\item At a regular weight we can take constant terms of
automorphic forms. After removing the boundary we count the
cuspidal classes with a given finite part
(\S\S\ref{subsec:cuspidal-injection}--\ref{subsec:regular-packet}).
This gives the upper bound $4^d$ used in
\S\ref{sec:tensor}.
\item At the weight of a surface we need a comparison on every
open of the flag variety, before introducing Lie coefficients.
Proposition~\ref{prop:open-boundary} gives this comparison.
We then restrict to a Bruhat cell $w$ and deduce concentration
in degree $\ell(w)$ in Lemma~\ref{lem:cell-boundary}. This is
the input to \S\ref{sec:concentration}.
\end{itemize}
The common observation is that an isotropic space defined over
the ground field has the same rank $h$ at every place. We can
therefore test for rank $h$ simultaneously at all places over a
rational prime $l$. The polynomial below includes both possible
ranks. Its constant term along either maximal parabolic has a
linear factor coming from the centre of the Levi.

\stage{The spherical polynomial}
For $A$ choose the cycle type of Lemma~\ref{lem:realization}
and for $B$ require splitting in $H^*$. Neither choice needs
a Steinberg place. Let $r$ be the number of places above $l$
and $f$ their common residue degree, so $rf=d$. For the
symplectic cocharacters $\lambda_1=(1,0)$ and $\lambda_2=(1,1)$
define by normalized Satake
\begin{equation}\label{eq:two-polynomials}
 P_l(Z)=\prod_{h=1,2}\ \prod_{(u_w)\in\prod_{w\mid l} W_w\lambda_h}
               \left(Z-\prod_{w\mid l} e^{u_w}\right).
\end{equation}
We vary the Weyl translate independently at each place,
keeping $h$ fixed in each inner product. Indexing by
cocharacters keeps the factors with their multiplicities
when values coincide.

The coefficients are integral away from $l$. The triangular
Satake change of basis for these cocharacters has powers of
$l$ on its diagonal since $\rho=(2,1)$. Moreover the sums
are identical on the full group, the adjoint group and each
common-multiplier copy. For the cosets, multiply an integral
similitude by an integral diagonal of inverse multiplier.
This diagonal commutes with the diagonal representative.
The symplectic representatives thus suffice and equality
of their cosets can be checked within the symplectic group.
A change of copy away from $l$ conjugates at $l$ by an
element integral modulo the centre, preserving the sums.

To see the linear factor, take the parabolic of rank $h$.
The tuple $(\lambda_h)_{w\mid l}$ is central in its Levi.
Its factor in \eqref{eq:two-polynomials}
is fixed by the Levi Weyl group, so the product of all the
other factors is invariant as well. Thus $Z-[\lambda_h(l)]$
divides the normalized constant term already in the Levi
algebra. For the unnormalized constant term the factor is
\[
        Z-l^{e_h}[\lambda_h(l)],\qquad
        e_h=\pm d\langle(2,1),\lambda_h\rangle .
\]
Each place contributes $f$ to the modulus exponent, giving
$rf=d$ with the same sign convention at the two primes.

We will raise the two central translations to powers for which
their product acts close to the identity on the boundary.
The next lemma makes this possible while keeping the products
of roots at the surface system away from one.
\begin{lemma}[Uniform separation at two primes]\label{lem:two-primes}
\resultbookmark{2}{Lemma}{Uniform separation at two primes}
One can fix two such primes $l_i\ne p$, a congruence precision on
their spherical coefficients, and positive integers $A_j,B_j$ such
that $u_j=l_1^{A_j}l_2^{B_j}$ tends to $1$ at $p$, is congruent to
$1$ modulo the prescribed old away modulus, and
$l_2^{B_j}\to1$ at $l_1$, $l_1^{A_j}\to1$ at $l_2$.
Write $P_i=P_{l_i}$ and
\[
 D_j(X)=\prod_{P_1(\theta)=P_2(\eta)=0}
                    (\theta^{A_j}\eta^{B_j}-X).
\]
At the geometric system and within the fixed precision,
$D_j(1)$ for large $j$ and $P_2(l_2^d)$ have fixed finite valuations.
After choosing additional levels at new rational primes avoiding a
fixed finite set one can rechoose $l_i$ congruent to one modulo
the new modulus without changing these bounds.
\end{lemma}
\begin{proof}
On a boundary term we want the scalar $u_j$ to tend to one
at $p$. On a surface system we want every
$\theta^{A_j}\eta^{B_j}$ to stay a bounded distance away from
one. To impose both conditions, we first separate characters
and then arrange different valuations for two logarithms.

For spin roots $s,sx,sy,sxy$ the two orbits in
\eqref{eq:two-polynomials} give
\[
 \{x,x^{-1},y,y^{-1}\},\qquad
 \{x^{\pm1}y^{\pm1}\}.
\]
For $A$ each place uses the $f$-th powers of the same
roots. Divide the exponent vectors by $f$. In the first
orbit the sum of the two coordinates of each vector is
$\pm1$, and in the second its first coordinate is $\pm1$.
Since $r$ is odd the relevant sum over places is odd.
No total vector vanishes. On the two symplectic planes the
substitution $x=\beta/\alpha$, $y=(\alpha\beta)^{-1}$ has
exponent matrix of determinant two, so the characters remain
nontrivial. For $B$ independence of the tori by
Proposition~\ref{prop:independent-aux} rules out cancellation
between places.

We must still avoid the kernels of these characters. For
example, $(r-1)/2$ choices of $xy$ and $(r+1)/2$ of $xy^{-1}$
in the second orbit give $x^r y^{-1}$ before the $f$-th power.
This nontrivial character takes value one whenever $y=x^r$.

We choose the Frobenius elements so that all these characters
can be tested by logarithms. Work close enough to the identity
that the Frobenius matrices and cyclotomic values are in the logarithm region
$v_p(z-1)>1/(p-1)$. Fix a finite value of $v_p(\log l_1)$.
For the second prime start on the cyclotomic kernel of the
small open group. Its Zariski closure contains the connected
derived group, so we can avoid all equations $\eta=1$ and
bound $v_p(\log\eta)$ from above by some finite $H_0$.
In this neighbourhood choose a nontrivial cyclotomic value
sufficiently close to one to ensure
\[
          a=-\log l_2/\log l_1,\qquad v_p(a)>H_0 .
\]
All these conditions are open and detected on finite quotients,
including the sum of the root valuations measured by $P_2(1)$.
For $A$ normal disjointness and the retained joint image
allow the required splitting. For $B$ use the tuple on
$G_{H^*}$ and its normal finite test quotient. Chebotarev
now gives the primes. A modulus at new primes unramified
in these quotients can be imposed independently, since its
cyclotomic Galois group is generated by inertia at those primes.

It remains to choose the powers. Let $m$ contain the old
principal level conditions away from
$p$. For $T_0=\varphi(m)(l_1-1)(l_2-1)$ the Chinese remainder
theorem gives positive multiples $A_j,B_j$ of $T_0$ satisfying
\[
 (A_j/T_0,B_j/T_0)\longrightarrow(a,1)
 \quad\text{$p$-adically},\qquad
     l_2^j\mid A_j,\quad l_1^j\mid B_j .
\]
The two divisibilities together with $l_i-1$ give the limits
at the opposite primes. The factor $\varphi(m)$ gives the old
congruence. At $p$ we obtain
\[
 \frac{\log u_j}{T_0}\longrightarrow a\log l_1+\log l_2=0 .
\]
For a pair of roots the limit is $a\log\theta+\log\eta$.
The first term has valuation greater than $H_0$ and the
second at most $H_0$. Thus there is no cancellation. On our
logarithm ball we get, eventually,
\[
 v_p(\theta^{A_j}\eta^{B_j}-1)
     =v_p(T_0)+v_p(\log\eta),\qquad
 v_p(l_2^d-\eta)=v_p(\log\eta),
\]
where the second equality uses $d\log l_2=-da\log l_1$.

The finite tests fix the total valuations over the finitely
many root pairs, including the contributions of $v_p(l_i-1)$.
The two products are integral symmetric expressions, so a
coefficient precision strictly above both valuations suffices.
For a new modulus choose the primes themselves congruent to
one there. This keeps $\varphi(m)$ and the bounds unchanged.
\end{proof}

\subsection{The classical comparison}\label{subsec:cuspidal-injection}
We first explain why the cuspidal classes survive in full
cohomology, even before imposing either test. This injection
will also be used in \S\S\ref{sec:switch} and~\ref{sec:original}.
In the adjoint description fix a
compact open finite level and an irreducible archimedean
summand $W$ in a cuspidal representation there. On the
automorphic quotient define $P_W f$ by
\[
  \langle P_W f,w\rangle_W=\int f(g)\overline{w(g)}\,dg
                          \qquad(w\in W)
\]
using the induced inner product on $W$. Rapid decrease of
$w$ and moderate growth of $f$ give convergence even after
differentiation. Only the finitely many compact types in $f$
contribute, and their isotypic spaces in $W$ are finite
dimensional by admissibility. The pairing thus defines a
vector of $W$. Invariance of the measure and integration by
parts give compact and Lie equivariance. On $W$ this is the
identity.

Tensor with the finite-dimensional coefficient and take
relative cochains. The retraction gives injectivity on
cohomology and \cite[Thm.~18]{Franke} identifies the target
with full cohomology. The argument applies to finite orthogonal
sums of cuspidal summands. The inclusion is Hecke equivariant
regardless of the choice of individual projections. It stays
injective on the finite copies of Lemma~\ref{lem:central-tower}.
\begin{lemma}[Removal of the classical boundary]\label{lem:cuspidal-filter}
\resultbookmark{3}{Lemma}{Removal of the classical boundary}
In the above neighbourhood the inclusion of cuspidal cohomology
computes the full algebraic-coefficient cohomology at
the specified systems. A parameter containing a pair of reciprocal
partners of ratio $l_2^f$ at every place above $l_2$ is excluded.
\end{lemma}
\begin{proof}
To exclude the indicated parameter choose the given ratio
in the second orbit of \eqref{eq:two-polynomials} at each
place over $l_2$. Their product $(l_2^f)^r=l_2^d$ would
force $P_2(l_2^d)=0$.

For surjectivity, \cite[Thm.~18]{Franke} for the adjoint group
reduces the problem to killing the quotient of automorphic
forms by cusp forms on relative cochains with the algebraic
coefficient. We can choose an annihilator for each cochain
separately.
Lift the finitely many values of the cochain at the fixed
level, averaging in the compact types. A common power
$\mathfrak a^n$ of the relevant infinitesimal character ideal
kills the lifts.

Take normalized maximal constant terms $F_h$ on all compact
translates, using the identity at the two spherical places.
Transitivity of constant terms gives joint injectivity modulo
cusp forms. By Iwasawa decomposition and integration along
the radical the spherical action on $F_h$ is through the
normalized constant term of the operator.

We now relate the archimedean action to the central factors
at the two primes. Let $H_h$ generate simultaneous real $\lambda_h$-translation
infinitesimally, and let $Z_i$ translate centrally in the
Levi by $\lambda_h(l_i)$. For the infinitesimal parameter
$\Lambda$ of the dual coefficient we have
\[
       \prod_{w\in W_\infty}(H_h-b_{h,w})^n F_h=0,\qquad
       b_{h,w}=\langle w\Lambda,H_h\rangle\in\mathbf Z .
\]
To derive this equation, project in PBW order with radical
first, then Levi, then opposite radical, and apply the modulus
shift. On centres this includes full real Weyl invariants
into Levi invariants. For a Cartan variable $\lambda$ the
polynomial $\prod_w(X-\langle w\lambda,H_h\rangle)$ vanishes
at $X=\langle\lambda,H_h\rangle$ by the identity Weyl element.
This evaluation is the linear function corresponding to $H_h$
on the Cartan. Subtract from the coefficients their values
at $\Lambda$. Each difference lies in the infinitesimal
character ideal, so the specialized polynomial evaluated at
$H_h$ lies in its extension. The Levi half sum pairs trivially
with $H_h$ and contributes no further shift. Taking the $n$-th
power gives the formula.

For large $j$ the product formula identifies $Z_1^{A_j}Z_2^{B_j}$
on all these translates with the real translation
$\lambda_h(u_j)^{-1}$, since the remaining units meet the level.
Exponentiating on the finite cyclic $H_h$-span, equivalently
solving the differential equation pointwise, gives
\[
       \prod_{w\in W_\infty}
       \big(Z_1^{A_j}Z_2^{B_j}-u_j^{-b_{h,w}}\big)^n F_h=0.
\]
The central factors of $P_1,P_2$ imply that
$Z_1^{A_j}Z_2^{B_j}-X$ divides the normalized constant term
of $D_j(X)$. This follows by factoring monic polynomials,
so it holds also at coincident roots.

Thus $\prod_{h,w}D_j(u_j^{-b_{h,w}})^n$ kills both maximal
constant terms. For these finitely many exponents
$u_j^{-b_{h,w}}$ tends to one at $p$ and
Lemma~\ref{lem:two-primes} bounds the valuation at one.
The annihilator is therefore eventually invertible at the
desired system. Localization kills the quotient cochain
by cochain, at each changing level separately.
\end{proof}

\subsection{Multiplicity at a regular weight}
\label{subsec:regular-packet}
At a regular test weight Lemma~\ref{lem:cuspidal-filter}
allows us to count classes in cuspidal cohomology. There
are two sources of multiplicity. A finite part may have
several level vectors, and each vector may occur several
times in cohomology. The bound $4^d$ needed in
\S\ref{sec:tensor} concerns the second number. We prove it
first and then isolate one level vector at a time.

Use \eqref{eq:arithmetic-pair}. We take $a_i-b_i$ and $b_i$
arbitrarily large for Borel, or $a_i$ arbitrarily large with
$b_i=0$ for Siegel. Impose sufficient divisibility for the
remaining smooth type at $p$ to be trivial. For nonzero
translations we always take the entire primary part.
\begin{lemma}[Regular systems and their multiplicities]\label{lem:regular-packet}
\resultbookmark{3}{Lemma}{Regular systems and their multiplicities}
At a test weight, on the cuspidal part singled out by
Lemma~\ref{lem:cuspidal-filter}, one additional fixed good-prime
factor, invertible near the given old system, suffices for the
following conclusions. The representations contributing have
discrete series at infinity and a semisimple four-dimensional
Galois representation of multiplier $\varepsilon^{-1}$, unramified
off $p$ and the nonspherical places, with Hodge--Tate numbers
$-a_i,-b_i,1+b_i,1+a_i$. A nonvanishing four-dimensional trace
Gram determinant of size sixteen forces general type. For each
fixed full finite part of general type, the cohomological multiplicity
is at most $4^d$, all in degree $3d$.
\end{lemma}
\begin{proof}
\stage{Excluding the nongeneric packets}
After central normalization the exponents are
$\pm(a_i+1/2),\pm(b_i+1/2)$. In \cite[\S3.2]{Mok} this
means $w=-2$, $m_1=a_i+b_i+1$, $m_2=a_i-b_i$, with the
required parity. There is at most one pair of exponents
differing by one. A nontrivial Arthur factor in the list
of \cite[proof of Lem.~2.9.1]{BCGP21} contributes a string
of step one. This rules out a length-four string, two
length-two strings and a two-dimensional term times a
length-two string. Only Saito--Kurokawa remains among the
nongeneric possibilities.

Reserve a fixed spherical good place outside the moving
system. Use the symmetric product of
$\alpha_i-q_v\alpha_j$ over distinct indices of its spin
roots. It vanishes for Saito--Kurokawa by
\cite[(3.11), Prop.~3.4]{Mok} and is a unit near the
target by purity.

For a simple generic parameter the transfer is algebraic
and essentially tempered at infinity as in
\cite[proof of Thm.~2.9.3]{BCGP21}. For a two-by-two
endoscopic parameter the common central character pairs
the opposite nonzero half-integers in each factor, giving
discrete parameters as in
\cite[proof of Lem.~2.9.1, case (b)]{BCGP21}. In either
case the four distinct exponents give discrete series.
Apply \cite[Thm.~3.5]{Mok} and \cite[Thm.~2.7.1]{BCGP21}
with $k_i=a_i+b_i+2,\ l_i=a_i-b_i+2$. This gives the
claimed unramifiedness, semistability at Iwahori places over
$p$ and the compatible return polynomial, with crystallinity
at spherical places. A nonzero Gram determinant of size
sixteen forces absolute irreducibility by the trace pairing
and thus excludes the two-by-two sum.

\stage{The multiplicity from the real places}
The full finite part determines the general-type transfer
by strong multiplicity one. The packet multiplicities are
one by \cite[Thm.~2.9.3]{BCGP21}. The Weyl group modulo
the compact Weyl group at each real place has size $8/2=4$.
Thus at most four discrete series on the positive component
have the given infinitesimal character. Removing the split
centre gives a real symmetric space of dimension six.
By \cite[Thm.~II.5.3]{BW} each matching discrete series
contributes a single line in degree three only.

To account for the components take a compact Cartan of the
derived group with one rotation on each symplectic plane.
Reversing both rotations has negative multiplier and
negates both entries of the Harish--Chandra parameter.
The compact Weyl group only permutes them. Distinct nonzero
absolute values preclude a compact Weyl orbit fixed by
negation. Each pair induces a single representation of the
full real group with the given centre, restricting to each
member once. Twisting the induction by the component sign
preserves its isomorphism class. The connected-domain
description with the copies of Lemma~\ref{lem:central-tower}
already counts both members. K\"unneth now gives degree $3d$
and multiplicity at most $4^d$.
\end{proof}

\stage{Uniformity for the old systems}
In \S\ref{sec:tensor} the Gram determinant must be controlled
before the arithmetic action on a lifted summand is known.
The perfect complex at fixed level bounds the dimension
on which the simultaneous semisimple algebra of good
operators acts. It therefore bounds the degrees of the
fields generated by the eigenvalues. The preceding lemma
also fixes the ramification set before the determinant
test. These are the two bounds of Lemma~\ref{lem:uniform-words}.

Any finite list of strict matrix conditions at the original
representation thus holds on all old systems after shrinking.
Otherwise we could take a sequence violating one condition
and converging as in that lemma, a contradiction. We need
no analogous bound on coefficient degrees at moving levels.

\Needspace{8\baselineskip}
\begin{lemma}[Splitting the level at a test weight]\label{lem:level-split}
\resultbookmark{3}{Lemma}{Splitting the level at a test weight}
Fix such a test weight. The full old summand, with one auxiliary
ordering if used, splits by one level operator into arithmetic
multiplicity spaces, each of dimension at most $n=4^d$. The
operator commutes with the central operators and arithmetic, and has
a fixed expression, with bounded denominators, on all sufficiently
late moving levels. Here the central operators at $p$ are the two
ordered translations in O and $U,T$ in P and S.
\end{lemma}
\begin{proof}
\stage{The number of level vectors at \(p\)}
Nonzero strict sums on the algebraic model give the smooth
Iwahori and Jacquet calculation of Lemma~\ref{lem:large-eval}.
Undoing the algebraic character at a Borel test weight gives
four slopes with consecutive gaps greater than one. For
Siegel let $u,t$ denote the values of $U,T$ and $u_2$ any
eigenvalue of $U_2$ in the block. Put
\[
     x=u/L_a(\varpi),\qquad y=u_2/u,\qquad y+q/y=t/u .
\]
The middle slopes lie in $(0,1)$ by $v_q(t/u)>0$, allowing
$t=0$. The outer slopes are $c-\operatorname{avg}a_i$
and $1-c+\operatorname{avg}a_i$ with $c=0$ or $1/2$.
Thus no ratio of roots equals $q$. The three smooth sums
take values $q^{-2},x,xy/q$. By \cite[Prop.~2.4.13]{BCGP21}
these determine an irreducible unramified principal series
also when $y=q/y$. The eight Jacquet graded terms give one
level vector for the Borel ordering and at most two for the
whole Siegel block.

\stage{Separating the two Levi types}
In the Siegel block the finite reflection distinguishes the
two lines even when the middle roots coincide. Set
\[
   E_+=(S_M+1)/(q+1),\qquad E_-=(q-S_M)/(q+1),\quad
   J'=B/U,\quad z=T/((q+1)U).
\]
The eigenvalues of $S_M$ on the two images are $q,-1$.
Substitution into $T=S_MB+BS_M+(1-q)B$ gives
$E_\pm J'E_\pm=\pm z E_\pm$. By \eqref{eq:levi-rel} we
also have $J'^2=1$. Insert $1=E_++E_-$ between the two
factors and subtract the diagonal contribution to get
\[
           E_\pm J'E_\mp J'E_\pm=(1-z^2)E_\pm .
\]
Thus the maps $E_-J'E_+$ and $E_+J'E_-$ compose in either
order to multiplication by $1-z^2$. A zero eigenvalue of
this central operator would give $y+q/y=\pm(q+1)$ and
hence $y\in\{1,q,-1,-q\}$. The strict middle slope bounds
exclude all four. The images have equal dimensions with
sum at most two, so each is a line on a nonzero block.
Only the integral idempotents $E_\pm$ will enter the
level operator.

\stage{The other level factors}
At a fixed bad place the convolution algebra on level
invariants acts irreducibly on the nonzero invariants of
a smooth irreducible. Any nonzero invariant generates the
whole representation under translation, and projection
back gives the assertion. Conversely, for a simple level
module $D$ and level idempotent $e_K$, form
\[
            \mathcal H e_K\otimes_{e_K\mathcal H e_K}D.
\]
The vectors killed by $e_K\mathcal H$ constitute its maximal
submodule. Any submodule detected by $e_K$ would generate
the entire induced module. The simple quotient with those
invariants is therefore unique, and distinct smooth
irreducibles give inequivalent level modules.

Density now supplies the product of full matrix algebras on
the finitely many level modules. Separate the good systems,
ordered local eigenvalues and signs by finite interpolation.
On bases of the resulting level spaces prescribe distinct
diagonal values. This one operator $B_\kappa$ leaves as
eigenspaces exactly the multiplicity spaces counted in
Lemma~\ref{lem:regular-packet}.

At the chosen test weight the expression for $B_\kappa$ is
finite. The new places eventually avoid its support. The
denominators on integral cochains are bounded since the
Levi reflection has highest-weight factor one and its orbit
preserves the opposite depths. The expression can be chosen
separately at each $\kappa$.
\end{proof}

\subsection{Interior comparison on a flag open}\label{subsec:flag-open}
Return to the second use of the tests. The argument of
\S\ref{subsec:cuspidal-injection} allowed a different polynomial
for every cochain. Here we have to compare two complexes on
each open of the flag variety, with all the spherical operators
acting at once.

Take the common-multiplier tower over $\mathbf C_p$ with toroidal
Hodge--Tate map $\pi:X\to Y$ and closed boundary ideal
$\mathcal I$ as in \cite[\S\S4.2--4.3, 4.5]{BCGP25}. The cone
of the map from the ideal to the structure sheaf measures the
boundary contribution. We test that cone by the following
construction.
\begin{definition*}[Multicone]
For commuting endomorphisms $h_1,\ldots,h_s$ of a complex
$C$, the \emph{multicone} is the total complex obtained by
taking a mapping cone in each of the $s$ directions. We use
the cohomological convention in which one direction is
$[C\xrightarrow{h_i}C]$ in extra degrees $-1,0$.
For two directions the extra differential is
\[
 C\xrightarrow{\,(-h_2,h_1)^t\,}C\oplus C
             \xrightarrow{\,(h_1,h_2)\,}C .
\]
In general this is the Koszul complex in extra degrees $[-s,0]$.
When the extra degrees are taken to be $[0,s]$ we indicate
the shift explicitly.
\end{definition*}

Let $T_1,\ldots,T_s$ be the nonleading spherical coefficients
of $P_1,P_2$, with geometric values $z=(z_i)$. Write $K_z$
for the multicone of $T_i-z_i$.
\begin{proposition}[Comparison on flag opens]\label{prop:open-boundary}
\resultbookmark{3}{Proposition}{Comparison on flag opens}
On the common diagram of levels, after returning to full spherical
level at the two primes,
\[
 K_z\,\operatorname{Cone}\big(R\pi_*\mathcal I\longrightarrow
                                     R\pi_*\mathcal O_X\big)=0 .
\]
The two direct images separately are invariant under refinements
of admissible fans and descend by finite-group invariants under
normal changes of away level, in characteristic zero.
\end{proposition}

\begin{proof}
Why keep the complex with all of its operators? Over
$R=E[x,y]$ consider the difference map
\[
                [\,R_x\oplus R_y\longrightarrow R_{xy}\,]
                   \qquad\text{in degrees }0,1.
\]
Its Koszul complex for $x,y$ is acyclic because each term is
a sum of modules on which one variable is invertible. Replace
the complex by its cohomology with zero differential. The
actions on cohomology are unchanged, but the degree-zero
summand $R$ now contributes $R/(x,y)$ to Koszul cohomology.

We shall work with the boundary cone itself. The key is to
obtain a power of $p$ annihilating the cohomology of an
integral multicone, uniformly in the precision. Individual
classes will still require different Hecke operators.
\begin{center}\small
\begin{tabular}{@{}lp{.67\linewidth}r@{}}
\toprule
& Calculation & Page\\\midrule
I & Realize the cone by integral boundary sections over
a flag open. & \pageref{proof:boundary-geometry}\\[3pt]
II & Filter by the two boundary ranks and identify the
induced modules. & \pageref{proof:boundary-induction}\\[3pt]
III & Compute the translation on the germ of a rank stratum
at a fixed level. & \pageref{proof:boundary-germ}\\[3pt]
IV & Obtain one exponent for every precision and recover
all spherical actions after completion. & \pageref{proof:boundary-limit}\\
\bottomrule
\end{tabular}
\end{center}

\proofpart{boundary-geometry}{I. The cone as a complex of boundary sections}
Fix a quasi-compact open $U\subset Y$. We need a finite-level
description of the boundary over $U$ on which we can compare
the two maps of a Hecke correspondence. We first descend the
open, then describe its boundary sections at each precision,
and finally check descent under refinements and changes of
level.

\stage{A common open for the two maps}
We use the toroidal charts and minimal image of
\cite[\S\S4.1.6, 4.4.27]{BP} and \cite[\S4.2]{BCGP25}.
To start the tower at one depth for all points, use the
trace embedding with pairing
$\operatorname{Tr}_{F/\mathbf Q}(c\psi)$ for a totally positive
$c$ generating the inverse different locally at $p$. At the
finitely many exceptional away places choose stable lattices
by summing the finite orbit of a lattice under the compact
group. Scale a primitive generator $b$ of $F$ to preserve
the lattices. Its centralizer in the ambient Siegel group
is $G^b$.

Enlarge each prescribed away level by a small normal principal
congruence subgroup of the ambient integral group. We can
arrange that the intersection with $G^b$ is exactly the
prescribed level, since the induced congruence subgroups
form a neighbourhood basis in $G^b$. At the fixed odd
principal prime keep the ambient level inside the principal
subgroup, using every factor above that prime. This ensures
neatness.

It remains to separate points at a uniform depth at $p$.
If two points coincide at ambient level via a rational
element $\gamma$, both $b$ and $\gamma b\gamma^{-1}$ commute
with the second complex structure and are self-adjoint for
its positive metric. Set $D=b-\gamma b\gamma^{-1}$. At
principal depth $n$ we claim
\[
       0\le\operatorname{Tr}D^2\le4\operatorname{Tr} b^2,\qquad
                  \operatorname{Tr}D^2\in p^{2n}\mathbf Z.
\]
For the divisibility, write $D$ in the second finite frame
as the difference of $b$ and its level conjugate. It is
integral everywhere and divisible by $p^n$ at $p$. Take
the trace after squaring. For the inequality the two summands
have the same norm $(\operatorname{Tr}b^2)^{1/2}$ for the
trace metric on self-adjoint operators. Choosing $n$ with
$p^{2n}>4\operatorname{Tr}b^2$ forces $D=0$. The rational
element already centralizes $b$. This proves geometric
injectivity uniformly in the point. The map is unramified
on the domains and finite by \cite[Prop.~3.4]{LanTor},
hence a closed immersion.

At the chosen depth take strictly compatible refinements of
any prescribed pair of fans by
\cite[Props.~4.9--10, 6.1]{LanTor}. Such pairs are cofinal.
The central cusp group has the form $1+B$ with $B$ in a
linear square-zero space. Increasing principal depth by one
multiplies the period lattice at $p$ by $p$ and leaves the
others unchanged. Both lattices thus change by the same
homothety. Their pulled-back fans stay compatible. For the
finitely many initial copies take the largest starting depth.

We descend $U$ on the minimal image first. The period map
of \cite[Thm.~IV.1.1]{ST} is defined on the
minimal \emph{image} in the ambient Siegel tower. For its
factorization and affinoid charts use \cite[\S4.4.27]{BP}.
Here the smaller flag variety can be identified directly.
A Lagrangian stable under $b$ splits over a splitting field
by the spectral idempotents of $b$. The summands are mutually
orthogonal and each is isotropic of dimension at most two.
Since their dimensions sum to $2d$, each is Lagrangian of
dimension two in its factor. Conversely any such tuple
gives a stable Lagrangian. Stability holds on the interior
by functoriality of the Hodge--Tate filtration and hence
everywhere by closedness and density.

Cover the smaller flag variety by finitely many affinoids
$V_i$ as in \cite[\S4.4.27]{BP} whose inverse images in the
minimal image are affinoid perfectoid and good. By
quasi-separatedness each intersection $U\cap V_i$ is a finite
union of rational opens of $V_i$, whose inverse images are
quasi-compact by the affinoid maps. In the spectral inverse
limit of the minimal images, pullbacks of quasi-compact opens
from finite stages form a basis. A finite subcover thus
represents the inverse image of $U$ at one finite image level.
Two representatives agree at a common deeper level by
compactness of their symmetric difference in the constructible
topology.

Pull this open back to the normalized minimal level and then
to the toroidal level. Denote the resulting toroidal open
by $X_n$ and its reduced boundary by $D_n$. The descent has
taken place on the image, so it needs no tilde-limit assertion
for the normalized minimal spaces.

Both maps of an away correspondence preserve this choice.
At a common source the two pullbacks on the normalized
minimal spaces agree at the very same $p$-depth.
On the toroidal tower both pull back to the inverse image
of $U$, since an away translation preserves the $p$-level
trivialization and the period map. To deduce equality below
we use surjectivity of the full toroidal tower onto the finite
normalized minimal level.

Each finite contraction and level map is proper with image
containing the dense interior. Over a point at finite level
the constructible fibres are compact and admit compatible
lifts by the finite intersection property. The topological
description of the toroidal tower supplies a point upstairs.
This proves the needed surjectivity for every away map
separately at the original depth. In particular the exponents
in the germ calculation below need only satisfy the
congruences of the chosen representative.

\stage{Boundary sections at finite precision}
We identify the cone on the tower and then express it in
terms of the $D_n$. Write $D_X$ for the pullback of the strong Zariski closed
minimal Siegel boundary. By \cite[II.2.9(ii), IV.1.1, IV.3.3]{ST}
this is strongly closed perfectoid and
$\mathcal I=\ker(\mathcal O_X\to\mathcal O_{D_X})$.
The trace embedding takes a nonzero cusp rank to a nonzero
isotropic space and the interior to the interior. Thus the
underlying closed set is the toroidal boundary. Reducedness
of perfectoid affinoids identifies the kernel with the ideal
of functions vanishing on that set.

To compare with finite level let $I_0^+$ be the integral
kernel on a standard minimal Siegel chart with ring $R_0^+$.
Take a good toroidal affinoid $V=\operatorname{Spa}(R,R^+)$
mapping to this chart and write $I_V^+$ for its integral
kernel. The map
\[
 I_0^+/p^a\otimes_{R_0^+/p^a} R^+/p^a
                 \longrightarrow I_V^+/p^a
\]
is almost surjective by \cite[Lem.~II.2.9(ii)]{ST}. Hence
for $f\in I_V^+$ write $pf$ modulo $p^a$ as a finite sum
of products in this image. Lemma~IV.3.3 of the same reference
represents the first factors at finite level with zero
restriction to the minimal boundary. By goodness of the
affinoid approximate the other factors modulo $p^a$ at finite
level. At a common level each product vanishes on the reduced
toroidal boundary. Dividing by $p$ gives an approximation
to $f$ with error in $p^{a-1}R^+$. After inversion the ideal
is therefore the closure of the union of the finite-level
reduced boundary ideals, the reverse inclusion following by
evaluation on $D_X$.

Strong closedness and successive approximation give a
surjection onto boundary functions after inversion. This is
a strict Banach quotient. A continuous family on a profinite
test lifts by first approximating it on a finite clopen
partition, lifting the finitely many values with the quotient
norm bound and repeating for the error with decreasing bounds.
The lifts sum to a continuous lift. The cone thus represents
the actual boundary structure sheaf also for solid coefficients.

Put $A_a=\mathbf Z/p^a$. For the boundary consider
\[
       \operatorname*{colim}_{n}
           R\Gamma_{\mathrm{\acute et}}(D_n,\mathcal O^+/p^a),
\]
and use the same expression with $X_n$ for the whole space.
The two hypotheses of \cite[Def.~7.14]{PS} are the
homeomorphism on the underlying inverse limit and density
on residue fields. Both hold for $X_n$ by the perfectoid
tower. For $D_n$ the inverse limit is the closed inverse
image and closed immersion preserves completed residue fields.
We use \cite[Thm.~7.17, Cor.~7.18, Thm.~6.3, Prop.~7.13]{PS}
to identify the displayed complexes almost with integral
analytic sections upstairs. At fixed $a$ we pass to an
inverse limit of spaces and a filtered colimit of sheaves.

First fix $a$ and a sheaf starting at level $i$. Corollary~7.18
computes its cohomology upstairs by pullback through levels
$n\ge i$. Now vary $i$ with the sheaf $\mathcal O_i^+/p^a$.
Cohomology commutes with this filtered colimit by
\cite[Tag 0739]{Stacks}. The quasi-compact quasi-separated
\'etale objects form a basis with cofinal finite covers whose
iterated fibre products over the object remain in the basis.
The diagonal $i=n$ is cofinal.

For the resulting sheaf use the basis of \'etale objects
pulled back from finite levels in the proof of Theorem~7.17.
Proposition~7.16 gives residue-field density there too.
Near a point $x$ above $x_n$, an integral function modulo
$p^a$ is locally determined in the analytic topology by its
value in $k(x)^+/p^a$ by \cite[Lem.~II.3.1]{ST}, valid over
any nonarchimedean field. Approximate that value to precision
$p^{a+1}$ by one in $k(x_n)$ at some level $n$. This
approximation is integral since the valuation at $x_n$ is
the restriction of that at $x$. Represent it modulo $p^a$
by a local integral function at $x_n$. Its pullback agrees
with the given function near $x$.

Conversely a finite-level section vanishing locally upstairs
has value divisible by $p^a$ at $x_n$. For a local lift $f$
the rational neighbourhood $|f|\le|p^a|$ already gives
divisibility there. Lifts exist \'etale locally for the quotient
sheaf. This proves the sheaf identification. On perfectoid
affinoids the two acyclicity assertions cited above identify
both the analytic and the \'etale calculations almost with
integral sections modulo $p^a$.

The remaining operations are derived inverse limit over $a$
and inversion of $p$. Integral sections modulo $p^a$ on
affinoids have surjective transitions. On extremally
disconnected profinite tests, compatible locally constant
families at these precisions are continuous integral families
in the limit. Compactness gives a common denominator after
inversion. The calculation is unchanged under finite
coefficient extension.

Before taking that inverse limit we need actual isomorphisms
in the derived category at each precision. Write
$O=\mathcal O_{\mathbf C_p}$ and $\mathfrak m$ for its
maximal ideal. At precision $a$, after taking sections, apply
\[
              \mathcal T(M)=\mathfrak m\otimes_O M
\]
over $O$ even when $p^a M=0$. Since $O$ is a valuation ring,
any two principal ideals are comparable. Thus $\mathfrak m$
is a filtered union of free rank-one ideals and is flat.
Furthermore each nonzero $x\in\mathfrak m$ has a square
root in $\mathfrak m$, giving $\mathfrak m^2=\mathfrak m$.
If $\mathfrak m M=0$, the tensor product factors through
$\mathfrak m/\mathfrak m^2=0$ in the first variable. Hence
$\mathcal T$ takes almost quasi-isomorphisms to quasi-isomorphisms.
It commutes with cohomology, finite filtrations and filtered
colimits, in particular with forming locally constant families
on profinite tests by taking filtered colimits of finite products.

To see why we may apply it after taking sections, consider
a bounded-below complex whose cohomology sheaves are killed
by $\mathfrak m$. In the hypercohomology spectral sequence
the same holds for all terms from the second page on.
In each degree the filtration is finite and
$\mathfrak m^r=\mathfrak m$ for all $r\ge1$, so the same
ideal kills the resulting cohomology.

For passage back to the original modules use
\[
        M\xrightarrow{\ x\mapsto p\otimes x\ } \mathcal T(M)
        \xrightarrow{\ b\otimes x\mapsto bx\ } M.
\]
The balancing relation makes either composite multiplication
by $p$. These maps commute with reduction in $a$. After
derived inverse limit and inversion of $p$ they therefore
identify the two calculations. No tensor product has to
pass through an infinite product.

\stage{Refinements and descent in the level}
We can now compare the boundary complexes for two fans or
levels. We use constant coefficients to compute the fibres,
then return to integral structure coefficients before taking
sections. Our proper maps come from finite type maps of
algebraic compactifications and strata restricted over the
chosen opens. The analytic bases are locally Noetherian. For
each such $f:X'\to X$ we use \cite[Thms.~4.3 and 5.1]{HeuerPCT}
first to commute $R^q f_*A_a$ with passage to geometric
fibres, including $p$-power coefficients, and then to obtain
the almost isomorphism
\[
    (Rf_* A_a)\otimes_{\mathbf Z_p}\mathcal O_X^+
           \longrightarrow Rf_*(\mathcal O_{X'}^+/p^a).
\]
For $a=1$ this is the projection formula map in Theorem~4.3
on the \'etale site with pseudo-uniformizer $p$. For larger
$a$ use the reduction triangles for $A_{a-1},A_a,A_1$
and $\mathbf Z_p$-flatness of both integral sheaves. The
natural maps commute with pullback in a square.

All computations of constant-coefficient stalks below can
be made on algebraic fibres. Before restriction to the open,
the maps are analytifications over $\mathbf C_p$. By
\cite[Prop.~3.7(1)]{BH} the direct image of $A_a$ is the
analytification of the algebraic direct image. Characteristic
zero permits $n=p^a$ in that proposition. Proper base change
then computes the fibres and their maps algebraically.
Descend each finite diagram of fibres and strata to a finitely
generated field over $\mathbf Q$, embed it in $\mathbf C$
and use invariance under algebraically closed extension and
complex comparison. Open--closed triangles allow compact
supports on the strata. Only finite constant coefficients
are transported between fields in this argument.

First consider the ideal. Let $i_n:D_n\to X_n$ be the closed
immersion and $j_n$ its
open complement. The fibre of $A_a\to Ri_{n*}A_a$ is
$j_{n!}A_a$. Proper comparison thus identifies the fibre
for integral structure coefficients almost with
$j_{n!}(\mathcal O^+/p^a)$. For a refinement $f$, possibly
preceded by an away cover, let $D'$ be the reduced boundary
above. Consider the fibre of
\[
           Rf_* A_a\longrightarrow R(f|_{D'})_* A_a.
\]
On the boundary the two proper fibres have the same reduction
so its stalks vanish. On the interior it is the direct image
for the finite \'etale map $f^\circ$. It is therefore
$j_{n!}f^\circ_*A_a$. Tensor as above to get the calculation
for the ideal. A refinement gives the identity on the interior.
For a normal cover the two trace composites there are the
degree and the group sum. This computes the ideal directly
from restriction, avoiding any assumption about pullback of
Cartier ideals.

On the boundary we treat a subdivision first and a normal
cover second. For the subdivision, trivialize the torsor over
a cone $\sigma$ and take the toric fibre over the closed
orbit. Cover
by the maximal subdividing charts. An intersection for a
face $\tau$ is nonempty exactly when $\tau$ meets the
relative interior of $\sigma$. An integral cocharacter in
the relative interior of $\tau$ contracts the intersection
onto its closed orbit, a torus of dimension
$\dim\sigma-\dim\tau$. With constant coefficients use the
complex comparison just described.

For degree zero slice $\sigma$ by a positive linear functional
at one. Trim slightly inside each facet so that the finitely
many intersections meeting the interior remain nonempty.
The resulting convex cover of the trimmed slice has contractible
nerve. This leaves just constants. In positive degrees the
torus cohomology is exterior on degree one. Pullback far
enough in the $p$-tower kills degree one modulo $p^a$ since
the saturated quotient lattices change by powers of $p$.
It kills the higher degrees as well. Repeating over the
finite \v{C}ech filtration kills extensions. A fixed refinement
has finitely many cone orbits, so proper base change and the
integral comparison give invariance in the colimit.

Now take a normal away cover with the pulled-back fan.
The cover is a finite geometric quotient also on the
reduced boundary, as one sees from the
change of torus lattices or normalization from the interior.
Every geometric fibre is a single orbit. On the finite direct
image of the constant sheaf the group sum therefore lands
in the constant sheaf below. The resulting trace and pullback
compose to the degree and the group sum even at ramification
points.

For compatibility in depth, characterize this trace by its
composite with pullback to the cover. Pullback is injective
on sheaves by surjectivity of the cover. At a deeper level
the two proposed traces have identical composites with that
injection, by equivariance of the group sum. Thus they agree.
The argument also gives compatibility with reduction in $a$.
We use injectivity here before taking cohomology. First make
the comparison on pulled-back fans, then apply the refinement
isomorphisms. The fixed cover degree is independent of $a$,
so these comparisons pass through the derived inverse limit.
The triangle of the ideal and boundary now gives the fan and
level assertions for the structure sheaf too.

This proves the two descent assertions of the proposition.
For the vanishing we may consequently work with principal
congruence subgroups of the standard lattice away from $p$ and the two
spherical primes. Take them inside the given level and include
their modulus in Lemma~\ref{lem:two-primes}. Depth zero
means the full integral group. If the new subgroup is not
normal, take its normal core in the given level and apply
the two invariant descriptions over that core. After
inverting the fixed index, averaging exhibits the original
complex as a summand at principal level. All maps commute
with the two spherical actions. We can consequently calculate
at a product level on the boundary Levi even when the given
level has no such decomposition.

\proofpart{boundary-induction}{II. The two boundary ranks}
At each precision we will filter the cohomology of the
boundary by subquotients of parabolically induced modules.
Two facts will be used in part~IV. The length of this
filtration is bounded independently of the precision, and
the inducing modules can be read off at a single cusp block.

Let $G_l$ be the product of the two test groups and $J_l$
the product of their hyperspecials. Write $J_l(n)$ for
principal depth $n$ and $c=[J_l:J_l(1)]$. At precision $a$
let $C_a$ be the integral boundary complex obtained by also
taking the smooth direct limit over the two test levels and
common fan refinements. We keep $\mathcal T$ on the sections
until the return to first principal level, writing it
explicitly when necessary. On smooth modules it commutes
with $J_l(1)$-invariants by integral averaging and then
with $J_l$-invariants by a finite kernel. This allows us
to work with actual modules throughout the filtrations.

To obtain the smooth action on cochains, proceed as in
Lemma~\ref{lem:weak-spectrum}. Take a joint resolution
of the pullback diagram over $O=\mathcal O_{\mathbf C_p}$,
including restriction of opens, refinements, translations
modulo the target level and reductions in $a$. Evaluation
at a vertex has the exact left adjoint given by sums of
inverse images. The resolution therefore computes sections
at each vertex.

Represent a translate by pullback to a level and fan refining
the translate of the original vertex. Two choices agree at
a common refinement, where composition is the arrow for the
product. Elements of the target level act trivially on the
representative in the colimit. This gives a termwise smooth
action commuting with reduction. Partitioning into cosets at
a common level proves the convolution identities for the
finite sums on invariant cochains.

At positive principal depth all subsequent principal level
quotients have order prime to $p$. The boundary trace of
part~I divided by the degree is the averaging retraction,
and invariants are exact. Thus $J_l(n)$-invariants for
$n\ge1$ compute sections at depth $n$ up to almost
isomorphism. For full level we retain the undivided trace
from depth one. Its composites are $c$ and the group sum
for every $a$.

\stage{The filtration by rank}
Apply Leray to the contraction of the boundary to the minimal
compactification. To see that the filtration respects
translations, take a square with contractions $f',f$ and
horizontal maps $u$ above and $v$ below. For constant
coefficients use the natural map
\[
  v^* Rf_* A_a\longrightarrow Rf'_* u^* A_a
\]
and the canonical identification of the pulled-back constant
sheaf. Inverse image is exact and these maps respect truncation.
They preserve both ranks and commute with composition and
restriction to opens. Relative primitive comparison in
part~I transports the maps to integral coefficients. Thus
the colimit of the finite-level Leray sequences carries the
action of both local groups.

For a higher direct image $\mathcal F$ let $j$ be the open
boundary rank and $i$ the closed complement. The sequence
\[
 0\longrightarrow j_!j^*\mathcal F\longrightarrow\mathcal F
   \longrightarrow i_*i^*\mathcal F\longrightarrow0
\]
gives two subquotients in cohomology. The contraction is
proper of fibre dimension at most $3d$. By part~I its
constant-coefficient $R^q$ vanishes for $q>6d$, and flat
tensor with $\mathcal O^+$ preserves the bound up to almost
isomorphism. Thus in a fixed total degree the Leray filtration
has at most $6d+1$ pieces. Refinement by the two ranks gives
at most $2(6d+1)$. We next identify the representations of
which these pieces are subquotients.

\stage{Induction from the germ at one block}
Fix a rank $h$ and let $P_h$ be the product of its two
parabolics. At principal depth $n$ group the cusps by
$P_hgJ_l(n)$. Their
rank is common to all places since the isotropic space is
defined over $F$. Each block gives a direct summand on
the pure stratum. For the open rank, extension by zero
preserves this finite decomposition even if distinct closures
meet. Equivalently extend by zero on the finite normalization
of each stratum closure and push forward. This agrees on the
stratum and has zero stalks outside. The comparison of
part~I identifies restriction of integral coefficients to a
closed stratum almost with its own integral coefficients.

Refinement partitions the cusp blocks. Hence on the colimit
$W$ of a rank term we can multiply by the indicators of clopens
in $P_h\backslash G_l$. Pullback by right translation by $g$
takes the piece over $D$ to the piece over $Dg^{-1}$. Write
$\rho:W\to V$ for passage to the germ at $P_h$. We claim the
following map is an isomorphism for unnormalized induction.
\[
  W\longrightarrow \operatorname{Ind}_{P_h}^{G_l} V,\qquad
             x\longmapsto \big(g\longmapsto\rho(gx)\big).
\]
It has the required covariance $\rho(pg x)=p\,\rho(gx)$ for
$p\in P_h$ and is smooth since $x$ is smooth. If all germs
vanish, finitely many clopens on which $x$ vanishes cover
the compact flag space. This proves injectivity.

Given an induced function $f$, lift $f(g)$ to $x_g\in W$
and choose a compact open $J_g$ fixing $f$ on the right
with $gJ_gg^{-1}$ fixing $x_g$. The image of $g^{-1}x_g$
then agrees with $f$ on $P_h g J_g$. Take a finite subcover
by such blocks and a subordinate disjoint clopen partition.
Multiplying the local lifts by the corresponding indicators
and summing proves surjectivity.

\proofpart{boundary-germ}{III. Translation on a fixed cusp block}
The description by induction reduces the calculation to
the germ $V$. We will show that the action factors through
the Levi and that, on any given $v\in V$, a suitable
translation differs from the identity by an operator whose
$C$-th power kills $v$. The choice of translation may depend
on $v$ and $a$, but $C$ will depend only on $d$.

To take this power we must be able to apply the same map
$C$ times. We construct a single endomorphism at the level
representing $v$. Write $N_h$ for the unipotent radical of
$P_h$ and $Z_h$ for its centre. We use the mixed Shimura
charts of
\cite[\S\S2.1.10--16, 2.1.18--19, 2.1.27--29]{MPTor},
in particular the two chart maps and their restrictions to
cone strata in Proposition~2.1.29 there.

\stage{The two projections over one cusp}
Choose a representative of $v$ at a finite stage with principal
level $J=J_l(n)$ at the test primes and the standard rational
isotropic space of rank $h$. For a cusp in $P_hJ$ take
the finite representative $g$ in the Levi at these primes
and in the Levi times the integral maximal compact elsewhere.
To achieve this, use Iwasawa decomposition and absorb the
finite radical coordinate modulo the conjugated open level
by one element of $N_h(\mathbf Q)$. Strong approximation for
the split successive vector groups gives this element. At
the two primes the compact factor already belongs to $J$.

The pure datum retains the multiplier and the symplectic
quotient of the orthogonal complement of the isotropic
space by that space. Above it the first torsor is abelian
with periods given by the projection of $N_h\cap gKg^{-1}$
to $N_h/Z_h$, where $K$ is the entire finite level.
The central period lattice is $Z_h\cap gKg^{-1}$. On the
stratum of a cone the second torsor is a torus torsor with
the subtorus spanned by the cone divided out.

For the action on these strata choose representatives of
the cone orbits. In the Levi blocks $(D,B,\nu(B)D^{-t})$,
with $B$ replaced by the multiplier at rank two, the linear
coordinate $D$ is independent of the pure coordinate $B$.
Principal congruence places separate conditions on the two.
Compact conjugation leaves the level unchanged and Levi
conjugation preserves the product decomposition. Every
permitted linear block can thus be lifted with identity
pure block.

The linear arithmetic stabilizer of an interior cone is
trivial. By neatness and finiteness of the stabilizer on the
period lattice it suffices to check the kernel of the lattice
action \cite[\S\S2.1.16, 2.1.19]{MPTor}. For $G^b$ the
squares of the central scalar entries at every embedding
agree over a splitting field. On the identity component the
entries themselves agree. The connected centre is therefore
a split $\mathbf G_m$, giving trivial kernel by
\cite[Lem.~2.1.20]{MPTor}. The torsor calculation on a cone
stratum has no further stabilizer quotient.

We now compare the two maps on these data. Put
$t_i=\lambda_h(l_i)$, $t=t_1^{A_j}t_2^{B_j}$ and
$J'=J\cap t^{-1}Jt$. At the two test primes the correspondence
is
\[
 \begin{array}{ccccc}
    G^b/J & \xleftarrow{\ \alpha\ } & G^b/J' &
                       \xrightarrow{\ \beta\ } &G^b/J\\
    gJ & \longleftarrow & gJ' &\longmapsto & gt^{-1}J,
 \end{array}
\]
where the groups stand for their local products. The element
$t$ centralizes the Levi and contracts the integral radical
in $P_h$. It follows that
\[
     P_h\cap J'=P_h\cap J,\qquad
     P_h/(P_h\cap J')\xrightarrow{\sim}P_h/(P_h\cap J).
\]
At the test primes $g$ preserves $P_h$ by conjugation. The
two conjugated levels therefore have identical intersections
with $P_h$. In particular $\alpha$ identifies the equivalence
relation on the cusp representatives, the pure level, both
period lattices and the arithmetic action on the fan. We
need this identification only at rank $h$ on the identity
block.

For $\beta$, multiply the representative on the left by
the rational element $\lambda_h(u_j)$. At $l_1$ cancellation
of $t_1^{A_j}$ leaves $\lambda_h(l_2^{B_j})$, and similarly
at $l_2$ it leaves $\lambda_h(l_1^{A_j})$. Both belong to
$J$ for large $j$. At the other places the remaining units,
conjugated by the compact factors of our representatives,
meet the level by Lemma~\ref{lem:two-primes} and the old
principal modulus. At $p$ impose the depth of the chosen
representative too. By part~I this is a finite set of
conditions at the fixed stage.

The map returns to the same cusp with the same pure datum.
In a Witt decomposition the rational element has diagonal
blocks $u_j I_h,1,u_j^{-1}I_h$. Conjugation therefore acts
by $u_j$ on $N_h/Z_h$ and by $u_j^2$ on $Z_h$. For $h=2$
the first vector group is zero.

We must realize these two maps on a common fan without
changing the chosen block. Let $\Sigma$ be the fan at level
$J$. At level $J'$ take
all intersections of cones of $\alpha^*\Sigma$ and
$\beta^*\Sigma$ and their faces. They give a complete
admissible fan. Intersections respect the cusp identifications.
A finite common refinement refines this fan as well, and
each intersection cone contains the relative interior of a
refining cone in its own relative interior. Hence there
are finitely many orbits. At this intermediate stage we may
use \cite[\S\S2.1.25--29]{MPTor} without smoothness of the fan.

Starting with projective fans also gives a projective
intersection compactification. Its proper map to the product
of the pullback compactifications is quasi-finite. To check
this on a stratum consider the two torus maps over the same
abelian torsor. For a source cone $\tau$ let $\sigma_1,\sigma_2$
be the smallest containing cones in the respective fans.
Their relative interiors meet in the relative interior of
$\tau$, giving
\[
 \operatorname{span}\tau
  =\operatorname{span}\sigma_1\cap\operatorname{span}\sigma_2 .
\]
A point of that common relative interior can be moved slightly
in both directions of any vector in the intersection of spans.
Thus the two torus maps have finite common kernel. There are
only finitely many strata, giving quasi-finiteness and hence
finiteness.

On the identity block at the chosen rank the two pullback
fans actually coincide. Multiplication by $u_j^2>0$ fixes
each cone, so the intersection introduced no subdivision
on this block. Here $\alpha$ identifies the strata by the
equality of cusp data. The other map $\beta$ preserves the
strata and has linear parts $u_j$ and $u_j^2$ on the abelian
and torus torsors, up to translations in local trivializations.
Both maps identify the pure bases in the same way. For
extension by zero take the normalizations of the closures
as in part~II. The finite maps on the normalizations are
birational and hence isomorphisms. They agree by agreement
on the dense open. Restriction to the chosen flag open is
therefore by pullback on this common base.

\stage{Iteration at the original level}
Let $\mathcal F^q$ be the higher direct image of $A_a$ by
boundary contraction at $J$, restricted to this pure base,
and $\mathcal F'^q$ its counterpart at $J'$. We have
\[
   \alpha^*,\beta^*:\mathcal F^q\longrightarrow\mathcal F'^q .
\]
On each proper geometric fibre both arrows preserve the
filtration by cone dimension. On every successive stratum
$\alpha$ is an isomorphism. The compactly supported sequences
for the filtration and proper base change thus prove that
$\alpha^*$ is an isomorphism on the sheaf. We can form
\[
                    S=(\alpha^*)^{-1}\beta^*
                         \quad\text{on }\mathcal F^q .
\]
It acts on the filtered cohomology of the original fibre.
This inversion on the entire higher direct image avoids
gluing inverses defined separately on strata. Part~I
transports the two pullbacks to integral coefficients up to
almost isomorphism, over the same base map.

Write $S$ also for the induced endomorphism of cohomology
of this rank term after applying $\mathcal T$. On passing
to the germ we get
\[
               t^{-1}\rho(x)=\rho(Sx).
\]
The second pullback implements $t^{-1}$ while the first
passes to the identity block at $J'$, a neighbourhood of
the germ. The equality $\beta^*x=\alpha^*Sx$ holds after
any common refinement. As it holds for every $x$ on the
original block, we can substitute $(S-1)^r x$ for $x$ with
$t$ fixed. Induction gives
\[
          (t^{-1}-1)^r\rho(x)=\rho\big((S-1)^r x\big).
\]

\stage{A bound independent of the germ}
It suffices to bound the exponent of $S-1$ on the sheaf
$\mathcal F^q$. Compute with $A_a$ on a proper geometric fibre. Filter by
cone dimension and use compact supports on each successive
stratum. There apply compactly supported Leray to the torus
torsor over the abelian torsor. After the identification by
$\alpha$ the map on the stratum is finite. Changes of local
origins act by translations and therefore act trivially on
the cohomology of both groups. In particular the cohomology
sheaves of the torus torsor are constant on the abelian fibre.

Multiplication by $m$ prime to $p$ acts on $H^1$ by $m$.
On an abelian variety its pullback on $H^q$ is $m^q$.
On an $e$-torus duality and the degree $m^e$ give $m^{q-e}$
on $H_c^q$. These are calculations on the algebraic fibres,
so part~I permits complex comparison. For $u_j\equiv1\bmod p^a$
the two multipliers $u_j,u_j^2$ consequently give the identity
on every term of the Leray page.

There are at most $6d+1$ Leray terms in a degree and at most
$3d+1$ cone dimensions. All cones of a given dimension
contribute to a single direct sum. Thus $(S-1)^{6d+1}$
annihilates each piece of the cone filtration, and
\[
          (S-1)^C=0,\qquad C=(3d+1)(6d+1)
\]
on fibre cohomology. The same $j$ works on the whole block.
Proper base change gives the identity $(S-1)^C=0$ on the
higher direct image sheaf. Transport through integral comparison and
$\mathcal T$ now gives zero in every cohomological degree
on the pure base. Iterating the germ formula and using
$(t-1)^C=(-t)^C(t^{-1}-1)^C$ yields
\[
        (t_1^{A_j}t_2^{B_j}-1)^C v=0\qquad (j\gg_v0).
\]

To use the Levi constant term it remains to show that
$N_h$ acts trivially on $V$. An integral radical element
preserves the identity block at
each principal depth. For a finite representative make the
fan invariant under the finite group of translates by taking
a common refinement. The compensation in $N_h(\mathbf Q)$
fixes the pure datum and acts trivially by conjugation on
$N_h/Z_h$ and $Z_h$. It fixes the cones and acts by translations
on the successive torsors. The same fibre computation gives
a unipotent action. Its order divides that of a finite quotient
of the two integral radicals, hence is prime to $p$. For this
order $m$, the factor $(X^m-1)/(X-1)$ is a unit at $1$,
so the action is trivial. Every local radical element is
conjugate into the integral radical by a power of $t_1t_2$.
This proves that $V$ is inflated from the Levi.

\proofpart{boundary-limit}{IV. From the germ to the simultaneous spherical action}
The power $C$ is now fixed, but each germ may still require
a different $j$. We first pass from operators to scalars on
Koszul cohomology. Lemma~\ref{lem:two-primes} fixes their
valuations for large $j$. We then carry the resulting bound
through completion and identify the simultaneous action at
full level.

\stage{A scalar bound through the filtration}
On full $J_l$-invariants, evaluation at the identity of the
induction identifies the action with the unnormalized constant
term on Levi compact invariants. The two distinguished linear
factors supply a factor of $D_j(1)$ equal to
\[
                  u_j^{e_h}t_1^{A_j}t_2^{B_j}-1 .
\]
For each $a$, take $j$ sufficiently large that $u_j^{e_h}=1$
modulo $p^a$. Part~III shows that $D_j(1)^C$ kills any
prescribed finite list of vectors for all sufficiently large
$j$.

For an invariant in a subquotient of the induction lift
arbitrarily, average over $J_l(1)$ and sum over $J_l/J_l(1)$.
The average is integral because $J_l(1)$ has pro-order prime
to $p$. The sum is invariant and maps to $c$ times the given
vector. The preceding annihilation of these lifts shows that
$P_j=cD_j(1)^C$ kills any finite list in the invariant
subquotient for all large $j$.

We apply this observation one piece at a time. Let
$M_a=H^i(\mathcal T C_a)^{J_l}$ and intersect it with the
filtration of part~II, writing
\[
       M_a=F^0\supset F^1\supset\cdots\supset F^b=0.
\]
Each graded piece injects into the invariants of the
corresponding subquotient. For a cycle $x$ in $K_z(M_a)$
choose $j_1$ large enough for $P_{j_1}$ to kill the images
of its finitely many coordinates in the first piece. Then
choose $j_2$ for the new coordinates in the next piece.
For two pieces the calculation is
\[
 x\in K_z(F^0)\ \xmapsto{\ P_{j_1}\ }\ 
 P_{j_1}x\in K_z(F^1)\ \xmapsto{\ P_{j_2}\ }\ 0 .
\]
In general use $b$ indices, each chosen after the valuation
of $D_j(1)(z)$ has stabilized. The available bounds are
\[
 b\le 2(6d+1),\qquad C=(3d+1)(6d+1),\qquad
 H=v_p\big(D_j(1)(z)\big)\quad(j\gg0).
\]
The first counts the pieces, the second the exponent within
one piece, and $H$ is fixed by Lemma~\ref{lem:two-primes}.

On the Koszul complex, exterior multiplication by the
$i$-th basis vector contracts the operator $T_i-z_i$.
Thus the product killing $x$ acts on its cohomology class
by the scalar $\prod_\nu P_{j_\nu}(z)$. Before reduction
its valuation is
\[
   v_p\left(\prod_{\nu=1}^b P_{j_\nu}(z)\right)
                      = b\bigl(v_p(c)+CH\bigr).
\]
Putting $\gamma=v_p(c)$, we see that the single power $p^R$
with
\[
       R=\left\lceil 2(6d+1)\big(\gamma+CH\big)\right\rceil
\]
is a multiple of every such scalar. It kills the cohomology
of $K_z(M_a)$ for every $i,a$, even though the indices
were chosen anew for each cycle.

\stage{A uniform bound before completion}
At full spherical level invariants may fail to be exact
modulo $p^a$. We pass to the exact invariants at $J_l(1)$
and impose full level by one extra equation. Normalize the
volume of $J_l(1)$ to one. Write $E_i$ for the same spherical
functions in this normalization and $E_0$ for the characteristic
function of $J_l$. These commute, with
$E_0^2=cE_0$ and $E_0 E_i=cE_i$. Let $K_a$ be the integral
Koszul complex on $C_a^{J_l(1)}$ for
\[
                         E_0-c,\quad E_i-cz_i .
\]
Keep $\mathcal T$ for the calculation. In
$H^i(\mathcal T C_a)^{J_l(1)}$ the image of $E_0$ lies in
$M_a$. On the quotient by $M_a$ the first operator is $-c$,
so contraction gives annihilator $p^\gamma$. On $M_a$ the
first operator vanishes and the remaining differential is
the old Koszul differential multiplied by $c$.

To bound the cost of rescaling a differential $d_0$, suppose
$a_0$ kills its cohomology and $cd_0x=0$. Then $cx$ is a
$d_0$-cycle, so $a_0cx=d_0y$ for some $y$. It follows that
$a_0c^2x=(cd_0)y$. Thus $p^{R+2\gamma}$ suffices on the
submodule and the long exact sequence gives $p^{R+3\gamma}$
on the whole principal-level cohomology module with its Koszul
directions. Taking cohomology in $C_a$ first, the spectral
sequence has at most $s+2$ columns for the $s+1$ directions.
Consequently
\[
                    r=(s+2)(R+3\gamma)
\]
gives an exponent for $H^\bullet\mathcal T(K_a)$. Here
$\mathcal T$ commutes with the finite cones and principal
invariants. The same bound holds on locally constant families.

We can now remove $\mathcal T$ and complete. Since the
two maps of part~I compose to $p$, the annihilator $p^r$
for $H^\bullet\mathcal T(K_a)$ gives $p^{r+1}$ on
$H^\bullet K_a$. This costs one power of $p$
in all, independently of the number of almost comparisons.
The Milnor sequence is
\[
 0\longrightarrow\varprojlim\nolimits_a^1 H^{i-1}K_a
 \longrightarrow H^i(R\!\varprojlim\nolimits_a K_a)
 \longrightarrow\varprojlim\nolimits_a H^iK_a
 \longrightarrow0 .
\]
Both ends are killed by $p^{r+1}$ since they are a cokernel
and a kernel on the corresponding products. The middle is
therefore killed by $p^{2(r+1)}$. The bound depends on the
two fixed primes and their tests, independently of $a$,
the fan and the depth representing a class. This uniformity
is what gives acyclicity after inverting $p$.

Project now by $E_0/c$. On its image the first Koszul operator
is zero, so its cone splits into a complex and its shift.
In the other directions $c$ is a unit. It remains to identify
the resulting acyclic summand with the desired multicone at
full level, keeping all its operators on one complex.

\stage{Returning to full level with all the operators}
At each precision take $J_l(n)$-invariants at a fixed
$n\ge1$ before taking the derived inverse limit. By part~II
this computes the geometric complexes at depth $n$ up to
almost isomorphism. For the pullback $i$ from full level to
depth one and the trace $\operatorname{Tr}$ back, we need
\[
       \operatorname{Tr}\circ i=c,\qquad
       i\circ\operatorname{Tr}=E_0
\]
as maps of systems after applying $\mathcal T$.

We construct the trace first for the constant sheaf $A_a$
on the cover with pulled-back fans. Part~I gives both maps
on its finite direct image. Tensor them with $\mathcal O^+$
on the base, take derived sections and apply $\mathcal T$.
The resulting maps $i_A,\operatorname{Tr}_A$ satisfy
$\operatorname{Tr}_A\circ i_A=c$ and
$i_A\circ\operatorname{Tr}_A=E_0$.

The primitive comparison of part~I now gives isomorphisms
$\alpha_0,\alpha_1$ to the complexes with integral structure
coefficients at full level and at depth one. We use them in
the derived category of systems in $a$. Pullback is natural
and the comparison is equivariant at depth one. We can
therefore take
\[
         i=\alpha_1 i_A\alpha_0^{-1},\qquad
         \operatorname{Tr}=\alpha_0\operatorname{Tr}_A\alpha_1^{-1}.
\]
The two identities follow by cancellation. This constructs
the trace without dividing by $c$ at finite precision.
After derived inverse limit and inversion of $p$, part~I
removes $\mathcal T$ and $\operatorname{Tr}/c$ identifies
the image of $E_0/c$ with full level.

The trace identifies the summand. To identify the entire
multicone we must realize the other operators on it as
commuting chain maps. For this use the original modules on
the fixed flag open in the following model.
\[
 C(n)=\operatorname{Cone}\left(
     \prod_a C_a^{J_l(n)}
      \xrightarrow{\,1-\mathrm{shift}\,}
     \prod_a C_a^{J_l(n)}
                \right)[-1][1/p],
       \qquad C_{\rm sm}=\operatorname*{colim}_{n\ge1} C(n) .
\]
The shift uses reduction in $a$. The formula applies on
each extremally disconnected profinite test. A translate
takes one fixed depth to another independently of $a$ and
thus acts on $C_{\rm sm}$ by a chain map. In each term of
either product the depth transitions are inclusions. At
depth $n$ averaging over $J_l(1)/J_l(n)$ projects onto the
product at depth one even before inversion. This projection
commutes with the shift, giving
\[
 C_{\rm sm}^{J_l(1)}=C(1),\qquad
 C_{\rm sm}^{J_l}=(E_0/c)C(1) .
\]
On the second complex the spherical actions are $E_i/c$,
since each right $J_l$-coset contributes $c$ equal terms
in the volume convention above. Finite Koszul totalization
commutes with the product cone with the usual total complex
signs. We have thus identified all directions simultaneously.

For the geometric comparison, pull back from each fixed
positive depth into the smooth colimit at precision $a$.
The images are invariant at that depth. The trace argument
in part~II gives almost quasi-isomorphisms of diagrams,
including conjugate levels. The natural comparison of part~I
relates the diagrams to analytic sections. Form the product
cone at each depth, invert $p$ and only then take the smooth
union. The two maps for $\mathcal T$ give quasi-isomorphisms
after this passage. On the smooth rational union $J_l$-invariants
are exact by averaging. Hence the comparison holds for the
complexes with all their commuting sums. This order keeps
the smooth union outside the derived inverse limit. It proves
the assertion on every quasi-compact flag open and therefore
on the flag variety.
\end{proof}

\subsection{Derived sections and continuous families}\label{subsec:section-models}
Proposition~\ref{prop:open-boundary} compares complexes on
flag opens. In passing to a cell we face two questions.
Can we keep the pullbacks, group actions and Lie contractions
on the same cochains? And when a summand of cohomology is
finite-dimensional on points, what are its continuous
families? The next two lemmas answer these questions.
We will also use the first construction for the commuting
Lie differentials of \S\ref{sec:wall}.
\begin{lemma}[Compatible models for derived sections]\label{lem:cover-resolution}
\resultbookmark{3}{Lemma}{Compatible models for derived sections}
Let $F^\bullet$ be a bounded-below complex of presheaves
on the quasi-compact opens of a spectral space, valued in
modules or solid modules as above. Normalize at
the empty open as below. The derived sections of its
sheafification have a simultaneous model using finite
limits, filtered colimits and bounded-below totalization.
It is functorial for spectral maps equipped with compatible
pullbacks on the presheaves.

Suppose in addition that quasi-compact opens have open
stabilizers. Compatible distribution actions of these
stabilizers and Cartan contractions on the original terms
then pass to this model.
\end{lemma}
\begin{proof}
First normalize the empty open. Set
$F^\bullet(\varnothing)=0$ throughout the diagram, leaving
nonempty opens unchanged. The natural map to this
normalized presheaf induces an isomorphism of sheafifications
since a sheaf of modules vanishes on the empty open.
A pullback with empty inverse image is zero and every
further inverse image is still empty. Thus the replacement
respects composition, actions and contraction identities.

To see what the empty open can contribute, take the
discrete two-point space and the presheaf equal to $E$ in degree
zero on the empty open and zero elsewhere. Its sheafification
vanishes. Without normalization, the formula below for the
finest cover gives $[E\to E^2]$ with diagonal differential
up to sign. At the empty open the augmentation is an
isomorphism, and at a singleton it maps zero quasi-isomorphically
to $[E\to E]$. Further innermost augmentations would thus
preserve the spurious first cohomology on the two-point space.

\stage{Compatible choices under refinement}
Use finite covers by quasi-compact opens containing the empty
open and closed under intersections. Require each refining
cover to be closed also under intersection with every old
member. This rule is transitive. If a third-cover member $W$
lies in a second-cover member $V$ and $U$ belongs to the
first, then $V\cap U$ belongs to the second and
$W\cap U=W\cap(V\cap U)$ to the third. Pairwise intersections
of members from two covers give a common refinement.

Send each new member to its smallest old container, the
intersection of all such containers. Let $V$ now be the
smallest intermediate member containing $W$. For any old
$U$ containing $W$, the intermediate member $V\cap U$ also
contains $W$. Minimality gives $V\subset U$. Thus $V$ and
$W$ have the same old containers and the maps compose
strictly.

For a spectral $f:X'\to X$ take for $W$ the intersection
of the old $U$ with $W\subset f^{-1}U$. Its inverse image
still contains $W$. In a composite $X''\to X'\to X$, use
closure of the intermediate cover under intersection with
$f^{-1}U$ in the preceding argument. This gives the same
composition law even when different old members have the
same inverse image.

This rule lets us iterate the construction. For a
quasi-compact open $V$ put
\[
 TF(V)=\operatorname*{colim}_{\mathcal U}
  \operatorname{Tot}
   \left(\prod_{U_0\supsetneq\cdots\supsetneq U_j\text{ in }\mathcal U}
                                             F(U_j)\right)_{j\ge0}
\]
using alternating deletions and restriction for the last
deletion. A chain with a repetition contributes zero under
normalized pullback. The composition law gives actual chain
maps. With the augmentation $\eta:1\to T$ set
\[
 T^\infty F=\operatorname*{colim}_{r}
 \bigl(T^r F\xrightarrow{T^r\eta_F}T^{r+1}F\bigr).
\]
Thus at each transition the new cover is inserted innermost.

\stage{Computing derived sections}
Suppose first that the presheaves of cohomology of $F$
sheafify to zero. Filter $T^r F$ by total cover degree and
compute cohomology in $F$ first. On a compact projective
test a first-page class is represented on finitely many
chains. Empty final opens contribute zero. For each nonempty
final open choose a finite cover killing the class there,
by local vanishing and quasi-compactness. Inserting covers
innermost allows these choices separately. Thus the transition
is zero on this page and hence on the associated graded of
cohomology.

If $F$ starts in degree $a$, the possible cover degrees in
total degree $n$ range from $0$ to $n-a$, independently of
$r$. Each transition increases the filtration by at least
one, so every class dies in finitely many steps. Applied to
a cone, this proves that $T^\infty$ inverts quasi-isomorphisms
after sheafification.

It remains to compute $T^\infty$ on injectives. For an
injective sheaf the augmentation on an open is a
quasi-isomorphism already for a single cover. Test against
a compact projective extended by zero from the final opens
of the chains. At a point the augmented resolution is the
augmented chain complex of the poset of members containing
the point. Their intersection is its minimum, giving a
contraction. Applying Hom into the injective proves the
claim.

Map $F$ to an injective resolution of its sheafification.
The vanishing argument applies to the cone. On the resolution
the preceding calculation works degree by degree and the
lower bound permits totalization. This gives derived sections.
For diagrams the exact left adjoint to evaluation, given
by sums of inverse images, ensures that evaluation preserves
injectives. The finite-cover spectral sequence also permits
resolutions by sheaves acyclic on the basis.

\stage{Stabilizers and contractions}
For a compact group preserving the given open, each cover
member has finite orbit by the open-stabilizer hypothesis.
Refine all translates together by intersections, close under
intersections and include the empty set. This gives cofinal
stable covers. For iterated covers use the same construction
on the final opens with the chain stabilizers. Orbits of
chains give finite inductions from open stabilizers, with
distribution action defined by
$D(J)=\bigoplus_{J/J'}\delta_gD(J')$ for $J'$ open.
For changes of fan intersect the stabilizers, transport and
pass to common refinements. The construction respects both
restriction and pullback and works for smooth actions too.
A contraction on the original terms acquires the sign of
the total cover degree, preserving its identities with the
differentials after totalization.
\end{proof}

The second question arises after a finite-slope calculation
on points. The difficulty is that a family of boundaries
may admit pointwise lifts at successively higher Banach
levels. We need one level for the entire family.

\begin{lemma}[Finite-dimensional summands of solid cokernels]\label{lem:solid-summand}
\resultbookmark{3}{Lemma}{Finite-dimensional summands of solid cokernels}
Suppose $B_m,Z_m$ are sequences of separable Banach $E$-spaces
with compatible continuous maps $d_m:B_m\to Z_m$, and put
\[
 H=\operatorname{coker}\left(\operatorname*{colim}_m B_m
                     \xrightarrow{\,d\,}\operatorname*{colim}_m Z_m\right)
\]
in solid modules. If $H_0$ is a solid summand with
$\dim_E H_0(*)=b<\infty$, it is the usual finite-dimensional
space $E^b$.
\end{lemma}
\begin{proof}
Lift a basis of $H_0(*)$ to $v_i\in Z_n$ at one large $n$.
A continuous family in $E^b$ mapping to zero has every
point value zero, so $E^b\to H_0$ is injective. We prove
surjectivity on maps from free solid modules on extremally
disconnected profinite sets. Write such a test module as
$(\prod_I\mathcal O_E)[1/p]$ with its product lattice by
\cite[\S3]{RJRC}. Compact projectivity lifts a map into
$H_0$ through $H$ to $Z_n$, increasing $n$ if necessary.

On the product lattice the lift depends on countably many
coordinates. For each ball in a countable basis at zero,
continuity gives a finite set of coordinates controlling
membership in that ball. Take the union of these sets.
Denote the resulting compact metrizable product by $D$
and the restricted map by $z$.

For each point $x\in D$ there are coefficients $c_i$ and a
level $m\ge n$ at which $z(x)$ differs from $\sum_i c_i v_i$
by a boundary. To make $m$ independent of $x$, consider the
closed additive subgroups
\[
 \{(x,c,y)\in D\times E^b\times B_m:
              z(x)_m-\textstyle\sum c_i v_{i,m}=d_m y\}
\]
of $D\times E^b\times B_m$, where the subscript denotes
transition to level $m$. They are Polish and their projections
to $D$ cover $D$. By Baire one projection $f$ has nonmeagre
image. For any open subgroup $U$ of its source, countably
many translates of $U$ cover the source. Thus
$\overline{f(U)}$ has nonempty interior and is an open
subgroup of $D$.

We can now lift continuous maps from a profinite set to
$\overline{\operatorname{im} f}$. Take a decreasing open
subgroup basis beginning with the entire source. At each
step partition the profinite set into finitely many clopens
and lift the error modulo the closure of the next image by
elements of the current subgroup. The corrections converge
uniformly by completeness. Since the closure of the full
image is open, for sufficiently large $s$ this applies to
$x\mapsto p^s x$ on $D$.

Divide the lifted coordinates $c,y$ by $p^s$. The coefficients
$c$ are continuous and $\mathcal O_E$-linear by uniqueness
on points. Pull this identity of continuous families at the
single level $m$ back to the original product lattice.
The choice of $y$ needs only continuity. Restrict the
identity to the original profinite set of generators.
The free solid module property gives maps to $E^b$ and
$B_m$ satisfying the indicated identity in $Z_m$. Passage
to the cokernel gives the required factorization through
$E^b$.
\end{proof}

\Needspace{15\baselineskip}
\subsection{Concentration on a Bruhat cell}\label{subsec:cell-concentration}
For a Bruhat cell $w$, let $\ell(w)$ be the sum of the
local lengths. We use the functors $\mathrm{HC}_{w,\lambda}$,
$\mathrm{HC}_{\mathrm{cusp},w,\lambda}$ and the germ functor
$\mathrm{HCS}$ of \cite[\S\S3.4,4.6]{BCGP25}. Throughout,
the operation on a cell is extension by zero. Tensoring with
the structure sheaf of the reduced cell would discard the
normal germs.
\begin{lemma}[Concentration on a cell]\label{lem:cell-boundary}
\resultbookmark{3}{Lemma}{Concentration on a cell}
For the integral-orbit Levi Verma modules, their finite-length
subquotients and outer twists used here, at the prescribed
compact type, nonzero translation parameters and spherical system,
the cuspidal and full cell complexes agree and have cohomology
only in degree $\ell(w)$. This is compatible with the individual
away operators and the torus translations preserving the cell.
\end{lemma}

\begin{proof}
The two endpoints have complementary cohomological bounds.
\[
 \begin{array}{ccc}
  \mathrm{HC}_{\mathrm{cusp},w,\lambda}&\longrightarrow&
       \mathrm{HC}_{w,\lambda}\\
  \text{degrees }\le\ell(w)&&\text{degrees }\ge\ell(w).
 \end{array}
\]
To apply both bounds we must show that the arrow is an
isomorphism on the prescribed system. The argument has
four steps.
\begin{center}\small
\begin{tabular}{@{}lp{.67\linewidth}r@{}}
\toprule
& Calculation & Page\\\midrule
I & Pass the comparison on flag opens to degree-zero
coefficient sheaves. & \pageref{proof:cell-coefficients}\\[3pt]
II & Restrict to the cell and keep the spherical operators
and translations on the same cochains. & \pageref{proof:cell-restriction}\\[3pt]
III & Select the translation parameters at $p$ and prove
finiteness on points. & \pageref{proof:cell-localization}\\[3pt]
IV & Recover continuous families and remove the spherical
cones on the prescribed primary summand. & \pageref{proof:cell-solid}\\
\bottomrule
\end{tabular}
\end{center}

\proofpart{cell-coefficients}{I. The comparison with coefficients}
We start with the descent assertions and the vanishing
of the multicone in Proposition~\ref{prop:open-boundary}.
We carry them first to analytic coefficients, then to
equivariant sections and finally to the degree-zero
coefficient functors.

Locally the coefficient is a filtered union of orthonormalizable
Banach levels or direct summands of them. In a free chart a
level amounts to tensoring with $c_0(I,\mathbf Q_p)$. This
is flat for solid tensor, which on Banach spaces agrees with
completed tensor \cite[Lemmas~3.13, 3.21]{RJRC}.

Here is the projection formula on quasi-compact opens. The
tensor operation is exact and preserves the finite equalizers
that impose the sheaf condition on this basis. On an injective
resolution it preserves surjectivity of restrictions on the
basis. Such sheaves are acyclic there by the finite-cover
flasque argument. Lift one piece at a time, extending a
difference on the overlap, and then use dimension shifting.
For solid sheaves test this on extremally disconnected
profinite sets. Their free solid modules are compact
projective generators \cite[Cor.~6.1]{Cond}. Evaluation
carries injectives to flasque sheaves by testing inclusions
of extensions by zero from the two opens. It also commutes
with stalks, sheafification and filtered unions. Thus the
projection formula is natural on the entire level diagram.

\stage{Sections before group cohomology}
We need to know which derived functor to apply to these
sections. Fix a Banach level and a small compact open $J_0$
preserving the chart and acting on the coefficient. Let $A$ be a
quasi-compact open upstairs preserved by an open subgroup
$N\subset J_0$. The functor of sections on $A$ with their
$N$-action has left adjoint
\[
      R\longmapsto L_A(R)
       =\bigoplus_{g\in J_0/N} j_{gA,!}\underline{{}^g R}
\]
for a solid $N$-representation $R$. Here $j_{gA}$ is the open
inclusion and the translates carry the induced action as
in the proof of \cite[Lem.~3.2.10]{BCGP25}. The formula
is exact on stalks. Thus for an equivariant injective
$\mathcal J$, the module $\mathcal J(A)$ is injective as
an $N$-module.

We need a second consequence. For $A'\subset A$ preserved
by $N$, the map $L_{A'}(R)\to L_A(R)$ is injective. Test
against $\mathcal J$ with $R$ first free over the solid group
algebra on a compact projective test module and then equal
to the test module with trivial action. The first choice
gives surjectivity of restriction on sections, the second
on invariant sections. Restricting injectives to smaller
open groups is valid because induction is an exact finite
sum of translates.

On a finite cover with its intersections we can take one
common $N$. The filtered colimit of invariant sections as
$N$ shrinks therefore satisfies the sheaf condition on the
basis and still has surjective restrictions. The two
surjectivities allow the same equivariant resolution to
compute underlying derived sections and, after invariants,
sections of the derived functor in \cite[\S4.5.1]{BCGP25}.
For the pulled-back coefficient $\mathcal G$ at this Banach
level the latter sections on $A$ are precisely
\[
  \operatorname*{colim}_{N}
        R\Gamma\big(N,R\Gamma(A,\mathcal G)\big).
\]
The inner functor is computed by $\mathcal J(A)$ termwise.
Its injectivity as an $N$-module then computes the outer
one. This construction is natural for restrictions and
level maps.

Forgetting the compact action detects zero, so the
comparisons on opens hold equivariantly. Apply derived
invariants and then pass to the filtered colimit over smaller
groups and larger Banach levels, as in
\cite[Thm.~4.5.4, around (4.5.6)]{BCGP25}. Each finite
diagram admits common choices, which may change from one
Banach level to another. We obtain both comparisons for
$\mathrm{VB}$ and $\mathrm{VB}_{\rm cusp}$ before taking
degree-zero sheaves.

\stage{Recovering the degree-zero sheaf}
A comparison of complexes need not survive passage to a
single cohomology sheaf. Here all the higher sheaves are
themselves degree-zero sheaves for other coefficients.
For the Siegel radical bundle $\mathfrak u_P^0$ close the
collection of coefficients under finite iterations of
$\mathcal F\mapsto\mathcal F\otimes
\bigwedge^i(\mathfrak u_P^0)^\vee$. In the Levi
trivialization the radical acts trivially on $\mathcal F$
and, being abelian, also on its dual Lie algebra. The Lie
differential vanishes and
\[
  H^i(\mathfrak u_P^0,\mathcal F)
    =\mathcal F\otimes\bigwedge^i(\mathfrak u_P^0)^\vee .
\]
The extra factors are finite locally free. This keeps all
the coefficients in the required LB category and in the
scope of the comparison on opens. By
\cite[Thm.~4.5.4(3),(6)]{BCGP25} applying the degree-zero
functors to these coefficients gives the higher sheaves of
$\mathrm{VB}$ and $\mathrm{VB}_{\rm cusp}$.

We check this identification for both arrows of an away
correspondence, for Verma coefficients and their tensor
products with these exterior powers. We will reach the
finite-length cases on cells by resolutions. In the interior
the tower maps at a common finite $p$-level are \'etale or
the identity. A toric chart for the target in the proof of
\cite[Thm.~4.5.4]{BCGP25} pulls back locally to one for
the source with the same Kummer coordinates and the same
group $\Gamma$ as in (4.5.6) there. The pullback acts on
coefficients in group cochains, induces a map on locally
analytic vectors and intertwines their derivatives. The
period map gives the same identification with the radical,
so the exterior factors in (4.5.11) pull back by the identity
on the flag chart. This proves compatibility in the interior,
where the map from cuspidal to full coefficients is the
identity.

For equality everywhere it suffices to check that the target
cohomology sheaf has no sections supported on the boundary.
Use the description by $\mathrm{VB}^0$ before invariants
and trivialize the finite factors. Shrinking the radii in
the Verma dual power series preserves each coefficient.
If a section from a Banach level vanishes on the interior
in the colimit, every coefficient vanishes there. It is a
function or belongs to the boundary ideal. Every nonempty
basic open descends to a finite-level open meeting the
interior, and interior points lift up the tower. Density
and reducedness therefore give zero. The argument applies
on compact projective tests since continuous families at
one Banach level are determined by their values. In this
way the cohomology sheaf comparisons work for all fan
refinements without a common toric chart.

Take the Postnikov filtration of the arrow diagram before
direct image and finite cones. By the compatibility just
proved, its $i$-th piece gives the degree-zero comparisons
for the enlarged collection shifted by $[-i]$. On the
unshifted cones we have the uniform lower bound $-s-1$.
Suppose simultaneously that all their degrees below $n$
vanish. For $i>0$ the shifted pieces contribute to degrees
$n-1,n$ only through $n-1-i,n-i$, both below $n$. The
filtration sequences identify degree $n$ of the unshifted
comparison cone with that of the total cone, which vanishes.
Induction from $n=-s-1$ proves the degree-zero comparison.

\proofpart{cell-restriction}{II. Restriction and translation on a cell}
To restrict the comparison we must retain the normal germs
and check that extension by zero commutes with the direct
image in question. In split coordinates let $P_w=w^{-1}Pw$ be the Siegel
parabolic and write its opposite radical as the direct
product $N=N_-N_+$, $N_+=N\cap B_{\rm Bor}$. The cell in
the chart $wN$ is $wN_+$. For stabilizer fibre
$V=\operatorname{colim}V_r$ use the local coefficient
$\operatorname{colim}_r(\mathcal O\widehat\otimes V_r)$.
The $P_w$-factor of $ng=p(n,g)n'$ acts through its Levi.

In the section $(n_-,n_+)$ of the germ group times the
Borel, the extra stabilizer is $(b^{-1},b)$ with
$b=n_+(n'_+)^{-1}$ in the positive germ. Both the right
character and the left unipotent radical act trivially on
this factor \cite[3.3.10--14, 3.4.12--18]{BCGP25}. This
identifies the restriction with the infinitesimal coefficient
$\mathrm{HCS}$. On a bounded chart at a fixed level shrink
the normal tube, then the group disc, until all factorizations
are defined. The inverse image of $\mathrm{VB}^0$ and the
germ construction now have the same indices, namely a Banach
level, a quasi-compact neighbourhood and a small stabilizing
group. Finite relations have common refinements. Shrinking
the normal tube and shrinking the group are independently
cofinal.

For the assertion about direct image, let $Y_{(y)}$ be
the intersection of the quasi-compact open
neighbourhoods of $y$, equivalently its generalizations.
For a spectral map $f$ we have
\[
 (R^a f_*\mathcal G)_y=
     H^a\big(f^{-1}Y_{(y)},\mathcal G|_{f^{-1}Y_{(y)}}\big)
\]
by \cite[Tags 01FE, 0A3E]{Stacks}, also on compact projective
tests. The description of inverse images of quasi-compact
opens in part~I of Proposition~\ref{prop:open-boundary}
makes the period map spectral.

The zero locus of an analytic function $a$ is stable under
specialization and generalization. Locally it is the
intersection of the rational domains $|a|\le|p|^n$ for
$n\ge1$. Even at higher rank, continuity of the valuation
gives $|p|^n<|a|$ eventually for $|a|>0$. The cell is given
by such equalities and their complements. Thus $Y_{(y)}$
is contained in the cell when $y$ is in it, and disjoint
otherwise. In the first case the stalk formula computes
both sides of base change on the same inverse image. In
the second the direct image of the extension by zero has
zero stalk. For a locally closed cell first work in an
open where it is closed and then extend by zero. This gives
the comparisons on cell coefficients. All pullbacks use
the natural map of boundary ideals and the diagrams include
all translates of the fan and the flag open at $p$.

\stage{The action as the fan varies}
As in \cite[\S4.2]{BCGP25} form each perfectoid tower with
a fixed fan. A rational translation at $p$ can take that
fan to another one. Include the translated towers and take
the filtered colimit $C_\infty$ of the section models
$C_\lambda$ over refinements. Use left actions on sections,
with $g\lambda$ denoting the receiving index for $g$. Let
$J$ be the rational group preserving the coefficient diagram,
for example the common Borel for a product of cells.

Choose a compact open $J_\lambda$ fixing the stage. For
locally analytic distributions, or smooth distributions in
the smooth calculation, use the decomposition
$D(J)=\bigoplus_{gJ_\lambda}\delta_gD(J_\lambda)$. On each
summand define
\[
 \begin{aligned}
 \delta_g D(J_\lambda)\otimes C_\lambda&\longrightarrow C_\infty,\\
                  \delta_g\nu\otimes v&\longmapsto
                    [g_*(\nu v)],
 \end{aligned}
\]
where $g_*$ takes sections to $C_{g\lambda}$. The compact
distribution action makes this independent of a right change
of $g$ by $J_\lambda$. To compare stages decompose into
cosets of the intersection of their compact subgroups.
Lemma~\ref{lem:cover-resolution} gives equivariant restrictions
there. The maps agree after pullback and give a solid action
map $D(J)\otimes C_\infty\to C_\infty$.

For associativity decompose the first distribution acting on
$v$ into terms $\delta_h\nu$ with $\nu\in D(J_\lambda)$.
At $h\lambda$ decompose the next using $hJ_\lambda h^{-1}$.
For $\mu$ in that distribution algebra we need
\[
        (\delta_g\mu)(\delta_h\nu)
           =\delta_{gh}(\delta_{h^{-1}}\mu\delta_h)\nu .
\]
Transport of the stabilizer action gives the identity on
the section models. This checks multiplication on full coset
summands, including positive-order distributions. Refinement
also respects away pullbacks. At finitely many away primes
take the smooth union and return by compact averaging. The
translations at $p$ and the away sums thus commute on the
same model.

For the original cell terms the two separate refinement
comparisons identify the cohomology of the colimit with
the fixed-fan calculation. For an intermediate cone or
kernel we may take its diagram directly. Exactness of
filtered colimits suffices, without first having to prove
fan independence for that intermediate object.

\proofpart{cell-localization}{III. Selecting translation parameters}
The translations now commute with the spherical comparison.
We must match their normalization and their primary summands
with those of the window in \S\ref{sec:window}.

\stage{The compact subgroup and positive translations}
The trace pairing of part~I of Proposition~\ref{prop:open-boundary}
gives Hodge type for the common-multiplier group. It is
quasi-split at $p$, since over a splitting field one checks
that the triangular group over $k$ with common multiplier
is a rational Borel. We may therefore use \cite[\S4.1]{BCGP25}
also when $k/\mathbf Q_p$ is ramified.

Let $K_U$ be the compact subgroup of the Borel unipotent
radical given by integral $\mathcal O_k$-root coordinates.
Each positive translation satisfies $tK_Ut^{-1}\subseteq K_U$.
Remove the outer twist, take $K_U$-invariants and specify the
compact torus type. For a positive coset sum of value $a$
the normalized average has value $a/[K_U:tK_Ut^{-1}]$.

The finite-slope comparison is independent of the choice
of $K_U$ by \cite[\S4.6.54, Lemmas~4.6.55--57]{BCGP25}.
For two choices pass to their intersection. Given
$K'_U\subset K_U$ take $t$ strictly positive with
$tK_Ut^{-1}\subset K'_U$. To reverse the normalized trace
from $K'_U$ to $K_U$, apply $t$ and then average to $K'_U$.
Transitivity of averages makes the two composites the
respective normalized $t$-operators, invertible at finite
slope. This compares the unipotent subgroups alone. In the
notation of \cite[\S3.5.1, Rem.~3.5.4]{BP} we need no
identification of $K_{p,1,0}$ with the Iwahori over $k$.

To determine which positive translations suffice, write
$t=(x,y,\nu/y,\nu/x)$ with $\nu\in\mathbf Q_p^\times$ and
put $e_k=v_\varpi(p)$, $b=v_\varpi(y)$, $m=v_\varpi(x/y)$
and $n=v_\varpi(\nu/x^2)$. Modulo $T^b(\mathbf Z_p)$ the
positive monoid of \cite[\S1.8.5]{BCGP25} is specified by
\[
  m,n\ge 0,\qquad e_k\mid 2b+2m+n.
\]
The two inequalities evaluate the simple roots. The
divisibility allows $\nu=p^{(2b+2m+n)/e_k}$ with
$y=\varpi^b$ and $x=\varpi^{b+m}$. Put $g=\gcd(2,e_k)$
and take $2a\equiv-g\bmod e_k$. The congruence first forces
$g\mid n$ and then determines $b$ modulo $e_k/g$. Thus
\[
  n=gj,\qquad b=-m+aj+(e_k/g)r,\qquad
  (r,m,j)\in\mathbf Z\times\mathbf N^2
\]
parametrizes the monoid uniquely, giving one invertible and
two positive directions even for even ramification index.

\stage{Localization on finite cones}
For a term $M$ before the slope cut choose generators
modulo the compact torus and include a strictly positive
element. Write $\zeta=(\zeta_j)$ for the prescribed nonzero
values in the normalization above and put $h_j=U_j-\zeta_j$.
We use $K_z$ for the spherical conditions away from $p$.
For the translation conditions at $p$ set
\[
  \mathscr L_\zeta M=\operatorname*{colim}_{\mathbf r}
       \bigotimes_j [1\xrightarrow{h_j^{r_j}}1]M
\]
in degrees $0,1$ per factor, with transitions $(1,h_j)$.
For a single $h$ the degree-zero kernels of $h^r$ grow by
inclusion. The degree-one cokernels map by multiplication
by $h$. Thus a nilpotent part survives entirely in degree
zero and disappears in degree one, whereas an invertible
part gives an acyclic cone at each exponent.

We show that each finite multicone is unchanged by the
finite-slope functor of \cite[\S4.6.50]{BCGP25}. Contraction
gives a homotopy for $h_j^{r_j}$. On cohomology the ideal
generated by the $h_j$ therefore vanishes to power
$1+\sum_j(r_j-1)$. Filter by this ideal. Each graded piece
has a single scalar character $\chi$, with the compact type
fixed and all translation values nonzero. Inversion of the
translations is a filtered colimit of isomorphisms on that
piece. The analytic part of localization still has to be
checked, as explained in \cite[Rem.~4.6.51]{BCGP25}.

For this last step work over a finite extension $E$ containing
the generator values and splitting the finite torsion. Write
the compact
torus as $\Delta\times\mathbf Z_p^u$ with $\Delta$ finite
and the translation lattice as $\mathbf Z^r$. Project by
averaging to the character of $\Delta$, allowed over $E$
even when $p\mid|\Delta|$. The solid group algebra here is
\[
 R_T=\mathcal O_E[[X_1,\ldots,X_u]][1/p]
                         [U_1^{\pm1},\ldots,U_r^{\pm1}],
\]
with compact generators $1+X_i$ by
\cite[Def.~4.1, Rem.~4.3]{RJRC}. Write $a_i=\chi(1+X_i)-1$
and $b_j=\chi(U_j)$. We have $|a_i|<1$, $b_j\ne0$. A free
resolution of $E_\chi$ is the Koszul complex for
\[
                X_i-a_i,\qquad U_j-b_j.
\]
For the compact variables translate by $a_i$ in the power
series lattice and divide a series of zero constant term
by $X_i$. For Laurent polynomials first clear negative powers.
These one-variable sequences split over $E$ by constant
sections and continuous division on kernels.

Exhaust by closed polydiscs times closed annuli. All
sufficiently large members contain our point in their
interiors. On each of them the same Koszul complex resolves
the residue field by convergent division. On an annulus
take the difference quotient at $b_j$ for the positive
series in $U_j$ and the negative series in $U_j^{-1}$
separately.

We need this argument for an arbitrary solid multiplicity
space $V$ over $E$. Let $N$ be a complex on one of these
large affinoids. Tensor--Hom adjunction for $E_\chi$ computes
derived maps from $V$ with action through $\chi$ to $N$
as derived $E$-linear maps from $V$ to the dual Koszul
complex on $N$. The calculation over $R_T$ and on the affinoid
gives identical matrices. The affinoid derived category is
full on complete objects in the derived category of underlying
modules, and a solid $E$-space at the point is complete by
restriction along evaluation. Thus pullback gives $V$ at the
point with identity restriction maps on this tail. The
derived limit is $V$ again.

Use exact triangles first for the ideal filtration, then
for cohomological truncations. Boundedness follows from
\cite[Thm.~4.6.49]{BCGP25} and the finite number of directions.
This proves that the localization unit is an isomorphism on
each fixed multicone. We can use naturality of this unit
before taking the colimit over exponents, avoiding a
commutation assertion for localization and arbitrary
filtered colimits.

\stage{Returning to the translations of the window}
Write $t_j(p)$ for $t_j$ with $p$ in place of $\varpi$.
For the coordinates $b,m,n$ above,
\[
  t^{e_k}\equiv (p I_4)^b\,t_1(p)^n t_2(p)^m
                \pmod{T^b(\mathbf Z_p)},
\]
since the right side has valuations $e_k(b+m),e_k b$ on
$x,y$ and $e_k(2b+2m+n)$ on the multiplier. These two
positive directions and the central one control powers of
all translations. On the full group $t_j(p)$ and $t_j^{e_k}$
differ by a compact torus element. Keep all clusters above
each power coordinate. The polynomial $X^{e_k}-a$ for
$a\ne0$ is separable in characteristic zero even when
$p\mid e_k$. After the identifications of
Lemma~\ref{lem:central-tower} split by compact type and the
original translations with their entire primary parts.

For a rational Levi Verma module of highest weight $\nu$
use the outer parameter $\lambda'=\nu-w^{-1}w_{0,M}\rho-\rho$.
By \cite[Thm.~4.6.61]{BCGP25} the finite-slope cohomology
for both endpoints agrees as torus modules with the theory
of \cite[\S\S5.1, 6.4.10]{BP}. The integral change
$\lambda-\lambda'$ in the outer parameter tensors by the
corresponding character by \cite[Prop.~3.4.18]{BCGP25}.

It suffices to take a retract. Smooth averaging after
untwisting splits off the compact type before localization.
The inclusion and retraction commute with translations,
so the splitting persists under the finite-slope functor.
On the retract the compact torus acts by the given scalars,
allowing use of the corresponding compact type on points
in Theorem~4.6.61. This keeps an infinite sum over types
out of the derived limit. The comparison on finite multicones
also commutes with transition in the exponents by naturality
of the unit.

On vector-space points cut the strictly positive compact
operator beyond the prescribed slope and split the finite
part by coprime factors. On the other windows the difference
from the chosen value has a unique inverse. These inverses
are compatible and act also on the product. For a power
coordinate take all roots over the specified value. It
follows that each finite multicone has finite-dimensional
cohomology on points.

\proofpart{cell-solid}{IV. The solid realization and the degree bound}
We can now apply Lemma~\ref{lem:solid-summand} to pass from
points to continuous families. We verify its hypotheses on
the geometric side and split off the rational cohomology
there. We work with the finite multicones
\emph{before} localization because they admit a presentation
by separable Banach spaces. The products after localization
need not admit one.

\stage{The Banach spaces and their maps}
Apply Lemma~\ref{lem:cover-resolution} with extension by zero
before taking cochains. In a fixed degree we have countable
cofinal choices of covers, refinements, group depths, rational
fans and radii. For rational domains in separable Tate
algebras perturb the defining tuple in a countable dense
subalgebra by less than a common lower bound for the tuple.
Separability of the affinoid algebras follows from finite-level
density and separability of $\mathbf C_p$.

In $wN$ coordinates we may interleave the Verma dual levels
cofinally with Tate function spaces. Shrinking the radius
multiplies bounded PBW coefficients by $\rho^{|\nu|}$ for
$\rho<1$, with any factorial losses absorbed by further
shrinking. These levels are separable. Finite matching
conditions, the boundary ideal and invariance under a fixed
small stabilizer are closed kernels. On a quasi-compact $V$,
extension by zero from an open $U$ is computed using finite
covers $V=A\cup B$, $A\subset U$, with the section on
$A$ vanishing on $A\cap B$. Start by choosing finitely many
zero neighbourhoods of $V\setminus U$. This works on compact
projective tests too. For closed restriction take the limit
over neighbourhoods.

We also need bounded representatives for the maps between
these spaces. For fixed Borel translations factor $n_+b=b_0 n'_+$ on
the cell in root coordinates. The Levi Borel term has fixed
diagonal and bounded unipotent coordinates on a bounded chart.
In each rank-one Levi, triangular factorization gives
$x\mapsto Ax/(1+Cx)$ with a scalar times a power of $1+Cx$
as weight factor. Shrink the radius and normal tube to
obtain bounded maps on whole Banach levels for any finite
family.

After removal of the outer twist a sufficiently small
compact subgroup acts trivially on the invariant levels,
by intersecting the stabilizers with the Borel
\cite[4.6.5, 4.5.18]{BCGP25}. Compact averages are then
finite sums. Composition, coset subdivision and the coefficient
cocycle hold on common refinements. At each level take
$Z_m$ to be the closed kernel of the outgoing differential
and $B_m$ the term in the preceding degree. Exactness of
filtered colimits gives the cokernel presentation of
Lemma~\ref{lem:solid-summand}.

\stage{The rational summand}
Up to the central twist, before localization the geometric
cones come from the rational ones by flat solid extension
to $\mathbf C_p$ by \cite[4.6.7, 4.6.46]{BCGP25}. For rational
cohomology $H_E$ use
\[
   H_E\longrightarrow H_E\otimes_{E,\mathrm{solid}}\mathbf C_p
                  \longrightarrow H_E,
\]
where the second map comes from a continuous $E$-linear
functional on $\mathbf C_p$ sending $1$ to $1$. Hahn--Banach
applies since $E$ is complete and discretely valued. The
composite is the identity. Thus $H_E$ is a solid summand,
and part~III gives finite dimension over $E$ for $H_E(*)$.
Lemma~\ref{lem:solid-summand} identifies $H_E$ with the usual
finite-dimensional space. Scalar extension gives the geometric
assertion. The functional only splits the underlying spaces.
All actions use natural base change, so we need no equivariance
of the functional.

Other outer twists shift parameters. For the indicated
subquotients use \cite[Thm.~4.5.16]{BCGP25} and the finite
resolutions obtained by tensoring rank-one Levi Verma
resolutions. In the colimit defining $\mathscr L_\zeta$ the
invertible parts disappear and the joint primary part
survives only in degree zero per direction. The decomposition
persists in extensions. If an endomorphism is invertible on
one piece and its $a$-th power vanishes on the other, the
kernel and image of that power split the extension. The
resulting finite-dimensional colimit of the usual finite
spaces again has its usual solid realization.

\stage{Removing the spherical cones}
Let $D_w$ be the cone of the arrow from the cuspidal to the
full cell complex at the start of the proof. Parts~I and~II
give $K_z D_w=0$. The translation functor $\mathscr L_\zeta$
commutes with these finite spherical Koszul cones, so
$K_z(\mathscr L_\zeta D_w)=0$. On the prescribed finite spherical
primary part all the differences from the specified values
are nilpotent on cohomology. An acyclic cone of such a
difference makes it invertible on cohomology, forcing that
cohomology to vanish. Apply this reasoning from the last
cone back to the first. The entire primary part of the
comparison cone vanishes.

The two endpoints therefore agree. The lower bound $\ell(w)$
on the full side and the upper bound $\ell(w)$ on the
cuspidal side from \cite[Thm.~4.6.62]{BCGP25} leave only
degree $\ell(w)$. All comparisons used the cell filtration
diagrams, so the conclusion holds for the actual generalized
summands with their operators.
\end{proof}

\section{Concentration in the middle degree}\label{sec:concentration}
\running{Concentration in the middle degree}
The projection $e$ of \S\ref{sec:early-extreme} is defined
using one arithmetic element $g$. The cell calculation of
\S\ref{sec:two-tests} controls degrees for the Sen operator.
We connect the two by showing that in each degree both
extreme Sen spaces have dimension equal to the rank of $e$.
One of these spaces has an upper degree bound and the other
a lower bound. The only possible common degree will be $3d$.

Fix the geometric system of $A/L$, or that of $B/H$ in O
at $p=2,3$, at any fixed small away level. The representation
of dimension four is absolutely irreducible on the normal
closure. We use $e$ even in O. At every weight in this
section take the generalized values of
\eqref{eq:arithmetic-pair} for the same smooth pair
$x_1=\alpha,x_2=\beta$, allowing both middle orders in P
and S. Thus $a=b=0$ gives the values following
\eqref{eq:levi-rel}. In a Siegel comparison in O we retain
only the ordered unit cluster of $U_2$. We allow the entire
summand to be zero.

\subsection{Weights that cannot contribute}\label{subsec:cell-input}
We will remove the corrections that lower the first weight.
To state the result we need the following notation for one
embedding.

\begin{definition*}[The middle and smooth coefficients]
Write $C_\ell$ for the flag cell of length $\ell$, with
$C_3$ open and $C_0$ closed. On the middle orbit
$C_2\cup C_1$, let $\mathcal F_k$ be the degree-one
cohomology sheaf of the right Lie complex of Siegel weight
$(k,k;2)$ after removing its outer character. We use $k=1,2$.
Let $\omega$ be the smooth coefficient of weight $(1,1;-2)$.
For $k=1$ the degree-zero layer on $C_3$ is $\omega|_{C_3}$.
\end{definition*}

\Needspace{15\baselineskip}
Here is how the local computation of
Lemma~\ref{lem:wall-table} enters this section.
At $(1,1;2)$ the two horizontal values are $-2$ and $-3$.
To a local Lie degree $q$ on $C_\ell$ we must add the
geometric degree $\ell$ from Lemma~\ref{lem:cell-boundary}.
A dash means there is no contribution.
\begin{center}\small
\phantomsection\label{tab:cell-degrees}%
\begin{tabular}{@{}ccccc@{}}
\toprule
&\multicolumn{2}{c}{Lie degree $q$}
&\multicolumn{2}{c}{Total $q+\ell$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Length $\ell$ & $-2$ & $-3$ & $-2$ & $-3$\\
\midrule
$3$ & $0$ & -- & $3$ & --\\
$2$ & $1$ & $2$ & $3$ & $4$\\
$1$ & $1$ & $2$ & $2$ & $3$\\
$0$ & -- & $3$ & -- & $3$\\
\bottomrule
\end{tabular}
\end{center}
The $-2$ column gives total degree at most three, the $-3$
column at least three. The local computation of $q$ in
\S\ref{subsec:horizontal-cells} uses neither concentration
nor the tensor comparison. The operator identities proved
there will first be needed in \S\ref{sec:sen}.
\begin{lemma}[Exclusion of a shift in the first coordinate]\label{lem:first-shift}
\resultbookmark{3}{Lemma}{Exclusion of a shift in the first coordinate}
In the product of the four-element weight orbits
\[
     (a_i,b_i)=(0,0),(0,-1),(-1,0),(-1,-1),
\]
every Borel Verma term with some $a_i=-1$ vanishes, as do the
corresponding leading cell terms and their Levi simple heads.
In particular a factor $\mathcal F_2$ or a closed-cell
factor $\omega|_{C_0}$ gives zero, with arbitrary other
factors from $\mathcal F_1$, $\mathcal F_2$ and the smooth
cells of $\omega$.
\end{lemma}
\begin{proof}
\stage{An induction preserving the smooth roots}
At one embedding the decreasing order is
\[
 (0,0)\ \longrightarrow\ (0,-1)\ \longrightarrow\
                  (-1,0)\ \longrightarrow\ (-1,-1).
\]
With half sum $\rho=(-1,-2)$, the successive differences
are $(1,-1),(-2,0),(1,-1)$. Hence the products containing
some $a_i=-1$ form a lower set. Starting at the bottom,
we prove vanishing of the whole Borel term, then of each
leading term and its simple head. Vanishing of the heads
will remove the corrections one step higher.

Write $n=3d$ and
\[
 \eta_w(\gamma)=w^{-1}(w\cdot\gamma+2\rho^M)
               =\gamma+w^{-1}w_{0,M}\rho+\rho ,
\]
where $\rho^M$ is half the sum of the radical roots.
The weights are integral and the radical abelian, so
\cite[2.3.19, 3.5.11, 3.5.20, 4.7.2]{BCGP25} gives at
weight $\gamma$ the leading Levi Verma module of weight
$\eta_w(\gamma)$ in local degree $n-\ell(w)$. Corrections
are Levi simples at $\eta_w(\gamma')$ for strictly lower
orbit weights. Non-head constituents of the leading Verma
have this form too, since each rank-one Levi reflection is
by a positive root after transport by $w^{-1}$ and the
added $2\rho^M$ is central.

We must read each correction at the smooth values already
used in the induction. By the outer twists of
\cite[3.4.15, 3.4.18]{BCGP25}, passing from the calculation
at $\gamma'$ to the one at $\gamma$ changes the outer
character by $\gamma-\gamma'$. In additive notation the
raw eigenvalue required in the earlier calculation is
therefore obtained by multiplication by $(\gamma'-\gamma)(t)$.
The two steps at the changed embedding use the following
ratios, evaluated through $\tau_i$.
\[
\begin{array}{c|cc}
 &t_1&t_2\\ \hline
 y/x&1&\varpi^{-1}\\
 x^2/\nu&\varpi^{-1}&1 .
\end{array}
\]
The first row lowers $b_i$ by one, dividing $U_2$ by
$\tau_i(\varpi)$ and leaving $U_1$ unchanged. The second
takes $(0,-1)$ to $(-1,0)$, dividing $U_1$ by the same
number and preserving $U_2$. These are precisely the changes
of $a_i+b_i$ and $a_i$ in \eqref{eq:arithmetic-pair}. For
$u_\gamma(t)$ the sum before removing the outer character,
we have
\[
   \frac{u_{\gamma'}(t)}{\gamma'(t)}
       =\frac{u_\gamma(t)}{\gamma(t)}
       \qquad (t=t_1,t_2).
\]
This is unchanged by dividing by the common coset index.
All lower terms thus vanish by induction. Every remaining
term has total degree $n$ by Lemma~\ref{lem:cell-boundary}.

\stage{The first slope in O and P}
The first smooth root $\alpha$ is a unit. Each shifted
embedding contributes $\tau_i(\varpi)^{a_i}$ of negative
valuation to $L_a(\varpi)$. All other factors have
nonpositive valuation, so $\eta=L_a(\varpi)\alpha$
has negative valuation.

We need to invert $U-\eta$ on the analytic complex itself.
In the rescaled orbit-map norm of Lemma~\ref{lem:fixed-window}
the integral representative is contractive on coefficients.
The opposite-group substitution preserves the integral
ball and the compact character has Gauss norm one on it.
The sum and the unit $\chi_1(t_1)$ preserve the bound
$\|U\|\le1$. Thus $U-\eta=-\eta(1-U/\eta)$ has a bounded
chain inverse given by the geometric series.
Since $U-\eta$ commutes up to homotopy with the strict
translation, so does its inverse. Compression preserves
the two inverse identities. The finite cut has zero
generalized $\eta$-space, proving the required vanishing
of the whole term in O and P.

\stage{A period obstruction in S}
In S the valuation of $\alpha$ is positive and can absorb
a shift at one embedding. We use the degree calculation
to deform a putative surviving term and obtain a line in
the intersection excluded by Lemma~\ref{lem:front-plane}.

If the term survives, it is concentrated in degree $n$.
Cancellation in the perfect model of
Lemma~\ref{lem:fixed-window} leaves a nonzero free term
on a full Borel weight disc. Approach its centre through
integral weights $(a',b')$ with every $a'_i-b'_i,b'_i$
tending to positive infinity, choosing the increments
divisible enough to preserve the compact torsion type.
Choose a simultaneous eigencharacter on each fibre.
Its value at each fixed operator converges to the prescribed
one since the central characteristic polynomial is a power
of a single linear factor.

Lemmas~\ref{lem:large-eval}, \ref{lem:cuspidal-filter} and
\ref{lem:regular-packet} give actual regular systems. The
commuting algebra acts in the endomorphisms of a free term,
so the square of its rank bounds the local coefficient degrees.
We have uniform convergence of the four-dimensional matrices
by Lemma~\ref{lem:uniform-words}.

Write $\bar a',\bar b'$ for the averages over embeddings of
$k$. Since both arithmetic valuations are bounded, the
smooth slopes for $v_q$ are, up to bounded errors,
\[
                    -\bar a',-\bar b',1+\bar b',1+\bar a'.
\]
All ratios avoid $1,q^{\pm1}$ for large weights, giving a
spherical local component by \cite[Prop.~2.4.13]{BCGP21}.
On the first crystalline eigenline the least possible induced
number at $i$ is $-a'_i$. Any increase, even at one embedding,
would make the induced average at least
\[
                 -\bar a'+\min_i(a'_i-b'_i)/d.
\]
The line has Newton number $-\bar a'+O(1)$, so weak
admissibility forces the least number at every embedding
for large weights. By \cite[Thms.~A,C]{Berger} and
\cite[Ex.~6.2.6]{KPX} this yields
\[
  0\ne f'\colon\mathcal R_k(\delta')\longrightarrow D_{\rm rig}(r'),
  \qquad \delta'|_{\mathcal O_k^\times}=L_{a'},\qquad
                           \delta'(\varpi)=U_1'.
\]
The line here belongs to the category of Robba modules.
We use no rank-one Galois subrepresentation.

\stage{Specializing existence of the map}
Take one affinoid containing the local matrices and their
limit. Use the framed deformation ring for their eventual
common reduction, imposing its relations on a closed
subdisc of the generator coordinates. The residual kernel
enters through its maximal pro-$p$ quotient, finitely
generated by local class field theory. For the character
take a disc for the units and an annulus for the nonzero
uniformizer coordinate $U_1'$, whose convergence we know
in the arithmetic normalization.

On this product the Herr complex for
$D_{\rm rig}(r')((\delta')^{-1})$ is represented by a
finite projective complex in degrees $0,1,2$ computing
derived fibres by \cite[2.2.17, 4.4.3, 4.4.5, 6.2.4]{KPX}.
Existence of a nonzero $f'$ means that the first differential
fails to inject. Its maximal minors impose a closed condition.
At the limit the comparison therefore gives a nonzero
filtered period map with image in the $\alpha$-eigenspace.
At an embedding with $a_i=-1$ the line has filtration at
least one, contradicting Lemma~\ref{lem:front-plane}.

This proves vanishing of the whole term in all three cases.
Since all surviving leading pieces would have the same
total degree, none can cancel against another in the
filtration. Each vanishes separately. Its non-head constituents
already vanished by induction, so the head vanishes too.

\stage{Translation into the cell notation}
The rank-one singular vector presents Siegel induction at
$(k,k;2)$ by the two Borel terms $(1-k,-1),(1-k,0)$.
Its radical homology therefore uses only constituents of
these terms. Lie Shapiro on each cell applies this calculation
to $\mathcal F_k$, leaving only first-coordinate shifts
for $k=2$. For the smooth weight $\kappa=(1,1;-2)$ the
Levi simple has weight $-w^{-1}w_{0,M}\kappa$ by
\cite[Lem.~4.6.6]{BCGP25}.

Let $s=w_{0,M}$ interchange the coordinates and $r$ negate
the first. Solving $\eta_w(\gamma)=-w^{-1}s\kappa$ gives
$\gamma=(1,2)+w^{-1}(1,0)$, omitting the common central
weight $2$. For later use the last two columns instead
keep $\gamma_1=(0,2;2)$ fixed, the weight at $(0,-1)$.
\[
\begin{array}{c|cc|cr}
 w&\gamma&(a_i,b_i)&\eta_w(\gamma_1)&
       \langle\eta_w(\gamma_1),-w^{-1}\mu\rangle\\\hline
 1    &(2,2)&(-1,0)&(-3,-1)&-3\\
 r    &(0,2)&(0,-1)&(1,-1)&-2\\
 rs   &(1,1)&(0,0)&(-2,2)&-3\\
 rsr  &(1,1)&(0,0)&(0,2)&-2
\end{array}
\]
For $\eta_w(\gamma_1)=(u,v;2)$ the final entry is
$\tfrac12\langle(u,v),w^{-1}(1,1)\rangle-1$, where the
central weight contributes $-1$. The Lie algebras form
a direct sum, so we can take external products of these
finite filtrations. Exactness of the cell coefficient
functors gives the claim for $\mathcal F_2$ and the closed
cell of $\omega$. The argument leaves open the contributions
of shifts in the second coordinate alone.
\end{proof}

\subsection{Two bounds for the same dimension}
The calculation just made applies to individual cells.
The next comparison is made on the whole window, where the
arithmetic action is available.
\begin{proposition}[The common degree and base change]\label{prop:fixed-ends}
\resultbookmark{3}{Proposition}{The common degree and base change}
At the centre in every mixed term of \eqref{eq:wall-triangle}
the spectral part $e$ and both arithmetic Sen parts
$+,-$ (generalized eigenvalues $-2d,-3d$) have equal dimensions
and occur only in degree $3d$. They are free and commute with
base change on finite Artin thickenings in their weight variables,
after extension to $\mathbf C_p$ for Sen. In O this concentration
and freeness hold for the full Borel term. If $d=1$ in scalar O
the positive part has half its rank.
\end{proposition}
\begin{proof}
\stage{The three ranks}
Fix a cohomological degree. By Lemma~\ref{lem:weak-spectrum}
and the argument of Lemma~\ref{lem:early-extreme}, the
semisimplified arithmetic action factors algebraically
through the joint tuple and all its torus weights belong
to the standard tensor. Restrict to the chosen place over
$p$. The Sen element of the tuple is in the Lie algebra
by Sen's theorem and is semisimple by Hodge--Tate comparison.
Conjugate it into the chosen torus.

On each reciprocal pair the entries before twisting belong
to $\{0,-1\}$ and sum to $-1$, so there is one of each.
Tensor products, duals and subquotients compute Sen on
each algebraic constituent using this same element of the
Lie algebra. On repeated copies it is identical. Consequently
either extreme set of weights can be carried to the selected
set by a Weyl element, independently on independent factors
and simultaneously on coincident ones. Exactness of the
generalized parts carries the equality of dimensions through
extensions.

For the independent full product the tensor weights form
one Weyl orbit. Each simple constituent therefore has the
same highest weight and is the standard tensor. This gives
the half-rank assertion for one full factor. In the two-plane
case use transitivity under the interchange of the planes.
We have used $e$ only on the full arithmetic module.

\stage{Upper and lower bounds}
Start with terms involving only $1,\mathsf P$. At $1$ all
corrections vanish by Lemma~\ref{lem:first-shift}. The leading
degree is $3-\ell_i$, with horizontal values $-2,-3,-2,-3$
in decreasing order of lengths by substitution into
$-w^{-1}\mu$ in \cite[4.7.2]{BCGP25}. Adding the geometric
degree $\ell_i$ gives exactly three. At $\mathsf P$ the
\hyperref[tab:cell-degrees]{last two columns of the table}
on p.~\pageref{tab:cell-degrees} give at most three for $-2$
and at least three for $-3$. The total geometric degree is
$\sum_i\ell_i$, so these local bounds add over the embeddings.
Combining them with the rank calculation gives
\[
 V^j_+=0\ (j>3d),\qquad V^j_-=0\ (j<3d),\qquad
 \dim V^j_+=\dim V^j_-=\dim eV^j .
\]
On either side of $3d$ one space in this equality vanishes,
forcing the other two to vanish. Induction on the number of
$0$'s using \eqref{eq:wall-triangle} gives the result for
every mixed term.

In O each shift of the second coordinate with all $a_i=0$
makes the second valuation negative. The same norm argument
as for the first shift kills it. Thus all lower corrections
to the all-$0$ Borel term vanish and the entire term is
concentrated in degree $3d$.

\stage{Base change, including the Sen parts}
For $e$ and for the full Borel term in O, cancel the unit
pairs in the primary summands of the perfect model of
Lemma~\ref{lem:fixed-window}. Only one free term remains.

For either Sen part let $J$ be the ring of a finite Artin
thickening and $E$ its residue field, extending coefficients
if needed. A finite $J$-module has a filtration by copies of
$E$. Exactness of the Sen operation on finite coefficients
and the cohomology sequence propagate concentration through
that filtration. Thus the degree-$3d$ functor $G$ on
finite $J$-modules is exact.

Use $J_C=J\otimes_E\mathbf C_p$ at the chosen embedding,
a local Artin ring with residue field $\mathbf C_p$.
Applying $G$ to a presentation $J^r\to J^s\to D\to0$
takes the cokernel of the same matrix on copies of $G(J)$.
Hence
\[
 G(D)=G(J)\otimes_J D
     =G(J)\otimes_{J_C}(D\otimes_E\mathbf C_p).
\]
A free resolution of $E$ by finite free terms over $J$
remains a resolution of $\mathbf C_p$ over $J_C$. Exactness
of $G$ gives $\operatorname{Tor}^{J_C}_1(G(J),\mathbf C_p)=0$.
A minimal finite free surjection onto $G(J)$ reduces to an
isomorphism. Tor vanishing makes the reduction of its kernel
zero, so Nakayama kills the kernel. This proves freeness over
$J_C$ and base change, with ranks given by the residue
calculation. In O the comparison with $\mathsf P$ at $b_i=0$
is an isomorphism by the same induction and vanishing of the
second shift.
\end{proof}

For the rest of the argument put
\[
             W=E[[(a_i)_i,(b_i)_{i\ \mathrm{in\ O}}]] .
\]
Use the all-Borel term in O and the Siegel term in P and S.
The completed $e$-module $\mathcal V$ over $W$ is free.
Its rank is positive whenever we have a sequence as in
Corollary~\ref{cor:early-nonzero} at this very level.

\subsection{Local periods from a global determinant}
\label{subsec:period-test}
The first-shift argument specialized a condition on local
periods. At a changing level the available coordinates are
determinants. A local determinant alone can miss the
condition, since two local representations with the same
semisimplification can have different extension classes.
We use a global determinant for which sixteen words span
the matrix algebra. It recovers a representation whose
restriction to a local factor retains those extensions.
We need equations in the determinant coordinates that
test the periods of this restriction.
\begin{lemma}[A closed condition on local periods]\label{lem:period-test}
\resultbookmark{3}{Lemma}{A closed condition on local periods}
Let $\mathcal G_0$ be the profinite free product of a finite rank
free profinite group and finitely many local Galois groups. Fix a
residual degree-four determinant and a finite list of additional
formal parameters. In the integral universal determinant ring
with these parameters let $H$ be the trace Gram determinant of
sixteen group elements. At finite extension points with $H\ne0$
the following joint condition is cut out by an ideal of
the integral ring. On a specified $p$-adic factor the actual
representation is semistable (or crystalline) of specified
Hodge type, and its return characteristic coefficients
and the extra parameters satisfy prescribed polynomial
equations over $E$.
\end{lemma}
\begin{proof}
\stage{Putting matrices over a projective scheme}
Restriction to the local factors and evaluation on the
free generators give the required finiteness of $H^1$ for
finite coefficients. By
\cite[Props.~3.2, 3.6 and Thms.~3.7, 3.8]{WE} the base
$\mathscr R$ is complete Noetherian local and its universal
Cayley--Hamilton algebra is finite over it. On the Grassmannian
of locally free rank-four quotients of this algebra impose
that the kernel be a left ideal. For the resulting quotient
representation $V$ also impose
\[
           \det(X-\rho_V(b))=D^{\rm univ}(X-b)
                            \qquad (b\in\mathcal G_0).
\]
These closed conditions include the locus $H=0$, where
a comparison by traces on the special fibre would be
insufficient. The integral expansion of characteristic
polynomials in words, first at finite precision, gives the
determinant identities on linear combinations too. It follows
that group characteristic coefficients minus chosen residual
lifts detect the relative cotangent dual of the universal
determinant ring. A finite subset therefore generates
topologically by complete Nakayama.

\stage{Periods on framed charts}
Complete this projective scheme along the closed fibre and
trivialize $V$ on formal charts. The restriction on each chart
is classified by the local framed space with its induced
residual determinant. On that space apply
\cite[\S\S4.4, 5.1, Thms.~6.1, 6.4, 6.6]{WE}. First remove
$p$-power torsion and dualize and twist to put the
contravariant filtration in the required nonnegative range.
After inverting $p$ pull back the resulting quotient and
the coefficients of its finite projective period module,
undoing the convention change. Read the return as
$\varphi^{[k_0:\mathbf Q_p]}$ on a chosen unramified factor
and impose the additional equations. It is the local framed
space that needs to be formally of finite type over the
local determinant ring. Our projective charts enter only by
pullback.

\stage{The image in determinant coordinates}
Take radicals after inversion of $p$ and contract to the
formal charts. The localized chart rings are Jacobson with
finite-extension closed points by \cite[Lem.~4.17]{WE}
over the complete base $\mathscr R$. At these points the
tests are basis invariant, giving equality of the reduced
equations on overlaps after inversion. Restriction to a
formal principal open preserves reduced quotients by excellence
and $p$-torsion-freeness by flatness. Thus the contractions
glue on the formal charts.

Formal existence algebraizes this closed subscheme. Take
its reduced closed image by the projective map. At a
finite extension point with $H\ne0$, the trace pairing
shows that the sixteen matrices span the full algebra,
so the representation is absolutely irreducible.

A point of the image lifts after finite extension. The
quotient there has the prescribed semisimplification and
by absolute irreducibility is itself the actual global
representation. Its restriction therefore satisfies the
period test. Conversely, if the test holds, every nonzero
vector of the global representation is cyclic and gives
such a quotient. Properness extends it over the valuation
ring. Torsion-freeness implies the contracted equations
there, so the point belongs to the image. This proves the
criterion at field-valued points. Lifting a cyclic quotient
over an Artin thickening would be a further assertion.
\end{proof}

\stage{The equations at one test weight}
Write $l_a=L_a(\varpi)$ and define $l_b$ similarly.
In O prescribe the characteristic polynomial with roots
in the order
\[
      x=U_1/l_a,\qquad y=U_2/(U_1 l_b),\qquad q/y,\qquad q/x .
\]
For P and S impose
\begin{equation}\label{eq:period-labels}
     \det(U-l_a\Phi)=0,\qquad
     l_a U\,\operatorname{tr}\Phi=U^2+q l_a^2+l_a T .
\end{equation}
On $U\ne0$ the first equation gives $x=U/l_a$ and symplectic
duality gives $q/x$. The second is the polynomial form of
the remaining trace condition
\[
               \operatorname{tr}\Phi-x-q/x=T/U,
\]
obtained on multiplying by $l_aU$. Thus \eqref{eq:period-labels}
also covers a double middle root and a zero middle trace.
For the integral test clear denominators and scale the
translations by a sufficiently high power of $p$ at this
weight to obtain the new formal variables. The value $l_a$
is evaluated only at this weight.

\stage{Verification on finite-level systems}
Take a system of Lemma~\ref{lem:regular-packet} with
nonzero Gram determinant and the required nonzero translations.
An invertible strictly positive sum gives smooth Jacquet data
with torus units fixed. From a deeper ball level iterate the
sum down to Iwahori level. The local representation is thus
an unramified principal-series subquotient. The modulus
calculation of Lemma~\ref{lem:level-split} gives the equations
on the semisimple Weil parameter. Its inertia is trivial,
so de Rhamness gives semistability. This still permits
monodromy.

\stage{Recovering the first line nearby}
Shrink the auxiliary disc about the chosen values to preserve
the slope bounds of Lemma~\ref{lem:level-split}. There are
no two roots with ratio $q$. Monodromy maps a generalized
return eigenspace to the one with eigenvalue divided by $q$.
The targets are zero, so the module is crystalline.

For each Frobenius-stable subobject with the induced
filtration use $t_H(D')\le t_N(D')$, both sides divided
by the local degree. In O the slope of the first designated
line equals the average of the least possible filtration
numbers $-a_i$. An increase at one embedding violates the
inequality. The line therefore has the least numbers at
every embedding and is admissible. Apply the same argument
to the next line in the quotient with numbers $-b_i$.
This gives the ordered ordinary flag.

In P and S the simple root $x=U/l_a$ has slope
$-\operatorname{avg}_i a_i+c$, with $c=0$ and $1/2$
respectively. The four possible numbers at $i$ are
$-a_i,0,1,1+a_i$. If the corresponding line $D_x$ misses
the minimum at even one embedding, then at the large test
weight we have
\[
 t_H(D_x)\ \ge\ -\operatorname{avg}_i a_i+
                       \frac{\min_i a_i}{d}
           \ >\ -\operatorname{avg}_i a_i+c=t_N(D_x).
\]
This contradicts weak admissibility. The saturated $B$-pair
line thus has parameter $\delta$ with
$\delta|_{\mathcal O_k^\times}=L_a$ and $\delta(\varpi)=U$.
In P this line is admissible. In S its positive difference
$c$ requires us to work with a $B$-pair.

\stage{The middle quotient}
The perfect filtered pairing identifies $D/D_x^\perp$ with
the dual of $D_x$ twisted by the multiplier, with its quotient
filtration. For strictness of restriction of functionals,
extend a basis of $D_x$ adapted to its induced filtration
to a filtered basis of $D$ and extend each functional by
zero on the added vectors. Thus at embedding $i$ we obtain
\[
\begin{array}{c|ccc}
  & D_x & D_x^\perp/D_x & D/D_x^\perp\\ \hline
 \text{filtration numbers} & -a_i & 0,1 & 1+a_i\\
 \text{return trace} & x & T/U & q/x\\
 t_N-t_H\ \text{(averaged)} & c & 0 & -c
\end{array}
\]
The multiplier has number one and return $q$, so additivity
gives the middle column. Vanishing of the middle difference
by itself gives no inequalities for subobjects of the middle
quotient. The filtered-module comparison for the strict maps
gives a crystalline $B$-pair with the prescribed trace. We
need neither an eigenbasis nor \'etaleness of this $B$-pair
in S.

\stage{The input for Part III}
We will construct the initial systems in
\S\S\ref{sec:switch}--\ref{sec:original}. Assuming their
occurrence, Proposition~\ref{prop:fixed-ends} now gives
the free module in degree $3d$ and weight base change
for \S\ref{sec:moving}. Lemma~\ref{lem:weak-spectrum}
bounds the spectrum of each element. To recover the action
of words and its nilpotent part we will need
\S\ref{sec:tensor}. Likewise the determinant equations of
Lemma~\ref{lem:period-test} concern field-valued points.
Lemma~\ref{lem:marked-transfer} will distinguish the transfer
of these equations from equality of operators.

\partmark{III}{The Clifford--Sen differential}
\section{Lifting the fixed summand to varying levels}\label{sec:moving}
\running{Lifting the fixed summand}
For Part III assume the specified summand exists at a fixed
level. Our goal is to determine enough of its arithmetic
action to construct a nonzero class in the homology of the
Clifford--Sen differential. We first treat $A_L$ at $p=3$. For the auxiliary surface $B$ the independent
case of Lemma~\ref{lem:independent-tensor} will bypass the
variation of level.

We want to lift the module of \S\ref{sec:concentration}
while retaining the action of the auxiliary variables $Y$.
The first question is what setting $Y=0$ recovers. At each
new place diamond augmentation gives Iwahori level by
Lemma~\ref{lem:measure-chain}. There are eight symplectic
orderings of the roots. Choose which reciprocal pair comes
first and then orient each pair. We must account for all
$2\cdot2\cdot2$ choices in comparing with the old spherical
level.

\subsection{Augmentation and the ordered root algebra}
We construct the two maps before any concentration hypothesis.
Their composites are controlled by the quartic discriminant,
as in the symplectic analogue of
\cite[Prop.~3.1 and Lem.~3.2]{NT}. The comparison can then
be split at a characteristic-zero primary part with distinct
roots.
\begin{lemma}[Recovering the old copies]\label{lem:diamond-augmentation}
\resultbookmark{3}{Lemma}{Recovering the old copies}
Modulo $3^N$, after derived diamond augmentation the cochains and
$8^m$ copies of the old level admit maps in both directions with
both composites the product of the auxiliary quartic discriminants.
The copies carry the regular action of the algebra of ordered
symplectic roots. The maps intertwine arithmetic, the roots and
the operations at the other places. In the limiting comparison at
a primary old summand where the discriminants are units, specifying
an ordering identifies exactly one copy, with all nilpotents.
\end{lemma}
\begin{proof}
\stage{Coordinates at one auxiliary place}
Fix a place of \S\ref{sec:measure} with residue cardinality
$q\equiv1\bmod3^N$. An integral torus basis consists of the
cocharacters $d_1=t_1,d_2=t_2/t_1$ and the scalar $c$. Write
\[
       x=U_1,\quad y=qU_2/U_1,\quad z=q^3T_0=q,\qquad
                    x^*=z/x,\quad y^*=z/y .
\]
Here the $U_i$ are the unscaled auxiliary Iwahori sums and
$T_0$ is scalar translation. The centre gives $q^3T_0=q$.
The Bernstein--Satake lengths of $t_1,t_2$ are $3,4$, so
$x,y$ are the normalized $d_i$ variables times $q^{3/2}$
for the square root congruent to one. The roots of
\eqref{eq:pospoly} are $x,y,y^*,x^*$.

The quadratic and length-zero relations make the Iwahori
sums invertible. Before augmentation the inverses exist
up to integral homotopy. To see this take the cone of a
sum. It becomes contractible on augmentation and hence
modulo the radical of the local completed group ring.
Successive cancellation of the lifted unit pairs in the
bounded free complex makes the original cone contractible.

\stage{Eight free copies}
In our coefficients $q=1$. By the Bernstein relations
\cite[\S7.4, pp.~179--180]{BCGP25} the Iwahori algebra is
$A\rtimes W_0$ with $W_0$ of order eight, interchanging
the pairs and reversing either one. Let $t=x+x^*$, $u=y+y^*$,
$s=t+u$, $b=tu$ and $S_0=(\mathcal O/3^N)[s,b]$. The
Laurent torus algebra with $z$ fixed is
\[
 A=S_0[t,x,y]/(t^2-st+b,\ x^2-tx+z,\ y^2-(s-t)y+z).
\]
The first monic equation chooses the pair, the other two
choose its orientation and that of the remaining pair.
Successive monic division gives the free basis $t^i x^j y^k$
for $i,j,k\in\{0,1\}$. Taking invariants first by pair
reversals and then by interchange gives $S_0$. Finite flag
decomposition identifies this action with the spherical
operators. For pullback $i$ and trace $r$ it gives the
correspondence identities $ri=8$, $ir=\sum_{w\in W_0}w$.

\stage{The discriminant in the two composites}
The quartic splits into two monic quadratics with linear
coefficients $-t,-u$ and constant term $z$. The second
quadratic evaluated on the two roots of the first gives
resultant $(t-u)^2xx^*=z(t-u)^2$. Thus the discriminant is
\[
                 D=z^2(t-u)^4(x-x^*)^2(y-y^*)^2 .
\]
To realize it without division take
\[
 \sum a_j\otimes b_j
 =z^2(t-u)^3(x-x^*)(y-y^*)(t'-u)(x'-x^*)(y'-y^*)
                   \quad\text{in }A\otimes_{S_0} A ,
\]
where primes belong to the second copy. The two $A$-actions
on this element agree. The relation $(t'-t)(t'-u)=0$
first permits replacement of $t'$ by $t$ in the presence
of the factor $t'-u$. The two remaining quadratics give
the analogous identities for $x,y$. Furthermore
\[
                \sum_j a_j w(b_j)=D\,\mathbf1_{w=1}.
\]
An interchange kills $t'-u$. With the pair order fixed
a reversal kills $x'-x^*$ or $y'-y^*$. At the identity
the expression evaluates to $D$.

It follows that the maps from the extended old complex to
Iwahori level and back given by
\[
        a\otimes l\longmapsto a\,i(l),\qquad
        v\longmapsto\sum a_j\otimes r(b_jv)
\]
are $A$-linear. On the Iwahori side the composite is
\[
   \sum_j a_j\, ir(b_jv)
       =\sum_w\left(\sum_j a_j w(b_j)\right)w(v)=Dv .
\]
On the old side apply the composite to $1\otimes l$.
Invariance of $i(l)$ gives
$ir(b_ji(l))=\sum_w w(b_j)i(l)$. Since $ri=8$ and $8$
is invertible we may recover the trace coefficient on the
old copy. Its orbit sum belongs to $S_0$, so it passes
through the tensor sign. The same substitution now gives
$D(1\otimes l)$, proving the identity by $A$-linearity.

The tensor notation stands for eight free copies with this
multiplication table in the homotopy category. Repeating
over the $m$ places gives $8^m$ copies and the product of
the discriminants as common composite. At the old
characteristic-zero primary summand with distinct roots
we may finally split the three monic extensions by Hensel's
lemma. No residual root difference has been inverted on
the integral complex.
\end{proof}

\stage{Residual projection on both sides}
We next impose residual values at the unchanged good places.
We retain every ordering at each new place on both sides.
For example, if one quartic has distinct roots modulo $\pi$,
imposing one order on the Iwahori side alone would discard
seven of the eight factors. The composite on the spherical
side would be the discriminant times a projection to one
copy. The residual determinant of Lemma~\ref{lem:marked-transfer}
uses only the unchanged good places, so the choice of ordering
can wait for characteristic zero.

Use the cellular complex of Lemma~\ref{lem:measure-chain}
with its full $I$-action at $p$. Let $\Lambda_+=S_N[[I^+]]$
with radical $\mathfrak r$. The $I$-equivariant chain maps
form a closed subring of a finite product of matrix rings
over $\Lambda_+$. This ring is profinite. The null homotopies
are the image of a compact group of graded maps, so the
homotopy quotient is profinite too. For a good coefficient
$T$ and specified residue $c$ take
\[
              1-\lim_{r\to\infty}(T-\tilde c)^{r!}.
\]
On each finite quotient the powers of $T-\tilde c$ are
eventually periodic. Factorial powers stabilize at zero on
the nilpotent part and at one on the invertible part, giving
precisely the generalized residue $c$ in the display.

The cohomology after derived reduction modulo $\mathfrak r$
is finite. Finitely many operators distinguish the desired
characters among the finitely many occurring there. This
finite test detects the homotopy idempotents as well. If
one acts by zero on the reduced cohomology, it is
null-homotopic over the residue field. Lift the homotopy on
the free graded $\Lambda_+$-modules and subtract its boundary.
The remaining entries belong to $\mathfrak r$. Their matrix
powers tend to zero while representing the same idempotent
class. That class is zero, and averaging a null homotopy over
$I/I^+$ makes it $I$-equivariant.

Lift the product of the finitely many selected projectors
to one $I$-equivariant chain map. Its factorial powers converge
in the profinite chain ring to an idempotent, since the
powers are eventually periodic in every finite quotient.
The powers represent the desired class even if the individual
lifts fail to commute on chains. The image is termwise
projective and hence free over $\Lambda_+$. For a map on an
intersection subgroup project on both sides. The polynomial
identities and compactness preserve composition and the old
comparison up to integral homotopy with the full compact
action.

Choose the separating list on the old side first and keep
the new places away from it. At stage $N$ add the finitely
many unchanged good coefficients needed there and use the
union at both ends. Each further good projector is the
identity on the old residual part by detection modulo the
radical. If $e_{\rm old},e_K$ denote these projectors on the old
copies and the augmented complex, the maps $u,v$ of the
lemma satisfy $e_Ku\simeq ue_{\rm old}$ and $ve_K\simeq e_{\rm old}v$
modulo $3^N$. Thus the composites are $De_K,De_{\rm old}$ up to
homotopy, with the identical $e_{\rm old}$ on all $8^m$ copies.

A small disc suffices to retain the whole chosen old part.
On fixed analytic balls substitution on integral monomials
shows that deep translations approach the identity uniformly
on the Gauss unit ball. The group-ring action therefore
factors through a finite quotient at each precision. This
verifies the factorial limit on analytic balls and, by the
same precision argument, on algebraic lattices. Shrinking
is needed only for the fixed old list.

\subsection{Two lifts of one summand}
On setting $Y=0$ and taking the limit,
Lemma~\ref{lem:diamond-augmentation} gives
\[
                   K_{\rm old}\xrightarrow{u}K_0\xrightarrow{v}K_{\rm old},\qquad
                   uv\simeq D_K,\quad vu\simeq D_{\rm old} .
\]
Here $K_{\rm old}$ is the sum of $8^m$ old copies with the limiting
spherical matrices, $K_0$ the moving complex after augmentation,
and both sides have the good projection. The fixed old sizes
give the required limits by compactness. Choose a finite
list of operators commuting up to homotopy, including $D$,
the ordered roots and a strictly positive operator. One
arithmetic element may also be included.

Take a separated primary summand of $K_{\rm old}$ on which $D$ is
invertible. Identify it by the chosen order with the original
summand and suppose that its cohomology has dimension $r$
in degree $i$ and vanishes elsewhere. On the analytic side
concentration will let us continue a projection in $(W,Y)$.
At a fixed algebraic test weight it will instead kill an
obstruction to lifting the summand through powers of $(Y)$,
retaining cyclic traces. Lemma~\ref{lem:comparison-corner}
will relate these two lifts without identifying the two
projections themselves.

\begin{lemma}[Two lifts of the old summand]\label{lem:finite-lift}
\resultbookmark{3}{Lemma}{Two lifts of the old summand}
There is a finite free summand of rank $r$ in degree $i$ on a
small analytic disc in $(W,Y)$, compatible at $Y=0$ with the
corresponding old summand. On a fixed algebraic test weight there
is also, with its own list of operators and old summand, a finite free
summand in the homotopy category of \eqref{eq:matrix-category}
over $E[[Y]]$ order by order. In either construction, passage
to the summand for maps commuting up to homotopy with the
listed operators preserves sums
and products. In the second case, with $p_j$ the projection at order
$j$ and $P_j$ its finite module, there is a cyclic supertrace
satisfying
\begin{equation}\label{eq:cyclic}
           \operatorname{str}(p_j B)=(-1)^i\operatorname{tr}(B|P_j)
\end{equation}
for every such operator $B$.
\end{lemma}
\begin{proof}
\stage{The analytic projection at the centre}
For bounded chain maps at the centre take the quotient by
the norm closure of the null homotopies. This closure is a
two-sided ideal. Between complexes with one term in degree
$i$ it vanishes, since their differentials are zero.

Take the sum $X_*$ of a strictly positive $t$ as in
Lemma~\ref{lem:fixed-window}. In Borel type both simple
roots must contract, which excludes using $U_1$ alone.
Only on the old side will we need compactness. Choose a
slope cutoff avoiding the spectra and let $Q(X)$ be the
characteristic polynomial of the finite invertible block
on the sum of the terms. Since $Q(0)\ne0$, represent
$X^{-n}$ modulo $Q$ by $P_n$ of degree less than $\deg Q$.
Then $X_*^nP_n(X_*)$ is the identity on the block. If $\rho$
is the smallest absolute value of its roots, Jordan form
bounds the coefficients of $P_n$ by a constant times
$\rho^{-n}$. On the complement the spectral radius is
strictly smaller than $\rho$. Thus these polynomials converge
in norm to the old slope projector.

Split the finite complex and let $p_{\rm old}$ project to the chosen
cohomology in degree $i$. Let $b_{\rm old}$ be the inverse of
$p_{\rm old}D_{\rm old}p_{\rm old}$ on that image, extended by zero. Between the two
$p_{\rm old}$'s the homotopy $vu\simeq D_{\rm old}$ gives equality, whence
\[
      q_0=u b_{\rm old} v,\qquad
      q_0^2=u b_{\rm old}(p_{\rm old}vu p_{\rm old})b_{\rm old}v=u b_{\rm old}v .
\]
On the chosen term $b_{\rm old}v$ is a left inverse of $u$. Thus
$q_0$ has rank $r$ in degree $i$. On the finite old block
primary interpolation expresses $b_{\rm old}$ by a polynomial up
to homotopy. Transport this polynomial through $u,v$ and use
$uv\simeq D_K$. Along with the approximation to the slope
projector, this expresses $q_0$ in the closed quotient as
a norm limit of polynomials in the moving operators.

\stage{Continuing the projection}
For each varying termwise projection $p$ use
$pp_0+(1-p)(1-p_0)$ to trivialize it near the centre.
Choose a norm adapted to $q_0$. In the preceding approximation
choose one polynomial and subtract $dh+hd$ for an actual
bounded homotopy to bring it within distance less than one
of $q_0$. Extend $h$ constantly and vary the differential
and operators. After shrinking, the chain map $a$ so obtained
satisfies $\|a-q_0\|<1$ in the analytic norm and $a,1-a$
have norm at most one.

For $P(X)=3X^2-2X^3$ we have
\[
 P(X)-X=(1-2X)(X^2-X),\qquad
 P(X)(1-P(X))=X^2(1-X)^2(3-2X)(1+2X).
\]
The first correction has norm at most $\|a^2-a\|<1$ and
each iteration at least squares the bound for the error.
The limit $q$ is a chain projection still within distance
less than one of $q_0$. The difference of
$qq_0+(1-q)(1-q_0)$ from the identity is $(q-q_0)(2q_0-1)$,
of norm less than one. This gives the termwise identification
of images.

In the closed quotient $q$ is a limit of polynomials in
the commuting operators. If $B$ commutes with them there,
$qB(1-q)$ vanishes in that quotient. We obtain
\[
                 qB_1B_2q=(qB_1q)(qB_2q)
\]
for two such maps. This is an actual identity on the
compressed one-term complex.

\stage{The restriction to \(Y=0\)}
At the centre $q$ and $q_0$ commute in the closed quotient
since both are polynomial limits in the same family.
Their difference $b$ satisfies $b^3=b$ and $\|b\|<1$,
so it is zero there. The comparison on the projected
terms is induced by $u$ with inverse induced by $b_{\rm old}v$.
Again the identities on the one-term complexes hold exactly.

Along $Y=0$ the old spectral gap persists. The old primary
summand and the inverse of its discriminant vary analytically.
After shrinking, the idempotent $ub_{\rm old}v$ stays within distance
less than one of $q$. On each fibre slope approximation and
finite interpolation express it again as a polynomial limit
in the closed quotient. The same argument identifies the
old factors throughout this disc.

For thickenings use the analytic maps $qup_{\rm old},b_{\rm old}vq$ between
finite free modules at $Y=0$, with the old cancellation
over the weight disc. Both inverse identities and the
identities comparing compressions of each fixed word hold
on all rigid fibres. Their differences are matrices over
a reduced polydisc algebra vanishing at every rigid point.
Hence they vanish identically and specialize to all Artin
coefficients. The fibrewise homotopies need no analytic
choice in this argument, and the moving operator was only
required to be bounded.

\stage{Keeping a trace at fixed algebraic weight}
We must take the matrix limit before passing to Banach
spaces or inverting three. A single cyclic factor of
order $3^a$ illustrates the point. At that stage we have
\[
              (1+Y)^{3^a}-1=3^aY=0\pmod{Y^2}.
\]
Inverting three here would lose the linear term. Modulo
a fixed $\pi^l$, however, the relation is vacuous for large
$a$. Taking the inverse limit in $l$ of the stable coefficient
spaces retains the linear term even after inversion.

Use the matrix spaces \eqref{eq:matrix-category}, allowing
fixed-rank objects and finite sums. Modulo $\mathfrak m^b$
these spaces are free over $S/\mathfrak m^b$, possibly with
infinite basis. Lift a basis modulo the radical. Each finite
subset is independent and can be completed to a basis in
almost all factors, giving independence of the lifts.
Nilpotence of the radical gives generation. The defining
ideals have fixed finite generating sets, so changing
precision is scalar reduction. Lifting the same basis
compatibly produces a completed free module in the limit.

In these limiting spaces reduce modulo $(Y)^j$ and then
invert three. In a lifted basis the restricted coefficient
families show that each graded piece is the constant space
tensored with the corresponding homogeneous monomials.
Composition and alternating trace are computed on finite
matrices at each precision. Thus cyclicity with the graded
sign holds also for maps between objects of different sizes,
and the supertrace vanishes on boundaries.

\stage{Lifting the algebraic summand}
At $Y=0$ take $ub_{\rm old}v$ in the homotopy category. Finite
interpolation on $K_{\rm old}$ again expresses it as a polynomial
in the operators. Lift that polynomial modulo $(Y)^j$.
The idempotence error belongs to the kernel of reduction
of homotopy endomorphisms to $Y=0$.

A product of $j$ elements of this kernel is zero. For
each factor lift a null homotopy of its reduction on the
graded modules and subtract the boundary of the lift.
Every entry then belongs to $(Y)$, so the product vanishes
modulo $(Y)^j$. The same polynomial iteration as above
therefore terminates in the homotopy category at each
order and yields compatible projections $p_j$.

At order one the image is a free object $A$ of rank $r$
in degree $i$. Lift the maps in both directions one order
at a time. For a tentative lift $A\to K$, project by a
chain representative of $p_{j+1}$. The obstruction then
belongs to
\[
          p_1 H^1\operatorname{Hom}(A,K_0)\otimes (Y)^j/(Y)^{j+1}
             \simeq H^1\operatorname{Hom}(A,A)\otimes
                                     (Y)^j/(Y)^{j+1}=0.
\]
The last group vanishes because $A$ has one term. For
the reverse map project on the right. The lifted composites
reduce to the respective identities, so are invertible by
nilpotence. Correcting a lift by the inverse composite
factors $p_{j+1}$ through the desired free object.

Write $p_j=\iota_j\rho_j$ with $\rho_j\iota_j=1$ on $P_j$.
Moving $\iota_j$ across the trace gives
\[
 \operatorname{str}(p_jB)=\operatorname{str}(\rho_jB\iota_j)
                  =(-1)^i\operatorname{tr}(\rho_jB\iota_j\mid P_j).
\]
This is \eqref{eq:cyclic}, the sign coming from the
unique cohomological degree.
\end{proof}

\subsection{Multiplication before arithmetic projection}
For the two lifts just constructed, compression respects
products of maps commuting with the defining operators.
An arithmetic projection $e$ brings in a different issue.
For two arithmetic matrices one has
\[
 e w_1 w_2 e-(e w_1 e)(e w_2 e)=e w_1(1-e)w_2 e .
\]
A vector may leave the summand under $w_2$ and return under
$w_1$. We will therefore compare a complete group word
between projections. This convention is also needed when
we transport the Sen operator.
\begin{lemma}[Compatibility for whole words]\label{lem:comparison-corner}
\resultbookmark{3}{Lemma}{Compatibility for whole words}
At a test weight use the algebraic construction \emph{before} any
arithmetic projection. Suppose its old summand and the old
analytic summand correspond by highest weight evaluation after
taking the prescribed primary cluster $e$ of an arithmetic
element $g$ (possibly $e=1$). When this projection is
needed include $g$ among the analytic operators. Let $e_j$
be its cluster on $P_j$ and $q_j$ the specialized analytic
projection. Then
\[
       F_j=q_j f_j e_j p_j:e_j P_j\ \xrightarrow{\ \sim\ }\ 
                                  \operatorname{im}q_j,\qquad
       (q_j w q_j)F_j=F_j(e_j w e_j)
\]
for each complete arithmetic word $w$ preserving $p_j$.
\end{lemma}
\begin{proof}
Choose the cluster by Hensel decomposition. At $j=1$ the
invertible discriminant identifies both old comparisons,
so $F_1$ is an isomorphism by Lemma~\ref{lem:large-eval}.
Since the two modules of $F_j$ are free, invertibility on
the residue fibre gives invertibility at order $j$.

We allow $w$ to move the $g$-clusters. Evaluation itself
intertwines $g$, and $q_j$ selects the specified cluster
on the analytic side. Coprimality of the two factors of the
polynomial of $g$ gives
\[
                    q_j f_j(1-e_j)p_j=0 .
\]
To remove the inner $q_j$ in $q_jwq_jF_j$, approximate
$q_j$ in the closed quotient by its defining polynomials
$Q_l$. Let $a_l$ be their algebraic restrictions to $e_jP_j$.
Intertwining the polynomials by evaluation gives
\[
               F_j a_l=q_j Q_l f_j e_jp_j\longrightarrow F_j .
\]
Invertibility of $F_j$ implies $a_l\to1$. On the one-term
modules this yields
\[
 \begin{aligned}
 (q_jwq_j)F_j
  &=\lim_l q_j w Q_l f_j e_jp_j\\
  &=\lim_l q_j w f_j e_jp_j a_l
     =q_j w f_j e_jp_j\\
  &=F_j(e_j w e_j).
 \end{aligned}
\]
In the last equality evaluation intertwines $w$ and the
complementary cluster contributes zero by coprimality.
Only the approximating polynomials passed through evaluation
inside the limit. The factors of $w$ had already been
multiplied before either arithmetic projection was applied.
\end{proof}

\section{Moving primes and relative dimensions}\label{sec:marks}
\running{Moving primes and relative dimensions}
The finite summands of \S\ref{sec:moving} come from
representations ramified at different sets of primes. To
evaluate a word on their limiting matrices we need a group
remembering the old local maps and also each new Frobenius
and inertia generator. We construct such a group and study
its matrix relations relative to the old local matrices.

We will use this construction first for the arithmetic action
on the given summand, then in \S\ref{sec:axes} to compare two
points on the definite side. Each use will have its own local
rules at the new places.

\subsection{A group for evaluating limiting matrices}
Take $p=3$. Fix a number field $K$ and a finite set $S$ of
old places containing those over $3$. At stage $N$ also allow
ramification at a set $Q_N$ of fixed cardinality. Number
the places to follow the choices across stages. Each sequence
of places eventually avoids every fixed finite set and its
norm tends to $1$ in $\mathbf Z_3^\times$.

Let $\Delta$ be a fixed finite quotient unramified outside
$S$ recording residual matrices, signs, residual multiplier
and the other fixed residual actions in use. The superscript
$\Delta$ means that we replace the kernel of the map to
$\Delta$ by its maximal pro-three quotient. In particular
\[
       \Pi_N=G_{K,S\cup Q_N}^{\Delta},
       \qquad \Pi_{\rm old}=G_{K,S}^{\Delta}.
\]
Both are quotients of $G_K$, but in general there is no
map from $\Pi_{N+1}$ to $\Pi_N$.

\begin{definition*}[Marks at a finite stage]
At each new place choose a prolongation. A \emph{mark}
is the pair $(\Phi,I)$ of images in $\Pi_N$ of geometric
Frobenius and a generator of pro-three tame inertia.
We use reciprocity sending a uniformizer to geometric
Frobenius. Lift $\Phi$ with abelianization given by the
uniformizer used for the local translations. Lift $I$
with abelianization given by the $3$-primary residue
generator used for the diamonds, lifted as a root of unity.
For residue cardinality $q$ we discard initial stages with
$3\nmid q-1$. Then the image generates a nontrivial quotient
of order $3^{v_3(q-1)}$, so $I$ generates the pro-three
tame factor.

The marked data also include the quotient to $\Delta$, the
multiplier, the old local Galois maps and any specified
global elements. All finite-precision maps below respect
these choices.
\end{definition*}
\begin{lemma}[The limiting marked group]\label{lem:marked-group}
\resultbookmark{3}{Lemma}{The limiting marked group}
After passage to a subsequence the quotients
$G_{K,S\cup Q_N}^\Delta$ have a finitely generated marked profinite
limit $\mathcal G_Q$, also denoted $\Pi$. It represents the eventual
matrix conditions at every fixed finite precision, including old
local maps. Deleting any batch gives exactly the quotient by the
closed normal subgroup generated by its inertias. Restriction to a
fixed extension has image of finite index in the lower marked group
when the same data are recorded, also after intersecting with the
cyclotomic kernel.
\end{lemma}
\begin{proof}
\stage{One free source}
Over the field cut out by $\Delta$ there are at most
$|\Delta|\,|Q_N|$ places over $Q_N$. Allowing ramification
at one adds at most one to the dimension of
$H^1(-,\mathbf F_3)$, since its tame inertia characters
have dimension one. The Frattini quotient therefore bounds
the number of generators of the pro-three kernel uniformly.
Add lifts of generators of $\Delta$ and choose one finite-rank
free profinite group $U_0$ with maps
\[
          U_0\xrightarrow{\ \rho_N\ }\Pi_N,\qquad
          K_N=\ker\rho_N .
\]

\stage{Stabilization}
Let $U_0[j]$ be the intersection of the open normal subgroups
of index at most $j$. Finite generation leaves only finitely
many such subgroups. In each finite $U_0/U_0[j]$ choose a
subsequence on which the image of $K_N$ is constant, then
diagonalize. The eventual images $\overline K_j$ are
compatible, so put
\[
              K_\infty=\varprojlim_j\overline K_j,\qquad
              \Pi=U_0/K_\infty .
\]
At each precision the marks have only finitely many possible
values. The old local maps also have finitely many possibilities
by finiteness of local extensions of bounded degree. Use
the same extraction for the maps, the multiplier at each
precision and all arrows in the finitely many diagrams
under consideration.

A map from $U_0$ to a fixed finite group factors through
some $U_0/U_0[j]$. It kills $K_\infty$ precisely when it
kills all sufficiently late $K_N$. The same test for a
finite semidirect product treats cocycles. In particular
the conjugation exponent in the tame relation tends to
one in $\mathbf Z_3^\times$, so each limiting pair
$\Phi,I$ commutes.

\stage{Keeping a specified reduction in a lifting problem}
Fix a finite diagram of finite local coefficient rings with
specified reductions, local matrices in comparison frames
and conditions on marks. Record matrices and frames before
quotienting by changes of basis. Only finitely many assignments
to generators of $U_0$ and the other coordinates are possible.
Choose $j$ for all the finite targets, including the local
maps, finite multiplier and any semidirect products. After
stabilization the lists of solutions on the free source agree
for $\Pi$ and $\Pi_N$. Compatibility with the arrows is an
equality on these same lists.

In particular a given reduction can be transported to a
late stage, lifted there and brought back with the prescribed
local data and reduction. For a commuting tame rule take $N$
large enough that the norm is one modulo the exponent of
the allowed inertia image, a finite $3$-group. Lifts with the
fixed residual data factor through the $\Delta$-quotient
since their new congruence kernel is a $3$-group. This
argument at each fixed precision avoids any use of a
degree-two comparison theorem for the limiting group.

\stage{Deletion and restriction}
At a finite stage the kernel of deletion is normally generated
by the inertias removed. These images are pro-three since
$\Delta$ is unramified there. In each $U_0/U_0[j]$ taking
their normal closure and taking stable images commute. This
proves the assertion for deletion of a batch.

For deletion of all new places the maps $U_0\to\Pi_{\rm old}$
stabilize on every fixed finite quotient of $\Pi_{\rm old}$.
Their limit is surjective by compactness and kills the
limiting deleted relations. Conversely, write $K_N^-$ for
the kernel after deletion. The maps from $\Pi_{\rm old}$
onto $U_0/(K_N^-U_0[j])$ all factor through the quotient
of $\Pi_{\rm old}$ of index cutoff $[U_0:U_0[j]]$. Any word
killed by the limiting map is therefore zero in every stable
deleted quotient. This identifies the quotient with
$\Pi_{\rm old}$.

For a fixed extension the image of restriction has index
at most the extension degree in each finite quotient, and
the same bound holds in the limit. Retaining the cyclotomic
character modulo each power of $3$ and using compactness
gives the assertion on the cyclotomic kernel. The group
$\Pi$ thus evaluates limiting matrices. This construction
does not supply a continuous $G_K$-representation ramified
at the moving places.
\end{proof}

\subsection{Relative tangents and obstructions}
We need two kinds of bounds. A presentation by variables
and equations gives a lower bound after imposing the old
local conditions. A tangent estimate at specified points
gives an upper bound on exceptional loci. Both come from
the same relative cochain complex.

\stage{Which matrices vary}
Over $L$ use symplectic matrices with multiplier
$\varepsilon^{-1}$. Over a totally real $T$ with CM
extension $K_{\rm CM}$ use polarized matrices of multiplier
$\varepsilon^{-3}$ as in \cite[\S5.1]{BCGP25}. In the second
case the first matrix on $G_{K_{\rm CM}}$ is general linear.
A fixed complex conjugation acts on the Lie algebra by
negative transpose relative to a symmetric form. All the
old and auxiliary finite places in this calculation split
in $K_{\rm CM}$, and we take one side. For the
$\chi$-interchange case we will also preserve the two-plane
decomposition with its prescribed permutation.

Use the first old frame to remove strict global conjugation,
retaining the other comparison frames. Write $\mathfrak l$
for the fixed-multiplier Lie module, $n$ for its dimension
and $c$ for the dimension fixed at a real place.
\[
\begin{array}{l|ccc}
   &\mathfrak l & n & c\\ \hline
 \text{symplectic}&\mathfrak{sp}_4&10&4\\
 \text{polarized}&M_4&16&6\\
 \text{prescribed interchange}&\mathfrak{sl}_2^2&6&3
\end{array}
\]

\stage{The finite-stage complex}
For duality take the full Galois group $G$ unramified
outside the indicated places, including the archimedean
places and those over three, and the full local groups $G_v$.
We pass to the $\Delta$-quotient only for the matrix lifts
and degree-one tests using the finite semidirect products
of Lemma~\ref{lem:marked-group}. With $U$ a finite coefficient
module of three-power order, take the homotopy fibre
\[
  \operatorname{Cone}\left(
    C^\bullet(G,\mathfrak l_U)\oplus\!\!\bigoplus_{v\ \mathrm{new}}D_v
      \longrightarrow
      \bigoplus_{v\ \mathrm{finite}}C^\bullet(G_v,\mathfrak l_U)
                    \right)[-1] .
\]
The last sum includes the allowed finite places. The arrow
subtracts the given local maps from global restriction.
Write $C^i_{\rm rel}$ for the cohomology of the fibre.
We will use three choices at a new place.
\begin{itemize}
\item For comparison with all framed local matrices set
$D_v=0$. The target retains the comparison frame.
\item For a varying smooth local rule without a comparison
frame use $D_v$ in degrees zero and one. Its differential
takes infinitesimal basis changes to changes of the framed
parameters. Differentiation of the rule maps it to local
cochains.
\item For an unrestricted place use the full local cochain
complex as $D_v$. This cancels the corresponding target.
\end{itemize}

The framing removes the common infinitesimal automorphisms,
so $C^0_{\rm rel}=0$. Degree one parametrizes relative
infinitesimal changes, with each comparison frame a local
trivialization and one common conjugation factored out.
For degree two choose arbitrary continuous lifts of the
matrices over a square-zero extension. The error in the group
law together with the local discrepancies is a relative
cocycle. Changing lifts adds a boundary, including changes
of the allowed smooth parameters. Conversely a boundary
expressing this cocycle supplies the corrections to the lifts.
This gives a functorial obstruction whose vanishing is
necessary and sufficient. When a smooth rule moves, fix the
finite precision before imposing a sufficiently deep norm
congruence for the tame relation. There is no positive-degree
correction at real places since two is invertible.

\stage{The Euler characteristic}
Write $d_K=[K:\mathbf Q]$ on the real base and $\ell$ for
length. Applying the global and local formulas
\cite[I, Thms.~2.8, 5.1]{Milne} to $\mathfrak l_U$ with
all primes dividing its order allowed gives, for $m$ new
smooth rules each with $h$ excess parameters,
\begin{equation}\label{eq:relative-euler}
 \ell C^1_{\rm rel}-\ell C^2_{\rm rel}+\ell C^3_{\rm rel}
                           =(hm-cd_K)\ell U .
\end{equation}
For the sign, the global characteristic is $(c-n)d_K\ell U$
and the sum of the local ones is $-nd_K\ell U$. Each smooth
rule contributes $(n-(n+h))\ell U$ to the source. The fibre
therefore has characteristic
\[
   \big((c-n)d_K+nd_K-hm\big)\ell U=(cd_K-hm)\ell U .
\]
Its negative gives \eqref{eq:relative-euler} since
$C^0_{\rm rel}=0$.

\stage{Dual classes and the new local directions}
Start with all $D_v=0$. This is the compactly supported
complex because the modified real cochains are acyclic at
three. By Poitou--Tate its degree $i$ is dual to
$H^{3-i}(G,\mathfrak l_U^\vee(1))$, with finite Pontryagin
dual. We use \cite[\S4.1, Thm.~4.5.1]{LS} for trivial
auxiliary group and finite $\mathbf Z_3$-modules, and
\cite[I, Thm.~4.10]{Milne} for the exact sequence. The
connecting map from local cohomology pairs by local cup
product with restriction of the dual global class.

Add the $D_v$ by the exact sequence of fibres. For smooth
rules $C^3_{\rm rel}$ is dual to the global invariants of
$\mathfrak l_U^\vee(1)$. The dual of $C^2_{\rm rel}$ consists
of the global degree-one classes annihilating the new tangent
directions. For unrestricted places let $T$ be the subgroup
of that global $H^1$ vanishing locally at all new places.
With $H_c^3$ denoting the third group when $D_v=0$ we have
\[
  0\to T^\vee\to C^2_{\rm rel}\to
    \bigoplus_{v\ \mathrm{new}}H^2(G_v,\mathfrak l_U)
      \to H_c^3\to C^3_{\rm rel}\to0.
\]
The full local complexes at the new places have Euler
characteristic zero. Substitution gives
\[
   \ell C^1_{\rm rel}=-cd_K\ell U+\ell T-\ell H_c^3
             +\sum_{v\ \mathrm{new}}\ell H^2(G_v,\mathfrak l_U).
\]

At an unramified new place the unramified subgroups on
the two sides annihilate one another and are exact
annihilators by local duality and the Euler characteristic.
Testing the unramified directions therefore forces a dual
class $f$ to be unramified. For any additional inertia
tangent $A$ the test left over is, up to a unit,
\[
                         \operatorname{tr}(f(\Phi)A).
\]
The cup product on the tame quotient evaluates $f$ on
Frobenius and the inertia tangent on the chosen generator.
We now use this pairing to choose the moving primes.

\subsection{Choosing primes by the trace pairing}\label{subsec:probe-choice}
We choose new places for two purposes. To bound the relative
tangent space we need a finite list of trace tests detecting
dual classes. To separate tensor positions in
\S\ref{sec:tensor} we also need to know which Frobenius
line carries a given inertia character. For the latter
purpose we reserve places with the following properties.

\begin{definition*}[Probe]
For $r_*=V_3(A)|_{G_L}$ a \emph{probe} is one of the
numbered sequences of new places. Its places have degree one
over $\mathbf Q$, and the images of their chosen Frobenius
elements in the old group tend to a prescribed element
$g_\infty\in\ker\varepsilon$ with $r_*(g_\infty)$ of simple
spectrum.
The level changes at just that place over the underlying
rational prime. In the two-parameter rule we keep the two
independent diamond characters there.
\end{definition*}
The degree-one condition lets inertia act in one tensor
position at a time. Simplicity lets us recover its eigenvalue
on each line by inverting a Vandermonde matrix. We first
count parameters, writing $h$ for the number of inertia
parameters per place. After passing from traces to framed
matrices in \S\S\ref{subsec:transfer}--\ref{subsec:variable-frame},
we will choose the common limit $g_\infty$ for two probes
and, when needed, a second batch of places in
\S\ref{subsec:auxiliary}.
\begin{lemma}[The first choice of auxiliary primes]\label{lem:first-batch}
\resultbookmark{3}{Lemma}{The first choice of auxiliary primes}
Let $r_*=V_3(A)|_{G_L}$ and $d=[L:\mathbf Q]$. Use $p_1$ new
places with simple limiting Frobenius spectrum at $r_*$.
Use either $h=2$ reciprocal pairs of inertia values on ordered
eigenlines, or, for an early batch when $\xi=\chi$, $h=1$ and
\begin{equation}\label{eq:early-mark}
           I=(1+Z\Phi)(1+Z\Phi^{-1})^{-1}.
\end{equation}
On the characteristic-zero completed marked space at $r_*$,
variables minus equations relative to unrestricted old framed
matrices are at least $hp_1-4d$. The same lower bound holds for
arbitrary additional simple marks with the total number substituted.
For sufficiently many well-chosen marks the relative tangent
dimension at $r_*$ is at most $hp_1-cd$, using the full problem
if $\xi\ne\chi$ and the problem with the interchange involution
recorded in each old frame if $\xi=\chi$. One may include
further probes, counting them in $p_1$ and using the indicated
rule for the batch.
\end{lemma}
\begin{proof}
\stage{A relative presentation with all places framed}
First work at a finite stage and frame every place. Present
the global ring $R$ over the product of unrestricted local
deformation spaces, with base ring $D$, by
$P=D[[t_1,\ldots,t_m]]\twoheadrightarrow R$. Let $J$ be
the kernel and $\mathfrak a$ the augmentation prime at the
integral point $r_*$. The generators of
Lemma~\ref{lem:marked-group} and the frames bound $m$.
For $U=\mathcal O/\pi^j$ there is an exact sequence
\[
 0\to C^1_{\rm rel}\to U^m\to
   \operatorname{Hom}(J/\mathfrak a J,U)\to C^2_{\rm rel}.
\]
To verify it, push the universal lifting error for
$P/J^2\to R$ out by a homomorphism $J/\mathfrak a J\to U$.
Its kernel is finite after pushout, allowing continuous
lifts on finitely many clopen sets. Vanishing of the
relative obstruction gives a section over $D$. Its difference
from the map out of $P$ is a relative derivation with the
prescribed restriction to $J$, determined by $m$ entries
in $U$. Conversely a derivation with that restriction
corrects the lift. Derivations vanishing on $J$ give
precisely the relative tangents.

The length of degree three is bounded independently of
$j$ and the new primes. On the old cyclotomic kernel the
twist is trivial and the derived group has no rational
adjoint invariants. Choose finitely many old elements
witnessing this by a nonzero minor. Its valuation bounds
the invariant error at every precision. With all places
framed, exactness and \eqref{eq:relative-euler} give
\[
\begin{split}
  \ell\operatorname{Hom}(J/\mathfrak a J,U)
   &\le mj-\ell C^1_{\rm rel}+\ell C^2_{\rm rel}\\
   &=(m+4d)j+O(1).
\end{split}
\]

\stage{Equations and their relations in the limit}
Choose the same ambient coordinates at every stage. Use
matrix entries on the free source and the comparison frames,
the first frame fixing the basis. The old factors are fixed.
At a new place the residual action is unramified, so the
inertia image is in a pro-three congruence group. This kills
wild inertia and leaves the three-primary tame factor.
Thus the framed matrices $\Phi,I$ with their multipliers
and the tame relation suffice. On a fixed finite target
the relation eventually becomes commutation. This gives
a common ambient disc with the same $m$ relative coordinates.
Pass to a subsequence so that their values at the integral
points converge.

At $j=1$ the length estimate and Nakayama give a common
bound for the number of generators of $J$. Pad their lists
by zeros to a fixed length $b$, lift them to the common
disc and pass to a converging list. Modulo each power of the
maximal ideal the lists and the local equations stabilize.
On maps to finite local rings the resulting conditions are
precisely the limiting ones by Lemma~\ref{lem:marked-group}.
Testing each set of equations on the finite quotient by
the other proves equality of ideals to this precision.
Completeness shows that the limiting list generates the
relative ideal of the marked space.

We must retain relations too. The relations among the $b$
classes modulo $\mathfrak a J$ form a submodule of
$\mathcal O^b$ with at most $b$ generators. Take a converging
list of these as well. Each limiting relation holds because
in its expression in $\mathfrak a J$ we can also take limits
of the coefficients vanishing at the integral point. For
each fixed $j$ the relations on this list have the same
reduction as at a late stage. Imposing them gives the same
upper bound on the Hom length. Additional limiting relations
can only decrease it.

For a finitely generated $\mathcal O$-module the length of
its dual into $\mathcal O/\pi^j$ is its rank times $j$
up to bounded error. Division by $j$ and passage to the
limit thus give at most $m+4d$ equations after inversion
of $3$ and completion at the point.

\stage{Removing the new frames}
At a simple $\Phi$ the four ordered roots $\alpha_i$ lift
uniquely and a commuting inertia matrix is diagonal on the
four lines. For diagonal entries $u_i$ the traces against
$1,\Phi,\Phi^2,\Phi^3$ are $\sum_i u_i\alpha_i^a$,
$0\le a\le3$. The Vandermonde determinant is a unit in the
completed local ring, so the traces recover all four entries.
Each rule gives a smooth chart with ten framed Frobenius
parameters and $h$ inertia parameters, retaining $Z$ itself
in \eqref{eq:early-mark}.

The charts are invariant under basis change. Removing the
free factor of dimension ten for the comparison frame at
each new place gives the lower bound relative to the old
matrices
\[
          m-(m+4d)+(10+h)p_1-10p_1=hp_1-4d .
\]
This presentation can be pulled back by the old local
conditions.

\stage{The dual test for the upper bound}
When the interchange involution is prescribed, choose a
stable lattice on one plane and its translate on the other.
Scale the common alternating form to be perfect. Include
both residual actions in $\Delta$. Changes of lattice after
inversion require clearing only fixed denominators. Recording
the involution in every frame gives the block Lie module.

In the old group let $H=\ker\varepsilon$, allowing intersection
with any open normal subgroup in the block case. The algebra
spanned by $r_*(H)$ is the full matrix algebra in the full
case and the product of the two block algebras in the block
case. In particular for $\xi\ne1,\chi$ the group $H$ still
contains an interchange. Elements of simple spectrum are
dense, since the Zariski closure of every open coset contains
a coset of the derived group. On an interchanging coset
vary the product of the two off-diagonal blocks.

On $H$ the Tate twist disappears. For a dual cocycle $f$
put $\partial(u)=f(u)r_*(u)$. Then
\[
      \partial(uk)=\partial(u)r_*(k)+r_*(u)\partial(k).
\]
Suppose $\operatorname{tr}\partial(u)$ vanishes for all
simple-spectrum elements. It vanishes everywhere on $H$
by density. For any relation $\sum_i a_i r_*(u_i)=0$ and
any $k\in H$ we get
\[
  \operatorname{tr}\left(\sum_i a_i\partial(u_i)r_*(k)\right)
  =\sum_i a_i\operatorname{tr}\partial(u_i k)
    -\operatorname{tr}\left(\sum_i a_i r_*(u_i)\partial(k)\right)=0.
\]
Nondegeneracy of the trace pairing on either spanned algebra
makes $\partial$ respect all linear relations. Hence it
defines a derivation of that algebra.

The derivation is inner. Project an inducing matrix to its
skew-adjoint part. This projection commutes with conjugation
and fixes the values of $f$, making $f|_H$ a coboundary.
Subtract it globally. Normality now makes every value of
the remaining cocycle $H$-invariant, hence zero. Thus the
trace tests detect rational cohomology.

By finite dimensionality choose a finite detecting list.
Use Chebotarev to approximate it by degree-one Frobenius
representatives in successively deeper finite quotients,
including the cyclotomic precisions. The nonzero minor
witnessing detection persists under small changes.

\stage{Realizing the tests with the two rules}
For $h=2$ initially leave the new places unrestricted.
A dual class locally zero there descends to the old group.
At each new Frobenius its value is a coboundary. Pairing
with a commuting matrix kills that coboundary at the chosen
cyclotomic precision, so in particular the trace tests
vanish. Each local $H^2$ has length at most $2j+O(1)$ by
a nonzero minor of rank $\dim\mathfrak l-2$ for Frobenius
minus one on the adjoint.

For $h=1$ take the smooth rule. Orthogonality to unramified
directions again gives descent. At $Z=0$ the derivative in
\eqref{eq:early-mark} is $\Phi-\Phi^{-1}$. On a determinant-one
block $B$ use $B^{-1}=\operatorname{tr}(B)1-B$. The scalar
part pairs trivially with a traceless block, leaving twice
the trace test, with $2$ a unit.

\stage{The tangent dimension}
Use values of $f$ on fixed generators as coordinates.
The relation rows and the finite trace tests span a
submodule of a finite free dual over $\mathcal O$, so
finitely many of the original relation rows suffice. The
rational kernel consists precisely of coboundaries. Smith
normal form now bounds the length of the kernel modulo
$\pi^j$ after quotient by coboundaries independently of
$j$. At each fixed $j$ the marked-group construction realizes
these rows at all sufficiently late stages.

By \eqref{eq:relative-euler} and the unrestricted formula
the relative tangent length is at most $(hp_1-cd)j+O(1)$.
If there are $a$ independent characteristic-zero tangents,
scale them to integral ones. A nonzero coordinate minor gives
a lower bound $aj-O(1)$ on the length of their reductions.
For two parameters the simple-root and Vandermonde determinants
also bound the loss in recovering the roots and inertia values.
Letting $j$ grow gives $a\le hp_1-cd$.
\end{proof}

\subsection{Transferring relations by traces}\label{subsec:transfer}
At the original point the trace tests detect dual
cohomology classes. The Euler characteristic then bounds
the relative tangent dimension. To choose a second batch
of places we will need tests that work at nearby points
too. This requires a space of matrices with specified
local actions. We construct it from finite-level traces, for either
number of diamonds, without assuming an integral
pseudocharacter on torsion cohomology.

A relation on geometric characters is a statement about
scalar values. Traces of powers can detect nilpotence on a
generalized summand. To conclude that an operator vanishes
we will need
a further hypothesis on the central action.

\stage{A source with local factors}
Use Lemma~\ref{lem:marked-group} with $\rho_N:U_0\to\Pi_N$,
$K_N=\ker\rho_N$ and, in this subsection, $K=K_\infty$,
so $\Pi=U_0/K$. Mark sixteen fixed global words $h_i$ whose
matrices at $r_*$ have nondegenerate trace pairing. Denote
their trace Gram determinant by $H$. Form the free profinite
product
\[
               \mathcal G_0=U_0 * (*_{v\in S}G_{F_v}).
\]
The local factors and $U_0$ each map directly to $\Pi_N$.
This lets us compare a local element with a global word by
traces without choosing a section of $U_0\to\Pi_N$ on
the local group. Use the same ultrafilter throughout. For
the unitary application take the corresponding field, marks
and involution.

\stage{Hypotheses on the finite systems}
At both ends use commuting integral good coefficients on
their common generalized residual parts. A \emph{filter}
$A_N$ is a product of commuting operators with denominators
bounded at the fixed weight. Retain the systems on which its
value is nonzero. Assume that in characteristic zero these
systems have actual semisimple four-dimensional representations
with the specified good polynomials, unramified outside the
allowed sets. Require the limit $A$ to be invertible on
the generic fibre of the lifted finite summand.

We use either of the following realizations over $S_E=E[[Y]]$.
\begin{itemize}
\item A finite free summand in the matrix category of
\eqref{eq:matrix-category}, with cyclic trace \eqref{eq:cyclic}
and projections given at each order by polynomials in commuting
operators.
\item Finite free limiting matrices obtained directly, with
the trace computed by reduction at each precision.
\end{itemize}
At each fixed $Y$-order the integral operations must have
a common lattice bound on the finite module. In the first
case this follows from the two maps of
Lemma~\ref{lem:finite-lift}. The bound may depend on the
order and the summand. Require the original comparison on
$Y=0$ and there the specified residual determinant and
$H\ne0$.

Call an insertion \emph{central} if it commutes with the
listed operators and the operations being tested. Include
the filter in this commuting algebra. To test $D_N$ use
projection representatives commuting with the filter, the
central insertions and $D_N$ on finite-stage cohomology.
It suffices that the polynomials representing the projection
have these commutations. We will check them in each application.
\begin{lemma}[Transfer of the marked relations]\label{lem:marked-transfer}
\resultbookmark{3}{Lemma}{Transfer of the marked relations}
Use the above hypotheses. Tests on the filtered systems give
the following conclusions.
\begin{enumerate}
\item At every geometric central character on the generic fibre
there is a degree-four determinant with the specified marked
coefficients. Relations between them that hold on the tests hold
at that character. This includes integral converging power series
from the fixed determinant source with additional small parameters.
On $H\ne0$ the determinant gives actual matrices, over an
algebraic closure, factoring through $\Pi$ with the actual local
markings. Form or polarization identities transfer as well.
\item Suppose $D_N$ is formed integrally, up to bounded
denominators, from central operators and other operations
commuting with them. If it acts nilpotently on every filtered joint
generalized summand in cohomology, its limit acts nilpotently
on each generic central block.
\item If the central algebra acts by scalars on each such
block, part~(1) holds as equations of operators, before taking
the generic fibre. This last conclusion also holds for equations
in any reduced faithful finite central image. In an analytic
family of finite free summands it suffices to establish the
assertion after specializing at a dense set of weights and
comparing at every $Y$-order.
\end{enumerate}
\end{lemma}
\begin{proof}
\stage{One residual determinant}
At the unchanged good places all four characteristic
coefficients determine the geometric semisimple reduction
by Chebotarev and Brauer--Nesbitt, also in characteristic
three. Reduce a stable lattice and take a composition series.
The kernel of the fixed residual quotient acts trivially on
each graded piece. Its residual image is therefore unipotent,
and the congruence kernel on the lattice is pro-$p$. This
gives factorization through the marked group. On a set in
the ultrafilter the pullbacks to $\mathcal G_0$ have one
residual determinant.

Present its universal determinant ring by
\[
         \mathcal O[[z_1,\ldots,z_b]]\twoheadrightarrow R
\]
with generators as in Lemma~\ref{lem:period-test}. At each
fixed $N$ approximate each generator word by unchanged good
Frobenius classes. Chebotarev on a common finite quotient
gives simultaneous approximation at the moving and old ends.
Take compact limits of coefficients in both homotopy rings
with the comparison homotopies. Continuity gives the desired
values at every retained system.

After subtracting lifts of the residual values, the operators
are topologically nilpotent on the residual part. In any
finite quotient of the compact homotopy ring the factorial
projector of \S\ref{sec:moving} makes each centred good
operator nilpotent. Its compact limit in that quotient is
already attained among the approximants. For the finitely
many commuting centred operators with nilpotence exponents
$n_i$, every monomial of degree greater than $\sum_i(n_i-1)$
therefore vanishes there. This proves convergence of power
series in the $z_i$, with bounds allowed to depend on $N$.
The same proof applies to the finite matrix realization.

At this stage the source power series ring acts. To factor
through $R$ we still have to test its defining ideal. We
can include further words and small parameters by the
same construction.

\stage{Converging words at fixed auxiliary order}
For $\gamma_N\to\gamma$ in $\mathcal G_0$, allowing
convergence along $\mathcal U$, the universal characteristic
coefficients converge in $R$. Fix a lift of a limiting
coefficient to the source. If the difference at stage $N$
lies in a power of the maximal ideal, surjectivity lifts
it inside the same power. Use the largest such exponent
at most $N$ and add this lift to the fixed one. We have
chosen representatives converging already in the source.

On the finite module at $Y=0$ every eigenvalue of the
centred operators $z_i$ has norm less than one by the old
residual projection, also for the compact limits. At the
original analytic point simultaneous triangularization
and continuity of $r_*$ identify their diagonal entries
with the centred coefficients of $r_*$ on the old marks.
Now fix the $Y$-order. The successive quotients of its
finite ideal filtration have the action at $Y=0$.
Triangularize over a finite extension and choose $\rho<1$
bounding all diagonal entries of the $z_i$ in absolute
value and also $|\pi|$.

For matrix size $r$ let $B\ge1$ bound the entries. A term
in the expansion of a product entry can move strictly
above the diagonal at most $r-1$ times. Hence a product
of length $b'\ge r$ has norm at most
$B^{r-1}\rho^{b'-r+1}$, independent of the number of terms.
For $f_N\to f$ in the power series source truncate modulo
$(\pi,z_1,\ldots,z_b)^{b'}$. The polynomial part converges
by coefficient convergence. The remainder is a sum of
products of length $b'$ times integral series. After passage
to the limit the latter have the common lattice bound,
independent of $b'$. Letting $b'$ grow identifies the limit
action with $f(z)$. No uniformity across $Y$-orders is needed.

\stage{Lifting a trace expression to the whole complex}
Fix the order $j$. In the complex realization write
\[
        p_j=\sum_{\nu\in F_j}b_\nu(Y)\,W_\nu,\qquad
        b_\nu\in E[[Y]]/(Y)^j ,
\]
with $F_j$ finite and $W_\nu$ monomials in the listed
operations. For Lemma~\ref{lem:finite-lift} begin with the
interpolation polynomial at $Y=0$. The lifted error of
idempotence lies in an ideal of zero $j$-th power, so
$\lceil\log_2 j\rceil$ iterations of $3X^2-2X^3$ suffice.
A further multiplicity projection can be included by its
B\'ezout polynomial at this order.

Take for each $b_\nu$ the representative of total degree
$<j$, evaluate it in $S_N[1/p]$ and use the same operator
words at stage $N$. This gives $p_{j,N}$ on the whole
complex, without any interpolation on spaces of growing
rank. The coefficients and maximum word length are fixed.
By the nonarchimedean triangle inequality one denominator
depending on the weight and $j$ makes all these matrices
integral uniformly in $N$. We use the commutations of this
lift on cohomology. It need not be idempotent.

For fixed $a\ge1$ and central insertion $C_N$ form
\[
        \operatorname{str}\big(p_{j,N} C_N A_N D_N^a\big).
\]
In the direct matrix case take the trace on the given free
module with the identity in place of $p_{j,N}$.

\stage{Testing the diamond characters before truncation}
Evaluate in characteristic zero at every character of the
full diamond group ring. A nontrivial value $\zeta$ of
a generator sends its variable to $\zeta-1\ne0$, which
precludes evaluating that character modulo $(Y)^j$.
On the full ring the supertrace becomes the alternating
trace on cohomology. On a rejected generalized block $A_N$
is nilpotent, and on an accepted block $D_N$ is nilpotent.
In either case commutation gives zero trace. In the presence
of a level operator separating multiplicities, the inserted
product only needs to commute with these two operators.

The finite abelian group ring is torsion-free before
inversion and injects into the product of character fields
over a splitting field. Thus the trace vanishes in the full
ring coefficient by coefficient in the frame variables.
Clear a common denominator for the fixed $j,a$ and insertion.
To read coefficients of degree $<j$ modulo $\pi^l$ take
precision $\mathfrak m^{l+j}$ at late stages by
Lemma~\ref{lem:measure-eval}. Summing diagonal entries
does not enlarge the error even when ranks grow. Let $l$
increase, remove the denominator and apply \eqref{eq:cyclic}.
We obtain the trace identity modulo $(Y)^j$, up to the
single sign $(-1)^i$ in the complex case. Varying $j$ gives
\[
                     \operatorname{tr}(C A D^a)=0
                     \qquad(a\ge1).
\]

\stage{From power traces to nilpotence}
Extend to an algebraic closure of $\operatorname{Frac}S_E$.
For a retained central block $V$ write $e_V$ for its
projector. In the finite-dimensional commutative image
this is the idempotent of one local factor. Here $A$ is
invertible and Cayley--Hamilton expresses $A^{-1}$ as a
polynomial in $A$. Thus $e_VA^{-1}$ is a linear combination
of tested monomials. We may use it as $C$ in the trace
identity, introducing the inverse only on the generic fibre.

Let $r=\dim V$ and count the eigenvalues
$\lambda_1,\ldots,\lambda_r$ of $D|_V$ with multiplicity.
Then
\[
    0=\operatorname{tr}(e_VD^a)=\sum_{i=1}^r\lambda_i^a
                      \qquad(1\le a\le r).
\]
Newton's identities in characteristic zero successively
kill all elementary symmetric functions of positive degree.
The characteristic polynomial of $D|_V$ is $X^r$, proving
nilpotence and part~(2).

A single Jordan block of size two at zero passes every
one of these tests. For a geometric central character the
conclusion suffices, since a nilpotent scalar vanishes.
Apply it to the defining ideal of $R$ and the comparisons
of further words with their universal expressions. This
gives the asserted determinant relations of part~(1) even
though the finite-level tests used generalized summands.

\stage{Recovering words and their local images}
At a geometric field point take the semisimple representation
of the determinant by \cite[Thm.~2.12]{Ch}. Denote the
matrix of a word by $[\gamma]$. On $H\ne0$ the matrix
$B=(\operatorname{tr}[h_i h_j])_{ij}$ is invertible and
the sixteen $[h_i]$ form a basis of $M_4$. Thus
\[
      [\gamma]=\sum_i x_i(\gamma)[h_i],
      \qquad Bx(\gamma)=
         \big(\operatorname{tr}[\gamma h_j]\big)_{j=1}^{16}.
\]
For a product $[h_a][h_b]$ apply $B^{-1}$ to the triple
traces. This recovers the whole multiplication table.
After clearing powers of $H$, the unit, associativity and
$[\gamma\gamma']=[\gamma][\gamma']$ are polynomial
identities on word coefficients.

For $k\in K$ choose $k_N\in K_N$ approaching $k$. At stage
$N$ the traces of $k_N h_i$ equal those of $h_i$. Taking
limits in the displayed equations gives $[k]=1$. For
$\gamma_v\in G_{F_v}$ lift its image in each $\Pi_N$
arbitrarily to $U_0$. The ultrafilter limit has the same
sixteen mixed traces as $\gamma_v$, hence the same matrix.
The representation factors through $\Pi$ with the specified
local maps, independently of all choices of lifts.

For the symplectic adjoint prescribe $[g]^*=\mu(g)[g]^{-1}$
on the basis words, test it on each further word and verify
the anti-involution equations on basis products. In the
polarized case use the conjugate-dual rule with the marked
conjugation. The sign of the form is a scalar test too.
Over a splitting field, for a form matrix $B$ the trace
of $X\mapsto B^{-1}X^tB$ on $M_4$ equals
$\operatorname{tr}(B^{-1}B^t)$ by summing the diagonal
coefficients on matrix units. This is $-4$ for an alternating
form and $4$ for a symmetric one. Transfer this identity
with the product identities. After clearing powers of $H$
all these tests are polynomial. For a test valid only on
$H\ne0$, one additional factor $H$ gives vanishing also at
field points with $H=0$.

\stage{From characters to operators}
For part~(3), a central relation acts by a nilpotent scalar
on each generic block under the scalar action hypothesis.
It is zero there. Freeness embeds the endomorphism ring
into its generic fibre, giving the identity already over the
base. In a reduced faithful finite central image, nilpotence
likewise forces zero.

In the analytic case triangularize at the centre and rescale
the basis to make all strictly upper entries of the finitely
many $z_i$ small. The diagonal entries already have norm
less than one. Shrink the disc so all operator norms stay
strictly below one and the power series act analytically.
For a coefficient of total $Y$-degree $a$ work modulo
$(Y)^{a+1}$. Equality after specialization on a dense set
of weights makes that coefficient of the difference vanish
identically. Varying $a$ proves the series identity.

Suppose the auxiliary inertias act trivially at $Y=0$.
On every Artin thickening of the old module the determinant
is continuous on the old quotient. Each fixed good place
is eventually unchanged, giving its prescribed coefficients.
Chebotarev on the quotient proves uniqueness including
nondiagonal entries. We form the action image anew after
base change.
\end{proof}

\subsection{Matrices in a variable frame}\label{subsec:variable-frame}
Let $C$ be a finite local action image over the completed
analytic base of part~(3). The multiplication table defines
a free rank-sixteen algebra $\mathcal B$. In the dimension
count we will vary the frame, so we describe both the choice
of matrices and how to recover the basis change.

\stage{Splitting the algebra}
Lift the first diagonal matrix unit of the central fibre
to an idempotent $e$ in $\mathcal B$. The summand
$\mathcal B e$ reduces to a column of length four and
therefore is free of rank four over $C$. Left multiplication
gives
\[
                \mathcal B\longrightarrow
                    \operatorname{End}_C(\mathcal B e).
\]
This map reduces to an isomorphism between free modules of
the same rank sixteen and is thus an isomorphism. A cyclic
trace vanishes on off-diagonal matrix units and takes the
same value on each diagonal unit. Its value four on the
identity identifies it with matrix trace.

\stage{A symplectic basis}
In the symplectic case compose the adjoint with transpose.
The resulting automorphism is inner, as is seen by applying
its matrix units to a generator of the first line. Thus the
adjoint comes from a perfect form. Squaring the adjoint
shows that the transpose of this form equals it times a
scalar of square one. Since two is a unit and the reduction
is alternating, the scalar is $-1$. Choose a symplectic
basis lifting the original one.

For analytic germs start sufficiently close to the central
idempotent and iterate $x\mapsto3x^2-2x^3$. This squares
the idempotence error up to a polynomial factor. Elimination
then uses unit pivots. The Gram formula with the common
strict bound on the $z_i$ gives continuity of word
coordinates, in particular in the finite-dimensional
topology of every Artin quotient. For a completed finite
image use Artin--Rees on its inclusion in the finite
endomorphism module before passage to each quotient.

\stage{Recovering the ten parameters}
Fix the first local frame as global basis. The other frames
are independent $Y$-variables. Introduce the ten parameters
of a common symplectic basis change $P$ and take $P r P^{-1}$
as global matrices. We claim that the marked framed deformation
ring with the extra central operators surjects onto the
action image with these variables.

The image contains the word coefficients, hence the
multiplication table. The splitting above uses constant
lifts and operations in a complete local ring, so the image
contains the sixteen basis matrices before and after
conjugation by $P$. Write them as $h_i$ before conjugation.
At the identity the differential in the frame sends
$Z\in\mathfrak{sp}_4$ to $([Z,h_i])_i$. Its kernel commutes
with the full matrix algebra and hence consists of scalars.
The only scalar in $\mathfrak{sp}_4$ is zero. Some ten
coordinates therefore have invertible differential and
formal inversion recovers the parameters of $P$. This
accounts for all generators.

At Artin order continuity on the compact group bounds the
nilpotent parts of the matrix values after subtracting
their constants. A bounded lattice in the nilpotent ideal
together with the constant integral matrices generates a
finite integral algebra by nilpotence. Reduction factors
through the fixed marked quotients, giving genuine points
at every order. The argument extends to smooth polarization
frames modulo the scalar kernel.

\subsection{The two sets of auxiliary primes over the target field}\label{subsec:auxiliary}
Return to $F=L$, $p=3$. Write $\xi=1$ in the full symplectic
case. When an interchange occurs, it stays nontrivial on
$\Gamma=G_M$. We use $\chi$ also for the quadratic lift of
the mod-three cyclotomic character with values $\pm1$.

Two probes in the first batch will separate tensor positions
in \S\ref{sec:tensor}. A second batch is needed only when
$\xi=\chi$. The first tangent estimate in this case applies
with the interchange recorded. The dimension argument needs
a uniform estimate nearby where that self-twist has disappeared.
\begin{lemma}[A uniform relative tangent bound]\label{lem:second-batch}
\resultbookmark{3}{Lemma}{A uniform relative tangent bound}
We can take $p_1$ places in the first batch of
Lemma~\ref{lem:first-batch}, including the two probes below,
with two diamond parameters per place. If $\xi\ne\chi$ take
$p_2=0$. If $\xi=\chi$, there is a second batch of fixed size
$p_2$ for which the two-batch marked space, with the first old
frame fixing the basis, has relative tangent dimension over the
old framed matrices at most
\[
                       g=2(p_1+p_2)-4d
\]
at all nearby finite extension points with the second diamonds
trivial and without the $\chi$ self-twist. The tangent space here
allows \emph{both} batches to vary.
\end{lemma}
\begin{proof}
\stage{Two probes with one Frobenius limit}
Choose the same old Frobenius limit $g_\infty$ for two probes with
independent diamond variables. For $\xi\ne1,\chi$ choose
$g_\infty\in\ker\varepsilon$ interchanging the planes. This is
possible because $\chi$ is the only nontrivial quadratic
quotient of the cyclotomic image. Otherwise take
$g_\infty\in\ker\varepsilon\cap\ker\Delta$.

In either case choose four distinct eigenvalues. The Zariski
closure of any open coset in the specified kernel contains
a coset of the full connected derived group, by taking
commutators in a smaller open subgroup. On the interchanging
coset varying the product of the two off-diagonal blocks
allows roots $z,z^{-1},-z,-z^{-1}$. Apply Chebotarev in
normal closures of successively deeper finite quotients,
including $M$ and the cyclotomic precision. This gives two
places with the prescribed Frobenius representative to that
precision. Take distinct rational primes of norm $1\bmod 3^N$
and arrange eventual avoidance of every fixed finite set.

\stage{Inertia in a single position}
Choose the prolongation of a probe with decomposition group
$D_\ell$ over $\mathbf Q$. Its $L$-place has degree one,
so $D_\ell\subseteq G_L$. Unramifiedness in $M$ gives inertia
in $\Gamma=G_M$. Let $s_i$ represent the embedding $i$ of $L$.
If $s_j^{-1}s_i$ carries the chosen prolongation to another
above the same $L$-place then
\[
               s_j^{-1}s_i\in G_L D_\ell=G_L
\]
and $i=j$. Thus for inertia $\sigma$ at this prolongation,
the $j$-th conjugate of $s_i\sigma s_i^{-1}$ acts through
inertia at an unchanged place whenever $j\ne i$, hence
trivially. In position $i$ it acts by the chosen inertia.
We will use this on the tensor before projection.

\stage{Absolute irreducibility away from the self-twist}
Suppose $\xi=\chi$. In the first marked limit $\Pi_1$
put $H_0=\ker\Delta\cap\ker\varepsilon$. Near $r_*$ fixed
minors ensure absolute irreducibility of the full representation
and bound its centralizer on $H_0$ by dimension two. Over an
algebraic closure a simple $H_0$-submodule and its translates
span the full space. Hence the restriction is semisimple,
and its constituent multiplicities satisfy $\sum_i m_i^2\le2$.
The only reducible possibility consists of two inequivalent
constituents occurring once each. The full group permutes
them transitively, so opposite signs on them intertwine a
quadratic self-twist.

Finite generation of $\Pi_1$ gives finitely many quadratic
characters. For every nontrivial one other than $\chi$, choose
a word in $\ker\chi$ on which the character is negative and
$r_*$ has nonzero trace. Such a word exists by varying the
two independent $\mathrm{SL}_2$ factors in that coset. The
trace remains nonzero nearby and excludes that twist.
Shrinking for the finitely many characters proves absolute
irreducibility on $H_0$ off the $\chi$ self-twist.

\stage{One list of tests for all those points}
For a cocycle $f$ in the adjoint Tate dual consider
\[
           \operatorname{tr}(f(h)r(h)),\qquad h\in H_0,\quad
                     r_*(h)\ \text{of simple spectrum}.
\]
Simplicity is tested at $r_*$, so the set of words is fixed.
It is dense in $H_0$ by the coset calculation. At each point
off the self-twist the Tate twist on $H_0$ is trivial and
$r(H_0)$ spans $M_4$. As in Lemma~\ref{lem:first-batch},
vanishing of these tests makes $\partial(h)=f(h)r(h)$
a derivation of $M_4$. Project an inducing matrix to its
skew-adjoint part to get a coboundary on $H_0$. Absence
of adjoint invariants then gives a coboundary globally.

To choose the detecting words uniformly work over the
unconstrained integral first-batch framed ring. Assign
universal cocycle values to the free generators. Evaluation
on a word is linear in these values by the semidirect
product description at finite precision. In the finite
free dual take the submodule generated by the coordinate
rows for all kernel relations and the displayed trace rows
with a chosen lift of each word. Noetherianity selects a
finite subset of the original rows generating this submodule.
Every remaining row is a linear combination already before
specialization. The same list therefore suffices at every
point. Retain places for all its trace rows, adding places
if necessary.

\stage{Choosing the second batch}
At stage $N$ go far enough along the first sequence to
preserve its first $N$ finite quotient records and the
specified cyclotomic precision. In that quotient approximate
each chosen word by a degree-one Frobenius at a second-batch
place. Record maps and prolongations together. Deletion
of the second inertias recovers $\Pi_1$ with these Frobenius
marks by Lemma~\ref{lem:marked-group}. Why does a point with
trivial second diamonds factor through this deletion? At
such a place let $x_a$ be the four distinct Frobenius roots
and $\eta_a$ the eigenvalues of the commuting inertia on
their lines. With all four diamond values equal to one, the
trace equations \eqref{eq:four-moments} read
\[
                \sum_{a=1}^4 x_a^b(\eta_a-1)=0
                      \qquad(0\le b<4).
\]
The Vandermonde matrix is invertible. Thus every $\eta_a=1$,
so the second inertia is trivial.

\stage{A point descends while its tangents may vary}
Fix such a point $z$ off the self-twist and then a precision
$\varpi_z^j$. At the second batch a local coboundary vanishes
on inertia because the point is unramified. The strict dual
classes thus descend to the first marked group. At this
precision one finite quotient tests all assignments on free
generators into the finite semidirect product. At late stages
both relation and Frobenius rows have their limiting reductions.
The strict local condition kills the trace rows because the
cyclotomic value is one to this precision.

Rational detection and Smith normal form bound the joint
kernel length by $10j+O_z(1)$. Irreducibility gives at least
$10j-O_z(1)$ for the coboundaries, leaving bounded error
independently of $j$. At each new place a rank-eight minor
of adjoint Frobenius minus one bounds the local $H^2$ length
by $2j+O_z(1)$. Existing inertia in the first batch can
only decrease the invariant space. At the real places the
centralizer of an odd involution in $\mathfrak{sp}_4$ is
$\mathfrak{gl}_2$, giving the term $-4dj$.

A tangent at $z$ may change the second inertias, so we count
local terms from both batches. For $a$ independent relative
tangents scale the generator and frame coordinates to be
integral. Nonzero minors of these coordinates and the simple
root and Vandermonde calculations give
\[
     aj-O_z(1)\ \le\ \ell C^1_{\rm rel}\
          \le\ \big(2p_1+2p_2-4d\big)j+O_z(1).
\]
Dividing by $j$ and taking the limit proves the bound. The
number of primes is uniform in $z$ even though the precision
detecting each nonzero minor may depend on $z$.
\end{proof}

\subsection{The crystalline locus in the support}
\label{subsec:actual-cut}
For \S\ref{sec:sen} we need to specialize the arithmetic
module with every weight zero while still varying the
auxiliary coordinates. This is how we will obtain a line
annihilated by a specified Sen matrix. The centre itself
may have coincident roots.

The local calculations in \S\ref{sec:incidence} provide
two ways out of the coincidence. In scalar O we can
separate the two front roots on the unramified locus.
In S we can make the first Hom have rank one on the
crystalline locus of fixed type. It remains to see that
a component occurring in cohomology actually reaches one
of these open sets.

\stage{The coordinates on the support}
There is one place over $3$ with $[k:\mathbf Q_3]=d$.
Let $s$ count the old finite places, put $p'=p_1+p_2$
and count the auxiliary coordinates as follows.
\[
\begin{array}{l|r}
 \text{coordinates} &\text{number}\\ \hline
 \text{all old frames} &10s\\
 \text{diamonds in the first batch} &2p_1\\
 \text{diamonds in the second batch }Y_2 &2p_2\\ \hline
 \text{all auxiliary variables }Y &h=10s+2p'\\
 \text{auxiliary variables after setting }Y_2=0 &h_1=10s+2p_1
\end{array}
\]
Write $W$ for the weight coordinates, numbering $w=d$ in
S and $w=2$ in scalar O. For the relative tangent bound
$g=2p'-4d$ of Lemma~\ref{lem:second-batch} we have
$10s+g=h-4d$.

Let $\mathscr C$ be a reduced analytic local algebra finite
over the germ in $(W,Y)$, acting faithfully on a nonzero
finite free module over this base. Keep the notation after
completion. The embedding in a matrix ring makes $\mathscr C$
torsion-free over the regular base. Each minimal prime
contracts to zero since every nonzero base element is a
nonzerodivisor. Thus all components have dimension $h+w$.

We use the following hypotheses on this action image.
\begin{enumerate}
\item It carries the marked matrices and its old restrictions,
including the local parameters, lie in the images of
Lemmas~\ref{lem:line-incidence} and \ref{lem:scalar-incidence}
as applicable. The other old framed spaces are smooth of dimension
ten. No new variables besides the matrices, frames, new roots,
diamonds and indicated local parameters are necessary.
\item If $\xi\ne\chi$, take $p_2=0$. At the centre the relative
tangent dimension over the old local data is at most $g$. If
$\xi=\chi$, the same bound holds at all nearby finite field-extension
points on $Y_2=0$ without the marked $\chi$ self-twist.
This bounds the tangent space of the \emph{uncut} problem.
\item In the latter case the locus $Y_2=0$ admitting the self-twist,
with its normalized intertwiner, has relative tangent dimension
at the centre at most $2p_1-3d$ over its old local data with
intertwiners. For this bound local conditions may be imposed by
base change.
\end{enumerate}
Only upper bounds on the relative tangent dimensions are
assumed. They will come from the finite marked-group tests.
\begin{lemma}[A good prime on the support]\label{lem:actual-cut}
\resultbookmark{3}{Lemma}{A good prime on the support}
In scalar O there is a prime through the given germ at which the
front plane is unramified and the two first values are distinct.
In S there is one at which the total family is crystalline of
filtration numbers $0,0,1,1$, the first character is unramified
and the first Hom has rank one. More precisely these primes in the
completion contain the corresponding closed conditions and avoid
the indicated bad minors. In particular they contain $(W)$.
There is no stipulation that they contain $(Y)$.
\end{lemma}
\begin{proof}
\stage{Scalar O}
Lift relative cotangent generators. Complete Nakayama gives
a surjection onto $\mathscr C$ from the completed old local
product with $g$ additional variables. The factor at $3$
has geometrically integral completion of dimension sixteen
by Lemma~\ref{lem:scalar-incidence}. With the other smooth
factors the source is integral of dimension
\[
                10(s-1)+16+g=h+2
\]
because $d=1$. This equals the target dimension, so the
kernel is zero. The formal curve of that lemma now lies on
the actual support. Its generic point separates the two
front values with both weights zero.

\stage{Retaining the line in S}
For a simple first root take the central point. Otherwise
pull the proper line incidence back to $\mathscr C$. Each
point over the old image has a nonempty projective fibre
which stays nonempty under residue-field extension. Hence
the base change is surjective on underlying spaces.

Use small affinoid representatives and the projective model
of Lemma~\ref{lem:line-incidence}. The finitely many
components have closed images, so a reduced component $Z$
dominates a component through the centre and meets the
central fibre by properness. Work on this $Z$. At every
closed point we have local dimension at least $h+d$.
In fact the integral affinoid base has dimension $h+d$
and is finite over a polydisc. The residue extension at
a closed point is finite. The dimension formula over the
regular polydisc gives $h+d$ plus the transcendence degree
of the function field extension, and analytification has
the same completed local ring there. This also gives the
bound away from the central fibre.

Impose on $Z$ the crystalline incidence of
Lemma~\ref{lem:line-incidence}. Along the central fibre
it is smooth of codimension $2d$ in the smooth local line
space, so it is defined there by $2d$ equations. Their
pullback lowers dimension by at most $2d$ even if $Z$ is
singular. The crystalline locus in $Z$ therefore has
dimension at least $h-d$.

\stage{The case \(\xi\ne\chi\)}
Pull the relative tangent bound back to the incidence.
At a point $z$ over the centre it gives a surjection
\begin{equation}\label{eq:inc-iso}
  \widehat{\mathcal O}_{\text{old with line},z}[[t_1,\ldots,t_g]]
               \longrightarrow \widehat{\mathcal O}_{Z,z}.
\end{equation}
The regular source has dimension $10s+5d+g=h+d$, the
lower bound just proved for the uncut target. Thus the
map is an isomorphism. Vary the return in the crystalline
incidence as in Lemma~\ref{lem:line-incidence} to reach
the rank-one open.

\stage{The exceptional case \(\xi=\chi\)}
The bound $g$ is available on $Y_2=0$ off the self-twist.
Call a crystalline point bad if $\ker(\Phi-\delta(\varpi))$
has dimension at least two. We will bound the dimension
of the bad self-twist locus on $Y_2=0$ after forgetting
the line, and compare it with a lower bound for the image
of the crystalline locus.

The unit Gram determinant bounds the kernel of the
intertwining equations by dimension one near the centre.
On the self-twist locus solve by a nonzero minor and
normalize the scalar square to one with the choice at the
centre. This recovers the intertwiner up to sign. The sign
under the adjoint is locally the central one, so the
intertwiner is self-adjoint with two nondegenerate eigenspaces.
At an old place away from $3$, fixing it leaves a
six-dimensional adjoint summand. Its $H^2$ vanishes by
vanishing for the full module. The framed tangent thus has
dimension six, and the orbit of the involution adds four.

At $3$ the local sign is unramified quadratic. Over the
unramified quadratic extension $k'/k$ the positive plane has
fixed determinant and numbers $0,1$ at each of $2d$ embeddings.
Its framed crystalline parameters have dimension $3+2d$,
counting the return and filtration lines. To recover the
negative plane and the action choose the map from the positive
to the negative plane for an interchanging element. Its
determinant is prescribed and its square as an interchanger
determines the reverse map. This adds three parameters.
The involution adds four, the root choices are finite and
the middle trace is determined.

On the bad locus let $\lambda=\delta(\varpi)$. The
eigenspace for $\lambda$ has dimension at least two. The
unramified self-twist gives the same for $-\lambda$. These
distinct nonzero eigenvalues exhaust the space and
$\Phi^2=\lambda^2 1$. The return on the positive plane over
$k'$ is therefore scalar. With fixed determinant there are
only finitely many such scalars, losing all three return
parameters. At $3$ the dimension bound is now
$(3+2d)+3+4-3=7+2d$. Adding the other places and the
relative bound with involution gives on the reduced locus
\[
       10(s-1)+(7+2d)+(2p_1-3d)=h_1-d-3 .
\]

\stage{Comparing the two dimensions}
Suppose that near the central fibre no point of the crystalline
cut on $Z$ has first Hom of rank one. We have
\[
\begin{array}{l|r}
 \text{space} &\text{dimension bound}\\ \hline
 \text{crystalline cut on }Z &\ge h-d\\
 \text{the same cut with }Y_2=0 &\ge h_1-d\\
 \text{image after forgetting the line}&\ge h_1-d-1
\end{array}
\]
For the second row impose $h-h_1=2p_2$ equations at a point
of the central fibre. For the third, the eigenspace
$\ker(\Phi-\alpha)$ meets a filtration plane trivially at
the centre and so has dimension at most two. In the finite
Herr complex the corresponding minor remains nonzero nearby.
Thus the first Hom has dimension at most two throughout,
and the fibres of the forgetful map are contained in
projective spaces of dimension at most one. Apply the
dimension theorem for this proper map.

Under our supposition the image is bad. Since
$h_1-d-1>h_1-d-3$, it cannot be contained in the self-twist
locus. On small rigid representatives properness allows
shrinking along the whole central fibre. The Jacobson
property of affinoid charts supplies a finite extension
point off the self-twist arbitrarily near that fibre.
Lift it to $z\in Z$.

At this point $Y_2=0$ but the tangent estimate concerns
the problem with all $Y_2$ directions allowed. Hence we get
\eqref{eq:inc-iso} for the uncut space with the same regular
source of dimension $h+d$. The target again has dimension
at least $h+d$, so this is an isomorphism. The crystalline
cut in these coordinates is the local crystalline incidence
with free parameters adjoined. Near the central fibre its
rank-two kernel locus contains no component by smoothness
and the return variation of Lemma~\ref{lem:line-incidence}.
This contradicts our supposition.

\stage{Completion}
On the framed crystalline quotient the eigenline and trace
conditions of Lemma~\ref{lem:line-incidence} are closed.
The bad locus is closed by rank minors. Properness projects
a component of the cut meeting the good open to a closed
germ meeting that open. Faithfully flat completion preserves
this noncontainment. Choose a prime of the completed closed
germ in the open. It contains the weights, with no requirement
that it contain every auxiliary coordinate.
\end{proof}

The preceding argument chooses a point on the crystalline
cut. In \S\ref{sec:tensor} we will need a different
consequence of the local conditions. To generate matrices
at every height-one prime we must exclude a divisor on which
the self-twist persists. The following bound does this when
$d\ge2$.

\begin{lemma}[Codimension of the self-twist]\label{lem:twist-codim}
\resultbookmark{3}{Lemma}{Codimension of the self-twist}
Suppose $\xi=\chi$ with the inert choice of local sign.
In O the roots are distinct since interchange negates them,
so we use $w=2d$. In S the
marked self-twist on the first-line image forces every $a_i=0$
on the reduced locus. In O it forces $a_i=b_i$ for all $i$.
Thus on a finite support over $(W,Y)$ its dimension is at most
$h+w-d$.
\end{lemma}
\begin{proof}
Normalize the intertwiner $J$ as above. In O it preserves
the front plane. Neither of its one-dimensional constituents
is isomorphic to its own nontrivial quadratic twist, so the
twist exchanges them. Since it is unramified the two unit
characters agree, giving $a_i=b_i$.

In S choose the actual line $\mathcal L=W(\delta)$ over
a finite extension. By alternation and self-adjointness
\[
    \langle v,Jv\rangle=\langle Jv,v\rangle
                       =-\langle v,Jv\rangle .
\]
Thus $J\mathcal L\subseteq\mathcal L^\perp$. Its map to
$\mathcal D=\mathcal L^\perp/\mathcal L$ is nonzero, since
otherwise we would have a nonzero map from $W(\chi\delta)$
to $W(\delta)$ despite the nontrivial unramified sign.
Dualize the evaluation inclusion of
Lemma~\ref{lem:line-incidence} and tensor with $W(\mu)$.
Writing $N_k$ for the norm gives
\[
     \mathcal D\longrightarrow W(\bar\beta)\otimes V_{F_{\rm mid}/\beta}
                                      \otimes W(N_k^{-1}).
\]
Take a two-step unramified flag of the target, also in the
Jordan case. For one middle root $b$ the rank-one Hom
criterion \cite[Prop.~2.10(1)]{NakB} gives
\[
       \bar b N_k^{-1}/(\chi\delta)=\prod_i\tau_i^{-n_i},
                       \qquad n_i\in\mathbf Z_{\ge0}.
\]
Near the centre $b,\delta(\varpi)$ both have valuation
$1/2$ for $v(q)=1$. Since $v(N_k(\varpi))=1$ and
$v(\tau_i(\varpi))=1/d$, evaluation gives
$-1=-\sum_i n_i/d$. Only finitely many nonnegative integer
tuples have sum $d$. Restrict to units and shrink about the
centre. Of the finite list of resulting unit characters
for $\delta$, only the trivial character remains, giving
$a_i=0$.

Either case imposes $d$ independent weight equations.
Finiteness over $(W,Y)$ bounds the dimension by $h+w-d$
on the reduced analytic locus and then on its completion.
The estimate concerns only this reduced locus.
\end{proof}

\section{Recovering the arithmetic tensor}\label{sec:tensor}
\running{Recovering the arithmetic tensor}
A two-dimensional Jordan block and the sum of its constituents
have the same eigenvalues on all powers. In \S\ref{sec:sen}
the nilpotent part of the action enters the differential,
so we have to recover the extension data that the spectral
inclusion of Lemma~\ref{lem:weak-spectrum} cannot see.

We will identify the action of each complete arithmetic
word $w$ between two projections. In the notation of
\S\ref{sec:moving} this means $e\,w\,e$ on the image of $e$.
For $w=w_1w_2$ the calculation includes the term
$e\,w_1(1-e)w_2\,e$ that would be lost on compressing the two
letters separately.

\stage{Two sources of independent tensor factors}
Assume the generalized $e$-summand of
\S\ref{sec:concentration} is nonzero at the original point.
For O we may take $e=1$ by Proposition~\ref{prop:fixed-ends}.
Write $\Sigma_F$ for the embeddings of $F$, $d=|\Sigma_F|$ and
$\Gamma=G_{F^*}$ with $F^*$ the normal closure.
\begin{itemize}
\item For $B/H$ take $F=H$ and work with $\Gamma$ at the
old level. The conjugates already have joint derived group
$\mathrm{Sp}_4^d$.
\item For $A_L$ take $F=L$, so $F^*=M$. The conjugates at
the centre come from a single representation of $G_{\mathbf Q}$. We
distinguish the $d$ positions by varying inertia at the
primes of Lemma~\ref{lem:second-batch}. An arithmetic word
can now vary with the stage, so we use the group of sequences
$\mathcal G=\prod_N\Gamma$.
\end{itemize}
The mixed complexes and both Sen extremes are at the old
level. For Sen theory we will return to constant sequences.

Let $W$ be the completed weight ring and $\mathcal V$ the
old projected module in degree $3d$. The variables $Y$
record diamonds and frames. Augmentation sets $Y=0$ with
the weights still free. On the tensor let $e_{\mathscr T}$
select the same cluster of the fixed element $g$ as $e$,
taking $e_{\mathscr T}=1$ if $e=1$.
\begin{theorem}[Finite summand comparison]\label{thm:finite-summand}
\resultbookmark{2}{Theorem}{Finite summand comparison}
For $A_L$ let $R=W[[Y]]$ with all auxiliary and frame
variables. For $B/H$ let $R=W$. The old
$e$-module $\mathcal V$ is the augmentation of a nonzero
finite free $R$-module $\mathscr N$ with finite reduced local
central image $\mathscr C\subset\operatorname{End}_R\mathscr N$.
There is a continuous four-dimensional representation $r$ over
$\mathscr C$ of the marked profinite group $\Pi$ for $A_L$ and
of the old Galois group for $B/H$.
It has the prescribed marked matrices, good polynomials,
multiplier, old local conditions and operator values. Continuity
over a completed local ring is understood on all finite-order
quotients with their coefficient-field topology. Write
\[
     \mathscr T=\bigotimes_{i\in \Sigma_F}(r^i\varepsilon^{-2}),
      \qquad \mathscr H=e_{\mathscr T}\mathscr T ,
\]
on the \emph{abstract} group of sequences $\mathcal G$ via
the maps of the next subsection, or on $\Gamma$
without auxiliaries. Then
\begin{equation}\label{eq:true-action}
     \mathscr N\simeq\mathscr H\otimes_{\mathscr C}\mathscr D
\end{equation}
with $\mathscr D$ nonzero finite free over $R$.
A word with projections only at the two ends acts as the
corresponding compressed matrix on the first factor. After
augmentation this is the actual old arithmetic action with
the two projections, compatibly with all finite weight thickenings.
\end{theorem}

\stage{Why the arithmetic projection comes last}
At a regular test weight we bound the dimension of one nonzero
level eigenspace in two ways.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\pdfbookmark[2]{Diagram. The two bounds before projection}{tensorbounds}
\phantomsection\label{map:tensor-bounds}%
\begin{tikzpicture}
\node[smallbox,text width=5.7cm] (u) at (-3.3,0)
 {One level eigenspace (\S\ref{subsec:tensor-rank})\\
  multiplicity at most $4^d$};
\node[smallbox,text width=5.7cm] (l) at (3.3,0)
 {Tensor spectrum and $\mathrm{Sp}_4^d$ (\S\ref{subsec:tensor-identify})\\
  simple constituents of dimension $4^d$};
\node[focus,font=\footnotesize] (t) at (0,-1.35)
 {One copy of the tensor before applying $e$};
\draw[arr] (u.south) -- ([xshift=-1.85cm]t.north);
\draw[arr] (l.south) -- ([xshift=1.85cm]t.north);
\end{tikzpicture}
\end{minipage}
\end{center}
The image of $e$ need not be stable under the group, so the
right-hand argument could fail on it. Lemma~\ref{lem:independent-tensor}
gives the bound for $B/H$ at the old level. For $A_L$ we
must first separate the factors. Once the bounds agree we
project whole words and descend their relations over $R$.

\subsection{Moving inertia in one tensor position}
For $A_L$ we need two maps with very different purposes.
The first evaluates a sequence in the marked group. The
second restricts the resulting tensor back to the old
Galois action at $Y=0$. We describe both before generating
matrices with a probe.

\stage{The common free source}
At each stage we have
\[
    G_L\xrightarrow{\ \pi_N\ }\Pi_N
           \xleftarrow{\ \rho_N\ }U_0 .
\]
The left arrow is the Galois quotient allowing the new
ramification. The right arrow uses the common free profinite
group of Lemma~\ref{lem:marked-group}. The kernels
$K_N=\ker\rho_N$ on this fixed source stabilize in every
finite quotient, giving $K_\infty$ and $\Pi=U_0/K_\infty$.
This is the source on which the limit is formed.

For $u=(u_N)\in\prod_N G_L$ choose $w_N\in U_0$ above
$\pi_N(u_N)$ and use the ultrafilter of \S\ref{subsec:transfer}.
Set
\[
 \lambda:\prod_N G_L\longrightarrow\Pi,\qquad
            \lambda(u)=\bigl(\lim_{\mathcal U}w_N\bigr)K_\infty .
\]
Compactness gives the limit. If we choose $w'_N$ instead,
the image of $w_N^{-1}w'_N$ in each finite quotient eventually
belongs to the image of $K_\infty$. The limits therefore
agree modulo $K_\infty$. Products of lifts lift products,
giving a homomorphism. To lift the class of $w\in U_0$
choose $u_N$ above $\rho_N(w)$ at each stage. Then all
$w_N$ can be taken equal to $w$, proving surjectivity.

\stage{Continuity after augmentation}
Every sequence supported at finitely many stages belongs
to the kernel because $\mathcal U$ is nonprincipal. These
sequences are dense in the product topology. A nontrivial
pullback along $\lambda$ to a Hausdorff target is therefore
discontinuous for that topology. We use this abstract group
map only for identities of matrices.

At $Y=0$ the new inertias become trivial. The representation
of $\Pi$ then factors through the old quotient by
Lemma~\ref{lem:marked-group}. A constant sequence maps there
to the original element. Thus we recover a continuous action
for the later differentiation. The old local maps into $\Pi$
themselves are continuous even before augmentation.

\stage{The image of the normal closure}
Put $\Pi'=\lambda(\mathcal G)$. It is normal in $\Pi$ by
normality of $\Gamma$ in $G_L$. In the finite set $G_L/\Gamma$
exactly one coset contains $u_N$ on a set in $\mathcal U$.
Changing the other terms of $u$ leaves $\lambda(u)$ unchanged.
Thus $\lambda(u)$ is the image of a constant coset
representative times an element of $\Pi'$. In particular
$[\Pi:\Pi']\le[G_L:\Gamma]$.

For closedness take in each $U_0/U_0[j]$ the ultrafilter value
of the image of $\rho_N^{-1}(\pi_N(\Gamma))$. These finite
subgroups are compatible. For a word in their inverse limit,
choose at stage $N$ a lift in the indicated preimage matching
it through the largest possible $j\le N$. This cutoff tends
to infinity along $\mathcal U$, giving the word as a limit
of such lifts. Hence $\Pi'$ is closed and its image after
inertia deletion is exactly the old image of $\Gamma$.

\stage{The \(i\)-th conjugate}
Fix $s_i\in G_{\mathbf Q}$ inducing $i:L\hookrightarrow M$.
Normality gives $s_i^{-1}\Gamma s_i=\Gamma$, so for
$\gamma=(\gamma_N)\in\mathcal G$ we can set
\[
  r^i(\gamma)=r\bigl(\lambda((s_i^{-1}\gamma_Ns_i)_N)\bigr),
  \qquad
  \varepsilon(\gamma)=\lim_{\mathcal U}\varepsilon(\gamma_N).
\]
Each component map onto $\Pi'$ is surjective. This alone
would still allow a diagonal image. Take instead a sequence
of tame generators at a probe and conjugate by $s_i$.
By \S\ref{subsec:auxiliary} the resulting tuple has the
chosen inertia in position $i$ and the identity in every
other position. Conjugation by any sequence preserves all
these identity entries, and surjectivity now lets us
conjugate the $i$-th entry by the entire image of $\Pi'$.

A probe has two independent diamond characters. Varying
one character with its inverse and fixing the other pair
produces the infinitesimal matrix $Z$ in the next lemma.
Its conjugates will give the Lie algebra in this one
position.

\begin{lemma}[Generation in one tensor position]\label{lem:probe-generation}
\resultbookmark{3}{Lemma}{Generation in one tensor position}
Let $\Phi$ be the Frobenius of either probe with ordered simple
spectrum, $P_1,P_4$ its first and paired projectors and
$Z=P_1-P_4$. In any field fibre of a local marked family through
$r_*$, the $\Pi'$-conjugates of $Z$ generate $\mathfrak{sp}_4$
as a Lie algebra, with the only possible exception of a
$\chi$ self-twist when $\xi=\chi$. This works also for a
second local family through a sufficiently near \emph{old}
system without this self-twist.
\end{lemma}
\begin{proof}
Let $\mathfrak a$ be the Lie algebra generated by the
conjugates of $Z$. It is stable under $r(\Pi')$ and its
Zariski closure. It will suffice in several cases to prove
generation at the closed point. Choose ten spanning brackets
of conjugates there, including brackets of length one.
Their determinant in a basis of $\mathfrak{sp}_4$ is a unit
of the local ring, so they span in every field fibre.

\stage{Full symplectic image}
If the connected derived group at $r_*$ is $\mathrm{Sp}_4$,
the nonzero stable subalgebra $\mathfrak a$ there is an
ideal of $\mathfrak{sp}_4$. Simplicity and the determinant
test give the claim.

\stage{Interchanging the two planes}
For $\xi\ne1,\chi$ write $V_1,V_2$ for the orthogonal
symplectic planes at the centre. As a module for their
two special linear groups,
\[
 \mathfrak{sp}(V_1\oplus V_2)=
 \mathfrak{sl}(V_1)\oplus\mathfrak{sl}(V_2)
                      \oplus(V_1\otimes V_2).
\]
The block sign $J$ equal to $1,-1$ on the two planes
anticommutes with $\Phi$. If $Z$ were block diagonal, $J$
would commute with it and preserve its $+1$ eigenline.
Yet $J$ takes the $\Phi$-eigenline for $x$ to the distinct
one for $-x$. Thus $Z$ has nonzero projection to the last
summand. By complete reducibility and inequivalence of the
three simple summands, $\mathfrak a$ contains $V_1\otimes V_2$.

The off-diagonal map for $u\otimes v$ takes $x\in V_1$ to
$\langle u,x\rangle v$ and $y\in V_2$ to $\langle v,y\rangle u$
up to a common sign convention. Bracket it with the map
for $u\otimes v'$. On $V_2$ the result is zero by
$\langle u,u\rangle=0$. On $V_1$ it is
\[
                  x\longmapsto
       2\langle v,v'\rangle\langle u,x\rangle u .
\]
For $\langle v,v'\rangle\ne0$ these maps span
$\mathfrak{sl}(V_1)$ as $u$ varies. Interchange the planes
to obtain $\mathfrak{sl}(V_2)$ and apply the determinant test.

\stage{A probe preserving the planes}
For $\xi=\chi$ the probe is in $\ker\chi$. Use $P=Z^2=P_1+P_4$
to define the planes $\operatorname{im}P,\ker P$ throughout
the family. The eigenvalues of $Z$ on them are $(1,-1)$
and $(0,0)$. Thus $\operatorname{ad}Z$ has weights $0,\pm2$
on the diagonal blocks and $\pm1$ off the diagonal. The
projection onto the diagonal blocks is
\[
     \mathcal P_Z=1+\tfrac13(\operatorname{ad}Z)^2
                                  ((\operatorname{ad}Z)^2-4).
\]
It takes values $1,0$ on the respective weight sets and
preserves $\mathfrak a$ since $Z\in\mathfrak a$.

At the centre the two special linear groups and an interchange
in $\Pi'$ give six projected conjugates spanning the diagonal
blocks. The corresponding minor remains invertible. Both
diagonal Lie algebras therefore belong to $\mathfrak a$ in
every fibre. If some conjugate has a nonzero off-diagonal
component, subtract its projection under $\mathcal P_Z$.
The two diagonal Lie algebras then generate the full
irreducible off-diagonal module from the difference.

\stage{How failure of generation gives a self-twist}
Suppose all conjugates in a fibre are block diagonal. Each
is semisimple of rank two and traceless on each plane.
A nonzero semisimple traceless two-by-two matrix has rank
two, so exactly one block is nonzero. Its supporting plane
is the translate of $\operatorname{im}P$ by the conjugating
element.

Write $\Pi'_0=\Pi'\cap\ker\chi$. For $b\in\Pi'_0$ the
first diagonal block of $r(b)$ is invertible at the centre
and hence in this fibre. The support of $r(b)Zr(b)^{-1}$
must therefore be the first plane. By orthogonality $\Pi'_0$
preserves both. Its commutant contains $P,1-P$ and is
exactly their span. In fact at the centre the independent
special linear groups give dimension two, and a minor of
the commutator equations gives the same upper bound
throughout the local family.

By normality of $\Pi'_0$ in $\Pi$, the group $\Pi$ permutes
the two primitive idempotents. To identify the permutation
sign, take representatives of the finitely many cosets
modulo $\Pi'_0$. The diagonal or off-diagonal block that
was invertible at the centre remains so, forcing the same
permutation. We obtain
\[
         (2P-1)r(b)(2P-1)^{-1}=\chi(b)r(b)
                       \qquad (b\in\Pi).
\]

\stage{A second family through a nearby old point}
At a nearby old point it suffices to check the invertibility
condition for $\Pi'_0$ on finitely many generators of the
image of $\Gamma\cap\ker\chi$ in the old quotient. That
image is open and topologically finitely generated. Plane
preservation extends to all of it by continuity. The minors
used so far, including the ones for coset representatives,
persist by Lemma~\ref{lem:uniform-words}. If the nearby old
point has no self-twist, generation therefore holds at it.
Choose a nonzero ten-column determinant at this particular
point. It stays a unit on the local family through it.
The final ten columns may depend on the old point.
\end{proof}

\subsection{A rank bound before arithmetic projection}\label{subsec:tensor-rank}
We begin the comparison at test weights. Two projections
will enter. The level operator $B_\kappa$ commutes with
arithmetic, so we can use its primary parts to separate
level vectors. The projector $e$ is itself defined by an
arithmetic element. Its image need not support an action
of the whole group. We postpone this second projection until
after identifying the representation.

\stage{The analytic lift}
At each new prime choose one order of the four roots. The
limiting Frobenius discriminants are nonzero at the old
system, hence invertible on its generalized summand as
nonzero scalars plus nilpotents. The chosen order thus
recovers one old copy by Lemma~\ref{lem:diamond-augmentation}.
Proposition~\ref{prop:fixed-ends} and the analytic lift of
Lemma~\ref{lem:finite-lift} give $\mathscr N$ on a disc in
the weights and auxiliary parameters.

For the count in \S\ref{subsec:actual-cut} use ten variables
per old comparison frame except the first. Add the ten
independent symplectic basis coordinates constructed after
Lemma~\ref{lem:marked-transfer}, by scalar extension on the
cochains. A common change of basis conjugates the recovered
tensor and its projector together. This leaves the comparison
unchanged and supplies exactly $10s$ frame coordinates for
$s$ old places.

\stage{The algebraic lift at a test weight}
In the small weight disc take integral weights with the
large gaps of Lemma~\ref{lem:large-eval} and the distinct
multisets of Lemma~\ref{lem:early-extreme}. They are dense.
Within each congruence class we can add arbitrarily large
independent multiples of the modulus, meeting the gap and
distinctness conditions while preserving the compact character.

At such a $\kappa$ retain all the old algebraic systems in
the primary neighbourhood in the fixed perfect window.
Lemma~\ref{lem:uniform-words} makes every one uniformly
close to the old system after shrinking. This uses the
bounded coefficient degrees and fixed ramification set
following Lemma~\ref{lem:regular-packet}. When $\xi=\chi$
a self-twist would give an unramified quadratic self-twist
at the place over $3$. It would take the return root of
smallest slope to its negative, impossible since this slope
has multiplicity one at a test weight.

Enlarge $E$ at $\kappa$ if necessary and apply the algebraic
lift of Lemma~\ref{lem:finite-lift} to the whole cluster
before taking $e$. The two constructions give the following
actions.
\begin{center}\small
\begin{tabular}{@{}p{.28\linewidth}p{.25\linewidth}p{.40\linewidth}@{}}
\toprule
Module & Parameters & Arithmetic operators\\
\midrule
Analytic lift $\mathscr N$ & weights and $Y$ &
words between two copies of $e$\\[3pt]
Algebraic lift at $\kappa$ & $S_E=E[[Y]]$ &
all words before taking $e$\\[3pt]
Common specialization & $\kappa$ and $Y=0$ &
old words on the chosen copy, compressed by $e$\\
\bottomrule
\end{tabular}
\end{center}
Lemma~\ref{lem:comparison-corner} compares the first two
rows after compression at every order in $Y$.

\stage{One level eigenspace}
On the algebraic lift use $B_\kappa$ of
Lemma~\ref{lem:level-split}. Its distinct primary factors
at $Y=0$ have pairwise invertible resultants. Hensel lifting
and B\'ezout give compatible polynomial projectors modulo
every $(Y)^j$. A nonzero image $\mathcal P$ is free as a
summand over a local ring and satisfies
\[
        1\le\operatorname{rank}_{S_E}\mathcal P
          =\dim_E\mathcal P/(Y)\mathcal P\le 4^d=:n .
\]
The bound counts the cohomological multiplicity of one
finite part. The old fibre of $\mathcal P$ has a single
central system. We will prove equality on the right.

\subsection{Which systems enter the trace calculation}
We verify the hypotheses of Lemma~\ref{lem:marked-transfer}
for $\mathcal P$. The filter $A_N$ will have two kinds of
factors. The first ones remain nonzero at the old system.
Those separating the inertia characters vanish at $Y=0$
and will be inverted only over the fraction field.

\stage{The classical boundary at the changing level}
Reselect the two primes of Lemma~\ref{lem:two-primes} and use
\[
                 \prod_{h,w} D_j(u_j^{-b_{h,w}})
                         \quad\text{and}\quad P_2(l_2^d).
\]
Fix $N$. The quotient by cusp forms has finite-dimensional
cohomology by the cuspidal injection in every degree and
finiteness of level cohomology. Choose cochain representatives
of a basis. By Lemma~\ref{lem:cuspidal-filter} a power of
the first product kills each of them for all sufficiently
large $j$. Hence a single $j=j(N)$ works for the whole
quotient at this level. We need the resulting vanishing
of the product at each quotient character, so the power
may depend on the level.

On the old systems we need a uniform valuation bound. Keep
the old modulus $m$ fixed and impose all new congruences
on $l_1,l_2$ themselves. Then $T_0$ contains only the old
totient factor. At the fixed weight take $j(N)$ large
enough also for each $u_j^{-b_{h,w}}$ to agree with one
beyond the precision for $D_j(1)$. Uniform convergence of
the old systems applies to the reselected primes too.
The valuations of both factors are bounded independently
of $N$, giving nonzero ultralimits there. The operators
are integral since $l_1,l_2$ are $p$-units.

\stage{Obtaining the four-dimensional systems}
Include the additional good-prime factor of
Lemma~\ref{lem:regular-packet}, the strict translations,
the Gram determinant $H$ and the Frobenius discriminants
at the new places. Use $U$ in Siegel type since $T$ can
vanish. First apply the boundary and good-prime tests.
These give the semisimple four-dimensional representations,
still allowing the endoscopic case. Now approximate the
sixteen-by-sixteen Gram determinant by good coefficients
simultaneously at both ends. The choice of weight disc
ensures nonzero old values. At the moving end the Gram
test removes reducible representations. This order lets
us use the determinant on the finite systems before
establishing any determinant relation on the lift.

\stage{Separating the four inertia characters}
For a new place $v$ with diamonds $u,v'$ put
\[
       \theta=(u,v',v'^{-1},u^{-1}),\qquad
           \Delta_v=\prod_{a<b}(\theta_a-\theta_b).
\]
Include $\Delta_v$ in the filter. Both batches here have
two independent variables per place. Thus $\Delta_v$ is
nonzero over the fraction field even though all four
characters become one on augmentation. The one-parameter
rule \eqref{eq:early-mark} will be used separately in
constructing the original systems.

Write the limiting product on $\mathcal P$ as
$A=A_0\prod_v\Delta_v$. The only eigenvalue of $A_0$
modulo $(Y)$ is a product of the nonzero values just
computed, so $\det A_0$ is a unit in $S_E$ even with
nilpotents in the old action. Each $\Delta_v$ belongs to
the base ring itself. Thus $A$ becomes invertible over
$\operatorname{Frac}S_E$ before we determine the central
action. All divisions by $A$ in the next calculation take
place over this field.

\stage{Commutation in the finite-stage traces}
All factors commute with $B_\kappa$. Its noncentral part
has fixed support at this weight. Choose the new and
reselected primes outside that support. In Siegel type
at $p$ the reflection idempotents commute with $U,T$
by \eqref{eq:levi-rel} and preserve opposite depths.
Inverting the radical translation returns the calculation
to Iwahori level by Lemma~\ref{lem:large-eval}. At a new
place the ordered translations commute with both diamonds
and are invertible by Lemma~\ref{lem:diamond-augmentation}.
Hence the polynomials for the lifting projection and the
$B_\kappa$-decomposition use commuting level operations
already before taking limits. Each commutes with every
arithmetic word on cohomology. This verifies the insertion
hypothesis of Lemma~\ref{lem:marked-transfer}. The arithmetic
projector $e$ occurs in none of these polynomials.

\subsection{Identifying the tensor at a generic character}\label{subsec:tensor-identify}
Fix a geometric generic character of the central algebra
on $\mathcal P$. The domain generated by its values is
finite over $S_E$ and local by integrality and completeness.
Its residue is the specified old system. Part~(1) of
Lemma~\ref{lem:marked-transfer} gives a determinant, and
$H\ne0$ recovers the matrices. To compare with cohomology we
first pair each new inertia character with its Frobenius
root, then bound the spectrum of every arithmetic word by
the tensor of the resulting representations.

\stage{Pairing inertia and Frobenius}
With the lifts of \S\ref{sec:marks} and the order of
Lemma~\ref{lem:diamond-augmentation}, the scalar tests are
\begin{equation}\label{eq:four-moments}
  \det(X-r(\Phi_v))=\prod_{a=1}^4(X-x_a),\qquad
  \operatorname{tr}(r(\Phi_v^b I_v))=
              \sum_a x_a^b\theta_a\qquad(0\le b<4).
\end{equation}
Here $(x_a)=(x,y,q/y,q/x)$ with $q$ tending to one. A
change from $\Phi_v$ to $\Phi_v I_v^c$ replaces each $x_a$
by $x_a\theta_a^c$ on the corresponding Weil character.
This would already change the first equation, invisibly
at augmentation. A matching change of uniformizer by a
unit multiplies $U_1$ by $\theta_1^c$ and $U_2$ by
$(\theta_1\theta_2)^c$ since $t_2=d_1d_2$, giving exactly
the same changes of $x,y$.

Check \eqref{eq:four-moments} at a finite-level system
retained by the filter. Its invariants give a subquotient
of a tame principal series by
\cite[Props.~2.4.2--2.4.4]{BCGP21}. On a Jacquet graded
character the modulus factors of the translations are
$q^{3/2},q^2$. Thus $x=U_1$, $y=qU_2/U_1$ are $q^{3/2}$
times its values on $d_1,d_2$, whereas on units the modulus
is one.

The upper Borel convention in \cite[\S2.4]{BCGP21} takes
diagonal coordinates $(x,y)$ to $(\nu/y,\nu/x)$. This sends
$t_1$ to $(\varpi,\varpi,1,1)$ and $t_2$ to
$(\varpi^2,\varpi,\varpi,1)$. For the Jacquet character
$\chi_1\otimes\chi_2\otimes\sigma$ the two cocharacters
$d_1,d_2$ thus give $\chi_1\chi_2\sigma,\chi_1\sigma$,
also on units. Use these cocharacters to name the diamonds
with the dual involution of Lemma~\ref{lem:measure-eval}.
Weyl conjugation permutes the roots together with their
unit characters.

On units the four spin characters in this order are the
restrictions of
\[
       \chi_1\chi_2\sigma,\quad \chi_1\sigma,\quad
       \chi_2\sigma,\quad \sigma .
\]
The ratios include $\chi_1,\chi_2,\chi_1\chi_2$ and
$\chi_1/\chi_2$. On the retained systems $\Delta_v\ne0$
makes each of these ramified, excluding $|\cdot|^{\pm1}$.
By \cite[Prop.~2.4.6(1)--(3), proof of Prop.~2.4.12,
Thm.~2.7.1]{BCGP21} the principal series is irreducible,
the parameter has zero monodromy and these pairs give the
four Weil characters with the required normalization. This
verifies the scalar identities. At finite level we make
no assertion about individual lines for coincident unit
characters.

\stage{The matrix at the limit}
By Lemma~\ref{lem:marked-group}, $[\Phi_v,I_v]=1$ at the
limit. The $x_a$ are distinct, so $r(I_v)$ acts by scalars
$\eta_a$ on the four Frobenius lines. The four moments give
\[
       (x_a^b)_{\substack{0\le b<4\\1\le a\le4}}\,
                     (\eta_a-\theta_a)_{a=1}^4=0 .
\]
The Vandermonde determinant is nonzero. Writing $P_a$ for
the Frobenius projectors gives
\[
                         r(I_v)=\sum_a\theta_aP_a .
\]
Only differences of $x_a$ were inverted here. They remain
nonzero at the old point, so the formula specializes to
identity inertia under augmentation even though $\Delta_v$
then vanishes.

\stage{Spectral inclusion for arbitrary sequences}
For $\gamma=(\gamma_N)\in\mathcal G$ let $Q_\gamma$ be the
characteristic polynomial of $\mathscr T(\gamma)$. Each
coefficient is separately symmetric in the roots in each
position. Integral polynomials in the marked characteristic
coefficients and cyclotomic units therefore give these
coefficients at each stage and in the limit. Write
$Q_{\gamma,N}$ for the finite-stage operator polynomial
and $V_N$ for the arithmetic action. Test
\[
                    D_N=Q_{\gamma,N}(V_N(\gamma_N)).
\]
On each retained generalized summand filter by powers of
the central maximal ideal. On the graded pieces the polynomial
has scalar coefficients. The finite-level assertion of
Lemma~\ref{lem:weak-spectrum} for the algebraic coefficients
at this stage puts every eigenvalue of $V_N(\gamma_N)$
among its roots. This holds before passing to the lifted
summand. Thus $D_N$ is nilpotent on all graded pieces and
hence on the summand.

In Lemma~\ref{lem:marked-transfer}(2) insert only central
operators and multiplicity projections. An additional
arithmetic word might fail to commute with $D_N$. On every
geometric generic central block $V$ of $\mathcal P$ this
gives
\[
            \operatorname{Spec}V(\gamma)\subseteq
                  \operatorname{Spec}\mathscr T(\gamma)
                      \quad(\gamma\in\mathcal G).
\]
So far the relation constrains only the set of eigenvalues.

\stage{Filling out the product group}
Consider the Zariski closure of the tuple before tensoring.
In position $i$ the isolated inertia sequence of
\S\ref{subsec:auxiliary} generates a dense subgroup of the
torus
\[
       (a,b)\longmapsto\operatorname{diag}(a,b,b^{-1},a^{-1})
\]
in the Frobenius basis. A character of this torus that is
trivial on the subgroup would give
$u^m(v')^l=1$, hence $m=l=0$ by independence of the diamond
variables. Every other position is trivial on the sequence.
Differentiation in the first coordinate therefore gives
$Z=P_1-P_4$ in position $i$ alone.

By the calculation with $\Pi'$ we can conjugate this Lie
algebra element by the entire image of $\Pi'$ in this
position. We excluded the self-twist at the nearby old
system, so Lemma~\ref{lem:probe-generation} supplies all of
$\mathfrak{sp}_4$ there. Varying $i$ gives
$\mathrm{Sp}_4^d$ in the closure. The remaining coordinate
is the common multiplier. Its image is infinite, so the
closure is the connected group
\[
   G^{=}
    =\{(g_i)_i\in\mathrm{GSp}_4^d:
                   \nu(g_i)=\nu(g_j)\ \text{for all }i,j\},
\]
an extension of $\mathbf G_m$ by $\mathrm{Sp}_4^d$.

\stage{From the spectrum to the representation}
For a simple arithmetic constituent $V_0$ of $V\ne0$, form
the joint closure on $V_0$ and the tuple. Its projection
onto $G^{=}$ is surjective. The spectral inclusion holds
on this entire closure. To see that it is closed, divide a
sufficiently high power of $Q_\gamma$ by the monic
characteristic polynomial on $V_0$. Vanishing of the
remainder expresses the inclusion by polynomial equations.

On the kernel of the projection, the tensor is trivial.
The cyclotomic twists are determined by the multiplier
and do not change this assertion. Thus the kernel acts
unipotently on $V_0$. Its nonzero space of fixed vectors
is stable under the joint group by normality, hence equals
$V_0$. This proves that $V_0$ is an algebraic representation
of $G^{=}$.

Restrict to a maximal torus. Each weight of $V_0$ must equal
one of the tensor weights, since otherwise the kernels of
its ratios with those weights would cover the torus by
finitely many proper closed subsets. These are weights on
the full torus, so this also determines the central character.
The four standard weights in each symplectic factor form
one Weyl orbit. The product Weyl group therefore gives
only one possible dominant weight. The highest weight
theorem yields $V_0\simeq\mathscr T$. Combining with the
bound from the level operators gives
\[
       4^d=\dim V_0\le\dim V
          \le\operatorname{rank}_{S_E}\mathcal P\le4^d .
\]
All inequalities are equalities. There is exactly one
central block, and its whole arithmetic action is the
simple action just identified. By Schur's lemma each central
matrix is scalar. Its off-diagonal entries and differences
of diagonal entries in an $S_E$-basis vanish over the
fraction field, hence over $S_E$ by freeness. This supplies
the scalar action in Lemma~\ref{lem:marked-transfer}.

\begin{lemma}[The independent case]\label{lem:independent-tensor}
\resultbookmark{3}{Lemma}{The independent case}
For the auxiliary surface with joint derived group
$\mathrm{Sp}_4^d$ the same conclusions hold on the old term
without any varying level or frame parameters.
\end{lemma}
\begin{proof}
Take $F=H$. At the centre the conjugates on $\Gamma$ have
joint derived group $\mathrm{Sp}_4^d$. We use the
\hyperref[arg:commutator-minor]{commutator calculation} in
the proof of Lemma~\ref{lem:early-extreme}
(p.~\pageref{arg:commutator-minor}). Its $10d$ commutators
are chosen once on a small open subgroup of $\Gamma$.
By Lemma~\ref{lem:uniform-words} the same minor is nonzero
at all sufficiently close old test systems. Thus their
joint derived group is still $\mathrm{Sp}_4^d$, without
using inertia at new places.

It remains to identify the action on each nonzero old
multiplicity space, before applying $e$. The multiplier
has infinite image, so the tuple again has closure $G^{=}$.
The spectral inclusion of Lemma~\ref{lem:weak-spectrum}
and the highest weight argument above force every simple
constituent to be $\mathscr T$, of dimension $4^d$.
Lemma~\ref{lem:level-split} bounds the entire space by
$4^d$. Hence there is just one constituent, and the central
operators act by scalars as before.
\end{proof}

\subsection{Descending identities from the test weights}
The choice of intertwiner just made depends on the primitive
summand and on the weight. We can dispense with all choices
by recording the identities they imply. We first descend the
central identities and local conditions on $r$, and then
those involving arithmetic words on $\mathscr N$.

\stage{Testing a matrix over the analytic base}
Represent the analytic lift $\mathscr N$ and any given finite
list of germs and relations on a common closed polydisc.
All evaluations away from the centre will be made on such
a disc containing the weight in question, before completing.
In a basis, expand a matrix entry as
\[
               \sum_{\alpha} f_\alpha(\kappa)Y^\alpha .
\]
To test the coefficient $f_\alpha$ at $\kappa$ it suffices
to work modulo $(Y)^j$ for $j>|\alpha|$. Vanishing at every
order and every test weight therefore gives $f_\alpha=0$
by density in weight. The radius in $Y$ for a calculation
at $\kappa$ may depend on $\kappa$, since this test only
uses the Taylor coefficients at $Y=0$.

\stage{Faithfulness after projection}
Write $\mathscr C$ for the algebra acting on $\mathscr N$
generated by the base, the fixed good and marked
four-dimensional coefficients, the new roots and the
central translations. Lemma~\ref{lem:measure-eval} supplies
a common disc for the marked coefficients by the integral
measure bounds. The image on this disc is finite, being a
submodule of the endomorphisms of a finite free module
over an affinoid algebra. Flat restriction to a smaller
closed disc preserves this inclusion. At a nonflat
specialization we take the image again. At the origin
we localize at the unique character given by the ordered
old system.

On every $\mathcal P$ at a test weight the characteristic
polynomial of the fixed element $g$ equals the tensor
polynomial over $S_E$, by the generic calculation and
freeness. Selecting two roots at each position gives rank
$2^d$ for the cluster of $e$, or rank $4^d$ when $e=1$.
In particular no primitive summand disappears under
projection. This is how the comparison still detects the
central scalars after cutting to $e$.

By Lemma~\ref{lem:comparison-corner} the compressed summands
give the analytic module modulo every $(Y)^j$. Each is
nonzero and free, with scalar central action. Any relation
in $\mathscr C$ thus holds among the scalars modulo all
$(Y)^j$, hence in $S_E$. A nilpotent of $\mathscr C$ maps
to zero under all these scalar actions. Applying the matrix
test to its action on $\mathscr N$ proves that $\mathscr C$
is reduced. It stays reduced on completion by excellence.

\stage{Recovering the four-dimensional representation}
For $A_L$ apply Lemma~\ref{lem:marked-transfer}(3)
and the frame construction following it. For the independent
case we give the argument at the old ramification set,
allowing also coefficient prime two.

Approximate the conjugacy class of any old Galois word
by good Frobenius classes. Take a compact limit of the
integral Hecke representatives of \S\ref{sec:measure}.
By continuity its scalars at each old test system are the
required characteristic coefficients. At the origin the
same calculation on the diagonal of a simultaneous
triangularization gives the coefficients of $B/H$. Any
two limits act by the same scalars on every multiplicity
space at the test weights, so the matrix test identifies
their actions on the free term. Apply that test also to the
relations between word coefficients, products and adjoints
after clearing the Gram determinant.

To see continuity, use the old residual quotient and its
pro-$p$ kernel as in Lemma~\ref{lem:period-test}.
Lemma~\ref{lem:uniform-words} gives the same residual
determinant at all sufficiently close tests. As at the
end of Lemma~\ref{lem:marked-transfer}, shrink the disc and
choose a basis in which the finitely many centred generators
are simultaneously strictly small. The convergent universal
expressions in them agree with the compact limits for all
other words by the matrix test. This constructs the
determinant and Gram table without an integral division
by two. Over $R$ we keep the notation $\mathscr C$ for
the completed image.

\stage{Which local equations can vary with weight}
Lemma~\ref{lem:period-test} involves powers of a uniformizer
at a fixed algebraic weight. To interpolate its conclusions,
use the following incidence spaces and take their closed
images under the proper maps forgetting the flags. In the
descriptions of unit characters $L_a,L_b$ we use the
analytic interpolation of \S\ref{sec:window}.
\begin{itemize}
\item In O take a line in a Lagrangian plane. Require
stability and give the two successive lines unit characters
$L_a,L_b$ and uniformizer values $U_1,U_2/U_1$. By local
reciprocity and the unit condition these specify Galois
characters on a small disc. The flag equations are closed
matrix equations. At the centre one inertia element
separates the front plane from the rear quotient. With
distinct front roots a Frobenius projector then picks out
the line. The projectors recover the same flag on the
incidence over Artin rings. For coincident roots keep the
projective incidence of Lemma~\ref{lem:scalar-incidence}.
\item In P require a stable first Galois line of character
$(L_a,U)$ with crystalline orthogonal quotient of numbers
$0,1$ and trace $T/U$. Its two central return slopes $1/2$
and two-dimensional central evaluation kernel give the
companion algebra of Lemma~\ref{lem:line-incidence}.
By slopes the first character has no map to either of
the two later graded terms. Its space of vectors at the
centre is therefore a line. A rank-three minor in the
equations for the vector is invertible nearby and recovers
this line uniquely on the image.
\item In S use the proper first-line incidence of
Lemma~\ref{lem:line-incidence}. The first character with
the same two parameters now specifies a $B$-pair. Keep
$T/U$ for the middle trace.
\end{itemize}
These constructions precede the dimension calculation of
Lemma~\ref{lem:target-germ}.

\stage{Passing to the closed image}
Fix $\kappa$. The first scalar tests impose the period
equations \eqref{eq:period-labels}, or the ordered equations
in O, on every $S_E$ summand. In the independent case these
equations hold directly. The series in determinant
coordinates and rescaled parameters converge near $Y=0$.
Their evaluations on the finite module have zero Taylor
series and so vanish as analytic germs. At all finite
extension points of a small auxiliary disc we may apply
the field criterion of Lemma~\ref{lem:period-test}. The
slope argument after \eqref{eq:period-labels} puts the
actual matrices in the stated incidence image.

Here passage from points to equations requires reducedness
at the \emph{fixed} weight. Take the image on the specialized
module on a small affinoid once more. Its completion at
$Y=0$ embeds in the product of the scalar actions over $S_E$
by comparison at all orders. Hence the germ is reduced.
Vanishing at the finite extension points gives the
equations of the closed image on this germ. These equations
vary analytically with weight, so the matrix test now gives
them on $\mathscr C$. The uniformizer powers in the period
test have only been evaluated separately at each $\kappa$.

\subsection{Extending the action to all matrices}
For $A_L$ set
\[
   \mathscr E_0=e_{\mathscr T}\operatorname{im}
        (\mathscr C[\mathcal G]\to\operatorname{End}_{\mathscr C}
                                      \mathscr T)e_{\mathscr T},
       \qquad \mathscr E=\operatorname{End}_{\mathscr C}\mathscr H .
\]
For the independent system replace $\mathcal G$ by
$\Gamma$, which acts on the full old free module.
Coprime factorization expresses $e_{\mathscr T}$ as a
polynomial in $g$ on the tensor. Its image $\mathscr H$
is free, being a summand of a free module over the local
ring $\mathscr C$.

\stage{An action of the compressed algebra}
Send $e_{\mathscr T}\mathscr T(w)e_{\mathscr T}$ to
the actual arithmetic word $w$ projected at its two
ends on $\mathscr N$. Consider any finite relation over
the analytic germs among these matrices, including products.
In a product of two compressed words the intermediate
projector is part of the relation.

Specialize to a primitive summand at a test weight. On
its generic fibre a \emph{single} intertwiner identifies
all words and carries the polynomial projector to the
projector for the same cluster. It carries the relation
with all intermediate projectors in place. Freeness gives
the relation over $S_E$. Reduce modulo $(Y)^j$ and apply
Lemma~\ref{lem:comparison-corner} for every $j$. The
matrix test proves the corresponding relation on
$\mathscr N$.

The module of compressed matrices is finite. Apply the
argument to the module relations and multiplication table
for a finite set of generating words, then to expressions
of any further words in these generators. Completion is
flat, so this presentation gives an algebra map
\[
                       \mathscr E_0\longrightarrow
                            \operatorname{End}_R(\mathscr N).
\]

\stage{Generation in codimension one}
For independent factors the derived product makes the
full tensor irreducible at the centre. Burnside gives all
matrices on this fibre and Nakayama kills the finite
cokernel of the word algebra before reduction. Compression
gives $\mathscr E_0=\mathscr E$.

For $A_L$ fix a height-one prime $\mathfrak q$
of $R$. We will prove $(\mathscr E_0)_{\mathfrak q}=\mathscr E_{\mathfrak q}$.
The two obstructions to the argument at the centre were
coincident inertia characters and a possible self-twist.
We check each on the fibres above $\mathfrak q$.

\emph{Inertia.}
Up to units the prime factors of $\Delta_v$ for one probe
are among
\[
                   u-1,\quad v'-1,\quad u-v',\quad uv'-1 .
\]
For example $u-u^{-1}=(u-1)(u+1)/u$ with $u+1$ a unit at
the characteristic-zero centre. Each equation eliminates
one variable. The second probe uses two disjoint variables,
so imposing one equation from each probe costs two
dimensions. At least one discriminant is therefore a unit
in $R_{\mathfrak q}$.

For this probe let $A_i$ be the isolated inertia matrix
in position $i$ on the tensor. The four interpolating
polynomials
\[
                  \prod_{b\ne a}
                \frac{A_i-\theta_b}{\theta_a-\theta_b}
\]
give the Frobenius projectors in this position and the
identity elsewhere. Subtract the fourth from the first
to get $Z$ in position $i$. We can take all conjugates
and brackets in the full word algebra before compressing.

\emph{Self-twists.}
If $\xi=\chi$ put
\[
       J_\chi=(\operatorname{tr}r(b):\ b\in\Pi,\ \chi(b)=-1).
\]
The Gram determinant preserves absolute irreducibility.
By the character criterion the vanishing of $J_\chi$
is precisely the self-twist condition. For a prime of
$\mathscr C$ over $\mathfrak q$ the quotient is finite
integral over $R/\mathfrak q$ and has dimension $\dim R-1$.
On the self-twist locus Lemma~\ref{lem:twist-codim} bounds
that dimension by $\dim R-d$. Here $d\ge2$, which excludes
every prime above $\mathfrak q$.

Over the geometric residue field of each maximal ideal
of $\mathscr C_{\mathfrak q}$, Lemma~\ref{lem:probe-generation}
now gives the symplectic Lie algebra independently in
each position from the conjugates of $Z$. The tensor is
irreducible under these algebras. As in the independent
case, fibrewise generation kills the finite cokernel by
Nakayama. Compressing gives $(\mathscr E_0)_{\mathfrak q}=\mathscr E_{\mathfrak q}$.

\stage{The multiplicity module}
Each element of $\mathscr E$ acts on $\mathscr N$ over
$\operatorname{Frac}R$. In an $R$-basis its entries belong
by the calculation at height one to
\[
             \bigcap_{\operatorname{ht}\mathfrak q=1} R_{\mathfrak q}=R
\]
by regularity of $R$. The action respects products and
agrees with the central action on $\mathscr N$, since it
does so over the fraction field and $\mathscr N$ is
torsion-free.

Choose matrix units $E_{ab}$ of $\mathscr E$ in a basis of
$\mathscr H$. The summand $\mathscr D=E_{11}\mathscr N$
is finite free over $R$ and nonzero since $E_{a1}$ identifies
it with every diagonal summand. The map in
\eqref{eq:true-action} sends the $a$th basis vector tensored
with $v\in\mathscr D$ to $E_{a1}v$. The inverse sends
$w\in\mathscr N$ to the tuple with components $E_{1a}w$.

At $Y=0$ a scalar annihilating $\mathcal V$ also annihilates
its first summand. The matrix units thus descend to the
image $\mathcal A$ of $\mathscr C$ on $\mathcal V$. By
the old comparison and Lemma~\ref{lem:marked-transfer},
constant sequences act by the original compressed words,
with the original four-dimensional coefficients. The
matrix identities survive every finite weight base change,
which proves Theorem~\ref{thm:finite-summand}.\hfill$\square$\par

\section{The Sen operators at the weight origin}\label{sec:sen}
\running{The Sen operators at the weight origin}
The tensor identity of Theorem~\ref{thm:finite-summand}
lives over $R=W[[Y]]$. Our homology group lives at the
closed point. There are two ways to get there, and we
will need both. Write $\mathfrak w$ for the ideal of the
origin of weight space in $W$ or its extension to $R$.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\pdfbookmark[2]{Diagram. Two ways to specialize the tensor}{diagram-specializations}
\phantomsection\label{map:specializations}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[box] (r) at (0,0) {$R=W[[Y]]$};
 \node[box] (w) at (-3.1,-1.15) {$W$};
 \node[box] (b) at (3.1,-1.15) {$E[[Y]]$};
 \node[box] (e) at (0,-2.3) {$E$};
 \draw[arr] (r)--node[lbl,above left] {$Y=0$}(w);
 \draw[arr] (r)--node[lbl,above right] {$\mathfrak w=0$}(b);
 \draw[arr] (w)--node[lbl,below left] {$\mathfrak w=0$}(e);
 \draw[arr] (b)--node[lbl,below right] {$Y=0$}(e);
\end{tikzpicture}
\end{minipage}
\end{center}
On the left we return to the old level, where we can
compare with geometry. The arithmetic action gives the
\emph{sum} of the geometric operators. By leaving one
weight free to sufficiently high order we will recover
each summand at the centre. On the right we keep the
weights zero so that the operators define a differential
over the whole base. We can then choose a first line
after moving in $Y$ and detect a homology class at the
centre. For $B/H$ there are no auxiliary parameters and
this second calculation takes place at the point itself.

Our sign convention is $\Theta(\varepsilon)=1$. The
\emph{positive part} is the generalized part for total
arithmetic Sen value $-2d$ at the centre.

\subsection{The two roots at one embedding}
For Sen theory restrict the four-dimensional matrices to
the old local Galois groups, where the representations are
continuous. The role of the sequence group was to give the
matrix identities of \S\ref{sec:tensor}, now available on
constant words.

Fix the place of $F^*$ above $p$ by
$\jmath:\overline{\mathbf Q}\hookrightarrow\mathbf C_p$.
A decomposition group element $\gamma\in\Gamma$ acts
in position $i$ through $s_i^{-1}\gamma s_i$ at the place
of $F$ defined by $\jmath s_i$. Although $F$ has only one
place over $p$, extension by continuity to its completion
$k$ gives the embedding $\tau_i=(\jmath s_i)|_k$. A different
lift $s_i$ gives a fixed change of basis. This identifies
the index of the tensor position with the weight index.

\stage{Why the operators commute with specialization}
We work over finite Artin quotients, extend coefficients
to $\mathbf C_p$ and take the inverse limit. For a
finite-dimensional semilinear $\mathbf C_p$-representation
$X$ of $G_k$ put $k_\infty=k(\mu_{p^\infty})$ and
$H_k=G_{k_\infty}$. Cyclotomic descent gives
\[
  \mathbf C_p\otimes_{k_\infty}(X^{H_k})^{\rm fin}
           \xrightarrow{\ \sim\ } X
\]
by \cite[Rem.~1.2(i), Thm.~1.3]{BergerColmez}.
Here the finite vectors are the union of the finite-dimensional
$k$-subspaces stable under the cyclotomic quotient. For
coefficients in $E$ we first tensor with $\mathbf C_p$
over $\mathbf Q_p$. To select the desired $E$-factor,
restrict to a finite extension of $k$ containing the image
of $E$, so that its idempotent is invariant. This leaves
the derivative unchanged since it is computed on an open
subgroup. We use the same convention for finite coefficient
algebras.

Naturality lets us check exactness of descent and compatibility
with tensor products after extending back to $\mathbf C_p$.
Differentiation then gives the sum rule on a tensor product.
In particular all coefficient multiplications commute with
the operator. Present a new coefficient algebra by two finite
free modules over the original Artin ring. Tensoring with the
representation and descending gives the cokernel of the same
matrix on copies of the Sen module. Thus the change of
coefficients may be nonflat. This applies also to the
semilinear representations obtained from the lattices below.

\stage{The summand near zero}
At the centre $r^i$ has Sen roots $0,0,-1,-1$. Lift the
two coprime factors of its characteristic polynomial and
denote by $L_i$ the rank-two summand near zero, by $N_i$
the operator on it. On twisting by $\varepsilon^{-2}$
the two clusters have central values $-2,-3$. Only the
choice of $L_i$ everywhere gives $-2d$ in the tensor.
The operator in position $i$ on this part is $-2+N_i$.

In O we work first with the full Borel weight ring and
set $b_i=0$ for the Siegel comparison. In P and S take
$b_i=0$ from the start. We will prove
\begin{equation}\label{eq:sen-two}
             \det(X-N_i)=(X-a_i)(X-b_i).
\end{equation}
On the space where a flag is given we need the stronger
assertion that its first line is a direct summand of $L_i$
as a module, with matrix in an adapted basis
\[
                   N_i=\begin{pmatrix}a_i&*\\0&b_i\end{pmatrix}.
\]
The entry denoted by $*$ can survive at $a_i=b_i=0$.

\stage{The two entries on the diagonal}
The first line can be a non-\'etale $B$-pair. Take the
positive de Rham lattice modulo $t$ in the factor $i$,
an exact operation on a saturated sequence. For a crystalline
term of fixed filtration type over a finite coefficient
algebra $A$, filtered comparison identifies this reduction
with the degree-zero graded space
\[
       \bigoplus_j \operatorname{gr}^j D_{\rm dR}
                              \otimes_k\mathbf C_p(-j)
\]
at the chosen embedding, with its coefficient action.
The operator on the $j$th summand equals the scalar $-j$
even over a nonreduced $A$. In particular at weights
$0,0,1,1$ the operator vanishes on the entire zero cluster
of a crystalline term.

For a rank-one parameter the unramified part contributes
zero by the crystalline dictionary, including nilpotent
increments of the uniformizer value. On units remove the
constant twist and take logarithms on a small subgroup.
The coefficients of the embedding logarithms are in the
maximal ideal of the Artin ring.

To track the sign and the embedding even for non-Galois
$k$, identify $k$ with its image by $\tau_i$ and restrict
to a finite Galois extension $k'/\mathbf Q_p$ containing
all conjugates. The derivative is unchanged and on units
restriction pulls the character back by $N_{k'/k}$. Put
$l_\sigma=\log(\sigma\circ\chi_{\rm LT})$ for a Lubin--Tate
character of $k'$. Up to an unramified term the logarithm
of the increment on the first line is
\[
       \sum_j a_j\sum_{\sigma|_k=\tau_j} l_\sigma .
\]
Geometric reciprocity gives the plus sign, sending a unit
$u$ to the action by $u$ on Lubin--Tate torsion.
For $\sigma\ne1$ the period $u_\sigma$ of
\cite[Theorem~4.1]{BergerColmez} gives
$l_\sigma(g)=g(\log u_\sigma)-\log u_\sigma$, since the
logarithm with $\log p=0$ commutes with Galois. These
coboundaries can be removed at every Artin order by
exponentiating the nilpotent increments. The sum of all
$l_\sigma$ equals $\log\varepsilon$ up to an unramified
term by reciprocity on units. The surviving coefficient
is therefore $a_i$, that of the identity embedding,
independently of the choice of uniformizer.

In O apply this calculation to both ordered characters,
giving $a_i,b_i$. In P and S the first gives $a_i$ and
the crystalline middle quotient contributes $0=b_i$
on its zero cluster. Coprimality makes projection to the
first cluster exact on the saturated sequence. The quotient
is a free line, so the first line is primitive in $L_i$.

\stage{Descending the polynomial}
Let $\pi$ forget the line and take its scheme-theoretic
image as target. The triangular calculation proves
\eqref{eq:sen-two} after pullback. We explain how to descend
the coefficients, which already involve $\mathbf C_p$.

Write $A$ for the completed image ring. The inclusion of
the image sheaf in $\pi_*\mathcal O$ survives completion.
By formal functions the target consists of sections on
the completion along the central fibre. At any finite order
a nonzero section has closed support containing a closed
point $\zeta$, where local completion is faithfully flat.
Taking all such points gives an injection
\[
                 A\longrightarrow\prod_\zeta\widehat A_\zeta
\]
with residue fields finite over $E$.

Extend coefficients on each local ring to $\mathbf C_p$
at finite order, taking all embeddings of the residue field
over $E$. Every difference between the two sides of
\eqref{eq:sen-two} vanishes on each factor. Apply any
$E$-linear functional $\mathbf C_p\to E$ at all finite
orders. The resulting element of $A$ vanishes in every
$\widehat A_\zeta$ and hence in $A$. These functionals
separate the finite sums of coefficients at each order.
This proves the identity over the completed scalar extension
of $A$ and thus of $\mathscr C$. The argument works with
arbitrarily many $\zeta$ and uses the injection before
taking further quotients.

Distinct lines in one fibre can yield the same polynomial.
For the basis used in Proposition~\ref{prop:sen-defect}
we will go back to the space of flags.

\subsection{Recovering the operators from their sum}
Along the left branch of the diagram, \eqref{eq:true-action}
compares the two arithmetic $e$-summands. The desired
comparison is on the positive Sen summands. We will move
between the two projections, then use a polynomial in the
total Sen operator to separate the embeddings. The degree
bounds in \S\ref{subsec:cell-input} used the horizontal
values on individual cells. Here we need the action on
extensions between the cells, including its nilpotent part.
Lemma~\ref{lem:wall-table} computes that action on the
one-direction thickenings used below.

\begin{lemma}[Simultaneous transport at the centre]\label{lem:sen-transport}
\resultbookmark{3}{Lemma}{Simultaneous transport at the centre}
On the full positive end $H_+$ in degree $3d$ of the
original Siegel coefficient there is an isomorphism
\begin{equation}\label{eq:sen-match}
       H_+\simeq
       \left(\bigotimes_i L_i\right)\otimes_{\mathscr C}
                \mathscr D\ \bmod (\mathfrak w,Y)
\end{equation}
over $\mathbf C_p$, intertwining \emph{each} geometric
$S_i=\Theta_i+2$ with $N_i$ in its own factor.
Here $\mathfrak w$ denotes the ideal of the weight origin.
\end{lemma}
\begin{proof}
\stage{A comparison with a common reduction}
For each direction $i$ specialize to
\[
 J=E[z]/(z^{2d-1}),\qquad
      a_i=z,\quad a_j=0\ (j\ne i),\quad b_j=0\ \text{for all }j,
      \quad Y=0 .
\]
The length will be determined by the polynomial calculation
below. Proposition~\ref{prop:fixed-ends} compares the required
Borel and Siegel terms in O. In P and S keep both orders in
the entire middle cluster. Write $V$ for the arithmetic
module in degree $3d$, $V_{\rm t}$ for the standard tensor
with multiplicity module at this specialization. For Sen
theory extend to $J_{\mathbf C_p}=\mathbf C_p[z]/(z^{2d-1})$.

On both modules use $e$ for the projector from $g$ (on
the tensor this is $e_{\mathscr T}$) and $P_+$ for the
generalized projector of $\Theta$ at $-2d$.
Theorem~\ref{thm:finite-summand} supplies the top arrow in
the diagram
\begin{center}
\begin{minipage}{\linewidth}
\centering
\pdfbookmark[4]{Diagram. From the group projection to the Sen projection}{diagram-transport}
\phantomsection\label{map:transport}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[box] (e) at (-2,0) {$eV$};
 \node[box] (et) at (2,0) {$eV_{\rm t}$};
 \node[box] (p) at (-2,-1.35) {$P_+V$};
 \node[box] (pt) at (2,-1.35) {$P_+V_{\rm t}$};
 \draw[arr] (e)--node[lbl,above]{\eqref{eq:true-action}}(et);
 \draw[arr] (e)--node[lbl,left,fill=none,xshift=-1pt]{$P_+b$}(p);
 \draw[arr] (et)--node[lbl,right,fill=none,xshift=1pt]{$P_+b$}(pt);
 \draw[arr,dashed] (p)--node[lbl,below]{$\iota$}(pt);
\end{tikzpicture}
\end{minipage}
\end{center}
We want a bottom arrow whose reduction is independent of $i$.
In the diagram all group matrices are extended linearly to
$\mathbf C_p$. Thus $b$ acts trivially on the scalars and
need not preserve the chosen place.

Both bottom modules are free over $J_{\mathbf C_p}$ by
Proposition~\ref{prop:fixed-ends} on the left and by
freeness of the rank-two factors and multiplicity module
on the right. If $e=1$, the top map intertwines all words
and hence $\Theta$ by functoriality. Its restriction gives
the required $\iota$.

\stage{Changing the projection}
For $e\ne1$ seek one $b\in\Gamma$ for which
\[
 u=P_+b:eV\longrightarrow P_+V,\qquad
 v=eb^{-1}:P_+V\longrightarrow eV
\]
are both invertible on both representations in all directions.
The second map will let us compute the inverse of the first
using only endomorphisms on the top row.

Work first at the centre on the finitely many simple
constituents. As in Proposition~\ref{prop:fixed-ends} they
factor through the joint tuple group. By tensor functoriality
one semisimple Sen element gives their projections through
its infinitesimal action. On a standard factor the two selected
lines of $g$, one from each reciprocal pair, span a Lagrangian.
The other two span a complementary Lagrangian. The two Sen
planes have this same property. A symplectic change of basis
carries one ordered decomposition to the other. In the
two-plane case use an $\mathrm{SL}_2$ in each symplectic plane.

Make one common change on the identical rational copies,
or independent changes in the product of symplectic groups
for the auxiliary surface. With the tori identified by
conjugation the selected tensor weights become the positive
weights. Weak support gives the same correspondence on
every simple constituent. Thus there is an element of the
algebraic group at which both determinants on every
constituent are nonzero. Their simultaneous nonvanishing
defines an open set, so density gives an actual $b\in\Gamma$.

The generalized projections are exact on the constituent
filtrations and the maps respect them. Thus this $b$ works
on the extensions at the centre. Specialization on cohomology
commutes with $b,b^{-1},e$ and, after scalar extension,
with $P_+$. For the two projected parts it identifies
reduction modulo $z$ with the part at the centre, by
Proposition~\ref{prop:fixed-ends} and the tensor description.
No such assertion on the rest of $H^{3d}$ is needed.
Both maps now lift to isomorphisms by equal-rank freeness
over $J_{\mathbf C_p}$. Use $u$ for the two vertical maps.

\stage{Expressing the derivative by complete words}
We have $u^{-1}=(vu)^{-1}v$, whether or not $v$ itself is
the inverse. Transport to the top row gives
\[
 u^{-1}\Theta u=(eb^{-1}P_+be)^{-1}
                        eb^{-1}P_+\Theta P_+be .
\]
It suffices to express $vu$ and $v\Theta u$ by the same
linear combinations of projected words on both sides.

Let $V_{\rm loc}$ be the direct sum over $E$ of the two
representations on all these thickenings. Write
$A_{\rm loc}\subset\operatorname{End}_E(V_{\rm loc})$
for the span of the local arithmetic matrices. This algebra
carries the action by left multiplication. For every
$w\in V_{\rm loc}$ evaluation
$\operatorname{ev}_w\colon A_{\rm loc}\to V_{\rm loc}$,
$A\mapsto Aw$, is equivariant. In the chosen $E$-factor
after restriction of scalars, functoriality of the cyclotomic
Sen operator \cite[Rem.~1.4(i)--(ii)]{BergerColmez} gives
\[
 \Theta_{V_{\rm loc}}(w)=
    \operatorname{ev}_w\big(\Theta_{A_{\rm loc}}(1)\big),\qquad
 \Theta_{A_{\rm loc}}(1)\in\mathbf C_p\otimes_E A_{\rm loc}.
\]
Expanding $\Theta_{A_{\rm loc}}(1)$ in a basis of local matrices
gives one linear combination valid on every summand, including
the Artin thickenings. This uses no Hodge--Tate semisimplicity.
The same algebra after scalar extension
contains the polynomial projector $P_+$.

Multiplying these expressions by $b^{-1}$ and $b$ and
projecting at the two ends gives the required words.
Equation~\eqref{eq:true-action} carries both $vu$ and
$v\Theta u$, hence also $(vu)^{-1}v\Theta u$. The bottom
isomorphism $\iota$ therefore intertwines the total operators.

\stage{Identifying the bottom right corner}
Only the $L_j$ in all factors contribute, and each twist
adds $-2$. To include multiplicities, present the specialized
$\mathscr D$ over the specialized $\mathscr C$ by a scalar
matrix. On copies of the tensor the total Sen operator
preserves these relations because the words act on the tensor
factor alone. Exactness of Sen descent and of the generalized
projector gives the same presentation on the product of
first clusters. Hence $\iota$ lifts \eqref{eq:sen-match}
and carries $\Theta+2d$ to $\sum_j N_j$, without any
flatness assumption on $\mathscr D$ over $\mathscr C$.

Reducing modulo $z$ now gives one map $\iota_0$ independent
of $i$. The top isomorphism specializes to the same one,
$b$ is common to all directions and the Sen projectors
commute with reduction.

\stage{The polynomial that selects one direction}
By Lemma~\ref{lem:wall-table}, $\Theta+2d=\sum_j S_j$
on the geometric side and
\[
 S_i^2=z S_i,\qquad S_j^2=0\quad(j\ne i).
\]
By \eqref{eq:sen-two} and Cayley--Hamilton the same holds
for the $N_j$. For either commuting family write $X$ for
its $i$th operator, $B_0$ for the sum of the others and
$T'=X+B_0$. Every product of $d$ of the other $d-1$
operators repeats one, so $B_0^d=0$.

If $X=0$ we can annihilate $T'$ by its $d$th power. If
$X=z$ we can ignore $B_0$ by working modulo $(T'-z)^d$.
This suggests multiplying $T'^d$ by the truncated expansion
of its inverse at $z$ and clearing denominators. The result is
\[
 \sum_{r=0}^{d-1}(-1)^r\binom{d+r-1}{r}
           T'^d(T'-z)^r z^{d-1-r}=z^{2d-2}X .
\]
This is an integral polynomial identity. To check it take
the universal ring
\[
       \mathbf Z[z,X,B_0]/(X^2-zX,B_0^d),
\]
which is free over $\mathbf Z[z]$ on $X^aB_0^b$ for
$0\le a<2$, $0\le b<d$. Here we may invert $z$ and split
into $X=0$ and $X=z$. The first component is zero by
$B_0^d=0$. On the second the left side is
\[
 z^{2d-1}(1+B_0/z)^d
       \sum_{r=0}^{d-1}(-1)^r\binom{d+r-1}{r}(B_0/z)^r
       =z^{2d-1}
\]
by the expansion of $(1+B_0/z)^{-d}$ modulo $B_0^d$.
Freeness proves the identity before localization, so it
can now be used with nilpotent $z$. For $d=2$ we recover
$3zT'^2-2T'^3=z^2X$ from the introduction.

\stage{Extracting the constant term}
Apply the identity to the two totals intertwined by $\iota$.
It gives
\[
               z^{2d-2}(\iota S_i-N_i\iota)=0.
\]
This explains the length $2d-1$. In this ring
\[
           z^{2d-2}\sum_{j=0}^{2d-2} a_j z^j
                  =a_0 z^{2d-2},
\]
and both positive parts are free. Entry by entry we obtain
$\iota_0 S_i=N_i\iota_0$. On the left the horizontal action
on right Lie cochains commutes with coefficient maps and
the positive part with base change. On the right we have
the finite-coefficient compatibility of Sen descent. Thus
we have the original operators after reduction, with one
map $\iota_0$ working for every $i$. For $d=1$ the total
is already the individual operator and the ring has length one.
\end{proof}

\subsection{A cycle at zero weight}
Return to the right branch of the diagram. For an ordering
of the embeddings let $U_{\rm cl}$ have basis $u_J$ indexed
by subsets of this ordered set. At the centre define
\[
        c_i u_J=(-1)^{\#\{j<i:j\in J\}}u_{J\triangle\{i\}},
        \qquad Q=\sum_i c_i\otimes S_i .
\]
Toggling the same index twice gives the same sign each
time. Interchanging two distinct toggles changes exactly
one sign. Thus $c_i^2=1$ and $c_ic_j=-c_jc_i$ for $i\ne j$.
The $S_i$ commute and square to zero, so $Q^2=0$.
Write $H(Q)=\ker Q/\operatorname{im}Q$.

\begin{proposition}[Nonvanishing on the arithmetic side]\label{prop:sen-defect}
\resultbookmark{3}{Proposition}{Nonvanishing on the arithmetic side}
On $U_{\rm cl}\otimes H_+$ the endomorphism $Q$ satisfies
$Q^2=0$ and has nonzero homology.
\end{proposition}
\begin{proof}
The cycle will be a tensor of first-line vectors. We begin
by specifying exactly what the lines must satisfy and showing
how they detect homology. We can then find them at any
convenient prime in the family of weight zero.

\stage{The family and a test for exactness}
Set $\mathfrak w=0$ and extend to $\mathbf C_p$ at each
finite order. Put
\[
 B=\mathbf C_p[[Y]],\qquad
 C=\mathscr C\widehat\otimes_R B,\qquad
 D=\mathscr D\widehat\otimes_R B .
\]
Use $L_i,N_i$ also after base change to $C$. On
\[
      \mathcal M_0=U_{\rm cl}\otimes_{\mathbf C_p}
                  \left(\bigotimes_{i,C}L_i\right)\otimes_C D
       \quad\text{put}\quad
          \widetilde Q=\sum_i c_i\otimes N_i .
\]
By \eqref{eq:sen-two} we have $N_i^2=0$, hence
$\widetilde Q^2=0$. Its reduction at $Y=0$ is $Q$ by
Lemma~\ref{lem:sen-transport}. Choosing $C$-bases of the
$L_i$ exhibits $\mathcal M_0$ as a sum of copies of $D$.
It is therefore free over $B$ by Theorem~\ref{thm:finite-summand}
even if $D$ has relations over $C$.

Suppose $H(Q)=0$. A complement to $\ker Q$ maps isomorphically
onto it. The inverse on the kernel, extended by zero on the
complement, contracts the differential at the point. Lift
this contraction to a $B$-linear matrix $h$. Then
\[
       U=\widetilde Qh+h\widetilde Q\equiv1\pmod{(Y)},
       \qquad U\widetilde Q=\widetilde Q U,
\]
where commutation follows from $\widetilde Q^2=0$.
The local ring $B$ makes $U$ invertible, giving
\[
           \widetilde Q(hU^{-1})+(hU^{-1})\widetilde Q=1 .
\]
Consequently $\ker\widetilde Q=\operatorname{im}\widetilde Q$.
Both are $C$-submodules, so their equality as $B$-modules
is also equality over $C$. This equality persists under
localization and flat extension over $C$, even though the
contraction need only be $B$-linear.

\begin{remark*}[The order of the two operations]
Over $k[\epsilon]/(\epsilon^2)$ multiplication by $\epsilon$
has kernel and image both equal to $(\epsilon)$. Its reduction
to $k$ is zero on a nonzero space. Thus homology on a new
residue field alone would give no contradiction. We must
construct cycles before reduction. We can then reduce to
exclude boundaries.
\end{remark*}

\stage{How a primitive line detects a class}
It suffices to find a prime $\mathfrak p$ of $C$ and a
faithfully flat extension $C'$ of $C_{\mathfrak p}$ on which
there are bases $e_i,f_i$ with
\begin{equation}\label{eq:primitive-line}
     N_i e_i=0,\quad N_i f_i=t_i e_i,\qquad
                                    t_i\in\mathfrak p .
\end{equation}
Here $\mathfrak p$ denotes the extended ideal in $C'$.
To see sufficiency, put $D'=D\otimes_C C'$.
The fibre $D_{\mathfrak p}/\mathfrak pD_{\mathfrak p}$
is nonzero. In fact before the weight cut $\mathscr D$
is finite and faithful over $\mathscr C$ by the direct sum
description in \eqref{eq:true-action}. At the contraction
of $\mathfrak p$ to $\mathscr C$, Nakayama gives a nonzero
fibre. Extension of its residue field and then faithful
flatness preserve nonvanishing, so $D'/\mathfrak pD'\ne0$.

Extract the coefficient of
$e_{\rm all}=e_1\otimes\cdots\otimes e_d$ and then reduce,
giving
\[
 \mathcal M_0\otimes_C C'
    \longrightarrow U_{\rm cl}\otimes_{\mathbf C_p} D'
    \longrightarrow U_{\rm cl}\otimes_{\mathbf C_p}
                                      (D'/\mathfrak pD').
\]
The vectors supported on $e_{\rm all}$ are cycles already
over $C'$ since $N_i e_i=0$, and they map onto the last
space. A boundary can contribute to this coefficient only
from a tensor with one $f_i$ and all remaining factors $e_j$.
Its contribution is divisible by $t_i$ and vanishes after
reduction. Thus the displayed map takes homology onto a
nonzero space, contradicting the equality of kernel and image.

It remains to prove \eqref{eq:primitive-line}. We need two
facts at the same prime. The matrix entries must vanish
at that prime, and the first line must admit a primitive
generator over a flat extension of the local ring.

\stage{Choosing the prime}
For simple first roots in O, P or S use the central point.
The local chart supplies the line, and Hodge--Tate comparison
for the surface gives vanishing of the entries. This covers
the auxiliary surface with no $Y$ variables.

For scalar O or a repeated first root in S use
Lemma~\ref{lem:actual-cut}. Theorem~\ref{thm:finite-summand},
the framed surjection after Lemma~\ref{lem:marked-transfer}
and Lemmas~\ref{lem:first-batch} and \ref{lem:second-batch}
give its hypotheses on the actual ring. We obtain a prime
on the completed support before extension to $\mathbf C_p$,
lying on the prescribed closed locus and avoiding the zero
set of a function $f$. In O take the difference of roots,
in S a minor making the first Hom of rank one.

\stage{Testing vanishing on a formal curve}
To apply the finite-order Sen calculation, choose a domain
quotient $A$ on the closed locus with $f\ne0$. By normalization
of parameters $A$ is finite over a power series ring $A_0$
over a finite extension of $E$. In dimension zero take a
constant point. In positive dimension the finite domain
over $\operatorname{Frac}A_0$ obtained by localization is
a field. Clearing denominators in $1/f$ gives a nonzero
$a\in A_0\cap fA$.

Choose a line in parameter space on which the initial form
of $a$ is nonzero. A prime over the ideal of the line exists
by lying over. It misses $a$ and hence $f$. The resulting
complete curve is finite over the line and its normalization
is $E'[[t']]$ for some finite extension $E'/E$. The generic
point of the curve still lies in the required open set.
Extend coefficients and take
\[
              \mathfrak p=\ker\bigl(C\longrightarrow
                                  \mathbf C_p[[t']]\bigr),
\]
using constant series for a point.

In O the front plane is unramified on this curve. In S the
framed crystalline equations of the fixed type vanish on
the incidence, hence on its reduced closed image and on
the curve. Each map to $E'[[t']]/(t'^m)$ therefore factors
through the framed crystalline quotient. Apply the Artin
criterion of \cite[Thm.~6.6(2)]{WE} with the dual convention
of Lemma~\ref{lem:line-incidence}. This uses the framed
equations directly and requires no lifting of a flag through
an infinitesimal quotient of the image. On every truncation
the unramified or fixed-type crystalline calculation above
kills the operator on the first cluster. Passage to the
limit gives vanishing of all entries of $N_i$ modulo
$\mathfrak p$.

\stage{Lifting the line without quotienting the local ring}
The map to $\mathbf C_p[[t']]$ detects vanishing modulo
$\mathfrak p$. It factors through $C/\mathfrak p$, so it
need not preserve exactness of the complex. To test the
cycle we return to the localization $C_{\mathfrak p}$.
Pull the proper incidence of \S\ref{sec:incidence} back to
$C$. Over the open set $f\ne0$ the map forgetting the line
is an isomorphism onto its image. In S the invertible minor
recovers the line by solving the kernel equations, and the
remaining equations hold on the scheme-theoretic image,
including over nonreduced rings. In O use the distinct-root
projectors. The inverse survives base change and the weight
cut, giving a lift of $\operatorname{Spec}C_{\mathfrak p}$.

Use the projective schemes over complete local rings given
by formal existence for the closed incidences. The generic
lift of the curve extends by properness, with special point
$\zeta$ defined over a finite extension before extension
of scalars. Write $A_\zeta$ for the local ring of the flag
scheme there after scalar extension. The point over
$\mathfrak p$ specializes to $\zeta$, since extending its
residue field to the fraction field of the curve gives the
generic lift. There is thus a map $A_\zeta\to C_{\mathfrak p}$.
Take
\[
       C'=C_{\mathfrak p}\otimes_{A_\zeta}\widehat A_\zeta .
\]
Faithful flatness of completion of the Noetherian local
ring $A_\zeta$ gives faithful flatness over $C_{\mathfrak p}$
by base change.

In affine flag coordinates at $\zeta$, completion uses the
same finite-order scalar extensions to $\mathbf C_p$ as in
\eqref{eq:sen-two}. By functoriality the matrices from $C$
agree with those on the completed flag chart. The first line
and quotient have exponent zero. Choose a generator $e_i$
of the line and lift a quotient generator to $f_i$ there.
Their images give a basis over $C'$. The only possible
nonzero entry is the upper right one, and the calculation on the curve
puts it in $\mathfrak p C'$. This proves
\eqref{eq:primitive-line} and completes the cycle argument.
At no point do we apply the Sen functor over a formal
fraction field.
\end{proof}

\section{From Clifford homology to coherent cohomology}\label{sec:wall}
\running{The geometric calculation}
We now compute the same homology by geometry at the old
level. The comparison will use a finite array. Its columns
give the differential $Q$ of \S\ref{sec:sen} on the positive
Sen part. Its interior diagonals give copies of a smooth
coefficient $\omega$, up to terms excluded by the local
eigenvalues. If $\omega$ contributes nothing, these two
calculations will force $Q$ to be exact.

The two calculations require the same derived functor
$\mathcal R$ on the analytic and smooth terms. We construct
it in \S\ref{subsec:derived-window}. For the columns we must
identify the actual operators, including their nilpotent
parts. In \S\ref{subsec:arithmetic-differentiation} we
identify their sum by arithmetic differentiation, and in
\S\ref{subsec:horizontal-cells} we compute the local degrees
used in \S\ref{subsec:cell-input} and the quadratic relations
used in \S\ref{sec:sen}.

For the diagonals we need operators whose squares vanish on
cochains. In \S\ref{subsec:strict-wall} we factor each
operator through a quotient and a subcomplex so that its
square is literally zero. This gives the differentials of
the array in \S\ref{subsec:wall-array}.

Use all finite copies of the tower of
Lemma~\ref{lem:central-tower}, with the arithmetic and outer
twists of \eqref{eq:arithmetic-pair}. In one direction let
$C_i$ denote the flag cell of length $i$ and put
\[
        O=C_3,\quad B'=C_2\cup C_1,\quad Z=C_0,\quad
        \Omega=O\cup B'.
\]
The cell $O$ occurs for every local type. Supports are
pulled back along the Hodge--Tate map with the inverse-image
structure sheaf. We use extension by zero for opens and
pushforward for closed immersions.

\subsection{The derived eigenspace on the tower}\label{subsec:derived-window}
We will take kernels, quotients and cones while passing
from the analytic coefficient to the smooth one. The first
issue is to carry a smooth group action through these
operations. We explain the construction on the Lie cochains
and then compare it with the action used to define the window.

\stage{Two infinitesimal actions}
Start with right Lie cochains on the locally analytic
structure sheaf with the specified coefficient and exterior
powers. Termwise these are the $\mathrm{VB}^0$ objects of
\cite[Rem.~4.5.14, Thms.~4.5.16, 4.7.1 and their proofs]{BCGP25}.
Form kernels and images on the tower, so preservation of
extensions across strata by a bundle functor is unnecessary.

The action in $\mathrm{VB}^0$ is the left action, including
the flag. The commuting right action gives the differential.
If $F$ is the inducing line and $\rho$ its infinitesimal
character, this uses $X*_{2}-\rho(X)$ on functions and the
bracket terms on arguments. Before twisting, the Borel acts
on arguments by the adjoint action, which preserves $\rho$
also with Artin coefficients. On the tower twist by the
inverse of the locally analytic character to give the Cartan
formula for this differential. Only here do we use the
values on the compact torus and their fixed extension on
translations from \S\ref{sec:window}. This avoids varying
a uniformizer power or giving a nonalgebraic character
the role of an algebraic Borel action on the flag.

\stage{Reduction to the parabolic complex}
For the generalized Verma module induced from $\mathfrak p$,
the comparison of resolutions includes
$\bigwedge\mathfrak p$ and the inducing term into the
standard resolution by PBW and freeness of induction.
For the completed dual take ordered PBW coordinates on the
opposite radical. We get analytic germs in these coordinates
with values in the dual inducing term. The factorials in
passing between powers and Taylor coefficients cost at most
an exponential, absorbed by shrinking the ball.

The dual comparison is evaluation at the identity with
restriction of arguments. To verify this, let $V$ denote
the right module of function germs. In the coinduced
description a $V$-valued function on the group germ satisfies
$f(hp)=\rho_F(p)^{-1}f(h)$ for $p$ in the parabolic germ,
where $\rho_F$ acts on the dual inducing term. Under the
diagonal action $f(h)\mapsto g f(g^{-1}h)$, the change
$f(h)\mapsto h^{-1}f(h)$ moves the action on values to
the covariance under $p$. Including the exterior arguments
identifies the complex with equivariant forms on the group
germ.

Write the germ as opposite radical times parabolic. In
the second variable equivariance reduces forms to their
values at the identity with the parabolic Lie differential.
In the first we have the de Rham complex of the opposite
radical germ. Integrating one coordinate at a time on
smaller balls contracts it to constants. The evaluation
map preserves the parabolic Cartan contractions and the
commuting left horizontal action.

There is one infinitesimal centre on the common-multiplier
tower. Near the identity the centre times the derived
group maps analytically isomorphically to its image by the
differential of multiplication, also at $2$ after shrinking.
After removing the central character, one-variable integration
again identifies the central de Rham complex with constants.
Use the subcomplex of central solutions with no central
exterior argument. Central contraction vanishes and the
remaining Lie algebra splits into the $d$ derived factors.
We include the fixed scalar contribution of the centre in
their horizontal values. For a finite weight algebra make
the construction on the free rank-one dual over the algebra
and then tensor with the desired finite module.

\stage{Retaining contractions on derived sections}
Take derived sections by Lemma~\ref{lem:cover-resolution}
throughout. Let $J$ be the group of rational points of
the right parabolic at the coefficient prime. On the full
Siegel complex we can use the Siegel parabolic. For cells
and mixtures of parabolics use the common rational Borel.
After splitting, its Lie algebra maps into every such product,
so the contractions are available without having to descend
one embedding factor separately. For the full Siegel term
we use the two unipotent calculations after
\eqref{eq:wall-triangle}.

Remove the outer character and put $A=D^{\rm la}(J)$ and
$D=D^{\rm sm}(J)$ with solid coefficients. Both algebras
are direct sums of compact distribution spaces indexed by
cosets of a compact open subgroup \cite[Lem.~2.1.10]{Solid}.
Use the compact actions of Lemma~\ref{lem:cover-resolution}
and the translated section models of
Lemma~\ref{lem:cell-boundary}, taking the colimit over fans
before acting by the full group. On each stage $g$ carries
contraction by $X$ to contraction by $\operatorname{Ad}(g)X$.
This compatibility passes to the colimit, including positive
translations.

\stage{The algebra acting on the complexes}
For the actual $\mathbf Q_p$ Lie algebra $\mathfrak j$
extended to coefficients, form the differential graded
algebra
\[
 \mathscr K^{-i}=A\otimes\bigwedge^i\mathfrak j,\qquad
 d\iota_X=X,\qquad
 \iota_X\delta_g=\delta_g\iota_{\operatorname{Ad}(g^{-1})X}.
\]
To give the last relation on arbitrary distributions,
choose a basis $X_b$ and write
$\operatorname{Ad}(g^{-1})X=\sum_b a_b(g)X_b$. Set
\[
   \iota_X\nu=\sum_b(a_b\nu)\iota_{X_b},
   \qquad (a_b\nu)(f)=\nu(a_b f).
\]
Associativity follows from the adjoint law. Differentiate
\[
 f(\exp(tX)g)=f(g\exp(t\operatorname{Ad}(g^{-1})X))
\]
at zero to obtain $X\nu=\sum_b(a_b\nu)X_b$. Along with
$[X,\iota_Y]=\iota_{[X,Y]}$ this verifies compatibility
of the differential with the mixed and exterior relations.

For the action on cochains, write $R_q(g)$ for the matrix
on the finite exterior factor in degree $q$. The diagonal
action uses the distributions $R_q(g)_{ab}\nu$ on the
function coefficient. The identity of analytic matrices
\[
  \iota_X R_q(g)=\sum_b a_b(g)R_{q-1}(g)\iota_{X_b}
\]
can be multiplied entrywise by $\nu$. Thus the module
relation holds on the cochains and descends to invariant
subobjects and quotients whenever the insertions do. It
also holds on the signed totalizations of
Lemma~\ref{lem:cover-resolution}. No density assertion in
a quotient of sections enters this argument.

Commuting Lie elements to the left produces the bracket
terms of the Lie chain resolution. Hence as left $A$-complexes
$\mathscr K\to D$ is a quasi-isomorphism by
\cite[Lemmas~2.1.12, 2.2.3, proof of Lem.~2.2.6]{Solid}.

\stage{Passing to smooth distributions}
A complex $C$ with these actions and contractions is a
$\mathscr K$-module. To change the acting algebra to $D$
use direct-sum totalizations in
\[
 C\ \xleftarrow{\ \mathrm{aug}\ }
 \operatorname{Bar}(\mathscr K,\mathscr K,C)
 \longrightarrow\operatorname{Bar}(D,\mathscr K,C).
\]
The left map is an equivalence on underlying complexes by
inserting the unit as extra degeneracy. For the right map,
filter by simplicial degree. The compact distribution spaces
are flat since they are Hausdorff Fr\'echet
\cite[Prop.~3.20 and Lem.~3.21]{RJRC}, and so are their
direct sums. The bounded exact cone of $\mathscr K\to D$
has flat cycles by descending induction. It thus stays exact
after tensoring with the bar terms even for nonflat $C$.
This proves equivalence at each finite filtration step
and on their union. The construction also preserves
triangles.

\emph{Agreement with the original action.}
For the original Lie complex the cochains are
$\underline{\operatorname{Hom}}_A(\mathscr K,V)$.
Right multiplication on the source gives contractions
and the inverse adjoint action on arguments, with convention
$(a\phi)(u)=(-1)^{|a|(|\phi|+|u|)}\phi(ua)$.
For a coefficient in degree zero the sign
$(-1)^{q(q+1)/2}$ in exterior degree $q$ identifies this
with the usual cochain convention. In particular multiplication
on the right by $\iota_X$ inserts $X$ first. Use total
signs for a coefficient complex.

For a bounded-below injective replacement $I$ of $V$ the map
\[
 \underline{\operatorname{Hom}}_A(D,I)\longrightarrow
 \underline{\operatorname{Hom}}_A(\mathscr K,I)
\]
is an equivalence, tested against flat free compact projectives.
The bar augmentation on the left recovers its existing
$D$-action. This identifies the action constructed above
with the natural derived one. Idempotence of the analytic
distribution algebra lets us check analytic equivariance on
underlying solid group actions
\cite[Cor.~2.2.2, Rem.~3.2.5, Prop.~6.2.1]{Solid}.

\emph{Restriction to the common Borel.}
For $J_1\hookrightarrow J_2$ push distributions forward
and include the Lie algebras. The resulting map of augmented
differential graded algebras gives
\[
 \operatorname{Bar}(D_1,\mathscr K_1,C|_{J_1})
       \longrightarrow
 \operatorname{Bar}(D_2,\mathscr K_2,C)|_{J_1}
\]
by applying the algebra maps factorwise and the identity
on $C$. The corresponding map of the middle bar terms
commutes with their augmentations. Since the two augmentations
and the two right arrows are equivalences on underlying
complexes, so is this map. The comparisons compose strictly,
apply to conjugation and include the case of the nonopen
Borel in the Siegel parabolic.

The original analytic representation remains locally analytic
on restriction \cite[end of \S3.3]{Solid}. Its full parabolic
Lie cohomology is smooth, as recalled below. It stays smooth
on restriction, so taking Borel smooth vectors after the
comparison retains the entire cohomology of this term.
Use the Borel construction from the outset on the others.
We need no general commutation of smooth vectors with
restriction to a closed subgroup.

\stage{Smoothness for mixed Lie cohomology}
We can now take smooth vectors and compact types by the
exact functors of \cite[Lem.~5.1.9, Props.~5.1.10--11]{Solid}.
For the original term smoothness after Lie cohomology
follows from \cite[Prop.~6.2.1, Thm.~6.3.4]{Solid}. For a
mixture restrict to the common Borel. Before the bar
construction the terms are the locally analytic complex
with finite exterior and character factors. The finite
filtration by exterior degree and
\cite[Props.~3.3.3, 3.3.5]{Solid} give locally analytic
cohomology. Cartan's formula kills the action of every
element of $\mathfrak j$ on it. We give the passage to
smoothness for a possibly nonseparated quotient.

Write $V_{\rm mix}$ for this cohomology and fix a compact
open $J_{\rm c}\subset J$. A map from a compact projective
to $V_{\rm mix}$ lifts to a stage $V_h\to V_{\rm mix}$
with $V_h$ a $D^h(J_{\rm c})$-module and the arrow
$D^{\rm la}(J_{\rm c})$-linear by the proof of
\cite[Prop.~3.3.5]{Solid}. Increase $h$ to an integer
and take the rational points $U$ of the open identity
ball at this stage. By the resolution above lift normalized
averaging $e_U$ in $D^{\rm sm}(U)$ to $\widetilde e_U$ in
$D^{\rm la}(U)$. Its image in $D^h(J_{\rm c})$ has
augmentation one in the distribution algebra of the identity
ball \cite[Rem.~2.1.3]{Solid}. Using inversion to pass to the right
module resolution in \cite[Lem.~2.2.3]{Solid}, we obtain
\[
           \widetilde e_U-1=\sum_b X_b\nu_b,
           \qquad X_b\in\mathfrak j .
\]
Apply the identity on $V_h$ before mapping to $V_{\rm mix}$.
The $\nu_b$ act on $V_h$ and the leftmost $X_b$ kill the
image in $V_{\rm mix}$. Thus $e_U$ fixes the given family.
The smooth subobject is the union of the averaging images
\cite[Lem.~5.1.9]{Solid}. Compact projectives detect equality,
so all of $V_{\rm mix}$ is smooth. The bar maps are over $A$
and preserve the underlying group action.

For a smooth coefficient we recover its usual action. On a
quasi-compact open a compact projective family occurs at
one finite level, also after the finite covers and filtered
unions of Lemma~\ref{lem:cover-resolution}.

\stage{Imposing the eigenvalues}
Use the translation multicones of Lemma~\ref{lem:cell-boundary}
and then the spherical tests of the same lemma. Choose
finitely many spherical operators separating the given
character from all others in the finite-dimensional terms.
Their filtered cones of powers are defined on the whole
diagram. On finite-dimensional cohomology they take the
primary part in degree zero. Enlarging the list has no
effect. In this way the last operation also preserves
triangles.

\begin{definition*}[Derived eigenspace]
Let $\mathcal R(C)$ denote the complex obtained from $C$
by taking derived sections with their Lie contractions,
passing through the bar construction to smooth vectors and
the prescribed compact types, and applying the translation
multicones and spherical primary conditions in that order.
Write $\mathcal R^j(C)=H^j(\mathcal R(C))$.
\end{definition*}
This functor preserves triangles on our bounded diagrams.
In particular we can compare two complexes by testing the
vanishing of $\mathcal R^j$ on the cone in every degree.

Throughout, restore the index of the normalized average
and the outer characters, keeping the smooth values fixed.
For Siegel type with $U\ne0$, \eqref{eq:levi-rel} identifies
the full $(U,T)$ part with the sum for the two middle
orderings, counted once if they agree. Take each ordering
on the Borel and then form this sum. We never apply a
Levi reflection to a single cell.

\subsection{Arithmetic differentiation on the original complex}\label{subsec:arithmetic-differentiation}
We return to the complex before the bar construction. Here
we can identify the sum of the horizontal operators with
the actual arithmetic Sen operator on the finite generalized
part, including the Artin coefficients of
\S\ref{sec:sen}. Use
\cite[\S4.4, Thms.~4.4.1, 4.5.19, 4.7.1]{BCGP25} and
\cite[Thm.~6.1.6, Cor.~6.1.7, Thm.~6.2.6]{RCSh} to compare
completed cohomology of the open variety with the analytic
sheaf through the pro-Kummer-\'etale site of the toroidal
tower. In applying \cite[Thm.~7.2.1, Cor.~7.4.1, (7.7)--(7.10)]{RCSh}
we need the charts of \cite[Prop.~6.2.8]{RCSh} on every
term and compatibility with the maps of a finite complex.

\stage{A common depth for the two kinds of charts}
The connected centre of $G^b$ consists of rational scalars,
so $Z_c$ of \cite[\S4.1]{RCSh} is trivial. Start with a
smooth projective toroidal level with normal crossings
boundary and take normalizations at deeper levels. Cover
the flag by finitely many affinoids trivializing the radical
bundle and its quotient in the constant Lie algebra. As in
part~I of Proposition~\ref{prop:open-boundary} in
\S\ref{sec:two-tests}, take one principal depth stabilizing
these opens at which their full inverse images descend.
The period lattices change by homotheties, preserving
smoothness on deepening.

At this depth choose toric charts. After a finite extension
the proof of \cite[Thm.~4.5.4]{BCGP25} gives affinoids $U_j$
covering inside the descended opens, mapping to products
of tori and polydiscs by rational localizations and finite
\'etale maps. Boundary coordinates give the disc factors
and log structure. Every $U_j$ pulls back entirely over a
single chosen flag open. Both conditions persist under
successive rational localizations.

\stage{Restrictions on the intersections}
For nonempty $I$ cover $U_I=\bigcap_{j\in I}U_j$ by finitely
many affinoids $W_{I,a}$ obtained by successive rational
localizations in \emph{each} $U_j$ for $j\in I$. Around a
point choose a rational neighbourhood in the first $U_j$
inside $U_I$, then one in the second inside this neighbourhood,
and continue. At each step the new open is rational in the
previous one by base change. Use quasi-compactness for
finiteness. We may do this at finite level over a finite
ground field and pull back the covers.

For strict compatibility refine the cover of $U_I$ to the
one indexed by $(a_H)_{\varnothing\ne H\subseteq I}$ with
members
\[
               \bigcap_{\varnothing\ne H\subseteq I} W_{H,a_H}.
\]
Keep the empty open with value zero. Starting from the
factor for $I$, each further intersection is a composite
of rational localizations by base change from any $U_j$,
$j\in H$. This also applies to intersections of tuple
opens. For $I'\subset I$ restriction just forgets the
indices absent from the list for $I'$. These maps compose.

Pull the alternating \v{C}ech complexes of the tuple covers
up to the tower, setting repeated indices to zero. The
result is a finite diagram. Each inner complex computes
derived sections over the inverse image of $U_I$ by the
acyclicity in (7.7) of the comparison cited above. The
outer alternating complex computes the original derived
sections, as is seen by inserting an injective resolution
in both finite cover directions.

\stage{One cyclotomic extension}
Choose $K$ containing the fields of definition of this
finite diagram and the coefficient field. Apply
\cite[Thm.~7.2.1]{RCSh} to the whole inverse image of
each final open. This gives one cyclotomic extension
without bounding the fields of definition of the individual
Banach levels of \cite[Thm.~4.5.4(4)]{BCGP25}. For this
calculation put $K_\infty=K(\mu_{p^\infty})$,
$H_K=G_{K_\infty}$ and $\Gamma=\operatorname{Gal}(K_\infty/K)$.
Each analytic coefficient $V$ on the cover has decompletion
\[
          V_0=(V^{H_K})^{\Gamma\text{-}\mathrm{la}},
       \qquad V_0\otimes_{K_\infty,\blacksquare}\mathbf C_p
                       \simeq V .
\]
Restriction of functions commutes with the compact action
at $p$ and with both Galois operations, so the alternating
sums are already defined on $V_0$.

The cyclotomic derivative is the sum of the horizontal
operators. This is $-\theta_\mu$ in \cite[Thm.~7.2.1]{RCSh}
and the horizontal action of $(-1/2,-1/2;1/2)$ in the
coordinates of \cite[\S4.8]{BCGP25}, giving
$\Theta(\varepsilon)=1$. The right derivatives commute
with the cyclotomic action and are defined before extension,
since differentiation on a joint analytic ball is bounded
after shrinking. For a finite right coefficient $F$ with
trivial Galois action we obtain
\[
 C^\bullet(\mathfrak p,V_0\otimes F)
       \otimes^{\mathbf L}_{K_\infty,\blacksquare}\mathbf C_p
       \simeq C^\bullet(\mathfrak p,V\otimes F),
\]
with equality of operators before cohomology.

\stage{Decompletion on cohomology}
To check nuclearity for \cite[Lem.~7.1.3, Cor.~7.1.5]{RCSh}
use Banach levels of analytic orbit maps for the compact
group at $p$ as in \cite[Rem.~6.2.7]{RCSh}. On the underlying
functions take the supremum norm on a finite affinoid cover.
Galois acts isometrically and commutes with the compact
group, hence preserves these levels. Each level injects in
$V$, so $H_K$-invariants of the union are the union of the
closed fixed subspaces.

For $\Gamma$-analytic vectors use a second radius. On a
compact projective test the orbit map factors through one
pair of levels, since the analytic function space is the
filtered union of Tate function spaces tensored with the
coefficient levels. At fixed radii the orbit identities
are closed linear conditions. Thus $V_0$ too is a filtered
union of Banach spaces over $\mathbf Q_p$. These spaces
are nuclear by \cite[Def.~3.14, Prop.~3.29]{RJRC}. In the
test with a free compact projective $P$, Banach flatness
makes $P^\vee\otimes-$ exact. The functor
$\underline{\operatorname{Hom}}(P,-)$ is exact and commutes
with filtered unions, as one checks on further compact
projectives using that their tensor product is Smith
projective \cite[Prop.~3.12]{RJRC}. The test thus passes
to kernels and cokernels, giving decompletion on cohomology.

\stage{Changing the fan}
The finite cover just used belongs to a single fan. For a
refinement take a common compact open fixing both fans.
Proposition~\ref{prop:open-boundary} compares the structure
sheaves. Global sections and derived locally analytic vectors
for this compact open give the comparison for the original
analytic sheaf by \cite[Thm.~4.4.1, Rem.~4.2.1]{BCGP25}.
Filter the right Lie coefficients by exterior degree to get
the same result. These maps commute with both the horizontal
operators and the arithmetic action. Thus the identity
passes to the diagram carrying translations, without choosing
a single cover or ground field for all the translates.

\stage{Identifying the mixed terms of the window}
Let $I$ be the set of embeddings with Siegel condition.
Adjoin to the Borel Lie algebra the negative Levi simple
root spaces at the embeddings in $I$, obtaining
$\mathfrak q_I$. Include the common centre or remove it
on both sides. After derived locally analytic vectors
take Lie cochains for $\mathfrak q_I$. Only the rational
Borel acts throughout the family. We check that the
resulting comparisons give \eqref{eq:wall-triangle}.

On the compact cochain terms of Lemma~\ref{lem:fixed-window}
work with germs in the multiplication chart
\[
     \bar N_{\rm Siegel}\ \times\
        U_{-\alpha,\mathrm{Levi}}\ \times\ B_{\rm Bor},
      \qquad \alpha=(1,-1;0).
\]
Write the second coordinate using the variables $\tau_j(z)$
of \S\ref{sec:window}. After extension of scalars the small
group chart has the split multiplication laws with one
common multiplier. The opposite radical coordinates of
$\mathfrak q_I$ come first. The right Lie fields for
$\mathfrak q_I$ frame the remaining directions
\[
             \big((\tau_i(z))_{i\in I},\,B_{\rm Bor}\big).
\]
Since $b_i=0$ for $i\in I$ the inducing character extends
in these directions. Divide by it and express forms in this
frame. The differential with its bracket terms becomes
relative de Rham differentiation. Integration on smaller
balls leaves cohomology only in degree zero. This uses a
linear coordinate change over $E$ on germs and needs no
rational subgroup for $\mathfrak q_I$.

Restricting arguments to the Borel identifies the zeroth
kernel with the joint kernel of the
$\partial/\partial\tau_i(z)$ on Borel solutions. Use the
inclusions of zeroth kernels before smooth compact invariants.
They are natural for translations and coefficient maps.
On a compact chart an additional derivative is surjective
by integration holding the other variables fixed, with
target twisted by the root of \eqref{eq:wall-triangle}.
Thus the long exact sequences are the ones for these Lie
cochains with the same positive sums after twisting. For
$I$ the full set the last Levi level change in
\S\ref{sec:window} gives the full Levi Iwahori on the
invertible part.

\stage{A finite Galois summand}
Fix a nonzero value $\lambda$ of a strictly positive
translation sum $X$. Lemma~\ref{lem:fixed-window} gives
a spectral gap making $X-\lambda$ invertible on the
complement, also on the radius union by uniqueness of
inverses. With the outer twists of \eqref{eq:wall-triangle}
write $T=X-\lambda$ on all three terms. For large $a$
we have splittings of the form
\[
 M=M_{\rm nil}\oplus M_{\rm inv},\qquad
 M_{\rm nil}=\ker T^a,\qquad M_{\rm inv}=\operatorname{im}T^a,
\]
where $M_{\rm nil}$ is finite dimensional and $T$ acts
invertibly on $M_{\rm inv}$. The splitting is functorial
and passes to kernels and cokernels.

For use in long exact sequences we verify closure under
extensions. Given $0\to L\to M\to N\to0$ with such
splittings on the ends, choose $T^a,T^b$ killing the
respective nilpotent parts. For $M_0=\ker(M\to N_{\rm inv})$
we have $T^bM_0\subset L$ and $T^{a+b}M_0=L_{\rm inv}$
by invertibility on $L_{\rm inv}$. Hence
\[
       M_0=L_{\rm inv}\oplus\ker(T^{a+b}:M\to M).
\]
This kernel is an extension of $N_{\rm nil}$ by $L_{\rm nil}$.
The quotient of $M$ by it is an extension of $N_{\rm inv}$
by $L_{\rm inv}$, so $T$ is invertible there. It follows
that $T^{a+b}M$ maps isomorphically onto the quotient.
This gives the splitting for $M$ and successively for the
mixed terms of \eqref{eq:wall-triangle}.

In the shifted cones for powers of $T$ the kernels grow
by inclusion and the cokernels die under transition, as
in Lemma~\ref{lem:cell-boundary}. Smooth compact invariants
inject by averaging. Thus the selected part maps naturally
to the original cohomology as a finite-dimensional
subrepresentation on which we apply the remaining commuting
operators. Compact averages and the canonical kernels and
images commute with Galois over the chosen local field,
so this finite part is a retract. Its decompletion is the
corresponding retract of decompleted cohomology by
\cite[Lem.~7.1.3, Cor.~7.1.5]{RCSh}.

Differentiating on this retract identifies the Sen operator
with the horizontal sum on the original complex. We have
made this comparison before the unbounded bar construction.
Distribute the central scalar as in \eqref{eq:arithmetic-pair}.
This leaves scalar Siegel weight $(k,k;2)$ in each direction.

\Needspace{23\baselineskip}
\subsection{Horizontal action on the four cells}\label{subsec:horizontal-cells}
We now justify the local degrees quoted in
\S\ref{subsec:cell-input} and compute what happens when
one weight moves. The second calculation is needed for the
polynomial in Lemma~\ref{lem:sen-transport}. Both calculations
start from the Lie complex.

\begin{lemma}[Horizontal values and local degrees]\label{lem:wall-table}
\resultbookmark{3}{Lemma}{Horizontal values and local degrees}
Let the right coefficient at each embedding be Siegel of weight
$(1,1;2)$. The table gives the local cohomological degrees
at each horizontal value. A dash denotes vanishing.
\[
\begin{array}{c|cc}
 \text{length}&-2&-3\\\hline
 3&0&-\\
 2,1&1&2\\
 0&-&3 .
\end{array}
\]
With $\mathcal F_k$ and $\omega$ as in
\S\ref{subsec:cell-input}, the open degree-zero layer for
$k=1$ is $\omega|_O$. The local calculations allow any of
the other indicated Lie factors and smooth cells as
additional factors.

On the full positive part, including the thickening
$a_i=z,\ z^s=0$ in one direction with all other weights
zero, the operators satisfy
\[
       \sum_j S_j=\Theta_{\rm arith}+2d,\qquad
       S_i(S_i-z)=0,\qquad S_j^2=0\quad(j\ne i),
                   \qquad S_j=\Theta_j+2 .
\]
\end{lemma}
\begin{proof}
The stabilizer fibre calculation of
\cite[\S3.3, Thm.~3.5.11, Prop.~3.5.14]{BCGP25} uses a double
complex of group germs. Contracting left-radical translations
gives the original right-weight complex. Contracting right
parabolic translations instead gives functions of a symmetric
matrix $X$ with a weight factor. We give the comparison,
compute the three orbits in the latter coordinates, and
then justify doing this in several directions at once.

\stage{Contracting one of the two translation complexes}
Let $\partial$ be the differential to be contracted and
$\delta$ the other, with total signs. Write $p,i,h$ for
evaluation, inclusion and integration in the translation
coordinates. In one variable take
$h(f(x)\,dx)=\int_0^x f(t)\,dt$ and $h=0$ on zero-forms.
In a product integrate successively, projecting the earlier
variables to constants. Telescoping gives
\[
     pi=1,\quad \partial h+h\partial=1-ip,\qquad hi=0 .
\]
The kernel in vertical degree zero is $\operatorname{im}i$.
Anticommutation of $\partial,\delta$ preserves it, giving
$\bar\delta=p\delta i$ and $\delta i=i\bar\delta$.

To obtain a homotopy for the total differential put
$L=1+h\delta$, $R=1+\delta h$ and
\[
       P=pR^{-1},\qquad I=L^{-1}i=i,\qquad
       H=hR^{-1}=L^{-1}h .
\]
The inverses are finite sums since the corrections raise
the other, bounded, degree. We have $PI=1$. For
$D=\partial+\delta$ anticommutation cancels the mixed terms in
\[
 \begin{aligned}
       L(DH+HD)R&=LDh+hDR\\
                  &=1-ip+h\delta+\delta h
                    =L(1-IP)R .
 \end{aligned}
\]
Hence $IP$ commutes with $D$. Using $DI=I\bar\delta$ and
cancelling $I$ gives $PD=\bar\delta P$. In particular
the remaining differential is precisely the induced action.
All maps are bounded after shrinking the ball. Equivariance
will be needed only on the comparisons of cohomology.

\stage{The open cell and the middle orbit}
On the open cell the three translations leave constants
in degree zero with horizontal value $-1-k$. At the
length-two representative of the middle orbit write
$X=\left(\begin{smallmatrix}v&u\\u&t\end{smallmatrix}\right)$.
One translation removes $v$. The remaining operators are
\[
     A=-t\partial_u,\qquad
     B=t(-k-t\partial_t-u\partial_u).
\]
For $A$ differentiate the lower elementary frame change
$X\mapsto D^{-t}XD^{-1}$. For $B$ differentiate the second
diagonal translation $X\mapsto X(1+SX)^{-1}$ with multiplier
$\det(1+SX)^{-k}$.

The operator $t\partial_u$ preserves total degree and
commutes with multiplication by $t$. Hence $A$ and $B$
commute. On homogeneous polynomials of degree $m$ in $u,t$,
\[
                     Bf_m=-(k+m)t f_m .
\]
Thus $B$ is injective with image $(t)$. For $k=1-z$ with
$z^s=0$ the inverse calculation uses
\[
             (1+m-z)^{-1}
                =\sum_{a=0}^{s-1}\frac{z^a}{(1+m)^{a+1}} .
\]
At fixed $s$ the denominators have at most polynomial
cost in $m$, so after division by $t$ the resulting series
converges on a smaller ball. This proves the same image
assertion for germs. On the cokernel $A$ is zero. Taking
$B$ first and then $A$ leaves the germs in $u$ once each
in degrees one and two.

In degree one a cycle $(a,b)$ satisfies $Ab=Ba$. Its class
is determined by $b(u,0)$. We record a representative
for later use. For $m>0$ take
\[
        b=u^m,\qquad a=\frac{m u^{m-1}}{k+m-1},
        \qquad Ab=Ba=-mtu^{m-1},
\]
and for $m=0$ take $b=1$, $a=0$.
In length two we have $w^{-1}\mu=(-1/2,1/2;1/2)$ and $u$
has weight zero. The character and first exterior factor
each contribute $-1$, so the whole degree-one layer has
value $-2$ even over the Artin ring. The second exterior
factor lowers it to $-3$. The right weight is a determinant
character, allowing the Levi reflection to carry both
values to length one.

\stage{The closed cell}
Here $k=1$ suffices. For symmetric coordinates $(x,y,z')$
let $Q_0=xz'-y^2$ and
$\Delta=\partial_x\partial_{z'}-\frac14\partial_y^2$.
With the trace pairing, addition of the parameter $S$
shows that
\[
      f\longmapsto
      f(\partial_S)\det(1+XS)^{-1}\big|_{S=0}
\]
intertwines coordinate multiplication and the three
infinitesimal translations. We show it is an isomorphism
of germs by computing its eigenvalues on the harmonic
decomposition and bounding the projectors.

The commutator $[\Delta,Q_0]$ is degree plus $3/2$.
In degree $m-2j$ the powers of rank-one linear forms supply
$2(m-2j)+1$ independent coefficients spanning the harmonics.
Use
\[
 \Delta_S\det(1+XS)^{-k}=
         k(k-\tfrac12)Q_0\det(1+XS)^{-k-1}.
\]
Iterating from $k=1$ gives $(1)_j(1/2)_j Q_0^j$ in rising
factorial notation. Differentiating $m-2j$ times in the
first diagonal entry gives $(-1)^{m-2j}(1+j)_{m-2j}$ on
the corresponding harmonic power. Since
$(1)_j(1+j)_{m-2j}=(1)_{m-j}$, the transform on
$Q_0^j\ker\Delta_{m-2j}$ is multiplication by
$(-1)^m(1)_{m-j}(1/2)_j$.

For $Q_0\Delta$ the same commutator gives eigenvalue
differences $(j-i)(m-j-i+1/2)$. The two strings of
denominators in each Lagrange projector cost $O(m+1)$
in valuation by the factorial bound, also at $2$.
The numerators, the scalars above and their inverses have
at most exponential growth. Shrinking the ball thus makes
both the transform and its inverse converge. The Koszul
complex for multiplication leaves the top constant of
horizontal value $k-4=-3$. At the open end the smooth
identification is \cite[Lem.~4.6.6]{BCGP25}.

\stage{Images on germs}
We have computed one direction. To use the answer with
the other factors present we must commute actual cycles,
boundaries and quotients in different directions and take
these calculations back to the tower.

On a cell compose the two translation comparisons through
the common double complex, then contract the symmetric
matrix complex. This gives a projection $p$ to cohomology
coordinates with zero differential and
$1-ip=\partial h+h\partial$ on the original complex.
The composite on the cohomology coordinates is the identity
since it is homotopic to the identity and their differential
is zero. On injective Banach levels $C_r^q$ of the germs set
\[
    B_r^q=C_r^q\cap\ker\partial\cap\ker p,\qquad
    Z_r^q=C_r^q\cap\ker\partial .
\]
Both are closed, as is seen by mapping to a sufficiently
late injective level. The first is the intersection with
the boundaries in the germ complex. Quotient transitions
are injective and $h$ lifts an entire level of these
boundaries to a later level. Thus they are the actual
images also on compact projective tests. Taking closures
at fixed radius would lose this lifting assertion.

\stage{The stabilizer action}
By \cite[Lem.~3.3.9, Def.~3.3.10,
Prop.~3.3.11]{BCGP25} the stabilizer is generated by the
left and right germ translations and simultaneous conjugation
by $P_w\cap B_{\rm Bor}$. The differential commutes with
the left action. On the right use the diagonal action on
functions and exterior arguments. Conjugation preserves
the right Lie algebra and $\rho$ on it. These are actions
on the whole complex before the outer twist. In particular
$\rho$ is only evaluated on Lie algebra elements.

At a fixed Banach level a sufficiently small stabilizer
preserves the ball. For a bounded chart of
$P_w\cap B_{\rm Bor}$ pass to a later level if needed.
Conjugation fixes the identity and after a common shrinking
the Taylor coefficients of its coordinate functions are
uniformly bounded. The actions preserve germ cycles and
boundaries. For the latter first lift the entire level
by $h$ and act on the lift. It follows that the coaction
to the closed quotient is zero. Equivalently one may test
on parameter balls at finite extension points using linear
functionals and uniqueness of Taylor series. The subspaces
and quotients have equivalent orthonormalizable norms
over the finite splitting field. Extending scalars in
these split Banach sequences gives the stabilizer
coefficients for \cite[Thm.~4.5.16(5),(8)]{BCGP25}.

\stage{Intersections of images}
Use unsigned differentials $d_1,d_2$ in two directions.
On $\operatorname{im}d_1$ we have $d_1h_1=1$. The second
coordinates and exterior factors are independent, so
$h_1d_2=d_2h_1$ on a common smaller ball. For
$x\in\operatorname{im}d_1$ with $x=d_2y$ we obtain
\[
           x=d_1h_1x=d_1h_1d_2y=d_1d_2h_1y .
\]
If instead $d_2x=0$, then $d_2h_1x=0$. The converse
inclusions follow by commutation. Thus
\[
 \begin{aligned}
 \operatorname{im}d_1\cap\operatorname{im}d_2
                         &=\operatorname{im}(d_1d_2),\\
 \operatorname{im}d_1\cap\ker d_2&=d_1(\ker d_2).
 \end{aligned}
\]
For the quotient take $d_2y\in\operatorname{im}d_1$.
Then $y-d_1h_1y$ represents the same class as $y$ modulo
$\operatorname{im}d_1$ and is killed by $d_2$. Thus every
cycle in the quotient lifts to a cycle.

For iteration, decompose any $y$ as $h_1d_1y+(y-h_1d_1y)$.
The second term is a cycle, hence the sum of
$ip(y-h_1d_1y)$ and a boundary. Projection to boundaries
is $d_1h_1$, and $h_1$ on the next boundaries splits off
the copy mapping to them. This decomposes the complex
into zero-differential terms and two-term identity complexes.
All operations commute with the other unsigned differentials.
Repeat in the other variables to obtain the same conclusions
with any successive kernels, images and quotients imposed.
Finitely many operations admit a common shrinking. Over
the Artin weight algebra the formulas on $\Omega$, including
the inverse series for $1+m-z$, are linear over that
algebra and remain contractions after tensoring with a
finite module.

\stage{Returning the calculation to the tower}
Only the canonical inclusions, projections and induced
maps must be transported. They preserve the stabilizer
action. The splittings were used to prove exactness.

Apply the restriction square of
\cite[Thm.~4.5.16(8)]{BCGP25} first to the function sheaf
and then to finite copies in bases of the exterior and
coefficient spaces. The matrix entries of the differential
are right derivatives and constant linear maps. Forgetting
the right group, these commute with the left infinitesimal
action. More explicitly, in the construction of
\cite[Rem.~4.5.14, \S4.5.15]{BCGP25} restrict the functions
to neighbourhoods of the cell and take the same small-group
invariants in the two descriptions. A right derivative may
cost one smaller radius. There it commutes with restriction.
Restoring the adjoint action on arguments gives Borel
equivariance of the differential. We thus have the restricted
complex without requiring the right parabolic differential
to be equivariant under the full group.

On the cell apply \cite[Thm.~4.5.16(5)]{BCGP25} to the
cycles and boundaries. Exactness gives the identities for
the actual images on the tower. The inverse image has the
prescribed stalks on the stratum and extension by zero has
zero stalks off it. Checking on the cell containing each
point gives the corresponding sheaf assertions, also on
compact projective tests. Restore the total signs after
these identifications.

\stage{The quadratic relation on the positive part}
In each direction take the good truncation through degree
one on $\Omega$ and extend by zero. To have total horizontal
value $-2d$ every entry in the table must contribute $-2$.
Using any omitted term gives at most $-2d-1$. Along the
finite cell filtration this identifies the cohomology
of $\mathcal R$ of the simultaneous truncation with the
full generalized $-2d$ part. For an Artin thickening filter
by length, using compatibility with reduction on $\Omega$.

In direction $i$ the open value is $-1-k=-2+z$, so $S_i$
acts by $z$ on the subcomplex of degree-zero solutions.
It acts by zero on the quotient represented by the middle
degree-one layer. These maps respect distributions and
contractions. For a class $x$ after applying $\mathcal R$
the image of $S_i x$ in the quotient vanishes. The long
exact sequence therefore puts $S_i x$ in the image of the
subcomplex, where $S_i-z$ kills it. This proves
$(S_i-z)S_i=0$ on the extension itself. Taking $z=0$ gives
$S_j^2=0$ in every other direction. Arithmetic differentiation
above gives the sum identity.
\end{proof}

\subsection{A square-zero map of complexes}\label{subsec:strict-wall}
At the centre the horizontal endomorphism acts by zero on
both cohomology sheaves of a two-term complex. It can still
record the extension between them. To retain this action
and make its square vanish on cochains we will realize it as
\[
   C'\ \twoheadrightarrow\ T\
       \xrightarrow{\ \sigma\ }\ A'\ \lhook\joinrel\longrightarrow\ C',
\]
where $0\to A'\to C'\to T\to0$ is exact. The projection
kills $A'$, so a second application gives zero. The object
to compare with a smooth bundle is the cone of $\sigma$,
the arrow from the quotient to the subcomplex.

\begin{lemma}[A filtered model with strict operators]\label{lem:strict-wall}
\resultbookmark{3}{Lemma}{A filtered model with strict operators}
At the centre, the preceding positive truncation has a model
with commuting chain operators $s_i$ of square zero inducing
the $S_i$. It has a two-step filtration $A'_i,T_i$ in each
direction, $s_i$ carrying the quotient $T_i$ to the subobject
$A'_i$. The cone $K_i$ of this latter map can be replaced by
the full smooth $\omega$ in that direction, with errors only
$\mathcal F_2|_{B'}$ and $\omega|_Z$.
\end{lemma}
\begin{proof}
We construct $C'$ and its cone on p.~\pageref{proof:wall-factor}.
The geometric question is the direction of the map between
this cone and the smooth line on the middle orbit
(p.~\pageref{proof:wall-middle}). Once it is known, we
can glue to the open cell (p.~\pageref{proof:wall-glue})
and determine both errors, with their translation parameters.

\proofpart{wall-factor}{I. The factorization and its cone}
In one direction, before inserting signs, let $B_0$ be the
image of the truncated differential and write
\[
       C^0\xrightarrow{d_0}B_0\xrightarrow{i} C^1
\]
with $d_0$ surjective and $i$ injective. Let $n_0,n_1$
denote the action of $S$ in the two degrees. By the table
$n_0$ vanishes on the kernel and $n_1$ induces zero on the
cokernel. This gives unique factorizations
\[
            n_0=u d_0,\qquad n_1=i v .
\]
Cancelling $i$ and $d_0$ at the ends of the chain equation
$i d_0 n_0=n_1 i d_0$ gives $d_0u=vi$.

\stage{One contractible pair}
Put the two factorizations into off-diagonal blocks by
taking the new complex and operator
\[
 C^0\oplus B_0\xrightarrow{\partial'}B_0\oplus C^1,\quad
 \partial'=\begin{pmatrix}d_0&-1\\0&i\end{pmatrix},\qquad
 s^0=\begin{pmatrix}0&u\\0&0\end{pmatrix},\quad
 s^1=\begin{pmatrix}0&v\\0&0\end{pmatrix}.
\]
Now $(s^0)^2=(s^1)^2=0$ and the chain condition is
exactly $d_0u=vi$. Compare with the old complex by
\[
\begin{array}{c|cc}
 &\text{degree zero}&\text{degree one}\\ \hline
 j& z\mapsto(z,d_0z)& x\mapsto(0,x)\\
 p& (z,b)\mapsto z & (b,x)\mapsto ib+x .
\end{array}
\]
These are chain maps with $pj=1$, as for example
$\partial'j(z)=(0,i(d_0z))$. The kernel of $p$ consists of
$(0,b)$ in degree zero and $(b,-ib)$ in degree one. The
differential in these coordinates is $-1$. Thus $p$ is
a quasi-isomorphism. The action under this retraction is
\[
        psj(z)=ud_0z=n_0z,\qquad psj(x)=ivx=n_1x,
\]
so equality of $sj$ and $jS$ on cochains is unnecessary.

\stage{Cartan contractions and other directions}
For each original contraction $\iota$ take
\[
             \iota'=\begin{pmatrix}
                 \iota i&\iota\\0&d_0\iota
                          \end{pmatrix}.
\]
Multiplication gives
\[
  \iota'\partial'=
    \begin{pmatrix}\iota i d_0&0\\0&d_0\iota i\end{pmatrix},
  \qquad
  \partial'\iota'=
    \begin{pmatrix}d_0\iota i&0\\0&i d_0\iota\end{pmatrix},
\]
the diagonal Cartan actions. From $\iota n_1=n_0\iota$
we get $\iota's^1=s^0\iota'$. The maps $p,j$ preserve
contractions. The subcomplex of first summands is
$A'=[C^0\to B_0]$, the quotient is $T=[B_0\to C^1]$,
and the arrow $\sigma$ is $(u,v)$.

A chain map respecting $S$ preserves its two unique
factorizations and $B_0$. Apply this observation to the
other unsigned differentials, contractions and operators
using the simultaneous images of Lemma~\ref{lem:wall-table}.
After inserting total signs for odd maps, the $s_i$ commute
strictly and each squares to zero. To transfer $s_i$ through
the composite inclusion and retraction, cancel the later
pairs by naturality, apply $ps_i j=S_i$ in direction $i$
and cancel the earlier pairs across $S_i$.

\stage{Cohomology of the cone}
Write $K=\operatorname{Cone}(\sigma)$, so $A'$ keeps its
degrees and $T$ occurs as $T[1]$. Explicitly $K$ is
\[
 B_0\xrightarrow{(u,-i)}C^0\oplus C^1
                      \xrightarrow{(d_0,v)}B_0
\]
in degrees $-1,0,1$. The composite vanishes by $d_0u=vi$.
The first arrow is injective by $i$, the last surjective
by $d_0$. The only cohomology to compute is
\[
 \frac{\{(z,x)\in C^0\oplus C^1 : d_0z+vx=0\}}
 {\{(ub,-ib):b\in B_0\}} .
\]
We identify this quotient without splitting $d_0$.

For the weighted right cochains of $P$ or $B$ adjoin a Lie
generator acting by $S$. Put its exterior form $H^*$ first,
so that the differential is
\[
     x+H^*y\longmapsto\partial x+H^*(Sx-\partial y).
\]
Write $\mathcal E_P,\mathcal E_B$ for first cohomology.
On $\Omega$ take $(z,x)$ to the class of $x-H^*z$ in
$\mathcal E_P$. Its cocycle equation $n_1x+i d_0z=0$ becomes
$d_0z+vx=0$ on cancelling $i$. For $b=d_0t$ the pair
$(ub,-ib)$ gives $-i d_0t-H^*n_0t$, the negative of the
differential of $t$. Every $b$ lifts and these give all
boundaries. This is an isomorphism on cohomology with ends
the open smooth extension by zero and $\mathcal F_1|_{B'}$.

\proofpart{wall-middle}{II. The quotient on the middle orbit}
We will obtain a surjection from $\mathcal F_1$ to the smooth
line with kernel $\mathcal F_2$. There are two points to
establish. The calculation with the Borel determines the map
on one cell. Its extension to the middle Siegel orbit requires
equivariance for a larger stabilizer.

\stage{Restriction to the Borel}
On $O\cup C_2$ specify a line in the graph plane by the
vector $(1,x)^t$. In coordinates $(x,u,t)$ the two residual
operators of Lemma~\ref{lem:wall-table} become
$\partial_x-t\partial_u$ and $B+(u+tx)\partial_x$.
Replacing $u$ by $y=u+tx$ cancels the derivatives in $y$
in both operators, giving
\[
      \partial_x,\qquad
      \widetilde B=y\partial_x+t(-k-t\partial_t).
\]
For a cycle $(a,b)$ subtract the coboundary of
$\int_0^x a(y-st,t)\,ds$ to kill its first component.
For the lift of $u^m$, $m>0$, in Lemma~\ref{lem:wall-table}
this primitive and its image are
\[
 \begin{aligned}
    f_m&=\frac{y^m-(y-tx)^m}{t(k+m-1)},\\
    \widetilde B f_m&=
          (y-tx)^m-\frac{k-1}{k+m-1}y^m .
 \end{aligned}
\]
Divisibility of the numerator by $t$ defines $f_m$ also
at $t=0$. Applying $y\partial_x-t^2\partial_t$ to the
power $(y-tx)^m$ gives the two terms in the second line
after including the weight and denominator. The corrected
component $b-\widetilde Bf_m$ is independent of $x,t$.
The previous radius estimate applies on germs.

A change of lift by the boundary of $g$ changes the primitive
to $f_m+g-g(0,y,t)$. The corrected component then changes
by $t(-k-t\partial_t)g(0,y,t)$, zero in the quotient. In
degree $m=0$ the first component was already zero. We
have computed the restriction itself,
\[
       1\mapsto1,\qquad
       u^m\mapsto\frac{k-1}{k+m-1}y^m\quad(m>0),
\]
whose image at $k=1$ is the constant line.

\stage{The kernel at weight one}
Pass to the homology convention of \cite[\S3.5]{BCGP25},
dual to the germs. Put $\beta=(-2,0;0)$, $\alpha=(1,-1;0)$,
$\gamma=\alpha+\beta$ and $\eta_k=(k,k;2)+\beta$.
Including the exterior factor, the degree-$m$ monomial
has weight $\eta_k-m\gamma$ with multiplicity one.
For $k=2$ the Levi Verma module is simple since
$\langle\eta_2,\gamma^\vee\rangle=-2$. For $k=1$ the
constant image dualizes to a one-dimensional submodule.
Quotienting removes the weight $\eta_1$. The next weight
$\eta_1-\gamma=\eta_2$ gives a highest-weight vector
generating the simple Verma module just found. Multiplicity
one exhausts the quotient.

\stage{Independence of the Borel chart}
Put $\delta=2\alpha+\beta=(0,-2;0)$. At the length-two
representative $w$, the action of $w^{-1}$ changes the
sign of the first coordinate and then interchanges the
coordinates. Thus
\[
 \begin{array}{c|c}
   \text{group}&\text{roots}\\ \hline
     U_{P_w}&\beta,-\alpha,-\delta\\
     P_w\cap P&\beta,-\alpha,\gamma\\
     P_w\cap B_{\rm Bor}&\beta,\gamma .
 \end{array}
\]
The two intersections have the same image in $M_w$, the
Borel with positive root $\gamma$. The extra root
$-\alpha$ lies in $U_{P_w}$.

On the Lie chains of $\mathfrak u_{P_w}$, exterior
multiplication by $X\in\mathfrak u_{P_w}$ contracts its
simultaneous action on arguments and coefficients. The
Lie algebra of $U_{P_w}\cap P$ therefore acts trivially
on homology. To deduce the group assertion for $k=1,2$,
remove the inducing character. The induced module is then
locally algebraic for $P$. The PBW filtration by opposite
radical degree is $P$-stable with finite-dimensional
algebraic terms. Tensor with the finite exterior spaces
and restrict to $P_w\cap P$. On finite-dimensional
subrepresentations in homology the root subgroups act by
exponentiating their derivatives. The character removed
is trivial on them. In particular the extra root preserves
the map.

This proves equivariance for the whole stabilizer on
algebraic homology. The two Lie comparisons of
Lemma~\ref{lem:wall-table} give the left germ action through
$M_w$ and the right parabolic germ action by the inducing
character. By \cite[Cor.~3.3.7, Props.~3.4.12--13]{BCGP25}
these data transport the map over the entire orbit.
Remove the outer characters also on noncompact translations.
Contravariance of the fibre functor reverses the arrows
again, yielding
\begin{equation}\label{eq:middle-exact}
       0\longrightarrow\mathcal F_2
       \longrightarrow\mathcal F_1
                 \xrightarrow{q_0}\omega|_{B'}\longrightarrow0 ,
\end{equation}
by \cite[Rem.~3.4.15, Def.~3.4.17, Lem.~4.6.6 and the
comparison following (4.10.5)]{BCGP25}. The restriction
$r:\mathcal E_P\to\mathcal E_B$ is the open inclusion
$j_O$ on $O$ and the composite $j_2q_0$ with the middle
inclusion $j_2$ on $C_2$.

\stage{Compatibility in the other directions}
Let $a$ be an unsigned differential, contraction or
horizontal action in a second direction, using primes for
the maps in its target degree. Both Borel restriction and
the constant inclusion $j_2$ commute with $a$. On $C_2$
we get
\[
    j'_2 q'_0 a=r'a=ar=a j_2 q_0=j'_2 a q_0 .
\]
Cancelling $j'_2$ gives $q'_0a=aq_0$. Transport to $C_1$
preserves the equality. The argument also applies to a
map of the other coefficients, hence to the simultaneous
images and quotients of Lemma~\ref{lem:wall-table}.

\proofpart{wall-glue}{III. Gluing to the open cell}
To extend $q_0$ we will put the smooth bundle inside
$\mathcal E_B$ on two charts. Factoring restriction through
this inclusion will give a map from $\mathcal E_P$ to
the smooth bundle.

\stage{Two representatives}
On $O$ send the open weight solution $s$ to $H^*s$.
On $O s_\beta$ send the reflected solution $s'$ to
$X_\beta^*s'$. In the latter cocycle $s_\beta\lambda
=\lambda+\beta$ cancels the exterior weight, $S s'=0$,
and the other radical roots and their brackets annihilate
$s'$. Compare on the overlap using the fibre at
$w_0^M s_\beta\exp(X_{-\beta})$ of
\cite[Prop.~3.6.15]{BCGP25}. First solve the right-weight
$\lambda$ equations for $\mathfrak h\oplus\mathfrak u_Q$,
leaving the $X_\beta$ and horizontal equations. By (3.6.16)
there the solution is a germ on $U_{-\beta}U_{-\gamma}T$
with torus factor $\lambda(t_0)$. For $x=x_{-\beta}$ the
formulas on p.~69 there give
\[
       S=(1+x)\partial_x+1,\qquad
       X_\beta*_{2}=\beta(t_0)(1+x)S .
\]
The germ $\log(1+x)s$ converges also at $2$. Keep the
torus factor and extend by the same radical invariance.
The equations already imposed still hold and
$S(\log(1+x)s)=s$ since $Ss=0$. Thus
\[
      d(\log(1+x)s)=H^*s+
              X_\beta^*\big(\beta(t_0)(1+x)s\big).
\]
The two terms represent opposite classes. This determines
the change of sign of the reflected representative.

To identify its coefficient, solve $Ss=0$ with
$y=x_{-\gamma}$. We get
\[
       s=\frac{a(y)\lambda(t_0)}{1+x},\qquad
       \beta(t_0)(1+x)s=a(y)(\lambda+\beta)(t_0).
\]
The second expression is independent of $x$. Since
$U_{-\beta}$ and $U_{-\gamma}$ commute, the reflected root
kills it. Changing the torus weight by $\beta$ subtracts
$\langle (w_0^M s_\beta)^{-1}\mu,\beta\rangle=1$ from
the constant term of $S$, leaving $(1+x)\partial_x$,
which also kills it.

The remaining ambiguity is a nonzero scalar. In
\cite[Lemmas~3.6.12, 3.6.14, (3.6.13), Prop.~3.6.15 and
proof of Thm.~3.6.9]{BCGP25} the reflected cocycle is
identified by inflation, gives the isomorphism on its chart,
and the overlap endomorphisms are scalars. For the line
in this comparison take $\lambda=(1,1;2)$,
$\eta=(0,-1;1)$ as in \cite[\S3.6.4]{BCGP25}. The simple
quotient of the Levi Verma at $\lambda$ is the determinant
line. Contravariance inserts it into the $Q$-orbit coefficient
of (3.6.5) there. By Proposition~3.6.3 there, restriction
to the two charts uses this quotient and its conjugate by
$s_\beta$. Including the exterior factor, the twist
$\lambda-\eta$ changes the outer characters from $\eta$
to $\lambda$ and $s_\beta\lambda-\beta=\lambda$, respectively.
Cancelling the common outer character identifies the two
inclusions of the same smooth bundle, as in the diagram
following (4.10.5) there.

\stage{Where the bundle functor is applied}
The reflection at one embedding changes coordinates on
the split flag over the splitting field. We do not translate
the tower by an element acting in that embedding alone.
Temporarily forget the right action and use the functor on
flag opens of \cite[Thm.~4.5.4(2)]{BCGP25}. The solution
sheaf and the terms receiving the cocycle on each chart
are left infinitesimal coefficients with trivial left
radical action. Apply $\mathrm{VB}^0$ on the two opens
to the respective maps from solutions to cycles. These
commute with the left action and have constant right exterior
factors. The cocycle identities persist by
\cite[Thm.~4.5.4, Rem.~4.5.14]{BCGP25}.

We used the logarithmic primitive only to identify overlap
classes. To see why this suffices on the tower, consider
the cells separately. On $O$ the Borel complex before
adjoining $H^*$ has cohomology only in degree zero and
$S$ acts there by zero. Multiplication by $H^*$ identifies
the solutions with degree-one cohomology in the enlarged
complex. On $C_2$ cohomology starts in degree one.
Forgetting $H^*$ identifies the new degree-one group with
the kernel of $S$ on the old one. These are the kernel and
cokernel descriptions from the cone of $S$, equivalently
\cite[Prop.~3.6.6, (3.6.7)]{BCGP25}. The cell calculation
preserves both after $\mathrm{VB}^0$. Hence the overlap
equality holds on the tower without applying that functor
to a primitive or an extension across strata.

\stage{Factoring restriction}
We have obtained a monomorphism
$\phi:\omega|_{O\cup C_2}\to\mathcal E_B$.
For some $c\ne0$ the two maps into $\mathcal E_B$ are
\[
 \begin{array}{c|cc}
             & O & C_2\\ \hline
       r     & j_O & j_2 q_0\\
       \phi  & c j_O & j_2 .
 \end{array}
\]
The composite of $r$ with the quotient by $\operatorname{im}\phi$
vanishes on both cells, hence everywhere. There is a unique
$g$ with $\phi g=r$. Its restrictions are $c^{-1}$ on
the open and $q_0$ on the middle cell.

Change coordinates by the Levi reflection for the second
chart. Use the same scalar on $O$. The Siegel character
is a determinant and we transported $q_0$ by that same
reflection, so this normalization agrees on the middle
orbit. The two charts omit different values of the
intersection line in a projective line and cover the orbit.
On the overlap the difference of the two maps has zero
middle projection and vanishes on the open cell. It thus
factors from an object supported on the middle orbit to
an extension by zero from the open cell, so it vanishes.

For equivariance on a stable quasi-compact open compare
acting by a distribution before and after $g$. The
difference has zero middle projection by the stabilizer
calculation. It lies in the open extension by zero, where
restriction to the open cell detects it. There the two
actions agree by $j_O$. On intersections use stable
quasi-compact subopens given by finite unions of translates,
testing on compact projectives as needed.

\stage{The two possible errors}
Extend by zero. The chain comparison is
\[
       K\ \longleftarrow\ \tau_{\le0}K
              \ \xrightarrow{\ (z,x)\mapsto g([x-H^*z])\ }\omega .
\]
The left arrow is a quasi-isomorphism by the calculation
of the cone in part~I. The sign of $-H^*z$ at the open
end gives the first row of the map on degree-zero cohomology,
\[
\begin{array}{c|c|c|c}
    \text{stratum}&\text{map}&\text{kernel}&\text{cokernel}\\ \hline
 O       & -c^{-1}:\omega\to\omega &0&0\\
 B'      & q_0:\mathcal F_1\to\omega &\mathcal F_2&0\\
 Z       & 0\to\omega &0&\omega
\end{array}
\]
The middle row is \eqref{eq:middle-exact}. To use this
table we must determine the translation parameters of the
two errors.

Let $\lambda_j=(j,j;2)$ for $j=1,2$. The homology module
of the middle kernel has highest weight $\eta_2$. As a
subobject in the first calculation its outer character is
$\lambda_1$. By \cite[Prop.~3.4.18]{BCGP25} replacing that
character by $\lambda_2$ tensors the action by
$\lambda_2-\lambda_1=xy/\nu$ in multiplicative notation.
On each of $t_1,t_2$ this is $1/\varpi$ before applying
the embedding. It divides both raw sums by $\tau_i(\varpi)$,
exactly the change from $(0,0)$ to $(-1,0)$ of
Lemma~\ref{lem:first-shift}. Removing the outer characters
thus gives $\mathcal F_2$ at the same smooth parameters.
For the closed cell use the weight in the first row of
the table of that lemma. This identifies both errors at
the spectral values at which we will remove them.

\stage{Iteration of the comparison}
Give the contractions on $T[1]$ the negative sign. Good
truncation then makes the map to the smooth term respect
contractions. For an unsigned map $a$ in another direction
as in part~II, the solution maps defining $\phi$ commute
with $a$. Thus $\phi'(g'a-ag)=r'a-ar=0$. Cancelling the
monomorphism $\phi'$ gives $g'a=ag$ on both charts. Restore
the exterior signs for maps of complexes.

More precisely, attach the two cocycles while the other
directions are still in their original cochain degrees
or have already been replaced by smooth bundles. Apply
the functor on flag opens to these terms. On the tower
then take restrictions, extensions by zero, kernels and
quotients in the other directions. The simultaneous image
calculations of Lemma~\ref{lem:wall-table} let these pass
through the cohomology calculation in the active direction.
For a smooth factor the same follows by local trivialization
of the line. Thus the induced maps are the required maps
on every intermediate term, and further replacements use
the same construction. All comparisons take place in the
domain of $\mathcal R$.
\end{proof}

\subsection{Two filtrations of a finite array}\label{subsec:wall-array}
For each column take a copy of the filtered replacement.
A piece of column $j$ uses the quotient $T_i$ for a subset
$I$ of the embeddings and the subobject $A'_i$ elsewhere.
An arrow to the next column replaces one $T_i$ by $A'_i$.
Thus it preserves $l=j+|I|$. At fixed $l$ for two embeddings
the arrows are as follows, omitting $U_{\rm cl}$ and the
internal differentials.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\pdfbookmark[3]{Diagram. A complete diagonal for two embeddings}{diagram-diagonal}
\phantomsection\label{map:diagonal}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box] (a) at (0,0) {$T_1 T_2$};
\node[box] (b) at (4,0.71) {$A'_1T_2$};
\node[box] (c) at (4,-0.71) {$T_1A'_2$};
\node[box] (e) at (8,0) {$A'_1A'_2$};
\draw[arr] (a)--node[lbl]{$c_1s_1$}(b);
\draw[arr] (a)--node[lbl]{$c_2s_2$}(c);
\draw[arr] (b)--node[lbl]{$c_2s_2$}(e);
\draw[arr] (c)--node[lbl]{$c_1s_1$}(e);
\node at (0,-1.55) {\small column $l-2$};
\node at (4,-1.55) {\small column $l-1$};
\node at (8,-1.55) {\small column $l$};
\end{tikzpicture}
\end{minipage}
\end{center}
The two paths cancel by commutation of the $s_i$ and
anticommutation of the $c_i$. After a change of signs
the square gives the total complex of the two local cones.
For $d$ embeddings we will have one term for each subset
of a $d$-element set, except near the two ends of the array.

\Needspace{6\baselineskip}
\begin{proposition}[Vanishing would force exactness]\label{prop:wall-detection}
\resultbookmark{3}{Proposition}{Vanishing would force exactness}
If $\mathcal R^j(\omega)=0$ for every $j$, then $Q$ on
$U_{\rm cl}\otimes H_+$ is exact.
\end{proposition}
\begin{proof}

\stage{The degree to be computed}
Let $C'$ denote the simultaneous replacement of
Lemma~\ref{lem:strict-wall}. Take columns $0\le j\le m$ of
$U_{\rm cl}\otimes C'$ with $m=8d+4$. We want an interior
column far enough from both ends that incomplete diagonals
cannot contribute to its cohomology degree. We will verify
this separation below. In column $j$ take
\[
 d_{\rm int}=(-1)^j(1\otimes\partial'),\qquad
 d_{\rm col}=\sum_i c_i\otimes s_i
                  \quad\text{if }j<m,
\]
with $d_{\rm col}=0$ in the last column and sign $(-1)^j$
also on the internal contractions. The $s_i$ are chain maps,
so the change of internal sign between columns cancels the
mixed terms. In $d_{\rm col}^2$ the square terms vanish by
$s_i^2=0$ and the remaining terms cancel in pairs by
$s_i s_k=s_k s_i$, $c_i c_k=-c_k c_i$ for $i\ne k$.
This gives a complex with Cartan contractions. Apply
$\mathcal R$ to get $\mathcal A$. We will compute its
cohomology in degree
\[
                       n=3d+m/2=7d+2 .
\]

\stage{Columns give Clifford homology}
Filter by $j\ge j_0$. The retraction of
Lemma~\ref{lem:strict-wall} identifies each graded column
with a copy of the original positive part tensored with
$U_{\rm cl}$. Only internal degree $3d$ survives by
Proposition~\ref{prop:fixed-ends}. Under inclusion and
retraction each $s_i$ gives $S_i$. The first page is
therefore the single row
\[
  U_{\rm cl}\otimes H_+\xrightarrow{Q}
  U_{\rm cl}\otimes H_+\xrightarrow{Q}\ \cdots\
     \xrightarrow{Q} U_{\rm cl}\otimes H_+.
\]
Any higher differential would have to change the internal
degree. In total degree $n$ there is just the contribution
of column $m/2$, with both an incoming and an outgoing
$Q$. It follows that
\[
             H^n(\mathcal A)\simeq\ker Q/\operatorname{im}Q .
\]

\stage{Diagonals give the local cones}
Filter now by $l=j+|I|\le l_0$. The internal differential
and contractions are upper triangular for $A'_i\subset C'$.
Their off-diagonal terms replace $T_i$ by $A'_i$ at fixed
$j$ and lower $l$. The column arrows keep $l$ fixed. Thus
we have an increasing filtration whose graded pieces lose
exactly those off-diagonal internal terms.

For $d\le l\le m$ every subset $I$ occurs in column
$j=l-|I|$. The total complex of the $K_i$ uses $T_i[1]$
in the positions of $I$, lowering degree by $|I|$. The
shift $[-l]$ adds $l$, giving $j$ as required. We identify
this shifted complex tensored with $U_{\rm cl}$ with the
graded piece, including the signs.

Write $p_i$ for the unshifted internal degree, $I_{<i}$
and $I_{>i}$ for the indices of $I$ before and after $i$.
From the shifted cones to column $l-|I|$ use
\[
           (-1)^{l|I|+\sum_i p_i\# I_{>i}}\,
                           \prod_{i\in I}^{\nearrow} c_i .
\]
This is invertible since each $c_i$ is an involution.
In the cone and column conventions the sign exponents
for the $i$th internal differential are respectively
\[
     l+\sum_{a<i}p_a-\# I_{<i}+\mathbf 1_{i\in I},
     \qquad l-|I|+\sum_{a<i}p_a .
\]
They differ modulo two by $\# I_{>i}$, the change in our
sign on raising $p_i$ by one. Lowering $p_i$ for contraction
has the same parity. For a cone arrow removing $i$, the
leftmost $c_i$ crosses $\# I_{<i}$ factors and cancels $c_i$
in the ordered product. Deleting $i$ changes the exponent
by $l+\sum_{a<i}p_a$ modulo two. Together these yield
$l+\sum_{a<i}p_a-\# I_{<i}$, the cone arrow sign.

\stage{Complete diagonals}
Replace the cones successively by smooth coefficients.
After the first $i-1$ replacements the two possible errors
in position $i$ are $\mathcal F_2|_{B'}$ and $\omega|_Z$
by the table of Lemma~\ref{lem:strict-wall}. Filter the
remaining cones by their two terms and then by cells.
The $A'$ factor gives the open degree-zero layer, $T$
the middle degree-one layer. The replaced factors give
smooth cells of $\omega$. These are precisely the other
factors allowed by Lemma~\ref{lem:first-shift}. Thus
$\mathcal R$ kills both errors. We can replace the next
cone, and after $d$ replacements the graded piece is a
shift of copies of $\mathcal R(\omega)$, zero by hypothesis.

\stage{Incomplete diagonals}
For $l<d$ we lose the largest subsets $I$, and for $l>m$
the smallest ones. To bound the degrees without identifying
these pieces with cones, filter further by $|I|$. This
removes the remaining column arrows on the graded pieces.
The cells contribute degrees in $[0,3d]$ by
Lemma~\ref{lem:cell-boundary}. Each $T_i$ can add one,
giving a range in $[0,4d]$ before the column shift. After
adding $j$ the bounds are
\[
\begin{array}{c|c|c}
 &\text{range of columns}&\text{bound on total degree}\\ \hline
 l<d & j\le d-1 & \le 5d-1\\
 l>m & j\ge m+1-d & \ge 7d+5 .
\end{array}
\]
With $m=8d+4$ our degree $n=7d+2$ lies strictly in the
gap. The complete diagonals vanish in every degree, and
both ends vanish in degree $n$. The long exact sequences
of the finite filtration give $H^n(\mathcal A)=0$. The
column calculation proves exactness of $Q$.
\end{proof}

\subsection{The coherent class at finite level}
It remains to identify what the smooth cohomology detected
by the array says at a finite level. We also need the
opposite implication when changing coefficient primes.

\begin{lemma}[Detection at finite level]\label{lem:smooth-return}
\resultbookmark{3}{Lemma}{Detection at finite level}
If $\mathcal R^j(\omega)\ne0$ for some $j$, there is a
nonzero canonical coherent generalized system at finite
level with spherical values \eqref{eq:pospoly} and the
prescribed central character at the finite places.
Conversely a finite-level smooth system with the indicated
Iwahori ordering and nonzero translation values contributes
to $\mathcal R^*(\omega)$. In O an ordered pair of unit
roots $\alpha,\beta$ has arithmetic values $\alpha,\alpha\beta$.
\end{lemma}
\begin{proof}
\stage{Pullback of the smooth bundle}
By \cite[Lem.~4.6.6 and (4.10.5)]{BCGP25} and
Lemma~\ref{lem:central-tower} the smooth coefficient is
the canonical extension of the scalar compact weight one
bundle with its finite twist. The smooth sheaf is the union
of the finite-level pullbacks. A finite cover, intersections
and restrictions representing a class or its vanishing all
descend to one common depth by Lemma~\ref{lem:cover-resolution}.
Before the positive sums its cohomology is therefore the
filtered colimit of finite-level coherent cohomology.

The pullbacks are injective. Use \cite[Prop.~1.7 and (1.24)]{Su}
for invariance under subdivision and functoriality of the
canonical extension. With a pulled-back fan the level map
is finite. Pass through a normal level. For the finite
quotient $f$, invariants in $f_*\mathcal O$ recover the
downstairs structure sheaf, also at the boundary by normality.
The projection formula and averaging after inverting $p$
identify the downstairs cohomology with the upstairs
invariants. Later smooth refinements preserve this
identification. It gives the invariants of the union at
any sufficiently small fixed level.

\Needspace{21\baselineskip}
\stage{Reduction to the Iwahori part}
Take compact unipotent invariants and the compact type by
exact averaging. Write $V$ for the result in one degree,
$X$ for a strictly positive sum and $V_I$ for the Iwahori
part. The depth calculation in Lemma~\ref{lem:large-eval}
shows that $X$ preserves $V_I$ and carries every $v\in V$
into $V_I$ after some power $X^r$. Let $W_I$ be the
invertible summand in the Fitting decomposition of the
finite-dimensional $V_I$. We claim
\[
             V=W_I\oplus\bigcup_{h\ge1}\ker X^h .
\]
Choose $s$ large enough to kill the nilpotent summand of
$V_I$. Then $X^{r+s}v\in W_I$. Its unique preimage in
$W_I$ under $X^{r+s}$ differs from $v$ by a vector killed
by this power. Invertibility on $W_I$ makes the sum direct.

For $\lambda\ne0$, $X-\lambda$ acts invertibly on the
union of kernels, with inverse on each vector given by a
finite geometric sum. Its multicone therefore kills that
union. All commuting positive sums and spherical operators
preserve the splitting. On $W_I$ the filtered cones of
powers take simultaneous generalized eigenspaces without
higher terms by Lemma~\ref{lem:cell-boundary}. Apply this
in every cohomology degree of the bounded smooth complex.
Every surviving system occurs at finite level. Conversely
each Iwahori primary part with these nonzero values belongs
to $W_I$ and survives. Lemma~\ref{lem:central-tower} keeps
the individual good-place actions and the centre.

For O the smooth sums before algebraic and normalization
factors are $\alpha$ and $\alpha\beta/q$. In
\eqref{eq:arithmetic-pair} these give $\alpha$ and
$\alpha\beta$.
\end{proof}

\Needspace{7\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:window-exit}]
\pdfbookmark[3]{Proof of the classicality criterion}{proofwindowexit}
\phantomsection\label{proof:criterion}
For the nonzero projected summand of the theorem,
Theorem~\ref{thm:finite-summand} and
Lemma~\ref{lem:sen-transport} identify the individual
horizontal operators on the positive Sen part with the
arithmetic operators of \S\ref{sec:sen}. Hence
$H(Q)\ne0$ by Proposition~\ref{prop:sen-defect}.
Proposition~\ref{prop:wall-detection} forces
$\mathcal R^j(\omega)\ne0$ in some degree.
Lemma~\ref{lem:smooth-return} supplies the coherent system
at the prescribed tame level with all the required
good-place values.
\end{proof}

We have passed from a nonzero eigenspace in the window to
a coherent class. We turn to the construction of that
eigenspace, first for $B$ at $2$, then for $A_L$ at $3$.

\partmark{IV}{Construction of the nonzero eigenspace}
\pdfbookmark[1]{Order of construction}{constructionorder}
\phantomsection\label{map:construction}
\begin{center}
{\large\scshape Order of construction}
\end{center}
We will join two integral points to the same arc in the
special fibre. On the left we start with an automorphic
point. On the right we start from the deformation problem
over $L$. When $\xi=\chi$, the point of the surface has a
self-twist. We first move it by Lemma~\ref{lem:replacement},
using only the primes already chosen at this stage.

\begin{center}
\begin{tikzpicture}
 \node[smallbox,text width=5.55cm] (l1) at (-3.45,0)
  {Proposition~\ref{prop:two-to-three}\\
   Change the coefficient prime for $B$};
 \node[smallbox,text width=5.55cm] (r1) at (3.45,0)
  {\S\ref{sec:marks} and the early choices in \S\ref{subsec:finite-lifting}\\
   Marked problem over $L$};
 \node[box,text width=5.55cm] (l2) at (-3.45,-1.85)
  {Proposition~\ref{prop:unitary-source}\\
   Automorphic axis $x'$};
 \node[box,text width=5.55cm] (r2) at (3.45,-1.85)
  {Target axis $x$ if $\xi\ne\chi$\\
   Lemma~\ref{lem:replacement} gives $y_0$ if $\xi=\chi$};
 \node[focus,text width=8.5cm] (a) at (0,-3.95)
  {Proposition~\ref{prop:arc}\\
   Common arc and a component for each old condition};
 \node[box,text width=8.5cm] (b) at (0,-5.95)
  {\S\ref{sec:labels} and Proposition~\ref{prop:matched}\\
   Definite support on the selected components};
 \node[smallbox,text width=4.85cm] (op) at (-3.3,-8.05)
  {O and P\\Retain the prescribed blocks};
 \node[smallbox,text width=5.3cm] (ss) at (3.3,-8.05)
   {S only, Proposition~\ref{prop:saturation}\\
   Recover the first character};
 \node[focus,text width=9cm] (endpt) at (0,-10.15)
  {Theorem~\ref{thm:original-window}\\
   Pull back to $L$, remove the marks and specialize};
 \draw[arr] (l1) -- (l2);
 \draw[arr] (r1) -- (r2);
 \draw[arr] (l2.south) -- ([xshift=-3.45cm]a.north);
 \draw[arr] (r2.south) -- node[lbl,right]{restrict and twist} ([xshift=3.45cm]a.north);
 \draw[arr] (a) -- (b);
 \draw[arr] ([xshift=-3.3cm]b.south) -- (op.north);
 \draw[arr] ([xshift=3.3cm]b.south) -- (ss.north);
 \draw[arr] (op.south) -- ([xshift=-3.3cm]endpt.north);
 \draw[arr] (ss.south) -- ([xshift=3.3cm]endpt.north);
\end{tikzpicture}
\end{center}

\stage{Before choosing the arc}
Fix the old local germs and early marks. In S take the
normalization of \eqref{eq:ordered-middle} over $L_v$
(p.~\pageref{eq:ordered-middle}). Here we need only its
dimension and the equations for the first character and
unordered middle pair. The lower bound
\eqref{eq:original-lower} and the dimension of the
self-twist locus give $y_0$ when required.

\stage{The ground fields}
These choices use $T_0$ and $K_{\rm CM,0}=T_0J_0$.
Each finite lifting step uses two cubic extensions
(p.~\pageref{map:cubic}). They preserve the images of
both axes and give the final fields $T$, $K_{\rm CM}=TJ_0$.

\stage{After the comparison}
The two changes of type (p.~\pageref{map:support-primes})
put the image of the original component in the upper
support. In S we must also change the local flag
(p.~\pageref{map:two-crossings}) and obtain an algebraic
vector at the original level (p.~\pageref{map:augmentations}).
\clearpage

\section{Changing the coefficient prime for the auxiliary surface}\label{sec:switch}
\running{Changing the coefficient prime}
The marking of $B[3]$ in Proposition~\ref{prop:independent-aux}
connects the auxiliary Jacobian $B/H$ to $A$. We want a
regular ordinary three-adic representation with this
residual system. Our ordinary lifting theorem applies
to $B[2]$. To go from one to the other we will use a
coherent Hecke system at finite level, defined over a
number field.

The upper row of the diagram uses two-adic coefficients,
the lower row three-adic coefficients. In both windows
we keep the order of the unit roots.
\[
\begin{array}{rcl}
\text{regular systems at }2
  &\longrightarrow& \text{ordinary window at }2\\
  &&\downarrow\ {\scriptstyle\text{Theorem }\ref{thm:window-exit}}\\
\text{smooth system at }3
  &\longleftarrow& \text{algebraic coherent system}\\
\downarrow\ {\scriptstyle\text{cells}}&&\\
\text{ordinary window at }3
  &\longrightarrow& \text{regular systems at }3 .
\end{array}
\]
At $2$ we can now apply Theorem~\ref{thm:window-exit}.
At $3$ the arrow we need goes from the smooth class to
the window. We will prove this implication by inspecting
the cells individually.

\subsection{Descent and the choice of level}
We first give the descent argument at regular weights.
It will let us use one level away from the coefficient
prime along a sequence of weights, both here and for
$A_L$ in \S\ref{sec:original}.

\begin{lemma}[Regular descent at bounded level]\label{lem:regular-descent}
\resultbookmark{3}{Lemma}{Regular descent at bounded level}
Let $K$ be totally real, $D/K$ solvable Galois and CM. Let $r$ be
a continuous symplectic representation of $G_K$ of multiplier
$\varepsilon^{-1}$, unramified outside finitely many places,
de Rham at $p$ with labelled numbers
$-a_i,-b_i,1+b_i,1+a_i$, $a_i>b_i\ge0$.
If $r|_{G_D}$ is absolutely irreducible and
$r|_{G_D}\varepsilon^{-1}$ is attached to a regular algebraic
conjugate self-dual cuspidal representation, then $r$ occurs in
a general-type cuspidal packet with centre $|\cdot|^2$.
For a family with fixed ramification set and fixed semisimple
reduction a single level away from $p$ suffices.
\end{lemma}
\begin{proof}

\stage{The multiplier through descent}
In \cite[\S2.1]{BLGGT} the multiplier of a polarized
automorphic pair $(\Pi,\chi_0)$ in dimension four is
$r_{p,\iota}(\chi_0)\varepsilon^{-3}$. For the conjugate
self-dual representation over $D$ we have $\chi_0=1$ on
$D^+$, admissible at infinity as four is even. This gives
$r|_{G_D}\varepsilon^{-1}$ with multiplier $\varepsilon^{-3}$
on $G_{D^+}$. Twist back by $\varepsilon|_{G_D}$.
Composed with transfer from $G_{D^+}^{\rm ab}$ this character
is $\varepsilon^2$ since it extends over the quadratic
extension. Thus \cite[Lem.~2.2.1]{BLGGT} gives automorphy of
\[
       (r|_{G_D},\,\varepsilon^{-3}\varepsilon^2)
                   =(r|_{G_D},\,\varepsilon^{-1}|_{G_{D^+}}).
\]
The alternating form over $K$ has multiplier $-1$ on every
complex conjugation, making $(r,\varepsilon^{-1})$ totally
odd. Solvability of $D/K$ and irreducibility on $G_D$ let
us descend this pair by \cite[Lem.~2.2.2]{BLGGT}. Solving
$r_{p,\iota}(\chi_0)\varepsilon^{-3}=\varepsilon^{-1}$ gives
$\chi_0=|\cdot|^2$ by geometric reciprocity.

\stage{The real parameter}
For the sign we give the argument over $K$, since
\cite[Prop.~7.5.3]{BCGP25} is stated over $\mathbf Q$.
Write $\Pi$ for the regular cuspidal descent. Then
$\Pi^u=\Pi|\det|^{-1}$ is unitary and self-dual. By
\cite[Thm.~5.16]{AS} in the form of
\cite[Thm.~2.3 and the paragraph following it]{Pat}, for
$(\Pi^u,1)$ either the exterior-square or the symmetric-square
function has a pole at one. In the symmetric case transfer
from an even general spin group with multiplier one gives
a nondegenerate invariant symmetric form on each real
parameter by compatibility at infinity.

The regular algebraic correspondence gives infinitesimal
exponents $\pm(a_i+1/2),\pm(b_i+1/2)$ after centring
the labelled numbers at $1/2$. As in Lemma~\ref{lem:coherent},
the strict bound of \cite[Thm.~1]{BB} excludes a
one-dimensional summand. The mean exponent of each induced
summand is in $\frac12\mathbf Z$, so the same bound forces
it to be zero. The two induced summands have circle exponents
$2a_i+1,2b_i+1$. Oddness gives determinant one and a unique
invariant pairing up to scalar, alternating in each case.
Distinctness excludes a cross pairing. This rules out the
symmetric form.

The transfer is therefore symplectic. Apply
\cite[Thm.~2.9.3]{BCGP21} with cohomological discrete
series at infinity of weights
\[
              k_i=a_i+b_i+2,\qquad l_i=a_i-b_i+2 .
\]
These satisfy $k_i\equiv l_i\bmod 2$ and $l_i>2$.
The good polynomials and semisimplicity identify the
representation of \cite[Thm.~2.7.1]{BCGP21} with $r$.
Absolute irreducibility follows from the restriction
hypothesis. Parts (2) and (4) of that theorem thus give
full Frobenius-semisimplified parameters and purity at all
finite places.

\stage{Bounding the paramodular level}
Fix a bad place of residue characteristic $l\ne p$.
On the kernel of the semisimplified reduction an integral
lift has pro-$p$ image. In a basis adapted to a residual
composition series the reduction on this kernel is
unipotent and the congruence kernel is pro-$p$. Wild
inertia in the kernel also has pro-$l$ image and hence
acts trivially. Thus wild inertia factors through the
fixed finite image in the residual semisimplification.
For each positive ramification group averaging has
prime-to-$p$ denominator, so its projector has the same
rank after reduction. The Swan conductor is fixed. For the
Weil--Deligne parameter $(\rho,N)$ the conductor exponent is
\[
 \operatorname{Swan}_v+\dim V-\dim(\ker N)^{I_v}
                         \le \operatorname{Swan}_v+4,
\]
which leaves room for varying tame unipotent inertia.

For the local step underlying \cite[Prop.~7.5.1]{BCGP25}
over $K_v$, unitarize. Purity gives a tempered parameter
with trivial multiplier. The packet contains a generic
member by \cite[Main Thm.~(vii)]{GT}. It has trivial centre
and by \cite[Thms.~2.3.3, 2.3.5]{JLRS} admits paramodular
vectors. Its minimal level exponent equals the exponent in
the epsilon factor of the parameter for an additive character
of conductor $\mathcal O_{K_v}$. The unramified twists
here leave that exponent unchanged. Make these local
choices simultaneously by \cite[Thm.~2.9.3]{BCGP21}.
Intersect the finitely many possible compact subgroups at
each allowed bad place and keep spherical level elsewhere.
\end{proof}

\subsection{An ordinary lift with the prescribed reduction}
\begin{proposition}[An ordinary source at three]\label{prop:two-to-three}
\resultbookmark{3}{Proposition}{An ordinary source at three}
There is a regular algebraic general-type cusp form over $H$
whose three-adic representation has semisimple reduction
$V_3(B)^{\rm res,ss}$ and is ordinary at the unique three-adic
place, crystalline with arbitrarily large consecutive labelled
gaps. Its connected derived group on the four-dimensional space
is $\mathrm{Sp}_4$.
\end{proposition}
\begin{proof}

We first construct a family through $V_2(B)$, then use the
coherent class at its centre to start a different family
at three. The two families are related only through this
class and the good polynomials.

\proofpart{switch-residual}{I. The ordinary deformation problem}
Write $r=V_2(B)$ and $d=[H:\mathbf Q]$. The image modulo
two is $S_5(b)$ and each real involution gives a nonidentity
element of $A_5(b)$. By \cite[Lem.~8.3.1]{BCGP25}, after
a solvable totally real extension followed by a CM quadratic
extension we obtain an ordinary regular algebraic conjugate
self-dual cuspidal representation with this reduction.
Both fields give residual image $A_5(b)$. To get from this
residual assertion to the point $r$ we will use the ordinary
deformation ring.

\stage{A solvable CM extension}
Take the normal closure over $H$. The conjugates of the
real field have solvable compositum. Above it the CM conjugates
contribute quadratic extensions. Complex conjugation is
central on their compositum and induces the nontrivial
involution on each CM field, so the compositum is CM.
We may enlarge by solvable totally real Galois extensions
of $H$ to obtain a CM Galois extension $D/H$ satisfying
the following conditions.
\begin{itemize}
\item $D/D^+$ is unramified at all finite places and split at
the places above $2$ and the ramification of $r$ and of the
automorphic source.
\item At every place above $2$ the residual representation and
the finite Weil inertia of the source become trivial. The local
field contains $\sqrt{-1}$ and has degree greater than seven
over $\mathbf Q_2$.
\end{itemize}
To absorb the prescribed finite local normal extensions,
use solvability of the local Galois groups. Realize cyclic
steps of prime degree by Grunwald with the real places
split, taking normal closures over $H$. At other places
base change preserves unramifiedness of the quadratic
extension.

Since $A_5$ has no nontrivial solvable quotient, its image
survives these solvable Galois enlargements. The residual
irreducibility needed for cuspidality under cyclic base
change persists. Strong multiplicity one preserves conjugate
self-duality.

\stage{Ordinarity under enlargement}
Let $v$ be dyadic in the first CM field and $w$ above it
in $D$. By \cite[Lem.~2.3]{ThorneR} the representation
of weight $\lambda$ at $v$ is a subquotient of normalized
induction of smooth characters $\chi_i$ ordered by
\[
  v_2(\chi_i(\varpi_v))
    =\frac{1}{e_v}\sum_{\tau\mid v}
          \bigl(\lambda_{\tau,5-i}-\tfrac32+i-1\bigr),
            \qquad 1\le i\le4 ,
\]
with $e_v$ the absolute ramification index. Solvable base
change restricts the semisimple Weil parameter by
\cite[Thm.~2.2, Lem.~2.7]{ThorneR}, and the Galois
normalization twist restricts by norm. Thus at $w$ the
multiset is given by $\chi_i\circ N_{w/v}$. The left
side multiplies by the relative residue degree $f_{w/v}$
since $\chi_i$ has finite image on units. On the right
each $\tau$ repeats $e_{w/v}f_{w/v}$ times with the
same weight and $e_v$ becomes $e_{w/v}e_v$. This gives
the same formula and strict ordering at $w$. The converse
in Lemma~2.3 proves ordinarity. The subquotient criterion
allows nonzero monodromy, since it does not require a
Steinberg segment to split.

For \cite[Thm.~5.7.14]{BCGP25} the field choices give
(1), (2), (7) and rank four gives (3). Proposition~8.2.5
there gives (4)--(6), with an element of order five as
regular element. Include the specified split places and
take the depths of Definition~5.7.13 there. For the field
$D$ we conclude that the ordinary deformation ring is finite
over its ordered inertia weight ring and that the kernel
of its map to the ordinary Hecke algebra is nilpotent.

\stage{The map to the ring over the original field}
Over $H$ fix multiplier $\varepsilon^{-1}$ and allow
ramification only above $2$ and at bad places of $B$.
At $2$ take a stable full symplectic flag, with characters
in the order fixed by the two unit roots,
\[
       \psi_1,\quad\psi_2,\quad\varepsilon^{-1}\psi_2^{-1},
                         \quad\varepsilon^{-1}\psi_1^{-1}.
\]
Retain $\psi_1,\psi_2$ as data, trivial on unit torsion.
Take the scheme-theoretic image of the projective map
forgetting only the flag. In particular the image records
the ordered characters.

In the completed ring $R$ at the residual data take a
slice for strict conjugation. The centralizer is scalar,
so the $\mathrm{PGSp}_4$ orbit has injective differential.
Fix at their original values ten entries of group matrices
on which this differential is invertible. The formal
inverse theorem applies to these coordinates also at $2$.

For the representation $\rho_R$ on this slice put
$\psi=(\rho_R\otimes\varepsilon^{-1})|_{G_{D^+}}$.
The twist enters the pairing twice, so the multiplier
is $\mu'=\varepsilon^{-3}$. With $J$ the alternating
matrix and $\jmath$ the nonidentity component generator
of $\mathcal G_4$, use the polarized lift of
\cite[Lem.~5.1.5 and Cor.~5.1.6]{BCGP25} given by
\[
 g\longmapsto(\psi(g),\mu'(g))\,
 \begin{cases}
  1 & g\in G_D,\\
  (J^{-1},-1)\jmath & g\in G_{D^+}\setminus G_D .
 \end{cases}
\]
The last factor squares to one and centralizes
$(B,\nu(B))$ for every symplectic similitude $B$, by
$B^tJB=\nu(B)J$ and $J^t=-J$. Thus the lift is multiplicative
over the integral ring. A symplectic basis change by $B$
acts by conjugation by $(B,\nu(B))$. The reduction is the
polarized extension just used, including at complex
conjugation.

At the chosen places above two the flag restricts to a
full flag with ordered unit characters pulled back by
local norm and twisted together. Under our local hypotheses
the upstairs flag scheme is flat and its scheme-theoretic
image is the ordinary condition
\cite[Prop.~5.6.7, Rem.~5.6.8]{BCGP25}. Its ordinary
equations vanish on our flag scheme. They involve only
the matrices and ordered unit data, hence vanish on its
scheme-theoretic image. Away from two all possible ramification
lies over the prescribed split set. This defines the map
from the ordinary deformation ring over $D$ to $R$.
Norms and twists factor the weight map through
\[
       \Lambda=\mathcal O[[(\mathcal O_{H_2}^\times/
                                    \mathrm{tors})^2]] .
\]

\stage{Finiteness downstairs}
By complete Nakayama it suffices to prove that the closed
weight fibre of $R$ has dimension zero. Work in any domain
quotient of this fibre. Finiteness upstairs makes the
restriction to $G_D$ residual up to strict conjugacy.
Undo the fixed twist and choose a basis realizing this.

For $g\in G_H$, normality shows that its matrix and the
residual lift give the same conjugation on $G_D$. Their
ratio $c_g$ is scalar by absolute irreducibility. Uniqueness
of the alternating pairing up to scalar makes the change
of basis a similitude. Equality of multipliers gives
$c_g^2=1$. In a characteristic-two domain $(c_g-1)^2=0$
forces $c_g=1$. The slice removes the remaining conjugation
modulo scalars. Each local $\psi_i(g)$ is a root of a fixed
characteristic polynomial, so the character parameters
are constant as well. This proves finiteness over $\Lambda$
without requiring the closed fibre to be reduced.

\proofpart{switch-dyadic}{II. The family through the dyadic point}
Complete at the characteristic-zero point $r$. After
adjustment by cyclotomic inertia a Frobenius lift has four
distinct values. The unit roots were already distinct by
Proposition~\ref{prop:independent-aux}. Its Hensel projectors
recover the only possible ordered flag, also over an
infinitesimal deformation. We can thus keep the flag to
compute the dimension of the image at $r$.

Local duality gives $H^2=0$ for the adjoint Lie module
and for its flag-preserving submodule. A quotient
$\varepsilon$ in the graded lists would require a product
of two unit roots to equal one, possibly with repetition.
Purity excludes this. The local Euler formula with
$[H_2:\mathbf Q_2]=d$ gives
\[
\begin{array}{l|l}
 \text{framed condition at }2&\text{smooth dimension}\\ \hline
 \text{unrestricted, fixed multiplier}& 10+10d\\
 \text{ordinary, fixed multiplier}&
       \underbrace{4}_{\text{flag}}+
       \underbrace{6+6d}_{\text{in a fixed flag}}
\end{array}
\]
The ordinary condition costs $4d$ equations.

Let $h^j$ be the global cohomology dimensions of the
symplectic adjoint with the specified ramification set.
Continuous cocycle obstruction theory gives $h^1$ generators
and at most $h^2$ relations on the unrestricted fixed-multiplier
slice. Each real centralizer has dimension four, giving
$h^1-h^2=6d$ by global Euler. These computations apply
to the characteristic-zero completion. On a finite nilpotent
thickening compactness bounds the deviations of all the
matrices in an integral lattice. Adjoin its products up to
the nilpotence index to obtain a finite order for the
calculation.

Combining the presentation bound and finiteness gives
\[
  2d = 6d-4d\ \le\ \dim\widehat R_r\
       \le\ \dim\widehat\Lambda_{\mathrm{wt}(r)}=2d.
\]
Equality on the left makes the ring a complete intersection.
It is therefore Cohen--Macaulay and finite free over the
regular completed weight ring. Lift the central fibre
idempotent by Hensel to a small closed disc, shrinking for
freeness. The factor containing $r$ has positive rank.

\stage{Regular points of the dyadic family}
At each embedding take
\[
           a_i=2z,\qquad b_i=z,\qquad z=N2^j
\]
for a fixed sufficiently divisible $N$, prescribing the
inertia powers by geometric reciprocity. These weights
approach the weight of $r$ two-adically with archimedean
gaps tending to infinity. Positive rank gives points
$r_j$ in our factor at all sufficiently late weights.
For any coordinate, the polynomial of multiplication on
this finite algebra specializes at the centre to a power
of a single linear factor. Every choice of a root tends
to the central value. The degree bound and finite topological
generation give uniform convergence on the Galois group.

The graded characters are crystalline, and the successive
extension coefficients have Hodge--Tate numbers at most
$-2$. Local Euler and the crystalline dimension formula
give $H^1_f=H^1$ for these coefficients. Induction up
the flag proves crystallinity of $r_j$.

For automorphy consider $r_j\varepsilon^{-1}$ over $D$.
Its successive numbers at each dyadic embedding are
\[
             (h_1,h_2,h_3,h_4)=(1-2z,1-z,2+z,2+2z).
\]
On units the $i$th exponent is $-h_i$. In the convention
of \cite[Def.~5.6.9]{BCGP25}, solving
$-h_i=1-i-\lambda_{5-i}$ gives
$\lambda=(2z-1,z,-z,1-2z)$. The equality holds also on
torsion since $N$ is divisible by the torsion exponent
downstairs and restriction uses the norm. This is the
algebraic specialization of the ordinary weight ring
including the shift $1-i$. A field point kills the nilpotent
kernel of part~I. The reduced isomorphism and
\cite[(5.7.4)]{BCGP25} give an automorphic representation,
cuspidal by residual absolute irreducibility.

Apply Lemma~\ref{lem:regular-descent} with one level
over $H$ for all $j$, full at $3$. The dyadic slopes
are separated. By reciprocity the values in
\eqref{eq:arithmetic-pair} specialize at $r_j$ as
\[
  \big(\psi_1(\varpi),(\psi_1\psi_2)(\varpi)\big)
                 \longrightarrow(\alpha,\alpha\beta).
\]
The prescribed Iwahori vectors occur in the principal
series by \cite[\S2.4]{BCGP21}. The retraction in
\S\ref{subsec:cuspidal-injection} keeps the cuspidal classes
in full cohomology. Lemma~\ref{lem:large-eval} puts the
systems into the fixed complex of \S\ref{sec:window}.
Independence of the conjugates gives
Corollary~\ref{cor:early-nonzero}, and
Proposition~\ref{prop:fixed-ends} gives a nonzero free
ordinary term at the limit.

\proofpart{switch-class}{III. The coherent system and its order at three}
At separated test weights Lemma~\ref{lem:large-eval}
computes the window in full algebraic cohomology. The
spherical tests and Lemma~\ref{lem:regular-packet} leave
regular systems. Their joint derived groups remain the full
product by Lemmas~\ref{lem:uniform-words} and
\ref{lem:early-extreme}. This is the independent case of
Lemma~\ref{lem:independent-tensor} with simple first root.
Thus in applying Theorem~\ref{thm:window-exit} here we use
no construction for $A_L$. Lemma~\ref{lem:sen-transport}
and Proposition~\ref{prop:sen-defect} give nonzero Clifford
homology. Proposition~\ref{prop:wall-detection} and
Lemma~\ref{lem:smooth-return} give the smooth system and
a coherent class at $k=1$.

\stage{From spherical to Iwahori eigenvalues}
The tame level was full at $3$, so this class comes with
the individual spherical operators there. Its primary
summand is defined over algebraic coefficients by the
finite-dimensional descent of Lemma~\ref{lem:coherent}.
Extend those coefficients to $\mathbf C_3$. Nonvanishing
and the good polynomials persist.

Choose an order $\alpha,\beta$ of the three-adic unit roots.
Generate a smooth cyclic module at this place from a
simultaneous spherical eigenvector and take an irreducible
quotient. The generator survives, so the quotient is
spherical with the prescribed parameter. The unit roots
are distinct by Proposition~\ref{prop:independent-aux},
and $q/\beta,q/\alpha$ are distinct of slope one.
Purity excludes every ratio $q^{\pm1}$. By
\cite[Prop.~2.4.6(1), Def.~2.4.11]{BCGP21} the unramified
principal series is irreducible and general, hence is this
quotient. For the chosen order \cite[Prop.~2.4.12]{BCGP21}
gives an Iwahori eigenline with unnormalized values
\[
             q^{-2},\qquad \alpha,\qquad q^{-1}\alpha\beta .
\]
Exact compact averaging keeps the map on Iwahori invariants
surjective. In the finite-dimensional Iwahori space primary
decomposition lifts nonvanishing of this joint primary
part from the quotient. The converse in
Lemma~\ref{lem:smooth-return} gives nonzero smooth
cohomology for $\omega$ at $3$ with values
$\alpha,\alpha\beta$.

\stage{The reverse implication at three}
Suppose the ordinary Borel window at $(0,0)$ were zero.
First remove all corrections involving a first shift by
Lemma~\ref{lem:first-shift}. In O every remaining second
shift has negative second valuation. The induction on lower
sets of Proposition~\ref{prop:fixed-ends} eliminates these
and their leading Levi heads. For unshifted surviving
cells the geometric and local degrees add to
\[
          \sum_i\ell_i+\sum_i(3-\ell_i)=3d .
\]
All terms lie in one total degree, so no differential can
cancel two of them. Vanishing of the window would force
the leading Levi simples to vanish individually.

In order of lengths $0,1,2,3$ the four smooth entries for
$\omega$ in Lemma~\ref{lem:first-shift} have indices
\[
             (-1,0),\quad (0,-1),\quad (0,0),\quad (0,0).
\]
The first two have been excluded and the other two use
only the leading simples just shown to vanish. Taking the
product over embeddings contradicts the nonzero smooth
cohomology at three.

\stage{Regular three-adic lifts}
The nonzero ordinary window is free near the centre by
Proposition~\ref{prop:fixed-ends}. Specialize at integral
weights tending to zero three-adically with all gaps tending
to infinity. The fibres are nonzero by freeness, and
fixed-level comparison gives regular systems. As in the
dyadic calculation the four-dimensional representations
tend uniformly to $V_3(B)$ and have full connected derived
group. For late points their semisimplified reductions
therefore agree with that of $V_3(B)$.

The ordinary prefix sums give equality in weak admissibility
at each of the three breaks. These subobjects give an
actual flag. A monodromy arrow would need two slopes
differing by one, impossible for these separated slopes.
Thus the lifts are ordinary crystalline with the asserted gaps.
\end{proof}

\section{The automorphic point on a definite unitary group}\label{sec:definite}
\running{The definite unitary group}
Proposition~\ref{prop:two-to-three} gives the residual
system we want and a full ordinary flag at $3$. To meet
the local conditions for $A_L$ we want ordinarity only
at specified breaks. In S, for example, we will need
two blocks of size two with equal slopes within each block.

We pass to a common CM field and realize forms on a
definite unitary group as functions on finite sets at
each level. This will allow us to change the Levi
representation integrally while keeping a test for
irreducibility. We retain the projected module for the
specified blocks and also the whole compact tower. The
latter will let us reorder the supersingular fibre in
\S\ref{sec:saturation}.

\subsection{The common field and the weights}
Write $K_{\rm CM}=TJ_0$, where $T$ is totally real containing
$MH^*$ and $J_0$ is imaginary quadratic. Put
$s=[T:\mathbf Q]$. We require $K_{\rm CM}/L$ solvable
Galois, $K_{\rm CM}/T$ unramified at finite places and
split above three and the other old places. Its sign
$\delta$ must be independent of the joint image of
$r_*,\xi,\varepsilon$.

\stage{An independent quadratic character}
Take distinct new rational primes $l,l'$ congruent to
$-1$ modulo $8$ and each prescribed odd rational prime.
Adjoin $\sqrt{ll'}$ to the real field first, then take
$J_0=\mathbf Q(\sqrt{-l})$. At a prescribed odd prime $-l$
is a square by the congruence, and $-l\equiv1\bmod8$ gives
the same at two. At $l,l'$ passing from the real quadratic
field to the compositum adds at most an unramified step.

Let $D_0$ be the avoidance field of \S\ref{sec:realization}
for the joint image. By Lemma~\ref{lem:realization} and
Proposition~\ref{prop:independent-aux} we have
$M\cap D_0=\mathbf Q$ and $H^*\cap MD_0=\mathbf Q$.
Normality of all three fields leaves the full image on $D_0$
over $MH^*$. Choose $l,l'$ unramified in $MH^*D_0$.
An inertia element at $l$ changes the sign of $\sqrt{ll'}$
and fixes $MH^*D_0$, so the real quadratic enlargement
preserves the image. Now multiply one inertia element
at each prime changing its own square root. The product
fixes $\sqrt{ll'}$ and $MH^*D_0$ but acts nontrivially on
$J_0$. Over $MH^*(\sqrt{ll'})$ this adds an independent
factor to the finite image, hence to the full compact
image by the same Frattini test. Include the sign in
the image preserved in all subsequent steps.

\stage{Local conditions on the field}
Starting from $MH^*(\sqrt{ll'})$ make further real
enlargements by cyclic steps and normal closure over
$\mathbf Q$ as in \S\ref{sec:realization}. Both $M,H^*$
are solvable Galois. The final additional real field of
\S\ref{subsec:finite-lifting} is cyclic over $\mathbf Q$.
Thus $TJ_0$ is solvable Galois over $\mathbf Q$ and over
both $L,H$. This gives the hypothesis of
Lemma~\ref{lem:regular-descent} even for nonnormal $L$.
In each completion $K$ above three include $\mu_3$, the
local residual kernel fields and the three-torsion field
of $E_0:y^2=x^3-x$. Make the absolute ramification index
and residue degree divisible by four. The same $E_0$ will
occur at the crossing of \S\ref{sec:saturation}.

\stage{The list of Hodge--Tate numbers}
Use the definite group of
\cite[(4.1), Thms.~4.2,4.4, Cor.~4.3]{ThorneU}.
Regular algebraic conjugate self-dual cuspidal representations
ramified only at split places descend. Conversely each
system of algebraic modular forms gives a semisimple
representation of $G_{K_{\rm CM}}$, de Rham above three,
with the full Frobenius-semisimple Weil--Deligne parameter
at split places including three. For the coefficient
module dual to the infinite component let $\lambda$ be
its highest weight. In the convention of
\cite[\S4, p.~27]{NT} the predicted numbers are
\[
       h_{\tau,i}=i-1+\lambda_{\tau,5-i},\qquad 1\le i\le4 .
\]
We will use the list for numerical comparisons first and
identify it with the actual Hodge--Tate numbers once we
can exclude discrete strings of length greater than one.

Such a string repeats a cuspidal representation with adjacent
norm twists in the unramified parameter. It is excluded
by the absence of norm ratios at one split unramified
place or by absolute irreducibility of the attached Galois
representation, by the description after
\cite[Cor.~4.3]{ThorneU}.

When all discrete constituents are cuspidal, twist a piece
of degree $b$ by $\zeta^{b-4}$, with $\zeta$ pulled back
by norm from a unitary character of $J_0$ of infinity type
$z/|z|$ restricting to the quadratic character on rational
ideles. Extend from the closed subgroup generated by
$\mathbf A_{\mathbf Q}^{\times}$ and the complex infinity
factor modulo principal ideles. The prescriptions agree
on the intersection, including $-1$. The twisted piece
is regular algebraic and conjugate self-dual. Apply
\cite[Thm.~2.1.1]{BLGGT} and twist back by the three-adic
character of $|\cdot|^{(b-4)/2}\zeta^{4-b}$. The split
polynomials identify the direct sum by Chebotarev.

For an infinitesimal exponent $c$ of this piece write $u$
for the exponent of $\zeta^{b-4}$ at the chosen embedding.
The correspondence gives $(b-1)/2-(c+u)$. Twisting back
subtracts $(b-4)/2-u$, leaving $3/2-c$. By
\cite[Thm.~4.2(3)]{ThorneU} the $c$ over all pieces come
from the dual coefficient representation. The four numbers
$3/2-c$ give exactly the displayed list for either extension
of the embedding to $J_0$. Absolute irreducibility now
forces a single cuspidal piece. Use its symmetric polarization
of multiplier $\varepsilon^{-3}$ from \cite[Thm.~1.2]{BC}.

\subsection{Integral control at the block breaks}
Choose an upper parabolic $MN$ according to the target.
Only the unit characters in the last column will vary.
\[
\begin{array}{c|c|l}
 &\text{block sizes}&\text{unit data}\\ \hline
\mathrm O&1+1+1+1&\text{all four characters}\\
\mathrm P&1+2+1&\text{the two outer characters}\\
\mathrm S&2+2&\text{the two block determinants}
\end{array}
\]
We first show that the ordinary part at these breaks is
controlled by the lowest Levi quotient of the coefficient
lattice. We then vary the characters in that quotient.

\stage{Stabilizers and residual summands}
Work with functions on definite double cosets with integral
algebraic coefficients. A temporary deep split principal
level makes the stabilizers trivial. Later we use a split
Iwahori at a good place $w_0$ of norm $-1\bmod3$.
The finite Borel there has order prime to three since both
$q$ and $q-1$ are units modulo three. The congruence kernel
is pro-residue-characteristic. Stabilizer orders are thus
still prime to three.

Use all four characteristic coefficients at split good
places to select the residual summand in characteristic
three. These operators are integral and commute, so
completeness gives compatible simultaneous local factors
on the finite free lattices.

\stage{The normalized sums}
For $c\ge\max(1,b)$ put $J(b,c)=N_0M(b)\bar N_c$.
Here $M(b)$ is principal level $b$ or the kernel of the
chosen quotient of block units modulo $\varpi^b$. Write
\[
   t_j=\operatorname{diag}(\varpi I_j,I_{4-j}),\qquad
   U_j=(w_{\rm long}\lambda)(t_j)^{-1}[Jt_jJ].
\]
At each break the representatives are $nt_j$ with
$n\in N_0/t_jN_0t_j^{-1}$, independent of $b,c$. Products
concatenate the representatives. The product over the
breaks is strictly contracting. The opposite factor in the
Iwahori decomposition returns depth $c+1$ to $c$. Thus
the unit part selected by factorial powers is independent
of opposite depth.

At block-unit levels with weights constant within each
block we also select the nonunit part at interior indices.
There we have representatives $mnt_j$, where $m$ runs
over the $q+1$ projective-line representatives in the
unique $\mathrm{SL}_2$ block cut by $j$. They normalize
the radical groups for the other translations. Representatives
in distinct blocks commute, giving commuting sums. The
lowest block character is trivial on these $\mathrm{SL}_2$
factors. In P take central block weight zero.

For a level element $k$ our convention is
$f(gk)=k_3^{-1}f(g)$ in the coefficient representation.
The action $f(g)\mapsto a_3 f(ga)$ of a representative
$a$ is unchanged on replacing $a$ by $ak$. Each lattice
weight differs from $w_{\rm long}\lambda$ by a nonnegative
integral sum of positive roots. For a positive diagonal
$t$ its coefficient action divided by
$(w_{\rm long}\lambda)(t)$ is therefore integral in the
weight decomposition. For the product over breaks the
only weights of normalized valuation zero use roots in
the Levi. They form the lowest Levi quotient. On each
single break translation this whole quotient has one weight.

\stage{Projection at finite precision}
Fix $\pi^h$ in the coefficient ring and take the opposite
depth large. Projection of the algebraic lattice to the
lowest Levi quotient induces an isomorphism on ordinary
functions modulo $\pi^h$. To check equivariance, the upper
radical acts trivially on the quotient, the Levi preserves
the projection, and a deep opposite radical acts trivially
on the whole lattice to this precision. Each $nt_j$ at a
break now acts on the coefficient quotient by the identity
after normalization. At an interior cut with block-constant
weights the extra $\mathrm{SL}_2$ representatives also
fix the lowest line. Thus the projection commutes with
the projectors at this level.

For surjectivity lift the value on each orbit, average over
the stabilizer of unit order, and apply the ordinary projector.
For injectivity, the weights remaining in the kernel have
strictly positive relative valuation for the product over
breaks. The accompanying upper unipotents preserve the kernel
integrally. The product maps the kernel into $\pi$ times
itself, so its $h$th power kills it modulo $\pi^h$. This
product is invertible on the ordinary part. The proof also
allows a compatible type.

At deep principal Levi level the compact action on the
lowest quotient is trivial to this precision, giving copies
of weight zero. At block-unit level the quotient is a line
and its character gives the inverse transformation law
on functions.

\stage{The family of characters}
For each indicated unit group take
\[
       U_K=\mathcal O_K^\times/(\mathcal O_K^\times)_{\rm tors}
                          \simeq\mathbf Z_3^{[K:\mathbf Q_3]} .
\]
The covers themselves use finite quotients of $U_K$, with
trivial character on torsion including three-power roots
of unity. In particular we never average over $\mu_3$.
Let $U$ be the product over the specified blocks at all
places above three. Then $\Lambda=\mathcal O[[U]]$ is a
power series ring of relative dimension $4s$ in O and
$2s$ in P and S. Allow also independent finite three-group
diamond covers $\Delta'$ at new places.

The ordinary dual is finite free over $\Lambda[\Delta']$.
At finite level the stabilizer has order prime to three
and trivial image in the covering group. The free orbits
give a free dual over the finite local group ring. At a
common opposite depth, coinvariants recover the lower
level. The class of evaluation at any point of an orbit
pairs to one with the constant function on it. On the unit
part one can now decrease opposite depth using the inverse
of the product of the break operators. The commuting projectors
split off projective, hence free, summands over these local
rings. Lift compatible bases and pass to the limit. The
finite-precision quotient calculation identifies specialization
with the dual of the actual algebraic space.

\stage{The Galois character of a block}
Our unit coordinate records right translation on functions.
On duals take its transpose, equivalently the inverse unit
in the contragredient action. Because the covariance is
inverse to the character of the lowest line, for
$\kappa=-w_{\rm long}\lambda$ this gives
\[
                  \kappa_i(u)=
                   \prod_\tau\tau(u)^{-\lambda_{\tau,5-i}} .
\]
On a constant block this is a character of the determinant.
With $N=N_{K/\mathbf Q_3}$ and $i$ the first position of
the block, the corresponding Galois character on units is
\begin{equation}\label{eq:block-coordinate}
           \kappa_i N^{1-i}
           =\prod_\tau\tau^{-h_{\tau,i}} .
\end{equation}
For a pair this describes the scalar twist whose removal
leaves numbers $0,1$. There need be no Galois line in the
pair. The left side is defined on the whole weight ring.
Since $\mu_3\subset K$, $N$ on units takes values in
$1+3\mathbf Z_3$ and kills torsion. Its fixed power
therefore preserves our branch.

\subsection{Reading slopes from the normalized operators}
Let $d_1,\ldots,d_4$ be the geometric roots in Jacquet order.
At a block break the smooth sum before the weight factor is
\[
 q^{j(4-j)/2}q^{-3j/2}d_1\cdots d_j
                 =q^{-j(j-1)/2}d_1\cdots d_j .
\]
To see the first factor, use the normalized Jacquet module
for the upper parabolic $P=MN$. Conjugation contracts
$j(4-j)$ entries of $N$ by $\varpi$. In coinvariants their
representatives give the same term with multiplicity
$q^{j(4-j)}$, and $\delta_P^{1/2}(t_j)=q^{-j(4-j)/2}$.
The other factor converts the smooth parameter to the
rank-four Galois normalization.

\stage{A cut inside a pair}
There is one fewer contracted entry in $N$. At full compact
Levi type the remaining $q+1$ representatives give the
rank-two spherical operator. In normalized induction the
$q$ upper triangular representatives give $q\cdot q^{-1/2}$
times the first character value and the last gives $q^{1/2}$
times the second. Thus the missing $q^{1/2}$ is restored
and the product uses $d_j+d_{j+1}$ in place of $d_j$.
This holds on a spherical subquotient by exactness of
compact invariants in characteristic zero.

Both computations pass in either direction between the
space and its Jacquet module. Use the product of the
\emph{break} translations for the positive contraction
of Lemma~\ref{lem:large-eval}. This commutes with the
compact Levi and the operators at interior cuts. The
interior eigenvalue may be zero.

\stage{Strict inequalities inside a block}
For now use only the predicted numbers. Put
$\overline h_i=[K:\mathbf Q_3]^{-1}\sum_\tau h_{\tau,i}$.
Adding the weight contribution
$-\sum_{i\le j}\overline\lambda_{5-i}$ in $q$-valuation
to the smooth calculation gives
\[
 v_q(U_j)=\sum_{i\le j}\big(v_q(d_i)-\overline h_i\big)
                  \qquad\text{at a break}.
\]
This vanishes by ordinarity. The same equality holds at
the final prefix by integral invertibility of the central
action, and at the empty prefix by convention.

For consecutive predicted averages $h,h+1$ in a pair,
order the slopes $u\le v$. Subtracting the two surrounding
break equalities gives $u+v=2h+1$. If $u\le h$, then
$v\ge h+1>u$ and the sum of the roots has valuation $u$.
After normalization at the interior cut this contradicts
the nonunit condition. Thus
\[
                            h<u\le v<h+1 .
\]
The slopes in a pair cannot differ by one. At separated
block weights consecutive predicted numbers across breaks
differ by at least two. The strict intervals and the singleton
equalities exclude a difference of one there as well.
Hence monodromy vanishes.

At algebraic specializations with full compact Levi type
the smooth vector is parahoric, so the inducing characters
are unramified. Absence of norm ratios gives an unramified
parameter and excludes longer discrete strings. We can now
identify the actual Hodge--Tate numbers with $h_{\tau,i}$.
Their order is the same at each embedding. Each induced
prefix has Hodge sum at least the minimum at that embedding.
Weak admissibility and the break equality force equality
on average, hence at every embedding. Thus the break
prefixes give stable subobjects.

\subsection{Changing the Levi representation}
We now construct the first of the two points to be compared.
It must agree residually with the twist $x$ of the surface.
Its weights and slopes will be chosen separately.
\begin{proposition}[The automorphic endpoint]\label{prop:unitary-source}
\resultbookmark{3}{Proposition}{The automorphic endpoint}
After these preparations there is a genuine ordinary-block
cuspidal point $x'$ of the definite group with
\[
\begin{array}{c|c|c}
 &\lambda& v_q(d_i)\\ \hline
 {\rm O}&(a-1,b,-b,1-a)&1-a,1-b,2+b,2+a\\
 {\rm P}&(a-1,0,0,1-a)&1-a,3/2,3/2,2+a\\
 {\rm S}&(a-1,a-1,1-a,1-a)&3/2-a,3/2-a,3/2+a,3/2+a
\end{array}
\]
for arbitrarily large gaps between blocks. It is spherical at
three, has unipotent inertia away from three, remains irreducible
on every open subgroup of the cyclotomic kernel, and shares a
perfect residual marking with $x=r_*|_{G_{K_{\rm CM}}}\varepsilon^{-1}$.
\end{proposition}
\begin{proof}

\stage{A test to carry through the level changes}
Base change the form of Proposition~\ref{prop:two-to-three}
in unitary normalization, twisting its Galois representation
by $\varepsilon^{-1}$. The connected image keeps it cuspidal,
since loss of cuspidality at a prime cyclic step requires
a nontrivial self-twist. Restrict the ordinary flags and
apply the smooth normalization above at each break. This
gives a fully ordinary system on the definite group.

The connected derived group acts irreducibly and powering
is dominant there. Choose sixteen words $g_i$ in the
subgroup generated by twenty-fourth powers in the cyclotomic
kernel such that at this point
\[
                D=\det(\operatorname{tr}r(g_i g_j))_{i,j}\ne0.
\]
Use $D$ as an integral operator at all levels. At a given
level approximate the finitely many traces simultaneously
on all systems by split good operators. Primes of $K_{\rm CM}$
over inert places have density zero, so split places suffice.
Scalar action on characteristic-zero constituents determines
the operator uniquely. Compactness supplies compatible limits
at the countably many levels and precisions.

Here is why nonvanishing of $D$ will suffice at the new
type. Restrict to a finite extension with connected Zariski
closure. The restriction is semisimple and the four distinct
Hodge--Tate numbers at each embedding remain distinct.
An isomorphism of two constituents would repeat a number.
Thus the component group permutes at most four distinct
constituents, each preserved by all twenty-fourth powers.
If there were several, the $g_i$ could not span the full
matrix algebra. But $D\ne0$ makes their sixteen matrices
independent. This gives irreducibility on the identity
component, hence on its derived group since the connected
centre acts by scalars. Commutators in the subgroup with
connected closure lie in the cyclotomic kernel and generate
a Zariski-dense subgroup of the derived group. Passage to
finite index preserves this connected group in the closure.
This proves the required open-subgroup assertion.

\stage{Keeping the determinant nonzero at a new type}
Enlarge coefficients to contain $\mu_3$, with uniformizer
$\pi$. Write $L_u$ for the ordinary weight-zero lattice
at principal Levi depth $u$ in the residual summand. Taking
a precision that detects $D$ on the known system, the
lowest-quotient comparison gives $D\ne0$ on some $L_u$.
At common opposite depth the inclusions
$L_u\subset L_{u+1}$ are saturated by compatibility of
the projectors. Hence the largest $r_u$ for which
$DL_u\subset\pi^{r_u}L_u$ is nonincreasing. It stabilizes
at an integer $r\ge0$.

Take consecutive depths after stabilization with $u\ge1$,
and a common opposite depth $c\ge2(u+1)$. The quotient
$M_u/M_{u+1}$ is the additive group of residue block
matrices since products of two increments have depth
at least $u+1$. In the Iwahori decomposition interchanging
a radical and an opposite element gives Levi corrections
of depth at least $c$. Thus projection to $M_u/M_{u+1}$
is a homomorphism on $J(u,c)$ with kernel $J(u+1,c)$.
The resulting deck action is free on double coset fibres
by prime-to-three stabilizers.

Choose $v\in L_u$ with $\pi^{-r}Dv$ nonzero modulo $\pi$.
On each free orbit choose an origin. For a character $\eta$
of the deck group multiply the constant value of $v$ at
$m$ by $\eta(m)^{-1}$. This gives the right translation
character $\eta^{-1}$ and the same reduction as $v$ since
$\eta\equiv1\bmod\pi$. Project to the residual and ordinary
parts. The block units centralize the break translations
and permute the radical cosets, so the projectors preserve
the character. The reduction is still $v$ at depth $u+1$.
Saturation keeps $\pi^{-r}Dv$ nonzero there modulo $\pi$.
Stabilization makes $\pi^{-r}D$ integral on $L_{u+1}$,
so it detects the twisted vector as well. This gives
occurrence with $D\ne0$ for every $\eta$ without dividing
by the order of the deck group.

\stage{The wild type and the algebraic weight}
Pair a nontrivial residue additive character by trace with
an elliptic matrix in each pair. For two pairs translate
an irreducible trace-zero matrix to give traces $1,-1$.
Use distinct scalars in singleton blocks. Fix this wild
type and a precision detecting $D\ne0$ on it. Take the
weights of the table with $a-1,b$ sufficiently divisible
and the block gaps arbitrarily large. The lowest Levi
line is trivial on the compact Levi to this precision.

Apply the integral comparison at $J(u,c)$ with the character
in the transformation law. Reduction of the character
lattice is onto. On each double coset the allowed values
are invariants in the twisted lattice under a stabilizer
of unit order. This remains true on increasing $c$ for
the comparison, and the ordinary projector commutes with
reduction. Thus the detected value lifts to an integral
algebraic vector of the same type with nonzero $D$.
Decompose in characteristic zero to obtain a system at
the required weight and type.

\stage{Equal slopes in the pairs}
The type occurs in the normalized Jacquet module at each
three-adic place. A principal series in a pair would,
by compact Iwasawa decomposition and exactness on compact
types, force its character to be trivial on a conjugate
upper root subgroup at the chosen depth. The trace pairing
would then give an invariant residue line for the defining
matrix, contradicting ellipticity. The pairs are therefore
supercuspidal.

Equal-size blocks have distinct deep central characters
and cannot be adjacent norm twists. This excludes longer
discrete segments. The determinant test now gives cuspidal
transfer. In an irreducible Weil pair a power of Frobenius
is scalar. The two slopes are equal and their sum is given
by the break equalities. For example in S the Hodge pairs
$(1-a,2-a)$ and $(1+a,2+a)$ give slopes $3/2-a$ and
$3/2+a$ respectively. These block parameters have zero
monodromy.

\stage{The final level}
Make a further solvable real enlargement as above killing
finite inertia at three and at the old bad places including
the temporary level. The resulting parameter at three is
spherical also for repeated middle roots. The prescribed
Iwahori levels suffice away from three. Require locally
trivial residual matrices at these bad places and norms
one modulo a sufficiently high power of three. The original
residual choice, common cyclotomic twist and
Lemma~\ref{lem:axis-bases} give the same marking as for $x$.
Choose a further split good $w_0$ with residual matrix
of a real conjugation and norm $-1\bmod3$ by independence
of $\delta$ and Chebotarev. Retain the actual unramified
matrices there.
\end{proof}

\section{A common arc for two integral representations}\label{sec:axes}
\running{The common arc}
The two points of \S\ref{sec:definite} have the same
semisimple reduction. If that reduction is reducible, an
action by characteristic coefficients at the closed point
can lose the extension data. To recover matrices from the
determinant in \S\ref{sec:matched} we will compare the two
points at the generic point of a common family in
characteristic three.

Call each integral point an \emph{axis} and the common
family over $k[[t]]$ the \emph{arc}. Our test for the arc
is a nonzero Gram determinant for the trace pairing on
sixteen words over $k((t))$. It may vanish at $t=0$.
We obtain these words by prescribing first derivatives
on the common kernel of the axes. They will also control
the obstructions to passing from a finite approximation
to the arc. Proposition~\ref{prop:arc} identifies the
resulting component for each old condition.
Lemma~\ref{lem:arc-section} then gives one point usable
for two choices of that condition.

\begin{lemma}[A common residual basis]\label{lem:axis-bases}
\resultbookmark{2}{Lemma}{A common residual basis}
On a CM extension with chosen conjugation $c$, suppose two
four-dimensional representations have the same semisimple
reduction and symmetric polarizations of the same multiplier, i.e.
$x(g)^t B x(cgc)=\mu(g)B$. In residual characteristic three one
can, after finite extension of scalars, use the same perfect
pairing and identical actual residual matrices. For a symplectic
$x$ extended to the real base with alternating form $J$ and
$\mu(c)=-1$, the symmetric matrix is $Jx(c)$.
\end{lemma}
\begin{proof}
The pairing dual of a stable lattice is stable since $c$
normalizes the group. Diagonalize the integral symmetric
forms. The half-exponent rescaling and self-dual flag
construction of \S\ref{sec:marking} apply here. The
polarization identity preserves orthogonal complements,
and adapted bases lift by splitting hyperbolic pairs
since two is a unit. This gives perfect forms and identifies
the actual residual representations.

To match the forms while preserving the action, set
$T=\bar B_1^{-1}\bar B_2$. It is self-adjoint for $\bar B_1$
and commutes with the residual matrices. Over a finite
extension choose a square root for each nonzero eigenvalue
of $T$. Twice the root is invertible, so it lifts through
the nilpotent ideal in its primary algebra. The Chinese
remainder theorem gives one polynomial $P$ with
$P(T)^2=T$. Thus
\[
             P(T)^t\bar B_1P(T)=\bar B_1 P(T)^2=\bar B_2 .
\]
This intertwining isometry works also with multiplicities.
To lift the congruence one order at a time solve
$B_1 X+X^t B_1=E$ for the symmetric error $E$ by taking
$X=B_1^{-1}E/2$.

For the last assertion $x(c)^tJx(c)=-J$ and $x(c)^2=1$
give $(Jx(c))^t=-x(c)^tJ=Jx(c)$. Substitution gives the
polarization identity.
\end{proof}

\stage{Fixing the lattice on the surface}
Write $T_0$ for the totally real field of
\S\ref{sec:definite} before the last cyclic enlargement.
It contains $MH^*$ and has the prescribed completions at
three. The CM field $K_{\rm CM,0}=T_0J_0$ is split at the
old places with the independent sign. We reserve $T$ and
$K_{\rm CM}$ for the fields after the cyclic enlargement.

Keep the lattice of \S\ref{sec:marking} for the surface,
dualized for cohomology and given the common twist.
Its reduction is still semisimple. The group $G_L$ retains
the image on the marking, and $G_{K_{\rm CM,0}}$ is normal
in $G_L$. In each simple summand the translates of a simple
submodule for the normal subgroup are simple and span the
summand. The same proof applies over $K_{\rm CM}$. Hence
in Lemma~\ref{lem:axis-bases} only the lattice on the
automorphic side need change, with its pairing brought to
the fixed one. A sufficiently close marked point in the
original problem uses this surface lattice and residue basis.

\subsection{Uniform finite lifting}\label{subsec:finite-lifting}
The first axis is $x'$. For $\xi\ne\chi$ the second is
$x$. When $\xi=\chi$ we make two choices, in this order.
First we choose early marks split completely in $K_{\rm CM,0}$
with the rule \eqref{eq:early-mark} and the two properties
described below. Then we use Lemma~\ref{lem:replacement}
over $L$ to choose $y_0$, integral in our marking, with
full symplectic derived group. The second axis is then
$y_0|_{K_{\rm CM,0}}\varepsilon^{-1}$.

We recall why this choice can be made before constructing
the arc. In \S\ref{subsec:dimension-over-L} the upper bound
for the dimension of the self-twist locus is at least $2d$
below the lower bound \eqref{eq:original-lower} for the
component through the original point. Thus we can move
off that locus arbitrarily near the point. Both bounds are
computed over $L$ using only the early marks. Neither depends
on the support of the definite module.

Once the axes are chosen, compose the alternating pairing
with real conjugation and correct the basis near the identity
to get the same symmetric
pairing. Both axes are absolutely irreducible on
$\mathcal H=\ker(\delta,\varepsilon)$. In the case
$\xi\ne1,\chi$ an interchange survives by independence and
the absence of a quadratic quotient of $1+3\mathbf Z_3$.
For coefficient integers $\mathcal O$, residue field $k$
and uniformizer $\pi$, fix a common $j\ge1$ such that the
span of each axis on $\mathcal H$ contains
$\pi^jM_4(\mathcal O)$.

\stage{Three indices}
The lifting step $r$ runs over a finite range determined by
$j$. The constant matrices of the axes must be retained to
arbitrarily high precision $b_0$. For each $b_0$ we may use
a sufficiently late stage $N$ of the moving primes. We must
choose one real field that works for every $b_0$ and all
sufficiently late $N$ at that precision. This will allow us
to use $y_0$ even if only its finite truncations occur at
moving levels.

\stage{The common first derivative}
We can state the lifting problem in terms of $j$ before
specifying the early marks. Choose
\[
 r_{\max}\ge 9(j+2)+1,\qquad
 A_r=\mathcal O[[u]]/(\pi,u)^r,\qquad C_r=A_r\times_{A_r/\pi}A_r.
\]
The two truncated series in $C_r$ agree modulo $\pi$.
At $r=1$ this gives the residual point of
Lemma~\ref{lem:axis-bases}. At $r=2$ we have $u^2=\pi u=0$,
so a matrix over $C_2$ has the form
\[
      (A+uE,\ A'+uE),\qquad
 A,A'\in M_4(\mathcal O/\pi^2),\quad
 \bar A=\bar A',\quad E\in M_4(k).
\]
The constants can already differ modulo $\pi^2$, but the
first derivative is common. This derivative will give
matrix units in Proposition~\ref{prop:arc}. The bound on
$r_{\max}$ will give divisibility by $t^9$ for the errors.

We claim that after composing $T_0$ with one fixed cyclic
real extension of $\mathbf Q$ there are polarized matrices
over $C_{r_{\max}}$ satisfying the following conditions.
\begin{enumerate}
\item Their constant terms are the two axes to the available
precision. At the old places, including the early marks, the
matrices are constant in the respective comparison frames.
\item On the common kernel of the axes, sign and multiplier the
first $u$-directions span $M_4(k)$.
\item Restriction preserves the joint constant image.
\end{enumerate}
\stage{The early Frobenius elements}
The first condition requires constancy at the early marks
even after we enlarge the real field. We now choose the
marks so that we can enforce it through the entire induction.
There are no early primes if $\xi\ne\chi$. For $\xi=\chi$
take arithmetic representatives $\gamma_i$ by inverting
the geometric representatives in the open tests of
Lemma~\ref{lem:first-batch}. Require them to fix
$K_{\rm CM,0}$ and the full three-adic cyclotomic tower.
In the block calculation of Lemma~\ref{lem:first-batch} the
open subgroup of the cyclotomic kernel fixing $K_{\rm CM,0}$
still has both connected derived factors. We can take its
image in the old quotient before choosing the finite list
there. Thus the tests have lifts to $G_L$ with these
restrictions.

As we do not yet know the fields in the induction, we impose
two requirements on this one tuple. The first will detect
inertia at all prolongations of the moving places. The
second will let us change a cyclic character while keeping
the early places split.

\emph{A spanning matrix for each finite field extension.}
Take any finite Galois $F_1/L$ containing $\mu_3$ and a
finite set of places of $F_1$ including those over three.
Use principal degree-one primes $(b)$ over distinct fresh
rational primes split completely in the normal closure of
$F_1$ over $\mathbf Q$. Require $b$ to be a cube at the
specified places. For $f_i=\operatorname{ord}(\gamma_i|_{F_1})$
require the rows
\[
 \left(\frac{(\widetilde\tau\gamma_i^{f_i}\widetilde\tau^{-1})
                       (\sqrt[3]{b})}{\sqrt[3]{b}}\right)_{i,\tau},
 \qquad
 \tau\in\operatorname{Gal}(F_1/L)/\langle\gamma_i|_{F_1}\rangle ,
\]
to span the full $\mathbf F_3$-space on the columns
$(i,\tau)$, identifying $\mu_3$ with $\mathbf F_3$.
Tildes denote lifts. At a finite-stage prime with the
specified Frobenius in $F_1/L$, the cosets index its
prolongations. Each possible inertia value upstairs thus
has its own column.

To realize a spanning matrix while retaining finitely many
earlier tests, take enough new primes split also in the
normal closure of a sufficiently deep ray field and
unramified in the test field. The ray condition gives
the generators $b$. Their conjugates over $L$ have valuations
supported at distinct primes. They are independent Kummer
classes even after adjoining $F_1$ and the cyclotomic
tower to the test field, since the additional fields are
unramified there.

We may therefore left multiply each $\gamma_i$ by an
element $\eta$ fixing this compositum and prescribe independent
Kummer increments. Write $h=\gamma_i|_{F_1}$, $f=f_i$,
and $\kappa_b(g)=g(\sqrt[3]{b})/\sqrt[3]{b}$ additively on
$G_{F_1}$. The identity
\[
 (\eta\gamma_i)^f
     =\left(\prod_{j=0}^{f-1}\gamma_i^j\eta\gamma_i^{-j}\right)
        \gamma_i^f
\]
gives the increment at $(i,\tau)$ as
\[
       \chi(\widetilde\tau)
       \sum_{j=0}^{f-1}\kappa_{h^{-j}\tau^{-1}b}(\eta),
\]
since $\gamma_i$ fixes $\mu_3$. The $f$ conjugates here
are distinct. Different cosets $\tau\langle h\rangle$
use disjoint conjugates because $(b)$ has trivial stabilizer.
Prescribe one summand and set the others to zero. This
works also if $3\mid f$, with no division by $f$. We can
choose the multipliers for different $i$ independently,
and distinct rows use disjoint primes. This realizes a basis.

\emph{Prescribed values of a cyclic character.}
For each odd prime power $a$, take any finite rational
normal extension containing $\mu_{2a}$ and a prescribed
Frobenius fixing those roots. Require a fresh rational
prime realizing it at which the order-$a$ power residue
character has prescribed values on all the $\gamma_i$.
Choose the prime by Chebotarev away from three and the
ramification of earlier tests. Its inertia surjects onto
the values of the residue character. Multiplying the
$\gamma_i$ individually by inertia elements realizes the
values while keeping the earlier tests and the cyclotomic
condition at three.

\emph{One tuple for the induction.}
Each requirement, including avoidance of any fixed finite
list of primes, is open because it has finite witnesses.
The two constructions prove density inside the initial
open tests. There are only countably many requirements,
so Baire gives a tuple meeting all of them. Successive
degree-one Chebotarev approximations give the early places
at stage $N$. Any fixed finite list of witnesses works for
all sufficiently large $N$. With no early places the row
space is zero and there are no character values to prescribe.

\stage{The kernel of one transition}
With the early marks chosen we can fix the axes, $j$ and
$r_{\max}$ in the order described above. Retain both
constant representations, sign and cyclotomic data to
precision $b_0\ge r_{\max}$. By
Lemma~\ref{lem:marked-group} they occur at every sufficiently
late stage. At order $r$ take the fibre product of this fixed
finite image with the polarized matrix group over $C_r$,
using both evaluations at $u=0$ and matching signs and
multipliers. At order $r+1$ take the full inverse image
of the preceding joint image.

This transition is surjective. In the identity component
the variable matrix is general linear with multiplier
recorded separately, so its entries lift with prescribed
constants and invertibility can be checked residually.
Use the fixed conjugation element for the other component.
The new monomials are $\pi^{r-i}u^i$, $1\le i\le r$,
since the constant term is already prescribed. Only $u^r$
survives reduction modulo $\pi$ and requires a common
coefficient. The kernel is therefore
\[
 U=\left\{1+\sum_{i=1}^r\pi^{r-i}u^i X_i\ \middle|\
       X_i\in M_4(k)^2,\quad X_r\in\operatorname{diag}M_4(k)\right\}.
\]
Here $\operatorname{diag}$ means that the two copies have
the same matrix. Products of new monomials vanish, so $U$
is additive. The residual identity component acts by
conjugation and the chosen conjugation element by negative
transpose for the common symmetric form. Thus $U$ is an
elementary abelian $3$-group whose action and splitting
field are independent of $b_0$, $N$ and any higher lift.

\stage{Why each step uses two cubic extensions}
To force the full kernel into the image we will prescribe
temporary inertia. First we need to lift with this inertia
and then to remove it while retaining the image. Reserve
two cubic extensions per step by setting
\[
 d_0=3^{2(r_{\max}-1)},\qquad
 J=\mathbf Q(\mu_{2d_0},v^{1/d_0}\,:\,v\in V),
\]
where $V$ consists of the rational primes below the old
places, including $2,3$, and the fixed exclusions. Choose
a fresh $l$ split in $J$ and $K_{\rm CM,0}$ with an
order-$d_0$ power residue character $X$ trivial on all
$\gamma_i$, using the second requirement on the tuple
for the compositum. Splitting in $J$ makes $X$ trivial
on $V$. For $b\mid d_0$ let $P_b$ be the degree-$b$
field cut out by $X^{d_0/b}$. These fields are totally
real since $d_0$ is odd.

At step $1\le r<r_{\max}$ put $a=3^{2r-2}$. Change $X$
only by characters of order dividing $d_0/(3a)$, so that
$D$ and $D'$ in the diagram stay fixed.
\begin{center}
\pdfbookmark[3]{Diagram. The two cubic extensions}{diagram-cubic}
\phantomsection\label{map:cubic}
\begin{tikzpicture}
 \node[box,text width=2.95cm,minimum height=1.32cm] (D) at (0,0)
       {$D=T_0P_a$\\[-1pt]\footnotesize data over $C_r$};
 \node[focus,text width=3.55cm,minimum height=1.32cm] (Dp) at (5.22,0)
       {$D'=T_0P_{3a}$\\[-1pt]\footnotesize temporary inertia};
 \node[box,text width=2.95cm,minimum height=1.32cm] (Dpp) at (10.44,0)
       {$D''=T_0P_{9a}$\\[-1pt]\footnotesize lift over $C_{r+1}$};
 \draw[arr] (D)--node[above,note]{degree $3$}
  node[below,note]{\ref{lem:first-cubic}}(Dp);
 \draw[arr] (Dp)--node[above,note]{degree $3$}
  node[below,note]{\ref{lem:second-cubic}}(Dpp);
\end{tikzpicture}
\end{center}
Over $D'$ changes of local lifts at a fixed set will
remove the global obstruction. Over $D''$ the extra
ramification will absorb the temporary inertia. The
conditions on $X$ keep the old places split and give
splitting at the early places for all sufficiently late
stages.

\stage{Local prescriptions at step \(r\)}
Let $D_1/D$ be the splitting field of the residual action
on $U$ with $\mu_{2d_0}$ adjoined. At $l$ it is unramified
and $D'/D$ is totally ramified. Thus $D_1\cap D'=D$.
Prescribe constant lifts at old and early places up to
lifted changes of frame. At an early prime the cyclotomic
twist is trivial at working precision, although the
prescribed inertia can be nontrivial. Start with unramified
lifts elsewhere, including above $l$. Real involutions
lift up to kernel conjugacy since two is invertible.

For each $\mathbf F_3$-basis vector of $U$ use a distinct
temporary degree-one prime of $D$ split in $D_1D'$, and
prescribe that vector on a tame inertia generator. Denote
this set by $B_r$. The residue cardinality is one modulo
three and Frobenius acts trivially on $U$, so the tame
relation holds for any lift of Frobenius. If these local
choices survive the global lifting, its image will contain
$U$.

\stage{Separating fixed and moving places}
Put $S_N=S_{\rm fix}\cup Q_N(D)$. Only $Q_N(D)$ moves,
consisting of the places above the early primes at stage
$N$. Include in $S_{\rm fix}$ the old places, $B_r$,
ramification of the fixed fields and the places over
earlier temporary primes. A prime on a set of places
denotes inverse image in $D'$. Let $U^\dagger=U^\vee(1)$
be the Tate dual of the finite $\mathbf F_3$-module.
The set $R$ below may depend on $r$, the fixed fields,
the residual action and the tuple $(\gamma_i)$. Its
independence of $b_0,N$ will let us choose the second
cubic extension before specifying the precision.

\begin{lemma}[A fixed set detecting dual classes]\label{lem:fixed-detectors}
\resultbookmark{3}{Lemma}{A fixed set detecting dual classes}
There is a finite set $R$ of degree-one primes of $D$ split
in $D_1D'$, disjoint from $S_{\rm fix}$, such that for all
sufficiently large $N$
\[
 \ker\!\left(
  H^1(G_{D',S_N'},U^\dagger)
       \longrightarrow\prod_{w\in R'} H^1(D'_w,U^\dagger)
       \right)
 \ \subseteq\
 \operatorname{Inf} H^1(\operatorname{Gal}(D_1D'/D'),U^\dagger).
\]
The same $R$ works at every retained constant precision $b_0$.
\end{lemma}
\begin{proof}
\stage{Eliminating the moving ramification}
Fix a finite Galois extension $F_1/L$ containing $D_1D'$
before choosing any dual class. Over $F_1$ the action on
$U^\dagger$ is trivial. A dual class restricts to a
homomorphism $z:G_{F_1}\to U^\dagger$, which we can
test one $\mathbf F_3$-coordinate at a time.

Apply the first requirement on the tuple to $F_1$ with
local cube conditions above $S_{\rm fix}$ and at the
ramification of the fixed fields. Choose a finite spanning
family of rows. The primes of $D$ under their principal
divisors form a set $R_1$ of degree-one primes split in
$D_1D'$. The rows are evaluated in fixed finite Kummer
extensions. For large $N$ the moving Frobenius representatives
therefore give the same matrix, including its list of columns.

Suppose the class is locally zero at $R_1'$. For an early
prime $w$ of $F_1$ of norm $q_w$ identify residue units
modulo cubes with $\mu_3$ by the power $(q_w-1)/3$.
Write $a_w$ for the value of $z$ on the corresponding
tame generator, with reciprocity fixed uniformly in the
rows. For a row generator $b$ the principal idele relation is
\[
              \sum_{w\mid Q_N(D)} \lambda_w(b)\,a_w=0,
     \qquad
     \lambda_w(b)= b^{(q_w-1)/3}\bmod w\ \in\mu_3\simeq\mathbf F_3 .
\]
Outside $S_N$ and the divisor of $b$ the homomorphism is
unramified and $b$ a unit. At the fixed places $b$ is a
cube. At its divisor the local restriction is zero and
the archimedean places contribute no term of order three.
The remaining coefficients $\lambda_w(b)$ are the ratios
of arithmetic Frobenius on $\sqrt[3]{b}$ to $\sqrt[3]{b}$,
precisely our row entries.

Since the rows span, each $a_w=0$. At these late stages
the early primes are unramified in $F_1/D'$, so inertia
upstairs and downstairs agrees. We have put the class in
$H^1(G_{D',S_{\rm fix}'},U^\dagger)$, a fixed finite group.

\stage{Testing the fixed group}
For each class in this group with nonzero restriction to
$G_{D_1D'}$ choose an element there with nonzero cocycle
value. The action there is trivial, making the test
independent of the representative. By Chebotarev in the
finite quotient recording the action and cocycle, choose
a degree-one prime of $D'$ split in $D_1D'$ with nonzero
local restriction. Frobenius conjugacy transports the
nonzero value by an invertible coefficient action. Avoid
all ramification. The prime below in $D$ has a degree-one
prolongation in the Galois extension $D_1D'/D$ and so
splits completely there. Put these primes of $D$ in $R_2$.

For $R=R_1\cup R_2$, local vanishing first removes the
dependence on $N$ and then forces zero restriction to
$G_{D_1D'}$. Inflation--restriction gives the inclusion.
Neither choice uses the constant matrices at precision $b_0$.
\end{proof}

\begin{lemma}[Lifting over the first cubic extension]\label{lem:first-cubic}
\resultbookmark{3}{Lemma}{Lifting over the first cubic extension}
For fixed $b_0$ and all sufficiently late stages there is a lift
over $D'$ to order $r+1$ with the given local prescriptions
outside $R'$, allowing changes of comparison frames. Its image
is the full inverse image of the preceding joint image. Any
new ramification is confined to the primes over $B_r\cup R$.
\end{lemma}
\begin{proof}
\stage{The obstruction and its allowed corrections}
Start with unramified lifts at $R$ and put $S^+=S_N\cup R$.
With all local lifts prescribed the relative complex of
\S\ref{sec:marks} gives a class
$\alpha\in H^2_c(D,S^+,U)$. The group law defect of a
set-theoretic lift is a $2$-cocycle. Its difference from
the prescribed local lifts gives local trivializations.
These data represent $\alpha$. Changing a local lift by
a $1$-cocycle adds the connecting image of that class.

Over $D'$ we may change the lifts at $R'$ alone. Thus
it suffices to put $\operatorname{res}\alpha$ in the image of
\[
 \bigoplus_{w\in R'}H^1(D'_w,U)
 \longrightarrow H_c^2(D',(S^+)',U).
\]
By Poitou--Tate duality its annihilator consists of global
dual classes locally zero at $R'$. Each such $\beta$ is
unramified there and belongs to
$H^1(G_{D',S_N'},U^\dagger)$. Lemma~\ref{lem:fixed-detectors}
makes it an inflation from $\operatorname{Gal}(D_1D'/D')$.
Under the restriction isomorphism
\[
          \operatorname{Gal}(D_1D'/D')
                 \simeq\operatorname{Gal}(D_1/D),
\]
the coefficient actions agree. Thus
$\beta=\operatorname{res}\beta_0$, where
$\beta_0\in H^1(G_{D,S^+},U^\dagger)$ is inflated from
$\operatorname{Gal}(D_1/D)$. Adjointness gives
\[
 \langle\operatorname{res}\alpha,\beta\rangle_{D'}
   =\langle\alpha,\operatorname{cor}\operatorname{res}\beta_0\rangle_D
   =\langle\alpha,3\beta_0\rangle_D=0 .
\]
This is where the degree three of $D'/D$ is used.
It kills $U^\dagger$, so $\operatorname{res}\alpha$ lies
in the double annihilator, equal to the image by perfectness.
Choose the local changes mapping to $-\operatorname{res}\alpha$.
A global cochain now corrects the group law and the local
coboundaries change the comparison frames. The prescribed
inertia at $B_r'$ has been retained.

\stage{The conjugation and the image}
To keep the chosen real conjugation $c$ fixed, write its
lifted value $(1+a)C$ with $C$ the prescribed involution
and $a\in U$ in additive coordinates. Squaring gives
$CaC^{-1}=-a$. Conjugate the lift by $1-a/2$ to restore
$C$. This has trivial constant terms, fixes $U$ pointwise
and is absorbed by the local comparison frames.

The preceding image is unramified at $l$, while $D'/D$
is totally ramified there of prime degree. Restriction
thus preserves the preceding image. Each inertia element
prescribed at $B_r$ is trivial in both the preceding
quotient and the retained constant quotient. Use first
the prolongation to $D'$ given by the chosen local embedding.
Since the place splits, its decomposition group already
lies in $G_{D'}$, and restriction keeps the chosen basis
vector itself. A frame correction by an element of the
abelian group $U$ fixes that vector. The new image therefore
contains a basis of $U$ and surjects onto the previous image.
\end{proof}

At this stage $U$ is in the image because of inertia at
the temporary primes. We must now make that inertia trivial
and still realize every element of $U$.

\begin{lemma}[Removing the temporary inertia]\label{lem:second-cubic}
\resultbookmark{3}{Lemma}{Removing the temporary inertia}
The character $X$ can be modified keeping $P_{3a}$, its values
on $V$ and the prescribed values on the early representatives.
Over the resulting field $D''=T_0P_{9a}$ the lift of
Lemma~\ref{lem:first-cubic} is unramified above $B_r\cup R$
and has unchanged joint image. The modification is independent
of $b_0$ and of the sufficiently late stage used for the lift.
\end{lemma}
\begin{proof}
Set $e=d_0/(3a)$, divisible by three since $r<r_{\max}$.
For each rational prime $v$ under $B_r\cup R$ choose an
order-$e$ residue character $\eta_v$. Such characters
exist since the places have degree one and split in a
field containing $\mu_{2d_0}$. Use one character per
rational prime even for several places above it. In choosing
the temporary primes exclude $l$, the conductor already
used for $X$ and ramification of the preceding fixed fields.

\stage{Preserving the lower fields}
The second requirement on the early tuple gives a fresh
partner $v'$ with the same Frobenius in $J$ and an order-$e$
character $\eta_{v'}$ matching $\eta_v$ on all $\gamma_i$.
Use the same power residue convention and the prescribed
prolongations. For $w\in V$ Frobenius on $w^{1/e}$ in $J$
reads the character value. Hence $\eta_{v'}(w)=\eta_v(w)$
as well. Choose the partners successively outside all
previously used primes and set
\[
             X_{\rm new}=X\prod_v\eta_v\eta_{v'}^{-1}.
\]
The ratios cancel on $V$ and on the early tuple. They are
unramified at $l$, leaving the inertia order $d_0$ there.
Since $X_{\rm new}^{e}=X^e$, the field $P_{3a}$ and all
lower fields are unchanged.

\stage{Two ramification tests}
At $v$, the new character $X_{\rm new}^{e/3}$ defining
$P_{9a}$ has factor $\eta_v^{e/3}$ of inertia order three.
The previous extension was unramified there. Thus
$D''/D'$ has ramification index three at the temporary
places. The inertia image of the lift over $D'$ lies in
$U$, so is tame of exponent dividing three. For a tame
generator $\sigma$ over $D'$ the tame group over $D''$
maps to the subgroup topologically generated by $\sigma^3$.
Its image in $U$ vanishes, and wild inertia acts trivially.
The lift was already unramified at the partner primes.

At $l$ the joint lift over $D'$ is unramified by prescription,
whereas $D''/D'$ is cyclic cubic and totally ramified.
The intersection is $D'$, so restriction keeps the whole
joint image, including $U$. Thus the image survives even
though the inertia groups that produced it now act trivially.
The only sets used to modify $X$ came from the residual
module and the fixed tests of Lemma~\ref{lem:fixed-detectors}.
They required no solution at a particular constant precision.
\end{proof}

\stage{Completing the induction}
At the next step replace $a$ by $9a$, so its initial field
is exactly the preceding $D''$. At conjugate places copy a
constant local prescription by taking the transporting
matrix divided by its constant term as change of frame.
This reduces to the identity at $u=0$. The early places
split for late $N$ since the character values are fixed
finite tests.

For each of the $r_{\max}-1$ steps choose $B_r$ and
$R_r=R$ before lifting. Lemma~\ref{lem:second-cubic}
needs only these sets to change $X$. We have therefore
made the choices in the order
\[
 \underbrace{T=T_0P_{d_0},\ (B_r,R_r)_{1\le r<r_{\max}}}
              _{\text{fixed for the whole induction}}
 \quad\longrightarrow\quad b_0\ge r_{\max}
 \quad\longrightarrow\quad N\ge N_0(b_0).
\]
For a given $b_0$ take the maximum of the finitely many
stage thresholds. The lifts themselves may depend on
both $b_0$ and $N$.

At the first step $U$ consists of the common matrices
$1+uE'$ modulo terms of total degree two. For each basis
matrix $E$ of $M_4(k)$ surjectivity gives an element with
first coefficient $E$ and trivial retained constants, sign
and multiplier. All later surjections and disjointness
arguments preserve these witnesses. They also preserve the
full finite joint constant image, including the sign and
cyclotomic data. After stabilization this holds at each
fixed precision. Compactness gives surjectivity on the
joint image at infinite precision. In particular both
sign and cyclotomic character can be kept trivial when
lifting a tuple with these entries trivial. This is why
our original $j$ works after the cyclic enlargement.

\stage{From finite witnesses to the actual common kernel}
Let $b_0$ tend to infinity with $N$ sufficiently large at
each precision. Use the common free source $U_0$ of
Lemma~\ref{lem:marked-group}. The matrices on its generators
have only finitely many possible values at fixed precision.
A diagonal subsequence stabilizes them and the local marks.
By that lemma the resulting maps factor through the limiting
marked group $\Pi$.

For a basis matrix $E$ let $K_b(E)\subset\Pi$ consist of
elements with first $u$-coefficient $E$, trivial sign and
both constant matrices and cyclotomic character trivial
modulo $\pi^b$. This is a finite quotient condition. For
$b_0\ge b$, once the finite map has stabilized lift the
basis witness to $U_0$ and take its image in $\Pi$.
This gives
\[
      K_1(E)\supseteq K_2(E)\supseteq\cdots,\qquad
      K_b(E)\ \text{closed and nonempty}.
\]
Compactness gives a point of the intersection. Both constant
matrices are the identity, sign and multiplier are trivial,
and the first coefficient is $E$. Taking a whole basis
proves the common kernel assertion. We next improve the
precision in $t$ while retaining these first coefficients.

\subsection{From finite order to a common arc}
Use the actual marked polarized matrices. There are $m_A$
early places upstairs with rule \eqref{eq:early-mark}.
Choose $m_B$ further split places with rule $I=1+Z\Phi$.
At a split place of $T$ all prescriptions refer to one
chosen place of $K_{\rm CM}$. At its conjugate use the
matrices forced by polarization. In particular we do not
impose the later rule a second time on the dual. Both rules
are series in $\Phi$, hence commute with it. All $Z$ have
zero reduction. Set $m=m_A+m_B$.

Temporarily put frames also at the early places. The base
$D$ now has unrestricted old framed local matrices and
$17$ parameters $(\Phi,Z)$ per early place. The marked
generators, frames and local equations give a finite relative
presentation $P=D[[X]]\twoheadrightarrow R=P/J_R$.
Use the first old frame to remove strict global change of
basis. Equivalently, correct the symmetric form at the
chosen conjugation by Lemma~\ref{lem:axis-bases}. The
remaining infinitesimal changes are skew-adjoint, so six
frame coordinates remove the orthogonal changes. This is
the framed problem of the relative complex in
\S\ref{sec:marks}.

\begin{proposition}[A common arc and its component]\label{prop:arc}
\resultbookmark{3}{Proposition}{A common arc and its component}
The further places can be chosen so that the axes, augmented at
them, are each joined by an integral formal scheme to a common
$k[[t]]$-arc over the residual old data with nonzero trace Gram
at its generic point. At both axes and at the arc, taken
generically, the map to the unrestricted old base is regular
of relative parameter count $m-6s$ after forgetting temporary
frames. On any geometrically integral complete local condition
$D_0$ of the old matrices (allowing extra coordinates), the
unique component through the arc has dimension
$\dim D_0+m-6s$ and contains every axis with those conditions.
\end{proposition}
\begin{proof}
The construction will keep the axes fixed by putting all
corrections in their common ideal $I$. It will also control
the order of those corrections in the arc parameter $t$.
Here is how the powers used below are related.
\begin{center}
\small
\begin{tabular}{@{}cl@{}}
\toprule
Power & Role in the lifting argument\\
\midrule
$t$ & The span of a finite set of words contains every $tE_{ab}$.\\
$t^4$ & Trace tests annihilate the two obstruction groups.\\
$t^5$ & The initial action at this precision controls each finite kernel.\\
$t^9$ & The first correction can lose four powers and still preserve five.\\
\bottomrule
\end{tabular}
\end{center}
We first produce the arc, then prove regularity allowing
the old matrices to vary, and only afterwards impose the
old conditions.

\proofpart{arc-ring}{I. A ring containing both axes}
Use $\mathcal O_*=\mathcal O\times_k\mathcal O$ and put
\[
 B=\mathcal O_*[[t,y]]/(ty-\pi^{j+2}),\quad
 u=t-\pi^{j+1},\quad I=(u,y-\pi).
\]
The three maps of interest are given by
\[
\begin{array}{c|cc|c}
  &t&y&\text{coefficients}\\ \hline
 \text{first axis}&\pi^{j+1}&\pi&\mathcal O
                                  \text{ by the first projection}\\
 \text{second axis}&\pi^{j+1}&\pi&\mathcal O
                                  \text{ by the second projection}\\
 \text{common arc}&t&0&k .
\end{array}
\]
In particular $B/I=\mathcal O_*$. Every correction in $I$
preserves both axes.

In the $\mathcal O$-basis $1,(\pi,0)$ of $\mathcal O_*$
we see that $B$ is the fibre product of two copies of
$\mathcal O[[t,y]]/(ty-\pi^{j+2})$ along $k[[t,y]]/(ty)$.
Each copy is a domain by the normality criterion, since
the hypersurface is regular off the closed point. Thus $t$
is regular on $B$ and on $B/I$.

Keep the old data constant. Lift the initial variables
from $C_{r_{\max}}$ to $\mathcal O_*[[u]]$ with their
actual constant terms and substitute $u=t-\pi^{j+1}$.
Writing a pair in the given basis costs at most one power
of $\pi$. The errors thus lie in $(\pi,u)^{r_{\max}-1}$.
In $B$ we have
\[
   (\pi,u)^{j+2}\subset(t),\qquad
   (\pi,u)^{r_{\max}-1}\subset t^9 B .
\]
For the first inclusion reduce modulo $t$, where
$u=-\pi^{j+1}$ and $\pi^{j+2}=0$. For the second use
$r_{\max}\ge9(j+2)+1$. The errors also vanish on both axes.
Regularity of $t$ on $B/I$ gives $t^9B\cap I=t^9I$.
The same estimate gives a finite image $R_0$ of
$C_{r_{\max}}$ in $B/t^5 B$ containing $t$.

\stage{Producing \(t\) times each matrix unit}
Choose a finite $S_0\subset\mathcal H$ and write $P_g$
for the initial matrices over $R_0$. Include the identity
and sixteen common kernel elements giving a basis of first
directions. The matrices $P_g-1=uV_g$ have $V_g$ forming
a basis by reduction. Thus their span contains $uE$ for
each matrix unit $E$. Since $tE=uE+\pi^{j+1}E$, it remains
to put $\pi^{j+1}E$ in this span.

For each axis $i$ add elements realizing the constant
span $\pi^j M_4(\mathcal O)$. Take a linear combination
$L_i$ with $i$th coordinate $\pi^j E+uW_i$. Writing
$\pi_1=(\pi,0)$ and $\pi_2=(0,\pi)$ gives
\[
       \pi_1 L_1+\pi_2L_2=\pi^{j+1}E+u(\pi W_i)_i .
\]
The last term is in the span from the kernel directions.
Subtracting it gives $\pi^{j+1}E$ and hence $tE$. Thus the
$R_0$-span of the $P_g$ for $g\in S_0$ contains $tM_4(R_0)$.

\proofpart{arc-dual}{II. Trace tests and the obstruction groups}
We choose the further places to obtain
\begin{equation}\label{eq:kill}
 t^4 C^2_{\rm rel}=t^4 C^3_{\rm rel}=0
\end{equation}
for the initial representation at every sufficiently late
finite stage and for every finite $R_0$-module. We will
count the four powers explicitly. One comes from expressing
$tE$ by words, two from applying the derivation identity to
a pair of such expressions, and one from passing to scalars.

\stage{Which words to test}
We will take geometric Frobenius elements approximating
$S_0^2,S_0^3,S_0H_0$ for a finite list $H_0$ in $\mathcal H$.
At each further prime start with trivial inertia and $Z=0$.
Varying $\Phi$ alone gives all unramified tangents. By
the local pairing of \S\ref{sec:marks} any annihilating
dual class $z$ is unramified there. Inertia acts trivially
on the coefficients, so the cocycle itself vanishes on it.
The map to the semidirect product recording action and
cocycle therefore kills the normal closure of these inertias.
It descends to the early group, including its $\Delta$-quotient
since the kernel over the fixed residual data is a three-group.

Now fix $\Phi$ and vary $Z$. The tangent to $I=1+Z\Phi$
on inertia is $P_\Phi$. The remaining local test is
$\operatorname{tr}(z(\Phi)P_\Phi)=0$. On $\mathcal H$
write $\dot P_g=z(g)P_g$. Thus the test asks for zero
first trace variation on the given products.

\stage{A list independent of the coefficient module}
On the early group, before adding the further places,
use its free profinite source $U_0$. Take the kernel of
the initial finite action, the sign and a cyclotomic
truncation killing the coefficient exponent. Its index is
bounded independently of the stage and of the number of
module generators. Every dual cocycle restricts there to
a homomorphism into an abelian group killed by the additive
exponent of $R_0$. The maximal abelian quotient of that
exponent has bounded order by Schreier. Its defining
subgroup is characteristic in the kernel, hence normal in
$U_0$. A single index cutoff $U_0[j']$ of
Lemma~\ref{lem:marked-group} lies in all those subgroups.
All the cocycles and their coefficient actions therefore
factor through the corresponding finite quotients.

In this quotient the image of the simultaneous kernel of
sign and cyclotomic character stabilizes as well. The
cyclotomic image of $U_0[j']$ has bounded index in the
fixed image and contains a common deep congruence subgroup.
Whether a coset meets the kernel is therefore a test to
finite depth. A sufficiently small cyclotomic error can
be corrected inside $U_0[j']$ with trivial sign. Take $H_0$
representing the stabilized image. The same correction lifts
the finite images of $S_0$ into the actual simultaneous
kernel at every late stage.

Choose the further primes by Chebotarev with the given
products in this quotient and the cyclotomic condition to
the desired stage precision. Choose the CM sides and
prolongations with the indicated representatives. After
the unramified descent the action, cocycle and trace depend
only on the finite quotient. The actual Frobenius need
only agree there with the chosen product in $\mathcal H$.
Extra split primes may be included to give $m_B\ge6s$.

\stage{The pair and triple tests}
For each matrix unit write $tE=\sum_{g\in S_0}c_{Eg}P_g$.
Define $L$ by
\[
 \operatorname{tr}(E L(X))
     =-\sum_{g\in S_0}c_{Eg}\operatorname{tr}(\dot P_g X).
\]
For $h\in S_0,S_0^2$ or $H_0$ we tested the trace of $gh$.
Differentiation gives
\[
  -\operatorname{tr}(\dot P_g P_h)
                  =\operatorname{tr}(P_g\dot P_h).
\]
Substitution yields $L(P_h)=t\dot P_h$. In particular the
triple tests supply this equality for $h=g_1g_2$ with
$g_1,g_2\in S_0$. The cocycle rule shows that
\[
             L(XY)-L(X)Y-XL(Y)
\]
vanishes on every pair $P_{g_1},P_{g_2}$. By bilinearity
it vanishes on $tE,tE'$ for all matrix units. Hence $t^2L$
is a matrix derivation. It is inner with witness
$A=\sum_i(t^2L)(E_{i1})E_{1i}$.

\stage{The fourth power}
Under the trace pairing dual coefficients are matrices
in the additive dual of the finite coefficient module
with a Tate twist. On $\mathcal H$ the action is conjugation.
The equality $t^2L(X)=AX-XA$ gives for our representatives
\[
         t^3 z(h)P_h=AP_h-P_hA,\qquad
         t^3 z(h)=A-hA ,
\]
where $hA$ denotes the module action. The finite cutoff
extends these identities to all of $\mathcal H$. Using
the full twisted action, subtract the global coboundary
$g\mapsto A-gA$ from $t^3z$ and call the result $z_0$.

For $h\in\mathcal H$ compute $z_0(hg)$ also by writing
$hg=g(g^{-1}hg)$. Since $z_0$ vanishes on $\mathcal H$,
\[
                     h z_0(g)=z_0(g).
\]
Thus $z_0(g)$ centralizes the $P_h$. Their span contains
$tE$ for every matrix unit $E$, so $t z_0(g)$ commutes
with all $E$ and is scalar. Over a torsion module we
cannot cancel this last $t$.

The scalar cocycle $w=t z_0$ descends to the image of
$(\delta,\varepsilon)$. Independence of the sign survived
the finite induction, so the image contains $c_0=(-1,1)$.
This central element acts by $-1$ on scalars by negative
transpose with trivial Tate twist. Comparing $w(c_0g)$
and $w(gc_0)$ gives
\[
                   2w(g)=w(c_0)-g w(c_0).
\]
Since two is a unit, $w$ is a coboundary. For an invariant
matrix the commutator argument likewise makes its multiple
by $t$ scalar, and invariance under $c_0$ kills that scalar.
Duality gives \eqref{eq:kill}.

\proofpart{arc-lift}{III. Improving the approximation}
Equation~\eqref{eq:kill} only kills multiples of obstruction
classes. We therefore compare two lifting problems in which
the map between kernels supplies exactly the required factor.
Given a solution modulo $t^nI$, $n\ge9$, take the square
\[
\begin{array}{ccc}
 B/t^{n+5}I&\longrightarrow&B/t^nI\\
 \downarrow &&\downarrow\\
 B/t^{n+1}I&\longrightarrow&B/t^{n-4}I .
\end{array}
\]
The two horizontal kernels are $t^nI/t^{n+5}I$ and
$t^{n-4}I/t^{n+1}I$. Both are square-zero. For the lower
row we need $2(n-4)\ge n+1$, explaining why $n=9$
suffices to start. Regularity of $t$ identifies each
kernel with $I/t^5I$. The vertical map is multiplication
by $t^4$ since
\[
                   t^n a=t^{n-4}(t^4 a).
\]

\stage{Keeping the factor on finite kernels}
The module $I/t^5I$ need not be finite. In the row of
index $q$ truncate both terms also modulo $\mathfrak m_B^h$.
In the same coordinates its kernel becomes
\[
 K_q(h)=I/\big(t^5 I+\{b\in I:t^q b\in\mathfrak m_B^h\}\big).
\]
Fix $h$ in the lower row. For the upper row Artin--Rees
gives $H\ge h$ with
\[
        t^n I\cap\mathfrak m_B^H\subset t^n\mathfrak m_B^h I .
\]
After cancelling $t^n$ the map of finite kernels factors as
\[
 K_n(H)\ \twoheadrightarrow\ K_{n-4}(h)\
        \xrightarrow{\ t^4\ }\ K_{n-4}(h).
\]
The first arrow is induced by the identity on $I$.
Both kernels are finite $R_0$-modules. Since $n-4\ge5$,
the action, local data and linearization of the later
rule on these kernels are those of the initial solution
modulo $t^5$. In particular we linearize at $Z=0$.

\stage{Gaining one order}
Use the current solution and its reduction as maps from
$R$ to the right column. In the left column prescribe
the $D$-maps given by the constant old and early data.
Apply the simultaneous test of Lemma~\ref{lem:marked-group}
at a stage late enough also for \eqref{eq:kill}.
The lower obstruction is the image of the upper one.
The factorization through $t^4$ kills it, so a lower
lift exists and transports back with the prescribed
$D$-structure and reduction.

This gives a nonempty finite set of lower solutions at
each depth $h$. A solution at the largest of finitely many
depths supplies compatible solutions at all those depths.
Compactness gives a solution modulo $t^{n+1}I$ agreeing
with the given one modulo $t^{n-4}I$. On iteration these
solutions form a Cauchy sequence since $n-4$ tends to infinity.
Completeness and closedness of the equations give a solution
over $B$.

Every correction lies in $I$ and even the first vanishes
modulo $t^5I$. Thus we have kept both integral points and
the first directions. Modulo $(y,\pi_1,\pi_2)$ the latter
give the full matrix span over $k((t))$, hence sixteen
words with nonzero Gram determinant at the generic point
of the arc.

\proofpart{arc-regular}{IV. The relative Jacobian along the three maps}
Let the old data vary. For an axis take $V=\mathcal O$
and $f=\pi^{j+1}$, for the arc $V=k[[t]]$ and $f=t$.
Write $\varpi$ for the uniformizer. We claim that for
$U=V/\varpi^r$ at every precision,
\[
 f^8 C^2_{\rm rel}=f^4 C^3_{\rm rel}=0,\qquad
 \ell C^1_{\rm rel}=(m_B-6s)r+O(1).
\]
Fix $r$ and choose a single sufficiently late stage for
both the solution over $U$ and its reduction modulo
$(f^5,\varpi^r)$. By part~III the latter comes from the
initial action through
\[
             R_0\longrightarrow V/(f^5,\varpi^r).
\]
The stage may depend on $r$.

\stage{A finite rank calculation}
Use a minimal free complex over $U$. For freeness of
continuous cochains with finite coefficients choose a
cofinal sequence of finite clopen partitions of each
profinite domain. At each refinement the old function
module acquires a free complement by choosing one subpart
of each previous part. Lift residual bases of cohomology
representatives and complements to cycles. For boundaries
use the actual differentials of the latter lifts. They
give bases even in infinite rank, since invertibility
modulo a nilpotent ideal lifts by a finite geometric sum.
Remove the resulting contractible pairs. The complex
that remains is compatible with reduction and its ranks
in degrees one through three are bounded by the generator
bound, local finiteness, duality and \eqref{eq:relative-euler}.

For $r\ge5v(f)$ put the last differential into Smith form.
By \eqref{eq:kill} modulo $f^5$ its pivots cover the target
and have valuations at most $4v(f)$. Thus $f^4$ kills the
last cohomology at full precision. In the middle term
project the preceding image onto the nonpivot coordinates.
It contains $f^4$ times that space modulo $f^5$, hence
also at full precision by Smith form.

For a middle cycle multiply by $f^4$ and subtract a boundary
to clear the nonpivot coordinates. What remains is a
cycle on the pivot coordinates, killed by a further $f^4$
by their valuation bounds. This proves the exponent eight.
If $r<5v(f)$, $U$ itself receives the indicated action of
$R_0$, so \eqref{eq:kill} applies directly. This covers
$4v(f)<r<5v(f)$ where $f^4$ need not vanish on $U$.
The bounded ranks give lengths $O(1)$ in degrees two and
three. Euler gives the asserted length in degree one.

\begin{remark*}[Two uses of the Smith bounds]
Over $A=V/(\varpi^9)$ put $f=\varpi$ and consider in
degrees one to three
\[
      A\xrightarrow{\binom{\varpi^5}{\varpi^4}} A^2
        \xrightarrow{(\varpi^4,\,0)} A .
\]
Modulo $f^5$ the two higher groups are killed by $f^4$.
At full precision $e_2$ and $f^5e_1$ are cycles and
$f^4[e_2]=[-f^5e_1]$. A boundary with second coordinate
zero must have multiplier divisible by $f^5$, so its first
coordinate also vanishes. Hence $f^7[e_2]\ne0$ whereas
$f^8[e_2]=0$. The two Smith bounds alone can thus require
both multiplications.
\end{remark*}

\stage{From obstructions to conormal functionals}
Write $x:R\to V$ for the axis or arc in this calculation
and let $R$ act on $U$ by reduction of $x$. Fix an
$R$-linear map $\lambda:J_R/J_R^2\to U$. For any such
map $\nu$ define the pushout
\[
 A_\nu=\big((P/J_R^2)\ltimes U\big)/
         \{(b,-\nu(b)):b\in J_R/J_R^2\},
\]
with square-zero ideal $U$. This ring is finite as a
$P$-module, complete and local, with $D$-structure through
$P$. Apply the map $(p,u)\mapsto(p,f^8u)$ to obtain
\begin{center}
\pdfbookmark[5]{Diagram. A map of the two lifting problems}{diagram-extension}
\phantomsection\label{map:extension}
\begin{tikzpicture}
 \foreach \x/\n/\v in {0/a/0,1.65/b/U,4.65/c/{A_\lambda},7.65/d/R,9.3/e/0}
  \node (\n) at (\x,0) {$\v$};
 \foreach \x/\n/\v in {0/aa/0,1.65/bb/U,4.65/cc/{A_{f^8\lambda}},7.65/dd/R,9.3/ee/0}
  \node (\n) at (\x,-1.48) {$\v$};
 \foreach \i/\j in {a/b,b/c,c/d,d/e,aa/bb,bb/cc,cc/dd,dd/ee}
   \draw[arr] (\i)--(\j);
 \draw[arr] (b)--node[lbl,left]{$f^8$}(bb);
 \draw[arr] (c)--(cc);
 \draw[arr] (d)--node[lbl,right]{$1$}(dd);
\end{tikzpicture}
\end{center}
To keep this map of kernels on a finite diagram, choose
$h$ so that the $h$th powers of both maximal ideals meet
$U$ in zero and $\mathfrak m_R^h U=0$. This follows from
Artin--Rees and finite length. Both powers map onto
$\mathfrak m_R^h$, so quotienting the middle rings and $R$
by these powers leaves the left vertical arrow unchanged.

Use the same reduction $R\to R/\mathfrak m_R^h$ in both
rows. Transport the whole diagram by
Lemma~\ref{lem:marked-group}, prescribing both lifts from
$D$ at the old and temporarily framed early places. Since
the lifts correspond and the right vertical arrow is the
identity, the lower obstruction is $f^8$ times the upper.
It vanishes by the estimate at this precision. Transporting
back gives a $D$-map
\[
       \sigma:R\longrightarrow
       A_{f^8\lambda}/\mathfrak m_{A_{f^8\lambda}}^h
\]
lifting that reduction. Here the finite test must keep the
arrows, since comparing the two sets of lifts separately
would give no relation between their obstruction classes.

Subtract $\sigma\circ(P\to R)$ from the natural map of
$P$ to the lower middle ring at depth $h$. The maps agree
on $D$ and coincide modulo the square-zero ideal $U$.
The difference is a continuous $D$-derivation whose
restriction to $J_R/J_R^2$ is $f^8\lambda$ by the pushout
formula. For $b=\# X$ the relative conormal map here is
\[
 L_x=(J_R/J_R^2)\otimes_{R,x}V
       \xrightarrow{\ \partial_X\ } V^b .
\]
Thus the cokernel of its $U$-dual is killed by $f^8$ for
all $r$. By Smith form $\partial_X$ is injective over
$\operatorname{Frac}V$, since a free kernel direction would
supply functionals of arbitrarily large order in these
cokernels.

\stage{Computing the relative rank}
For the cokernel use $U[\epsilon]/\epsilon^2$ with reduction
$x\bmod\varpi^r$ and $D$ constant in $\epsilon$. Differentiating
the equations identifies the lifts with
$\operatorname{Hom}_V(\operatorname{coker}\partial_X,U)$.
They are $C^1_{\rm rel}$ on a late stage by the simultaneous
finite test, with the comparison frames and variations of
the later rule in \S\ref{sec:marks}. Their length is
$\operatorname{rank}_V(\operatorname{coker}\partial_X)r+O(1)$,
so the rank is $m_B-6s$.

Choose rows forming a basis of the conormal space at the
generic point of $x$. Nakayama makes them generators of
the localized ideal, with an invertible relative Jacobian
minor of that size. The map $D\to D[[X]]$ is regular by
polynomial extension and completion of an excellent local
ring. In each geometric fibre where this minor and the
denominators for the generators are units, the rows are
independent in the cotangent space. The partial derivatives
extend to the localized fibre and kill squares of the
maximal ideal modulo that ideal. Thus the rows form part
of a regular system of parameters. The fibrewise regular
sequence criterion \cite[Tag 00MG]{Stacks} gives a flat
quotient with geometrically regular fibres. The same minor
and cleared denominators give this argument over a complete
Noetherian old base through the point.

We had temporarily included $17m_A$ early coordinates in
the base. Move them into the relative presentation and
remove the $16m_A$ free frame changes. This gives
\[
                 (m_B-6s)+17m_A-16m_A=m-6s .
\]
Equivalently cut the frame coordinates at their given
values. The new rows are independent on relative tangent
spaces by freeness of the changes of frame.

\proofpart{arc-component}{V. The component over an old condition}
Take a complete Noetherian geometrically integral local
condition $D_0$ with the given residual point, extending
coefficients if necessary. Its old coordinates on the
arc are constant at that point, including extra parameters.
The finite normalization of $D_0$ is local by completeness
and integrality. Its residue field cannot increase. Otherwise
Hensel would lift the separable generators of the larger
finite residue field and the normalization would split
after unramified coefficient extension. Passing to the
fraction field would contradict geometric integrality.
The same proof applies over the residue field for a
characteristic-three condition. At the arc the base change
stays local since the closed fibre of normalization is
local Artin with unchanged residue field.

Regularity of the relative map over the normal base gives
a normal local ring, hence a domain. By flatness the original
local ring embeds in it. This proves uniqueness of the
component through the arc. Write $b'$ for the number of
relative variables after base change and frame removal.
At the arc the independent rows of part~IV are a regular
sequence of length $b'-(m-6s)$. This is the height of the
selected component prime in the power series ring over
$D_0$, since localization at the arc preserves all primes
below it. Catenarity of the complete local domain gives
component dimension $\dim D_0+m-6s$.

For any axis satisfying the condition, take its domain
factor of $B$ and extend the old coordinates, including
extra ones, as constants. The kernel of the map to this
domain lies in both the axis prime and the arc prime.
They therefore lie on a common component, necessarily
the unique one through the arc.
\end{proof}

\subsection{A single section for different old conditions}
In \S\ref{sec:saturation} two orderings will describe the
same old matrices. We must be able to fill in the remaining
coordinates in exactly the same way for both orderings.
We do this by solving the unrestricted equations before
specifying the extra data.

\begin{lemma}[One section for all applicable conditions]\label{lem:arc-section}
\resultbookmark{3}{Lemma}{One section for all applicable conditions}
For any analytic family of old data on a closed polydisc,
strictly inside the residual tube, the unrestricted map has
a section over that family after a finite scalar extension.
Its Gram determinant and a relative Jacobian minor are nonzero
everywhere. At a point of the family the section belongs
to the selected component for \emph{every} applicable old
condition, with any compatible extra coordinates at that
point. These extra coordinates need not vary analytically.
\end{lemma}
\begin{proof}
Use the unrestricted presentation with temporary frames
removed. Lift the arc coordinates to $t\mathcal O[[t]]$
and keep the free columns fixed by these lifts. Choose
$N$ greater than twice each arc order of the relative
Jacobian minor, the denominator expressing the other
equations in its rows, and the Gram determinant. On the
disc with $R'=\mathcal O_E\langle U_1,\ldots,U_b\rangle$,
all old deviations lie in $\pi_E R'$ after finite extension.
This follows from the Gauss norm bound for the finitely
many centred generators and gives a continuous map from
the old ring to $R'$ in the $\pi_E$-adic topology.

To retain the arc while varying the old coordinates use
\[
 R'[[t,y]]/(t^Ny-\pi_E).
\]
This remains a domain after finite extension $E'/E$
and evaluation at a point with $\pi_E$ kept fixed. Give
$\pi_{E'},t,y$ weights $N+1,e,e$ with $e=e(E'/E)$.
The initial form $T^NY-cP^e$ is prime. The three chosen
functions are powers of $t$ times units and the initial
errors belong to $t^Ny$.

\stage{Correcting the dependent coordinates}
For the square Jacobian block $J$ of the selected equations
in the remaining variables write $\det J=t^h u$ with $u$
a unit. If the error vector is $t^qy\,v$, take
\[
          \Delta=-t^{q-h}y\,u^{-1}\operatorname{adj}(J)v .
\]
Then $J\Delta=-t^qy\,v$. The new error is at least
quadratic in $\Delta$, hence belongs to $t^{2(q-h)}y^2$.
Starting from $q=N>2h$ the exponent increases strictly.
By the choice of $N$, $q-h$ exceeds every order specified
above. The leading terms of the minor, denominator and
Gram determinant therefore survive. Completeness gives a
solution of the selected equations. Multiplying any
remaining equation by the surviving denominator puts it
in their ideal, and cancellation in the domain finishes
the solution.

\stage{The same point on every applicable component}
Each correction is divisible by $y$. Modulo $(y,\pi_{E'})$
we recover the original arc, also after adding any extra
constant coordinate at a disc point. After finite extension
choose $t_0$ with $|\pi_E|<|t_0|^N<1$, so we may specialize
$t=t_0$. Before specializing at a point valued in $E'$,
the map to $\mathcal O_{E'}[[t,y]]/(t^Ny-\pi_E)$ extends
to each applicable old base using the extra coordinates
as constants. Both the arc and the section point factor
through this domain. By part~V of Proposition~\ref{prop:arc}
the common component must be the selected one. The solution
of the equations used none of these extra coordinates.
Thus the same lifts, columns and $t_0$ give the same
global point for both descriptions.
\end{proof}

\section{The local components used in the comparison}\label{sec:labels}
\running{Local components}
Proposition~\ref{prop:arc} applies over a geometrically
integral old local condition. We now construct these
conditions and identify the germs at the surface. Two
local fields enter. Over a completion $K$ of $T$ we need
conditions for the definite group. Over $k=L_v$ we have
the original symplectic problem. Restriction and the common
twist relate them, with a further difficulty in S. The
flag on the automorphic side may have no counterpart at
the surface.

\subsection{The crystalline component with interior slopes}
Let $K$ be a completion above three as in \S\ref{sec:definite},
$n=[K:\mathbf Q_3]=ef$ with ramification index $e$ and
residue degree $f$. Use actual trivial residual matrices.
For $a=1,2$ let $B_a$ be the flat reduced closure in the
framed crystalline ring of points of labelled numbers
$(0^a,1^a)$ and slopes strictly between zero and one.

We claim that $B_a$ is geometrically integral of dimension
$1+4a^2+na^2$ and formally smooth after inverting three.
Smoothness of a characteristic-zero germ will refer to
the lifting criterion on its completion at a finite
extension point. We connect the reductions of the interior
points on a regular lattice model. Then we prove local
constancy of the two endpoint multiplicities in characteristic
zero to identify precisely which component we found.

\stage{The height-one convention}
Apply \cite[Thms.~3.2, 5.2(1), Props.~4.2, 4.4.2--3]{Kim}
to $V^\vee$ in the positive cyclotomic convention. Trivial
reduction satisfies the ramification hypothesis. The
framed height-one problem for the uniformizer tower has
the same generic fibre, over which the projective lattice
model is an isomorphism.

The functor of \cite[(2.2.2)]{Kim} includes a twist by
$\varepsilon$ at height one. Thus the underlying \'etale
module before twisting corresponds to
$V^\vee\varepsilon^{-1}$. It still has trivial reduction
since $\mu_3\subset K$. Its slopes are $1-s$ for slopes
$s$ of $V$, interchanging the endpoints. After inversion
the return modulo the lattice variable $u$ gives crystalline
Frobenius up to cyclic indexing by
\cite[(2.1.9), Prop.~2.1.10]{Bartlett}. The Frobenius
pullback there shifts the starting unramified index.

\stage{Intermediate lattices}
Over a splitting coefficient ring factor the Eisenstein
polynomial at each unramified index $j$ into
$u-\varpi_{j,i}$ for $1\le i\le e$. From $M_j$ to the
linearized Frobenius image of $\varphi^*M_{j-1}$ add a
descending chain with successive locally free rank-$a$
quotients killed by $u-\varpi_{j,i}$. These are projective
flags in the finite flat cokernel of
\cite[Lem.~2.4.2]{Kim}.

After inverting three the linear factors are pairwise
comaximal. The Chinese remainder decomposition of the
cokernel commutes with base change. The $i$th quotient
must be exactly its $u=\varpi_{j,i}$ part, giving uniqueness
also on Artin rings. Its rank counts elementary divisors
of exponent one since the only exponents are zero and one.
By \cite[Prop.~2.1.10(2)]{Bartlett} this is
$\dim\operatorname{Fil}^1$ at that embedding. The model
with flags thus gives the prescribed generic type on
points and completed local rings.

To lift a closed-point object across a small extension,
lift the free lattices and the successive Grassmann
quotients first. In an adapted basis each step multiplies
$a$ basis elements by $u-\varpi_{j,i}$, so the kernels
remain free. Lift the Frobenius isomorphisms onto the last
lattices independently. Inverting $u$ and applying the
\'etale module equivalence of \cite[\S2.4.1]{Kim} gives
the lifted representation, whose frame we lift as well.
The framed representation is allowed to vary. Multiplying
the successive factors shows that the last lattice contains
the Eisenstein multiple of the first, preserving height
at most one.

Thus the closed-point completions are formally smooth over
the splitting integers. Properness over the local base puts
all closed points over its closed point, and every point
specializes to one of them. Localization gives regularity
everywhere. The irreducible components are open and closed,
and each meets the generic fibre by flatness.

\stage{Connected fibres of the flag map}
Let $\overline{\mathbb F}$ denote the algebraically closed residue field
at a geometric point of the closed fibre. The rational modules
are $\overline{\mathbb F}((u))^{2a}$ with arrows taking $u$ to $u^3$
and fixing $\overline{\mathbb F}$. For a quotient $Q$ of length $ea$ killed by
$u^e$ the first flag choice is a codimension-$a$ subspace
$Q'$ satisfying
\[
                    uQ\subset Q'\subset\ker u^{e-1}.
\]
There are at least $a$ Jordan blocks and at most $a$ of
length $e$. Thus the choices form a nonempty Grassmannian.
The new $Q'$ has length $(e-1)a$ and is killed by $u^{e-1}$.
Induction and properness of the projections give connected
fibres on forgetting the flags.

\stage{Bounds from the two endpoint slopes}
Put $c=e/2$, $h=c/2$. An interior point specializes to
a lattice with nilpotent return modulo $u$, and so does
its height-one dual. We claim
\[
            u^{c-1}M^0\subset M_j\subset u M^0,\qquad
                     M^0=\overline{\mathbb F}[[u]]^{2a}.
\]
Iteration of the return would take a pole to poles of
unbounded order in the same lattice. Once poles are excluded,
a nonzero constant term would remain nonzero on iteration,
contradicting nilpotence modulo $u$. This proves the
right inclusion.

In the rational trivialization choose a basis matrix $P_j$
of $M_j$, so $F_j=P_j^{-1}\varphi(P_{j-1})$. The dual
basis $u^cP_j^{-t}$ has arrow
\[
  (u^cP_j^{-t})^{-1}\varphi(u^cP_{j-1}^{-t})
                    =u^{2c}F_j^{-t}=u^e F_j^{-t}.
\]
It is integral by height one and gives the height-one dual
arrow up to the unit in the reduced Eisenstein polynomial.
The unit does not affect nilpotence modulo $u$. Applying
the right inclusion to $u^c M_j^\vee$ and dualizing gives
the left inclusion.

\stage{A diagonal limit}
Forget the flags and record the images of the lattices in
\[
                 uM^0/u^{c-1}M^0 .
\]
The colength $m_j$ in $M^0$ satisfies $3m_{j-1}-m_j=ea$
by the Frobenius cokernel length. Cyclicity gives $m_j=ac$.
In the product of the corresponding Grassmannians impose
$u$-stability and
\[
              u^e M_j\subseteq\varphi^*M_{j-1}
                          \subseteq M_j .
\]
These are closed incidence conditions. Work modulo $u^b$
for $b\ge\max(3(c-1),e+c-1)$, so all three lattices contain
$u^b M^0$. They are formed by inverse image, multiplication
and Frobenius pullback of the given subspaces. This last
operation uses $u\mapsto u^3$ with fixed coefficients,
giving three copies in the residue classes of exponents
modulo three, truncated at $b$.

Act on every row by one diagonal torus with pairwise
distinct weights on the $2a$ coordinates, using a common
one-parameter subgroup. Frobenius fixes the coefficient
parameter and commutes with the action. Projectivity gives
a limit at zero. At this fixed point each subspace splits
by coordinate, and $u$-stability on one coordinate forces
a terminal string of powers of $u$. Thus we have joined
the specialization in a connected orbit closure to a
diagonal lattice with basis entries $u^{A_{ji}}$. Its
conditions are
\[
  1\le A_{ji}<c,\qquad 0\le s_{ji}=3A_{j-1,i}-A_{ji}\le e,\qquad
                    \sum_i A_{ji}=ac,
\]
where the sum follows also from $\sum_i s_{ji}=ea$
and cyclicity.

\stage{Connecting every diagonal point to the balanced one}
Each row has mean $h$. Choose a row $j$ maximizing the
positive deviation $\sum_i(A_{ji}-h)_+$, equal to the
absolute negative deviation. If this is positive, there
are indices $i,k$ with
\[
      A_{ji}>h,\quad s_{ji}<e,\qquad
      A_{jk}<h,\quad s_{jk}>0 .
\]
If every entry above $h$ had $s_{ji}=e$, then at each
such index
\[
             A_{j-1,i}-A_{ji}=(e-2A_{ji})/3>0 ,
\]
since $A_{ji}<c=e/2$. This makes the preceding positive
deviation larger. If all entries below $h$ had $s_{jk}=0$,
we would have $A_{j-1,k}=A_{jk}/3$ there and a larger
negative deviation.

Decrease $A_{ji}$ by one and increase $A_{jk}$ by one.
The incoming $s_{ji},s_{jk}$ change by $+1,-1$. The
outgoing values change by $-3,+3$, allowed by the bounds
$1\le A_{j+1,l}\le2h-1$ since
\[
 \begin{aligned}
 s_{j+1,i}&\ge 3(h+1)-(2h-1)=h+4\ge3,\\
 s_{j+1,k}&\le 3(h-1)-1=3h-4\le e-3 .
 \end{aligned}
\]
This move occurs on a projective line. The sum of the two
lattices modulo their intersection is two-dimensional and
killed by $u$. Intermediate lines give lattices of the
same colength. Since $f>1$, the other ends of both adjacent
arrows stay fixed. For the incoming inclusion both lattices
lie between the same fixed bounds. For the outgoing inclusion
the same holds after Frobenius pullback, which preserves
intersection and sum by flatness. Thus the entire line
satisfies both inclusions. Each move decreases the total
positive deviation by one. Iterating reaches $A_{ji}=h$
everywhere.

\stage{Lifting connectedness back to the model}
Take two interior points over a common finite extension
and use properness to extend them to the valuation ring.
In the geometric closed fibre the curves just constructed
connect their images after forgetting flags to the same
balanced lattice. All lattices on the curves admit flags
by the calculation with $Q$.

The inverse image of each connected joining curve is
connected. A decomposition into disjoint open and closed
pieces would have closed images by properness. Those
images could not meet by connectedness of the flag fibres.
This also connects all flag choices at a common endpoint.
Thus the two specializations lie in one connected subset
of the full closed fibre. Since the total model is regular
with open and closed components, the image lies in one
irreducible component, as do both valuation-ring maps.
Its generic fibre is open in an integral scheme, so our
two original points lie on one component after inversion.

\stage{Excluding slopes zero and one}
The connectedness argument puts the interior points on
one generic component. We must still exclude other points
on that component. In a crystalline $V$ with numbers in
$\{0,1\}$ the two endpoint multiplicities are the ranks of
\[
                 (V^\vee)_{I_K},\qquad (V\varepsilon)_{I_K}.
\]
For the first module dualize to $V^{I_K}$. The slope-zero
submodule has Newton number zero and all induced Hodge
numbers are nonnegative. Weak admissibility forces their
sum, hence each number, to vanish. The subobject inequalities
still hold. Thus this submodule is weakly admissible with
filtration concentrated at zero and gives an unramified
representation. Conversely $V^{I_K}$ is unramified of
slope zero. For the other endpoint replace $V$ by
$V^\vee\varepsilon^{-1}$.

In a short exact sequence of these crystalline objects
return polynomials multiply, so the slope-zero multiplicity
is additive. Together with left exactness this proves
exactness of inertia invariants on such objects.

\stage{Local constancy on the framed ring}
Every map from the framed crystalline ring to a finite
local $E$-algebra $A$ gives a crystalline $V_A$ of these
weights, also for nonreduced $A$, by
\cite[Thms.~6.4, 6.6(2)]{WE}. For a finite $A$-module $D$
let $D^*=\operatorname{Hom}_E(D,E)$. Then
\[
 \big((V_A^\vee)_{I_K}\otimes_A D\big)^*
              \simeq (V_A\otimes_A D^*)^{I_K}.
\]
On the right the representations are crystalline as quotients
of finite sums of $V_A$. Exactness of invariants just proved
and freeness of $V_A$ make the right side exact in $D$.
This proves flatness and hence freeness of the first
coinvariant module. Apply the same argument to
$V_A^\vee\varepsilon^{-1}$ for the second. Compare
\cite[Lem.~5.1.2]{Kim} for the unramified quotient.

Coinvariants are finite and commute with base change.
Lifting one residue basis through all Artin quotients of
a completed local ring proves freeness there. Faithfully
flat completion gives local freeness at the original
maximal ideal. The calculation also applies to the framed
tests of Lemma~\ref{lem:period-test} before any projective
image. Both ranks are locally constant. Since they vanish
at an interior point, the component found above has only
interior points. Finite extension points are dense on
every generic component by the Jacobson property, so the
interior locus is exactly one component. Repeat after any
finite extension of the splitting field and take flat
closure to get geometric integrality of $B_a$.

\stage{Dimension and a point with scalar return}
Use period frames. There are $f$ invertible matrices of
size $2a$, an $a$-plane in dimension $2a$ for each of the
$n$ embeddings and a representation frame. Removing the
$f$ period frames gives
\[
  1+f(2a)^2+na^2+(2a)^2-f(2a)^2=1+4a^2+na^2 .
\]
These count infinitesimal parameters because filtered
Frobenius lifts over Artin rings stay weakly admissible
by successive extension and the exact equivalence preserves
freeness. For a point take $H^1(E_0)^{\oplus a}$. The
count $\#E_0(\mathbf F_3)=4$ gives polynomial $X^2+3$.
Since $4\mid f$, the return is the scalar $3^{f/2}$.

\subsection{Ordered extensions of the blocks}
Use reciprocity taking uniformizers to geometric Frobenius.
On units take the indicated characters on the free part
with prescribed compatible torsion values.

\begin{lemma}[Dimensions of the ordered local images]\label{lem:old-labels}
\resultbookmark{3}{Lemma}{Dimensions of the ordered local images}
In the framed four-dimensional problem record a stable flag
with the ordered factors in the table. Take the reduced
projective image retaining the indicated unit data.
\[
\begin{array}{c|l|l|c}
 &\text{factors}&\text{units}&\text{relative dimension}\\ \hline
 {\rm O}&\text{four characters}&\text{all}&16+10n\\
 {\rm P}&\text{line},W,\text{line};\ W\varepsilon\in B_1
                                      &\text{outer}&16+8n\\
 {\rm S}&W_1,W_2;\ W_i\theta_i^{-1}\in B_1
                                &\theta_1,\theta_2&16+8n
\end{array}
\]
Here $\theta_i$ are one on the uniformizer. All three images
are flat and geometrically integral. They are smooth at a
point if, at each embedding, all labelled Hodge numbers of
each block are at least two less than those of the next block. In O also recording the four uniformizer
values gives a finite surjective refinement. Its completed germ
is geometrically integral when some inertia element separates
the first plane from the last two characters.
\end{lemma}
\begin{proof}

\stage{When the extension equations lose rank}
Use the Demushkin presentation of the maximal pro-three
quotient in \cite[\S4]{KKL} with inverse generators. The
commutator in \cite[\S2]{KKL} is $g^{-1}h^{-1}gh$.
Inverting each generator gives the relation on $n+2$
generators
\[
 R=x_1^{-Q}\prod_i x_i y_i x_i^{-1}y_i^{-1},\qquad
 Q=|\mu_{3^\infty}(K)|.
\]
To attach a block at either end take a cocycle with
coefficients in $M=\operatorname{Hom}(\text{right},\text{left})$
of rank $b$. Its generator values $Z$ must satisfy
$LZ=z(R)=0$, a system of $b$ scalar rows. We show that
the rows lose rank exactly when $M$ admits a quotient
$\varepsilon$.

Let $X_i,Y_i$ be the generator actions. Transport a left
annihilator $\lambda$ of $L$ through the prefix before
the $i$th commutator to a row $l$. With
$C_i=X_iY_iX_i^{-1}Y_i^{-1}$ the cocycle rule gives
\[
 z([x_i,y_i])=(1-X_iY_iX_i^{-1})z(x_i)+(X_i-C_i)z(y_i).
\]
The columns for $i>1$ therefore give
\[
      l X_iY_iX_i^{-1}=l,\qquad l X_i=lY_i^{-1}.
\]
These yield $lX_iY_i=lX_i$ and $lX_iY_i=l$, so $X_i,Y_i$
both fix $l$. Work backwards through the commutators using
the full relation. Each such $l$ equals $\lambda$ and
$\lambda X_1^{-Q}C_1=\lambda$. The first $y$ column gives
$\lambda X_1^{1-Q}=\lambda$. The geometric sum left after
factoring $X_1-1$ is invertible at the identity since
$1-Q$ is a unit. Hence $\lambda X_1=\lambda$ and the
first $x$ column gives $\lambda Y_1=(1-Q)\lambda$.
Conversely these equations annihilate all the columns.

To identify this character note that the action on
$\mu_{3^r}$ and a cocycle together factor through the
pro-three quotient, since $\mu_3\subset K$. Kummer theory
gives
\[
 \#Z^1(G_K,\mu_{3^r})
 =\#\big(K^\times/(K^\times)^{3^r}\big)
                     \frac{3^r}{|\mu_{3^r}(K)|}
 =3^{r(n+2)} .
\]
This counts all assignments to the generators. For the
cyclotomic character the relation imposes no condition
on a cocycle at any precision. Hence the character found
by the row calculation is $\varepsilon$.

\stage{Codimension of the rank drop}
Let $l$ now count the independent scalar parameters of
the new block. The steps are
\[
\begin{array}{c|l|l}
 &\text{order of assembly}& (b,l)\text{ at successive steps}\\ \hline
 \mathrm O & \text{from the left}
             &(1,n+1),(2,n+1),(3,n+1)\\
 \mathrm P & \text{middle, then left, then right}
             &(2,n+1),(3,n+1)\\
 \mathrm S & \text{from the left}&(4,n)
\end{array}
\]
The scalars are values on $n$ free unit generators and,
for a line, on the uniformizer. In S take the free unit
values of $\theta_2$ with $W_2\theta_2^{-1}$ fixed.

At a rank drop evaluate the quotient $\varepsilon$ on a
reciprocity lift for each variable. That scalar or its
inverse must occur as an eigenvalue of the remaining
tensor matrix with the specified twist. The latter is
independent of all $l$ variables. Its characteristic
polynomial gives a monic degree-$b$ equation, also for
an inverse since the constant coefficient is a unit.
Trivial reduction makes it distinguished in the centred
coordinate. Successive monic division gives a locus finite
over the base omitting all $l$ coordinates. Thus before
imposing the $b$ rows the rank drop has codimension at
least $l$, also in mixed characteristic. At each step
$l>b$.

\stage{Full rank at every generic point}
On a completed flag chart the completed product of the
independent flat geometrically integral bases is
geometrically integral by \cite[Lem.~1.4]{ThorneR}. Call
the preceding reduced base with the new diagonal variables
$A$, integral by induction. Put $B=A[[Z]]$, $I=(LZ)$.
Every minimal prime $\mathfrak p$ over $I$ has height at
most $b$. Thus some maximal minor $\Delta$ lies outside
$\mathfrak p$.

To prove $\mathfrak p\cap A=0$ first contract to
\[
                 B_0=A[Z]_{(\mathfrak m_A,Z)} .
\]
The contraction is minimal over the equations by flatness
and going down for completion. In $B_0[1/\Delta]$ linear
elimination gives a localization of a polynomial ring over
$A[1/\Delta]$. Its unique minimal prime contracts to zero
on $A$. Doing the elimination here avoids substituting
fractions with unbounded denominators in formal series.

\stage{Uniqueness after completion}
The substitution $Z\mapsto(1+T)Z$ preserves $I$ and
permutes the minimal primes in $B[[T]]$. These are exactly
the extended minimal primes since power series extension
preserves domains. Modulo $T$ the substitution fixes each,
so the permutation is trivial. For
$g=\sum_j g_j(Z)\in\mathfrak p$ written in homogeneous
pieces we have
\[
             \sum_j(1+T)^j g_j(Z)\in\mathfrak p[[T]].
\]
Modulo $\mathfrak m_B^r$ only $j<r$ occur. Comparing
coefficients downwards from $T^{r-1}$ gives
$g_j\in\mathfrak p+\mathfrak m_B^r$, hence $g_j\in\mathfrak p$
by varying $r$. In particular $g_0=0$ by contraction to
$A$, so all minimal primes lie in $(Z)$.

The completion of $(B/I)_{(Z)}$ is
$\operatorname{Frac}(A)[[Z]]/(LZ)$, a power series ring
in $(n+1)b$ variables by full rank. Faithful flatness
and the preceding containment give a unique minimal prime
in $B/I$, of height $b$ in $B$. Reduction thus adds
$(n+1)b$ variables without a vertical component. This
works over every finite coefficient extension.

For block sizes $n_i$ write $b_{\rm tot}=\sum_{i<j}n_i n_j$.
The flag contributes $b_{\rm tot}$ more dimensions beyond
$(n+1)b_{\rm tot}$ for the extensions. The totals are
\[
\begin{array}{c|ccc}
 &\text{diagonal}&b_{\rm tot}&\text{total}\\ \hline
 \mathrm O &4+4n&6&4+4n+6(n+2)=16+10n\\
 \mathrm P &6+3n&5&6+3n+5(n+2)=16+8n\\
 \mathrm S &8+4n&4&8+4n+4(n+2)=16+8n .
\end{array}
\]
In O the flagged space is normal even before reduction.
The initial character rings are regular. The height
calculation makes the $b$ equations at each step a regular
sequence over the preceding complete intersection, giving
$S_2$. At full rank the polynomial localization above is
followed by the regular map of completion of an excellent
ring. Thus points with full rank throughout are regular.
At the last step with a rank drop, catenarity gives
codimension at least $l-b\ge2$. All subsequent full-rank
steps are flat there. This gives $R_1$ and proves normality
inductively by Serre's criterion.

\stage{From charts to the image}
Complete the proper flag scheme along the closed fibre.
The framed crystalline ideals are invariant under integral
change of basis, also for universal invertible matrix
variables, by flat reduced closure and the finite extension
point criterion of \cite[Lem.~4.17]{WE}. Glue and use
formal existence. Zero extensions are available everywhere,
so the support of the closed fibre is the full connected
partial flag variety. Properness and the integral charts
give geometric integrality after reduction.

At separated points disjoint Hodge numbers force uniqueness
of the flag and vanishing of vertical tangents. Their
separation even after cyclotomic twist keeps the rows of
the extension equations of full rank. Proper quasi-finiteness
and Nakayama identify the image locally with this smooth
chart. Such points exist by the elliptic example with
separated scalar twists. The dimension of the image is
therefore the dimension just calculated.

\stage{Recording the uniformizer values in O}
The four extra values are roots of the characteristic
polynomial of a uniformizer lift. Forgetting them is finite
and surjective by construction from the same proper flag
scheme. At a point with the stipulated inertia separation,
the front plane $U$ is the sum of the two prescribed
generalized eigenspaces with multiplicity. For the complete
characters $\psi_i$ and ambient representation $V$ the
possible lines on the two sides are parametrized by
\[
  \mathbf P\operatorname{Hom}_{G_K}(\psi_1,U)
        \ \times\
  \mathbf P\operatorname{Hom}_{G_K}(\psi_3,V/U).
\]
Determinants force the complementary characters. The product
is nonempty and connected also at coincidence of two
characters on one side.

Complete the refined image at this point. The proper source
stays normal since completion of the excellent local base
is regular. Each component meets the closed fibre. Its
connectedness thus makes the normal source integral.
The base injects into the global functions of the source
by the scheme-theoretic image construction and flat base
change. Hence the base is integral. The proof works over
every finite extension of the point field.
\end{proof}

\stage{Matching the weight variables}
Over $\Lambda$ use \eqref{eq:block-coordinate} for the
unit data of Lemma~\ref{lem:old-labels}. With
$N=N_{K/\mathbf Q_3}$ the lists are
\[
\begin{array}{c|l}
 \mathrm O&\kappa_1,\ \kappa_2N^{-1},\
                   \kappa_3N^{-2},\ \kappa_4N^{-3}\\
 \mathrm P&\kappa_1,\ \kappa_4N^{-3}\\
 \mathrm S&\theta_1=\kappa_1,\quad \theta_2=\kappa_3N^{-2}
                   \quad\text{on units}.
\end{array}
\]
In P the middle block has $\kappa_2=\kappa_3=1$ and
first number one, so we remove the twist $\varepsilon^{-1}$.
In S extend both $\theta_i$ to $K^\times$ by the value
one on a uniformizer. The preceding dimensions already
include the varying compact characters.

\stage{Equations on the determinant space}
We will test these images at finite extension points on
the determinant source of Lemma~\ref{lem:period-test}
where $H\ne0$. Add the stable flag and character equations
to the projective cyclic quotient. On formal charts the
untwisted two-dimensional blocks have the determinant
of the trivial representation residually. At every residual
geometric point each matrix acts unipotently and the twists
reduce to one. Hence the differences of characteristic
coefficients are topologically nilpotent, even if the
block matrices are nontrivial modulo the maximal ideal.

Use the local framed determinant criterion of
\cite[Thms.~6.1, 6.4, 6.6]{WE} on each block. On its
crystalline generic fibre take the open and closed locus
where both endpoint ranks vanish. The reduced horizontal
closures on the charts glue by the field-point test and
regularity of formal localization as in
Lemma~\ref{lem:period-test}. Algebraize by formal existence.
Field-valued flags extend over integers after finite
extension, so properness gives the required closed image.
This gives the point test without requiring a flag to
lift over Artin quotients of the image.

For a lattice with actual trivial reduction, saturated
intersection gives trivially reduced graded pieces and
hence exactly the components above. The separated algebraic
systems on the definite side satisfy the equations.
In S remove the specified scalar twist, correcting its
uniformizer value by an unramified unit twist and keeping
that correction in $B_1$. The nonunit projectors put the
slopes in the interior. Parallel cyclotomic twists are
trivial on local torsion and residually trivial here.

\subsection{The germs at the surface}
Return to the fixed-multiplier symplectic problem over
$k=L_v$. We give local coordinates in the smooth cases.
The two exceptional incidences were treated in
\S\ref{sec:incidence}.
\begin{lemma}[The symplectic germs]\label{lem:target-germ}
\resultbookmark{3}{Lemma}{The symplectic germs}
On $k=L_v$, with fixed symplectic multiplier $\varepsilon^{-1}$,
the framed germs at the surface in O with distinct ordered unit
roots, and in P with its first line and crystalline middle,
are smooth over their compact weights, of dimensions
$10+6d,10+5d$ respectively. In P the general linear image of
Lemma~\ref{lem:old-labels} upstairs is smooth at the restricted
and twisted surface. Away from three pure points are smooth of
framed dimension ten or sixteen in the respective problems.
\end{lemma}
\begin{proof}

In O inertia separates the two halves and the ordered values
distinguish the lines on the front plane. In P the outer
weights before twisting are zero and one. The slopes separate
these characters from each other and from the middle. The
inertia characters at this point fix the weights, so any
competing line or quotient has zero map to or from the
other factors, also after scalar extension. Thus each flag
is unique with zero vertical tangent. We can compute on
the flagged germ.

\stage{The symmetric extension in O}
The front plane $U$ has two independent characters and one
upper cocycle. The character ratio is unramified at the
centre, so duality gives zero obstruction for the cocycle.
The remaining symmetric extension has coefficients in
$\operatorname{Sym}^2 U(1)$. Its possible obstructions
correspond to $i\le j$ with $\alpha_i\alpha_j=1$ for
the unramified roots.

Vary the unramified parts by first-order parameters $t_i$.
The $(i,j)$ product varies by $t_i+t_j$. Cup product with
the original Kummer classes gives the linearized obstruction
\[
                         (t_i+t_j)S_{ij},
\]
where $S_{ij}$ pairs the Kummer class with the unramified
additive character. To see its nonvanishing, use
$N\Phi=q\Phi N$. A back eigenline of root $q/\alpha_j$
maps into the front eigenspace of root $1/\alpha_j$.
By weights only toric roots can pair this way. Their
number is the rank of $N$, so each such map is nonzero.
Distinctness leaves only one possible $i$.

Pull back the extension to that back character and push
out to the $i$th front character. Its monodromy on semistable
periods is the nonzero entry just obtained. Twisting to
make the quotient trivial gives an extension by $E(1)$.
Vanishing of $S_{ij}$ would make it crystalline by the
Kummer calculation of Lemma~\ref{lem:scalar-incidence}.
Thus the parameter $t_i+t_j$ works for a distinct inverse
pair and $2t_i$ for a self-inverse root. Distinctness of
the two roots precludes a diagonal obstruction when there
is an off-diagonal one. Otherwise the diagonal parameters
vary independently. The derivative is onto.

\stage{The central extension in P}
Write the factors before twisting as
$\psi,W,\eta=\varepsilon^{-1}\psi^{-1}$. Slopes and duality
give zero $H^2$ for
$\operatorname{Hom}(W,\psi)$ and $\operatorname{Hom}(\eta,W)$.
The central $\operatorname{Hom}(\eta,\psi)$ is obstructed
only if $\psi^2=1$, when it equals $E(1)$. Multiplication
of block matrices gives the central equation as the
differential of the central cochain plus the cup product
of the adjacent cocycles.

For $\psi^2=1$ write $x,y$ for the adjacent classes.
Composition identifies their modules as Tate duals.
At fixed graded data the derivative is
\[
        (\dot x,\dot y)\longmapsto \dot x\cup y+x\cup\dot y
                    \quad\text{in }H^2(k,E(1)).
\]
Local duality gives surjectivity if either class is nonzero.
In the symplectic problem there is a single adjacent module.
Its alternating pairing into $E(1)$ together with the
degree-one cup sign gives a symmetric perfect pairing $B$
on $H^1$. The derivative of $\tfrac12 B(x,x)$ is
$B(x,\dot x)$, again onto for $x\ne0$. All these changes
fix the compact weights.

If both classes vanish, change basis to kill the two
representatives. Only a toric extremity can have $\psi^2=1$,
so monodromy is nonzero in the centre. Its valuation pairs
nontrivially with the unramified variation of $\psi$, doubled
in the symplectic case. The same calculation applies upstairs
with independent outer characters.

Across any small extension the multiplication defect gives
a relative $H^2$-class. The displayed derivatives vary it
in the kernel of the extension. By local Euler each framed
cocycle of rank $b$ contributes $(d+1)b$ parameters after
cancelling the $H^2$ terms against the parameters used to
kill obstructions. The symplectic counts are
\[
\begin{aligned}
 \mathrm O:\quad &4+2(d+1)+(1+3)(d+1)=10+6d,\\
 \mathrm P:\quad &3+(d+1)+(3+d)+(2+1)(d+1)=10+5d.
\end{aligned}
\]
The first terms count flags, the last terms the extension
modules. In P the fixed-determinant crystalline plane gives
$3+d$ by unramified twisting.

\stage{Away from three}
Local duality reduces $H^2$-vanishing to excluding a map
from the pure Weil--Deligne module to its Tate twist.
For weight $w$ a string of length $r$ has a top vector
of weight $w+r-1$ killed by $N^r$. The target has centre
weight $w-2$. A string there containing weight $w+r-1$
has length at least $r+2$, so $N^r$ is injective on that
weight space. Every top vector must map to zero. This
proves vanishing, also for the fixed-multiplier adjoint
as a direct summand. Local Euler gives the dimensions.

The finite inertial type stays fixed nearby. Wild inertia
is trivial on a fixed finite-index kernel and Frobenius
bounds the orders of tame eigenvalues. Thus unipotent
inertia persists upstairs after the enlargement of
\S\ref{sec:definite}. The final auxiliary extension splits
the old places.
\end{proof}

\section{Support on the component through the arc}\label{sec:matched}
\running{Support on the component through the arc}
There is a distinction between agreeing over the special
fibre and occupying a prescribed component. For example
over $B=\mathcal O[[u]]$ the modules
\[
                 B/(u),\qquad B/(u-\pi)
\]
are flat over $\mathcal O$, have the same dimension and
both reduce to $k$ at the origin. Their horizontal supports
are different.

We face this issue twice. At an old place away from three
we will pass from one component of the trivial type to the
unique component with distinct tame characters, then return
to a prescribed component of the trivial type. To do so
we need the integral comparison of the two modules, a
special prime identifying the desired component, and the
dimension of the support at the generic point of the arc.
The last calculation uses the Gram determinant of
Proposition~\ref{prop:arc} to pass from the characteristic
coefficients acting on definite forms to actual matrices.

There is one further use of the integral comparison in
\S\ref{sec:original}. Setting the parameters of one batch
to zero must recover spherical level there, with the
operators for the other batch still acting. We establish
this before any localization at the arc.

\stage{Levels and types}
Let $e_T$ count the old finite places of $T$, including
those above three. Use spherical level outside the old
and moving sets and Iwahori level at $w_0$ and its copies.
At the remaining old places away from three use the Iwahori
with trivial character or four distinct residue characters
of three-power order. The norm conditions of
\S\ref{sec:definite} ensure existence of these characters.
At three use both the full compact tower and the ordinary
block module with complementary projections constructed
in \S\ref{sec:definite}.

\subsection{An integral identity for traces at a moving place}
Let the residue cardinality be $q\equiv1\bmod 3^N$.
Take the kernel $J$ of the four ordered unit quotients
of order $3^m$ of the upper Iwahori. We let $m$ and
$N-m$ both tend to infinity. Denote right translation by
one residue generator in position $i$ by $\delta_i$,
its reciprocity lift by $I$ and the uniformizer lift by
$\Phi$. Normalize the translations by
\[
 x_1\cdots x_j=q^{j(j-1)/2}[Jt_jJ].
\]
On duals take transposes throughout. For the adjacent
reflection sum $T_i$ define first in characteristic zero
\[
 e_i=3^{-m}\sum_{b=0}^{3^m-1}(\delta_i/\delta_{i+1})^b,\quad
 R_i=(e_i+q^{-1/2}(1-e_i))T_i,\quad E=\sum_{w\in S_4}R_w
\]
with the square root near one. We will use the image
of $E$ integrally. The factor $3^{-m}$ in $e_i$ explains
why room is needed between $m$ and $N$.

\stage{Reflections without denominators}
The adjacent reflection exchanges the two diamonds. In
the two-row coset product $q$ terms return to the identity.
Each remaining term gives a diagonal $(b,b^{-1})$ with
$b$ a nonzero residue followed by $T_i$, the signs lying
in $J$. Grouping by the unit quotient gives the first
relation below, and splitting by $e_i$ the second,
\[
 T_i^2=q+(q-1)e_i T_i,\qquad
 R_i^2=1+(q-1)e_i(1+R_i).
\]
Write the coefficient of $T_i$ in $R_i$ as
$q^{-1/2}+(1-q^{-1/2})e_i$. The choice of square root
makes $1-q^{-1/2}$ divisible by $3^N$. Thus both
$(1-q^{-1/2})e_i$ and $(q-1)e_i$ are integral and divisible
by $3^{N-m}$. This proves integrality of $R_i$ and $E$.

Length-additive products enumerate successive inversion
root groups, with monomial matrices normalizing the diagonal
kernel. This gives the braids for $T_i$. Each inverted
pair contributes its normalizing factor once in a reduced
word, giving the same braids for $R_i$. Conjugate the end
reflection by the length-zero cycle for the affine roots.
The inverses $T_i^{-1}=q^{-1}(T_i-(q-1)e_i)$ and their
affine analogues are integral. Length-zero elements have
their group inverses. Factoring translations gives integral
inverses, and length additivity on the positive cone gives
commutation. Diagonal translations commute with diagonal
units, preserving the ordered diamonds.

Modulo $3^{N-m}$ we have $R_i=T_i$ and $R_i^2=1$.
The monomial operators satisfy the extended affine Weyl
group law and permute both lists $\delta_i,x_i$. Before
reduction pair each word in $E$ with its adjacent left or
right translate of different length. The quadratic relation
gives exactly
\[
      R_i E=(1+(q-1)e_i)E,\qquad E R_i=E(1+(q-1)e_i).
\]

\stage{An integral determinant action before taking the sum}
Put the characteristic coefficients of all words in
$G_{K_{\rm CM}}$ on the original integral modules before
taking the image of $E$. We use three tests.
\begin{itemize}
\item At fixed algebraic level approximate simultaneously
at split good places as in Proposition~\ref{prop:unitary-source}.
\item For the full compact tower choose a weight with
adjacent gaps at least two. Its infinite parameters exclude
longer discrete segments. At any given precision trivialize
the lattice on a deep principal level. Operators away from
three act on copies of the unweighted functions. Descend
by coinvariants.
\item On the weight module use separated algebraic weights.
The strict block slope intervals exclude longer segments.
These weights are Zariski dense by successive one-variable
accumulation with the larger gaps chosen last.
\end{itemize}
Compactness gives simultaneous good approximations.
Freeness and scalar action on each system give integral
identities, also on the multiplicity spaces.

Subtract residual lifts from the finitely many generators
of the determinant source. On the closed fibre the differences
are nilpotent, as tested by the matrix characteristic
polynomials at a separated weight with trivial diamonds and
the prescribed residual polynomials. Thus polynomial
identities pass to convergent formal relations. We obtain
the continuous universal determinant action of
Lemma~\ref{lem:period-test} on the fixed free source,
including the actual local factors of \S\ref{subsec:transfer}.
The conjugate-duality multiplier is $\varepsilon^{-3}$
also on direct sums.

\stage{Coincident characters in the image of \(E\)}
We need divisibility of a trace expression by the differences
of three pairs of diamonds. We first analyze its value
when one such difference vanishes. Work in characteristic
zero and let $p_\theta$ project to an ordered tuple of
diamond characters. Suppose $p_\theta E$ is nonzero. If
two adjacent characters differ, $e_i$ kills both orderings
and
\[
       R_i p_\theta E=p_{s_i\theta}R_iE=p_{s_i\theta}E .
\]
Here $R_i^2=1$, so the exchanged ordering also occurs.
Group equal characters consecutively. Within a block we
have $e_i=1$ and $T_i p_\theta E=q\,p_\theta E$.

Extend each block character by the determinant to the
full integral linear group of that block. After untwisting,
$(1+T_i)/(1+q)$ averages over the minimal parahoric on
Iwahori invariants. The finite Bruhat decomposition shows
that these parahorics generate the block parahoric. Thus
we obtain the compact type with the indicated distinct
characters on the block determinants.

On the dual use the identity for $E R_i$. The type can
then be detected on the original space as well. After the
same untwisting, the average over the whole block parahoric
is $\sum_w T_w/\sum_w q^{\ell(w)}$ for its Weyl subgroup.
A simultaneous $q$-eigenfunctional for the transposed
simple sums is fixed by the transpose of this average.
Thus the average is nonzero. This division is used only
in characteristic zero.

\stage{Excluding monodromy at a coincidence}
The map from $J$-invariants to the Borel Jacquet module
is injective. Averaging over a sufficiently large upper
unipotent kills a vector in its kernel. Translating back
would kill the vector by an invertible strictly positive
translation. The geometric lemma and Langlands classification
for $\mathrm{GL}_4$ thus express the standard module as
induction from character twists of Steinberg representations.

Lift the compact type to this module by exactness. By
Iwasawa decomposition and the finite parabolic double cosets,
a nonzero function has nonzero evaluation at a permutation
representative. Call the inducing blocks rows and the
compact type blocks columns. On a Steinberg row the
intersection requires the column determinant characters
on its occupied subblocks. Restrict to the row Iwahori
and lift to the defining Borel induction. Evaluating at a
permutation on diagonal units forces all columns occupied
by the row to have the same character. The columns have
distinct characters, so the row lies in just one.

After untwisting, that row must have a full compact vector.
For a Steinberg row of length greater than one the defining
induction has just the constants as compact invariants.
They die in the quotient, and compact averaging is exact
in characteristic zero. Thus every row has length one. This gives zero monodromy with the specified inertial
multiplicities. If all four characters differ, the principal
series is irreducible. The same permutation calculation
gives one line per ordered type. Evaluation at the identity
gives $q^{j(4-j)/2}$ times the product of the first $j$
inducing values for $[Jt_jJ]$. Thus $x_i$ is geometric
Frobenius on the indicated inertia line.

\stage{Dividing the output}
For a group-algebra expression expand $\operatorname{tr}$
linearly in word traces. For a word $g$ and vector $v$
we claim the existence of integral $v_i$ with
\[
  \operatorname{tr}\!\left(g\prod_{j\ne i}(I-\delta_j)\right)Ev
            =\prod_{j\ne i}(\delta_i-\delta_j)v_i .
\]
Fix $j\ne i$. Reduce the \emph{output} on the left modulo
$\delta_j-\delta_i$ in the original free module. This order
is essential because the summands of $E$ permute the
diamonds and $E$ may have no action on the quotient.
In characteristic zero this tests just the components of
$Ev$ with $\delta_j=\delta_i$. The factor indexed by $j$
kills the repeated inertia value there. Every other value
has its own factor. By the monodromy calculation the
product kills the entire inertia representation. The
output therefore vanishes on the quotient, first in
characteristic zero and then integrally by torsion-freeness
of the quotient from joint diamond freeness.

We have divisibility by each difference separately. Put
$d_j=\delta_j/\delta_i$ for $j\ne i$. Together with
$\delta_i$ these form another basis of the diamond group.
In the tensor decomposition split each factor as
$\mathcal O[\langle d_j\rangle]=\mathcal O\cdot1\oplus I_j$
with augmentation ideal $I_j$. Membership in
$(\delta_i-\delta_j)$ selects exactly the summands with
$I_j$ present. Intersecting the three conditions selects
their product. This works in the free module before taking
the image of $E$ and proves existence of $v_i$. Uniqueness
at a coincidence is unnecessary.

\stage{Removing the product of differences at finite precision}
For distinct characters
\[
             \prod_{j\ne i}\frac{I-\delta_j}{\delta_i-\delta_j}
\]
projects to the $i$th inertia line with Frobenius value
$x_i$. Summing on the lines gives
\[
 \sum_i f(\delta_i,x_i)v_i=\operatorname{tr}(g f(I,\Phi))Ev,
                      \qquad f=1,X,Y,XY^{-1}.
\]
Put $D_\Delta=\prod_{i<j}(\delta_i-\delta_j)$. For
every integral choice of the $v_i$ satisfying the division
identities above, multiplication by $D_\Delta$ kills the
error in the four sums. The error
vanishes on a distinct tuple and $D_\Delta$ vanishes on
a repeated tuple. Freeness gives the assertion integrally.

Filter by the maximal ideal before substitution. Give
degree one to a coefficient uniformizer, any centred
weight variables and $u_i=\delta_i-1$. The relations
$(1+u_i)^{3^m}-1$ have no terms below degree $m+1$, since
\[
 v_3\binom{3^m}{b}\ge m-v_3(b),\qquad b-v_3(b)\ge1
                   \quad(1\le b\le3^m).
\]
This bound remains valid for uniformizer valuation in
any coefficient extension. In degrees below $m+1$ the
associated graded ring is polynomial and $D_\Delta$ starts
with the degree-six Vandermonde in the $u_i$. In a free
basis a first nonzero error term in degree $j<r$ would
therefore give a nonzero product term in degree $j+6$
once $m>r+6$. This proves the identities to precision $r$.
They pass to every subsequent quotient, even one on which
$D_\Delta$ itself vanishes.

\subsection{The inertia equations and return to spherical level}
Adjoin $Z_v$ for each moving place and impose
\[
 \delta_i(1+Z_v x_i^{-1})=1+Z_v x_i\quad\text{(early)},\qquad
 \delta_i=1+Z_v x_i\quad\text{(later)}.
\]
At total precision $r$ also require $N-m>r+6$, so the
reflection relations and the trace identities are available
at the same precision.

\stage{Freeness after eliminating the diamonds}
With $u_i=\delta_i-1$ the initial forms are $u_i-Z_v C_i$.
Here $C_i$ are the commuting constant matrices of
$x_i-x_i^{-1}$ in the early case and $x_i$ in the later
case. On vector polynomials use
\[
 u^\alpha v\longmapsto\prod_i(u_i-Z_v C_i)^{\alpha_i}v
\]
with the corresponding variable $Z_v$ at each place.
This intertwines coordinate multiplication with the initial
operators. Commutation gives the inverse by changing the
sign. Thus the graded Koszul complex is the one for the
independent $u_i$. Retain coefficients of degree less than
$r-b$ in homological degree $b$, exactly the degree pieces
of that complex below the cutoff. Positive homology vanishes
and degree zero has the original free basis over the base
without diamonds. Lift this basis to get a filtered map from
a free module over the new truncated base. The associated
graded map is an isomorphism and the filtration is finite,
so the map itself is an isomorphism.

\stage{Eliminating the ordered translations}
The reflections now act as a product of symmetric groups.
On the image of the total sum combine the identities for
$1,X,Y,XY^{-1}$. For the early rule the combination is the
trace of $g(I+Z_v I\Phi^{-1}-1-Z_v\Phi)$, and for the
later rule omit the term involving $\Phi^{-1}$. Thus
\begin{equation}\label{eq:mixed}
 \operatorname{tr}(gD_v)=0,\qquad
 D_v=I(1+Z_v\Phi^{-1})-1-Z_v\Phi
 \quad\text{or}\quad I-1-Z_v\Phi .
\end{equation}
The ordered $x_i$ have disappeared. Equation~\eqref{eq:mixed}
uses only the determinant data and $Z_v$, hence makes
sense on the image of the sum.

\stage{The sum at a spherical fibre}
We need the image of this sum to be a free summand compatible
with base change. Already for a single $S_4$ the sum in
the group algebra has $E^2=24E$. We cannot divide by $24$
at three. We will split the maps onto and out of the image
separately.

On the closed fibre, invariance under the adjacent reflections
equals invariance under the minimal parahorics by the
averages $(1+T_i)/(1+q)$. The simultaneous invariants are
the spherical part. Bruhat decomposition identifies the sum
with trace to spherical level followed by pullback.

Over a spherical coset there are
$\prod_{j=1}^4(1+q+\cdots+q^{j-1})$ flags before taking orbits.
Since $q\equiv1\bmod3$, this number is congruent to $4!$
and cannot be used as an averaging denominator. But the
stabilizer $\Gamma$ has order prime to three by the Iwahori
condition at $w_0$. Every orbit length $b$ is therefore a
unit. To lift a $\Gamma$-fixed value $a$, put $a/b$ on a
single orbit of length $b$ in the chosen trivialization and
zero on the others. This equivariant function has trace $a$.

\stage{The direction of the maps on duals}
Use the perfect pairing weighted by reciprocal stabilizer
orders. On a free diamond cover with group $\Delta'$ and
function lattice $\mathcal F$, restriction of a functional gives
\[
 (\mathcal F^\vee)_{\Delta'}\ \xrightarrow{\ \sim\ }\
                          (\mathcal F^{\Delta'})^\vee .
\]
The class of one evaluation pairs to one with the constant
function on each orbit, without an averaging denominator.
This description passes to compatible summands. Setting
the four diamonds to one therefore gives the dual Iwahori
module.

On invariant functions the simple sums are the usual
Iwahori sums. Their double cosets are inverse-stable, so
they are self-adjoint for the weighted pairing. Trace and
pullback are adjoint as well. On the dual the factorization
of the sum is
\[
 (\text{Iwahori})^\vee
 \xrightarrow{\ \mathrm{pullback}^{\,t}\ }
 (\text{spherical})^\vee
 \xrightarrow{\ \mathrm{trace}^{\,t}\ }
 (\text{Iwahori})^\vee .
\]
The first arrow is surjective and the second injective
with split image. In the reverse order the composite is
the index, which need not be a unit. This calculation can
be made before the commuting projections at the other places.

\stage{Lifting the image of the sum}
Lift a basis of the spherical part by applying the sum
to lifts of preimages. Its span splits since the reductions
are independent. For any invariant vector consider its
first nonzero term in the base-adic filtration. Each graded
piece consists of copies of the closed fibre with trivial
action on the monomials. Subtract a combination of the
lifted vectors to cancel this term and repeat. The finite
filtration shows that their span contains every invariant.
The span is in the image of the sum, which consists of
invariants, so all three agree. Both inclusion of the image
and surjection onto it split. Tensoring preserves the two
splittings and hence formation of the image.

\stage{Deleting one batch while the other varies}
If $Z_v=0$ in either rule then all four $\delta_i$ at $v$
become one. Perform trace and pullback there first. At
other places the substitutions are cokernels of commuting
operators. Both maps commute with those operators, the
good correspondences and every change of level at three.

Omit the deleted primes from the good tests on both sides.
At spherical level this leaves the residual summand unchanged.
The remaining split primes determine the residual characteristic
coefficients of every word by Chebotarev, including Frobenius
at a deleted prime, where these are the spherical coefficients.
First check on a finite algebraic lattice. Its commuting
good algebra is finite torsion-free over the coefficient
integers, so every residual ideal lifts to a characteristic-zero
system after scalar extension. Pass to the towers by the
finite-precision specializations above.

After the other substitutions and before summing at the
remaining places, the Koszul calculation makes both modules
free over the truncated base. The induced maps are still
a split injection and a split surjection, as is seen by
lifting invertible minors from the closed fibre. Their
composite on the Iwahori module is the sum at the deleted
places by the factorization before substitution. Its image
is exactly the spherical module. Apply the remaining sums
to that image. Simultaneous approximation at good primes
before reduction identifies the word operators there as
well. All characteristic coefficients factor through
deletion of the corresponding inertia. This proves the
spherical comparison with all the other parameters and
actions retained.

\stage{Simultaneous passage to the limit}
Take one subsequence for all modules and comparison maps.
At fixed precision the ranks are bounded by fixed spherical
levels. Choose bases to record the finite matrices and
arrows together. Count the weight variables in the total
degree, taking that degree large enough for each specified
finite group-ring quotient.

At fixed finite length the maximal ideal of the determinant
source acts with bounded nilpotence exponent. It acts
nilpotently on the closed fibre, whose dimension after
summation is bounded independently of the moving primes.
A bounded power thus maps the module into its product with
the maximal ideal of the coefficient base. Iterate for the
length of that base. As in the matrix argument of
Lemma~\ref{lem:marked-transfer}, the word evaluations now
factor through a common finite quotient. Eventual equality
of the images of the kernels for the moving generators in
that quotient passes the equations to the limiting marked
group. For either deletion we included the spherical maps
and their identities at the same precision. The two old
types give identical reductions modulo $\pi$ with all
actions, since they use the same reduced functions,
correspondences and simultaneous good approximations.

\subsection{The full compact tower at three}\label{subsec:compact-tower}
At three the block module will suffice to prove
Proposition~\ref{prop:matched}. In the supersingular case,
however, the middle two positions belong to different
blocks. To exchange them we will use the space of four
independently varying characters constructed in
\S\ref{subsec:four-support}. We therefore keep the full
compact action in the preceding integral calculation.

Write $K_3$ for the full compact. We show that the dual
of the complete compact tower is finite projective over
\[
                     \mathcal O[[Z_1,\ldots,Z_m]][[K_3]] .
\]
Take an open normal $H\subset K_3$ with $G=K_3/H$ and
a truncated coefficient base $B$ with residue field $k$.
At the moving places the closed fibre is spherical.
Before residual projection it is a sum of modules induced
from stabilizers of order prime to three. Each is projective
over $k[G]$ by averaging on the stabilizer and induction
of free modules. The good operators commute with $G$,
so residual projection leaves a projective summand.

Write that summand as the image of an idempotent on
$k[G]^a$. Lift the idempotent to $B[G]^a$ across the
nilpotent maximal ideal of $B$ and let $P$ be its image.
Projectivity of $P$ lifts the closed-fibre identification
to a $B[G]$-map from $P$ to the dual at $H$. Both are
free over $B$, the latter by the image calculation above.
The lifted map is an isomorphism by reduction.

\stage{Change of level and coefficients}
Write $D_H$ for the dual at $H$ over $B$. Let
$H\subset K'\subset K_3$ and let $W$ be a finite free
coefficient lattice at this precision on which $H$ acts
trivially. Use the diagonal action with contragredient
coefficient dual. The dual at level $K'$ with coefficients
in $W$ is
\[
                (D_H\otimes_B W^\vee)_{K'/H}.
\]
Before the moving-place operations this follows by pairing
with equivariant functions orbit by orbit. On the stabilizer
it is invariants-coinvariants duality for a group of order
invertible in $B$. The comparison map commutes with the
moving-place operations and therefore descends.

To check that the descended map is an isomorphism, restrict
the projective $B[K_3/H]$-module $D_H$ to $K'/H$. It
remains projective. On a regular module tensored with
$W^\vee$, $g\otimes w\mapsto g\otimes g^{-1}w$ changes
the diagonal action to action on the first factor alone.
Thus the coinvariants are projective, hence free, over $B$.
The target is also free. The orbit calculation at spherical
level identifies the closed fibres, so Nakayama proves the
claim. This includes $W=B$ and uses no division by $[K':H]$.

A fixed open normal pro-three subgroup gives a uniform
generator bound by Nakayama. At finite precision the sets
of splittings from the resulting fixed free module are finite.
Compactness gives compatible splittings and proves projectivity
in the limit. Compare correspondences at three on common
finer levels to recover also the block comparisons of
\S\ref{sec:definite}.

\subsection{Transferring support through the special fibre}
We return to the block module. Its two old types gave
identical reductions at the end of the moving-place
calculation. We now ask when this equality transfers
support from one component to another.

Work on the matrix space of Proposition~\ref{prop:arc}.
Fix a real conjugation $c$ and its symmetric form $J_c$.
A strict basis change makes a lifting form equal to $J_c$
since two is invertible. Use the remaining orthogonal
changes to cut six coordinates in the first old frame.
A complement to the skew-adjoint subspace has split
linear part, so one can solve successively. Write
$\mathbf f$ for the remaining $16e_T-6$ parameters.

\stage{Two coefficient rings}
Let $\mathcal B$ denote the actual matrix ring with these
frames and the weights adjoined, before imposing the old
conditions. For the marked subgroup over $K_{\rm CM}$
use the determinant source $\mathscr R_{\det}$ with
$\mathbf f,Z$ and weights. Impose conjugate duality with
multiplier $\varepsilon^{-3}$ on all characteristic
coefficients and \eqref{eq:mixed} for all words. Equivalently,
on the fixed free source identify the characteristic
coefficients on every coset of the limiting kernel. This
suffices by integral expansion on products. Keep the
involution by $c$ on the finite quotients.

There is a map $\mathscr R_{\det}\to\mathcal B$. On the
definite side let $\tau_0$ denote trivial old type and
$\tau_1$ the type with four distinct tame characters at
each changing place. The block modules $M_\tau$ with
$\mathbf f$ adjoined carry an action of $\mathscr R_{\det}$.
To obtain a support on the matrix space form
\[
 \mathcal M_\tau=\mathcal B\otimes_{\mathscr R_{\det}}M_\tau,
 \qquad
 \mathcal S_\tau=\operatorname{Supp}_{\mathcal B}\mathcal M_\tau .
\]
These modules are finite over $\mathcal B$. For a prime
$\mathfrak q$ over $\mathfrak r$ in the determinant space,
\[
 \mathcal M_\tau\otimes_{\mathcal B}\kappa(\mathfrak q)
 \simeq
 \bigl(M_\tau\otimes_{\mathscr R_{\det}}\kappa(\mathfrak r)\bigr)
   \otimes_{\kappa(\mathfrak r)}\kappa(\mathfrak q).
\]
Consequently $\mathcal S_\tau$ is exactly the inverse
image of determinant support, since field extension
preserves and detects nonvanishing.

Reducing the tensor product means tensoring over
$\mathscr R_{\det}/\pi$ with $\mathcal B/\pi$. The integral
comparison identified the two actions modulo $\pi$, so
\[
       \mathcal M_{\tau_0}/\pi\mathcal M_{\tau_0}
       \simeq
       \mathcal M_{\tau_1}/\pi\mathcal M_{\tau_1}
       \qquad\text{over }\mathcal B/\pi
\]
without any flatness hypothesis on $\mathcal B$ over
$\mathscr R_{\det}$. As the example at the start of the
section shows, this identifies support only over $\pi$.
The following lemma specifies the extra information that
recovers a horizontal component.

\begin{lemma}[Transferring support at a special prime]\label{lem:support-prime}
\resultbookmark{3}{Lemma}{Transferring support at a special prime}
Let $B$ be a Noetherian $\mathcal O$-algebra of finite
dimension. Let $M,M'$ be finite $B$-modules with isomorphic
reductions modulo $\pi$. Suppose
$\pi\in\mathfrak q\subseteq\mathfrak a$ and
$\mathfrak q\in\operatorname{Supp}M$. Assume that
\begin{enumerate}
\item each minimal prime $\mathfrak p$ of $\operatorname{Supp}M'$
contained in $\mathfrak a$ has $\dim B/\mathfrak p=n_0$ and
$V(\mathfrak p)$ lies in one of a finite list of closed loci,
\item among the listed loci, those containing $\mathfrak q$
are contained in a single irreducible closed set $X'$ of
dimension $n_0$.
\end{enumerate}
Then $X'\subseteq\operatorname{Supp}M'$.
\end{lemma}
\begin{proof}
Over $B_{\mathfrak q}$ the element $\pi$ belongs to the
maximal ideal. Thus Nakayama and the given isomorphism give
\[
 M_{\mathfrak q}\ne0
 \ \Longrightarrow\ (M/\pi M)_{\mathfrak q}\ne0
 \ \Longrightarrow\ (M'/\pi M')_{\mathfrak q}\ne0
 \ \Longrightarrow\ M'_{\mathfrak q}\ne0.
\]
Choose a minimal support prime $\mathfrak p$ of $M'$ below
$\mathfrak q$. The inclusion
$\mathfrak p\subseteq\mathfrak q\subseteq\mathfrak a$
gives the first hypothesis. A listed locus containing
$V(\mathfrak p)$ also contains $\mathfrak q$, so the second
hypothesis puts $V(\mathfrak p)$ in $X'$. A strict inclusion
would extend a chain of length $n_0$ by one step inside
$X'$. Hence $V(\mathfrak p)=X'$.
\end{proof}

In our application $\mathfrak a$ is the generic point of
the arc. To retain a choice of old component, we will take
a special prime $\mathfrak q$ below it, choosing this prime
afresh on the return to trivial type. We must keep $w_0$
and all its copies on the unramified component throughout.

\subsection{Support on each prescribed component}
\begin{proposition}[Support on the selected component]\label{prop:matched}
\resultbookmark{3}{Proposition}{Support on the selected component}
For the trivial old type, on pulling back support to $\mathcal B$,
the actual block module contains the selected component of
Proposition~\ref{prop:arc} for every combination of horizontal
unipotent components away from three, with $w_0$ unramified
and the three-adic conditions of Lemma~\ref{lem:old-labels}.
In O this holds also on the finite ordered refinement.
\end{proposition}
\begin{proof}

We will apply Lemma~\ref{lem:support-prime} twice.
Parts~I and II compute the dimensions in its first
hypothesis, first at $x'$ and then at the generic point
of the arc. Part~III gives the finite list of local
possibilities and a way to distinguish them in the special
fibre. Parts~IV and V start from the automorphic point and
make the two changes of type.

\proofpart{support-six}{I. Six parameters from determinants to matrices}
At the generic point of $x'$ or of the arc take sixteen
words with nonzero Gram determinant $H$. At the arc
adjoin on each side a parameter $t_{\rm aux}$ sent to $t$,
so that both point quotients are $k[[t]]$. At $x'$ use
the coefficient integers of the point. We claim that the
localized completions satisfy
\begin{equation}\label{eq:six}
          \mathcal B^*\simeq\mathscr R_{\det}^*[[l_1,\ldots,l_6]] .
\end{equation}
The six parameters will come from orthogonal conjugation
after fixing the symmetric form.

\stage{The test rings}
Fix the given matrix representation $r_0$ at the generic
point in its given basis. At the arc put
\[
       C_*=\widehat{\mathcal O[[t_{\rm aux}]]_{(\pi)}},
       \qquad \kappa_* = k((t)).
\]
At $x'$ take $C_*=\kappa_*=\operatorname{Frac}\mathcal O$
after enlarging the coefficient integers if necessary.
Test the two completions on local Artin $C_*$-algebras $A$
with identified residue field $\kappa_*$, fixing the residue
map. A composition series makes these finite $C_*$-modules.

At the arc, $C_*/\pi^n=(\mathcal O/\pi^n)((t_{\rm aux}))$.
Once $t_{\rm aux}$ is inverted every series nonzero modulo
$\pi$ is invertible by a finite nilpotent correction. Use
the topology given by lattices even though $t_{\rm aux}$
is a unit of $A$. In a presentation of $A$ take the image
of a finite sum of copies of
$(\mathcal O/\pi^n)[[t_{\rm aux}]]$ and its successive
multiples by $t_{\rm aux}$. Two such lattices are
commensurable by clearing powers of $t_{\rm aux}$. Completeness
follows on cyclic summands over the discrete valuation
ring $C_*$. At $x'$ use the finite-dimensional coefficient
topology.

For each original centred coordinate $X_i$ lift its arc
value to $a_i\in t_{\rm aux}\mathcal O[[t_{\rm aux}]]$.
At $x'$ use its value in $\pi\mathcal O$. Write its test
value $a_i+b_i$ with $b_i\in\mathfrak m_A$ and take
$\mathfrak m_A^s=0$. In a monomial of degree $h$ at least
$h-s+1$ factors must come from the $a_i$ to survive.
Products of at most $s-1$ elements $b_i$ lie in a fixed
bounded lattice up to a common denominator. This proves
continuity and convergence of evaluation.

The values determine the local map uniquely. Translation
by the $a_i$ is an automorphism before localization. After
evaluation only Taylor terms below degree $s$ in the
translated variables remain. Conversely these assignments
invert all elements outside the point prime and extend to
the localized completion. Thus the tests evaluate the
original formal presentations without choosing a coefficient
field section of $C_*$.

\stage{Recovering the action and local rules}
A determinant on a test of $\mathscr R_{\det}^*$ reduces
to that of $r_0$, split absolutely irreducible by the Gram
condition. By \cite[\S\S1.17--1.22, Thm.~2.22(i)]{Ch} the
Cayley--Hamilton quotient over the Henselian ring $A$ is
$M_4(A)$ with its determinant. Choose a realization reducing
to $r_0$. This is unique up to conjugacy, since a basis
lifted from matrix units makes every automorphism of this
split algebra over a local ring inner.

For the sixteen word matrices $A_i$ put
$G_{ij}=\operatorname{tr}(A_iA_j)$. Its determinant $H$
is a unit, so these matrices form a basis. The coordinates
of $r(g)$ are
\[
 G^{-1}\big(\operatorname{tr}(A_i r(g))\big)_i .
\]
The universal coefficients and the preceding evaluation
make these traces continuous in $g$, hence also the
matrices. Their centred generator entries have the stated
residues. Continuity extends word evaluation to the relations
of the profinite presentation. Writing $D_v=\sum_j d_jA_j$,
the mixed equations give
\[
          0=\big(\operatorname{tr}(A_iD_v)\big)_i
                       =G(d_j)_j .
\]
Thus both inertia rules hold as matrix equations on the test.

Conjugate duality of the determinant makes the corresponding
realizations conjugate and gives a perfect intertwining form,
unique up to scalar since the matrices span $M_4(A)$.
Transposition gives another such form since $c^2=1$ and
the multiplier is $c$-invariant. The ratio squares to one
and reduces to $+1$ by $J_c$. Thus the form is symmetric.
Scale it to reduce to $J_c$ and correct it to $J_c$ by
Lemma~\ref{lem:axis-bases}. The marked group is the
semidirect product of its index-two subgroup by $\langle c\rangle$.
The intertwining identity is its conjugation relation, so
we have a polarized realization with the chosen value at $c$.

\stage{Choosing one reference realization}
Choose these matrices compatibly on successive maximal-ideal
quotients of $\mathscr R_{\det}^*$. At a small extension
take any realization above and conjugate by a lift of the
required conjugating matrix below. After matching the
matrices the form below is a unit multiple of $J_c$.
Lift the inverse unit, rescale and correct the remaining
symmetric error by a congruence trivial below. These choices
give a reference realization $r_{\rm ref}$ by pullback on
every test.

Place the first frame in $1+$ the self-adjoint subspace
for $J_c$. Multiplication of the formal orthogonal group
with this slice has tangent map the direct sum of the
skew-adjoint and self-adjoint spaces. It is invertible
since two is a unit. Solving at successive orders gives
a unique representative. The other frames are free.
These identities hold on the original residual tube and
therefore on the completed tests. Thus $\mathbf f$ specifies
the frames independently of the matrices. No old conditions
have yet been imposed. We keep $Z$ and the weights unchanged.

\stage{Counting the choices}
Any other realization in the same basis modulo
$\mathfrak m_A$ and with this form is $gr_{\rm ref}g^{-1}$.
The reduction of $g$ is scalar, so normalize to $g\equiv1$.
We have $g^tJ_cg=aJ_c$ with $a\equiv1$. Divide by the
unique square root of $a$ congruent to one. The resulting
strict orthogonal matrix is unique since the only scalar
orthogonal matrix reducing to one is the identity.
Conversely any such matrix gives a realization with the
same determinant, frames $\mathbf f$, $Z$ and weights.
The inverse formulas
\[
        C_g=(g-1)(g+1)^{-1},\qquad
        g=(1+C_g)(1-C_g)^{-1}
\]
identify these matrices with skew-adjoint matrices over
$\mathfrak m_A$. The six entries of $J_cC_g$ above the diagonal are
arbitrary since $J_cC_g$ is alternating. This natural
bijection of tests forgets exactly those six parameters
on passing to the determinant. It proves \eqref{eq:six}.

\proofpart{support-dimension}{II. Dimensions of the support}
For either type $M_\tau$ is finite free over
$S=\Lambda[[\mathbf f,Z]]$, a domain because the block
covers in \S\ref{sec:definite} use free unit quotients.
At spherical augmentation $x'$ makes $M_{\tau_0}$ nonzero.
The same reduction gives $M_{\tau_1}$ the same positive
free rank.

The image of $\mathscr R_{\det}$ in
$\operatorname{End}_S(M_\tau)$ is finite torsion-free over
$S$. Its minimal primes contract to zero, since each is
associated and no nonzero element of $S$ kills a nonzero
element of the image. Integral extension preserves dimension.
Every determinant component is therefore horizontal of
dimension $\dim S$.

There are $16e_T-6$ frame coordinates, $m$ variables $Z$
and $w$ weight parameters. The six variables of
\eqref{eq:six} restore the missing frame count. Thus the
expected integral dimension in matrix coordinates is
\[
 \begin{aligned}
       n_0\coloneqq\dim S+6&=1+(16e_T-6)+m+w+6\\
               &=1+16e_T+w+m\\
               &=(1+16e_T+6s+w)+(m-6s).
 \end{aligned}
\]
The last line separates the dimension of the old base from
the relative dimension of Proposition~\ref{prop:arc}.

\stage{Returning from the completed point to integral dimension}
For a minimal prime $\mathfrak p$ of the pulled-back support
through the point under consideration, let $\epsilon=0$
at $x'$ and $\epsilon=1$ at the arc. It counts the variable
$t_{\rm aux}$ added to both rings before localization.
Each point quotient has dimension one. On an integral
component localization at that point thus subtracts one
by catenarity. Before completion we obtain
\[
 \begin{array}{l|c}
 \text{determinant support} & \dim S+\epsilon-1\\
 \text{matrix support on }V(\mathfrak p)
                       & \dim(\mathcal B/\mathfrak p)+\epsilon-1 .
 \end{array}
\]
Each excellent local domain has equidimensional completion.
Faithful flatness makes all the components in question
visible there. By \eqref{eq:six} the completed module is
extended in six formal variables, so each component of
its support has dimension six more than the corresponding
determinant component. The terms $\epsilon-1$ cancel, giving
$\dim(\mathcal B/\mathfrak p)=n_0$.

At the arc we also need horizontality. Freeness over $S$
makes $\pi$ injective on $M_\tau$. This persists through
the flat operations of adjoining $t_{\rm aux}$, localizing,
completing on the determinant side and adjoining the six
variables of \eqref{eq:six}. Thus $\pi$ is in no minimal
prime of the completed support. The extension of each
$\mathfrak p$ under consideration is a minimal support
prime after adjoining the parameter and survives localization
at the lifted point. Faithful flatness of completion excludes
$\pi\in\mathfrak p$. At $x'$ the point itself already has
characteristic zero.

\proofpart{support-loci}{III. Which old components can occur}
We first constrain the possible local flags on the support.
Use the fixed free profinite source with its old local maps
as in \S\ref{subsec:transfer}. Lift the sixteen words
defining $H$ to it. The flag equations of \S\ref{sec:labels}
use just the determinant, local maps and compact characters.
We can therefore test them before imposing the later
relations on moving inertia.

\stage{An equation on the whole module}
For a defining function $f$ of the closed flag image, clear
a power of $\pi$ if needed. We claim $Hf=0$ on the block
module. At finite stage before diamond substitution test
on a separated algebraic weight and on every diamond
character. The word coefficients are scalar on each good
system. If $H\ne0$, the sixteen matrices span the full
matrix algebra. The realization is absolutely irreducible,
and the flags of \S\ref{sec:definite} put its determinant
in the closed image. Thus $f=0$. On every other system
$H=0$. This gives the scalar identity on all multiplicity
spaces. Diamond freeness and density in weight give the
integral identity. Impose the substitutions, take the image
of the sum and pass to the limit. We obtain the equation on
the marked determinant space without mapping a finite-stage
Galois group to the limiting marked group.

On $\mathcal B[1/H]$ cancel $H$. At characteristic-zero
finite extension points the Gram calculation makes the
realization unique up to conjugacy. Thus the field-valued
criterion of \S\ref{sec:labels} applies to the actual
matrices. We need only closed-set containment on this open,
so no lifting of flags on Artin thickenings is inferred.

\stage{Density at the two points}
For a component through either point choose a Gram determinant
nonzero there. Both $\pi$ and $H$ are nonzero on the integral
quotient. After inverting $\pi$ the ring is Jacobson with
finite extension closed points by \cite[Lem.~4.17]{WE}.
Thus the closed points there with $H\ne0$ are dense in
the whole component. Make the choice separately at $x'$
and at the arc, where the lists of words may differ.

At an old split place away from three the Iwahori character
specifies the inertia polynomial by the Borel Jacquet
calculation, which puts each segment on its prescribed
unit characters. At $w_0$ this still permits unipotent
inertia. Thus the dense points of the actual component
lie in a finite union of old conditions, including for
now all unipotent components at $w_0$.

For the list of Lemma~\ref{lem:support-prime} take the
irreducible components through the arc of the inverse
images of these conditions. Since $H$ is nonzero at
the generic point of the arc, it stays nonzero at every
generalization. By closedness each irreducible support
component through the point lies in one member of the list.

\stage{The places where the type varies}
Here the actual residual matrices are trivial and
$q\equiv1\bmod3$. Apply \cite[Prop.~3.15]{ThorneR} in
rank four at coefficient prime three. Its proof of
smoothness for distinct characters includes the range
where the prime is at most the rank. Use $\chi_{v,i}$
there inverse to the inertia characters under reciprocity
to match characteristic polynomials. Inversion preserves
distinctness and trivial reduction.

After enlarging coefficients the horizontal components
of trivial type are geometrically integral of dimension
seventeen. Each special minimal prime lies over exactly
one of them, and each has such a prime by dimension.
For distinct tame characters the reduced ring has a single
geometrically integral component of that dimension. Before
reduction of the rings the original equations agree modulo
$\pi$. This identifies the available special primes. The
uniqueness of the horizontal trivial-type component under
each such prime comes from the component theorem just cited.

\stage{A separate test at \(w_0\)}
At $w_0$ the residual matrix need not be scalar and
$q\equiv-1\bmod3$. Let $F=\operatorname{Fr}_{\rm ar}$
in the local representation and $1+U$ be the image of
the tame generator, of characteristic polynomial $(X-1)^4$.
At a field point with $U\ne0$,
\[
       FUF^{-1}=(1+U)^q-1=qU+\binom q2 U^2+\cdots.
\]
Thus $\operatorname{Ad} F$ preserves the span of the
positive powers of $U$. Modulo powers of degree at least
two, the class of $U$ is nonzero by nilpotence and the
action is multiplication by $q$. Every component with
generically nontrivial inertia therefore satisfies
\[
                      \det(\operatorname{Ad}F-q)=0 .
\]
The argument works also in the special fibre.

The unramified locus is a formal disc of lifts of $F$.
Its special generic point avoids this determinant equation.
Diagonalize the residual involution and specialize to
diagonal $F$ with independent entries $f_i$ lifting the
residual entries. The factors $f_i/f_j-q$ are nonzero
for $i\ne j$, and $1-q$ is a unit. This separates the
unramified disc as a component. At the residual point
itself opposite signs can have ratio $q\bmod3$. Hence
for the two changes of type we must use the special
\emph{generic} point. At $x'$ we will use purity. Make
these tests independently at each copy of $w_0$.
Together with Lemma~\ref{lem:old-labels} this gives old
bases of dimension $1+16e_T+6s+w$.

\proofpart{support-entry}{IV. Entering the support at the automorphic point}
Let $\mathfrak a$ be the prime in $\mathcal B$ of the
generic point of the arc. Keep the same conditions at
three and the unramified disc at every copy of $w_0$.
At the other old places away from three take in succession
\[
 \begin{array}{cl}
 X_{\rm in} &\text{the trivial-type components through }x',\\
 X_{\rm t}  &\text{the components for distinct tame characters},\\
 X_{\rm out}&\text{any prescribed trivial-type components}.
 \end{array}
\]
Each row denotes the selected component through
$\mathfrak a$ for these choices, given by
Proposition~\ref{prop:arc}. Its dimension is $n_0$ since
the old base has dimension $1+16e_T+6s+w$.
Our goal is $X_{\rm out}\subseteq\mathcal S_{\tau_0}$
for every choice in the last row.

At $Z=0$ in both batches the spherical comparison in
\S\ref{sec:matched} retains all the word operators.
Proposition~\ref{prop:unitary-source} gives a system there
at $x'$. Specialize the free frames to the axis coordinates.
The fibre formula puts $x'$ in $\mathcal S_{\tau_0}$.

At $w_0$ and its copies the unramified parameter is pure
by \cite[Thm.~2.1.1(2)]{BLGGT}. All Frobenius eigenvalues
have the same absolute value, excluding the determinant
equation of part~III. At the other old places away from
three monodromy is allowed. Purity still gives local
vanishing of $\operatorname{Hom}(r_{x'},r_{x'}(1))$ by
the string argument of Lemma~\ref{lem:target-germ}.
Duality kills $H^2$ and the finite inertial type is locally
constant. Thus the unipotent locus is smooth at this point.
At three the gaps between blocks give smoothness by
Lemma~\ref{lem:old-labels}.

By Proposition~\ref{prop:arc} the relative map is regular
at $x'$ and $x'$ lies on $X_{\rm in}$. Hence the allowed
locus has just one germ there. By part~III a component of
the support through $x'$ has germ contained in that of
$X_{\rm in}$, so its generic point is in $X_{\rm in}$.
Both have dimension $n_0$ by part~II. This proves
\[
                X_{\rm in}\subseteq\mathcal S_{\tau_0}.
\]
In particular the support contains $\mathfrak a$. The arc
keeps the old matrices at their residual values, which can
belong to several unipotent components. To distinguish them
we go to more general points of the special fibre.

\proofpart{support-twice}{V. The two changes of type}
Write $\mathfrak p_{\rm in},\mathfrak p_{\rm t},
\mathfrak p_{\rm out}$ for the three component primes.
Each arrow below goes from a smaller prime to a larger
one, in the direction of specialization.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\centering
\pdfbookmark[5]{Diagram. The primes in the two changes of type}{diagram-support-primes}
\phantomsection\label{map:support-primes}
\begin{tikzpicture}
 \node[smallbox,minimum width=3.15cm] (i) at (-4.25,0)
  {$\mathfrak p_{\rm in}$\\initial trivial type};
 \node[smallbox,minimum width=3.15cm] (t) at (0,0)
  {$\mathfrak p_{\rm t}$\\distinct tame type};
 \node[smallbox,minimum width=3.15cm] (o) at (4.25,0)
  {$\mathfrak p_{\rm out}$\\chosen trivial type};
 \node[box,minimum width=3.3cm] (a) at (-2.125,-1.75)
  {$\mathfrak q_{\rm in}$ over $\pi$};
 \node[box,minimum width=3.3cm] (b) at (2.125,-1.75)
  {$\mathfrak q_{\rm out}$ over $\pi$};
 \node[focus] (arc) at (0,-3.25)
  {$\mathfrak a$ \enspace generic point of the arc};
 \draw[arr] (i) -- (a);
 \draw[arr] (t) -- (a);
 \draw[arr] (t) -- (b);
 \draw[arr] (o) -- (b);
 \draw[arr] (a) -- (arc);
 \draw[arr] (b) -- (arc);
\end{tikzpicture}
\par\smallskip
{\footnotesize The two middle primes are chosen separately.
Each belongs to both supports.\par}
\end{minipage}
\par\medskip

\stage{From the initial component to tame type}
At each changing place take a generic point of the special
fibre of the initial component. Use the special generic
points of the unramified discs at $w_0$ and its copies,
and the corresponding special-fibre choices at three.
The completed product of the chosen special integral
quotients is flat over every factor. A minimal prime of
the product therefore contracts to the chosen generic
points. This gives a prime of the old base below the image
of $\mathfrak a$.

By Proposition~\ref{prop:arc} the relative map for this
condition is flat at $\mathfrak a$ and the local ring
there has only the selected component. Going down lifts
the chosen prime to one satisfying
\[
 \mathfrak p_{\rm in}\subseteq\mathfrak q_{\rm in}
       \subseteq\mathfrak a,\qquad \pi\in\mathfrak q_{\rm in}.
\]
By part~IV, $\mathfrak q_{\rm in}\in\mathcal S_{\tau_0}$.

Apply Lemma~\ref{lem:support-prime} in the order
$\mathcal M_{\tau_0},\mathcal M_{\tau_1}$. Every minimal
tame support prime below $\mathfrak a$ has dimension $n_0$
by part~II and lies in the list of part~III. There is only
one horizontal tame component at each changing place.
At $w_0$ the determinant of part~III is outside
$\mathfrak q_{\rm in}$, so it is outside every prime below
it. This excludes ramified choices there and at all copies.
The conditions at three are fixed. For these old conditions
Proposition~\ref{prop:arc} gives just $X_{\rm t}$ through
$\mathfrak a$. We conclude
\[
        \mathfrak p_{\rm t}\subseteq\mathfrak q_{\rm in},
        \qquad X_{\rm t}\subseteq\mathcal S_{\tau_1}.
\]

\stage{From tame type to a prescribed component}
Fix $X_{\rm out}$. Choose at each changing place a special
minimal prime on the desired trivial-type component.
By part~III that same prime lies on the tame side because
the original equations agree modulo $\pi$ and reduction
preserves the space of primes. The tame component is unique.
On the trivial side the prime specifies exactly one
horizontal component, the one we chose.

Keep the unramified choices at $w_0$ and its copies. Form
the product of special choices as before and apply going
down on $X_{\rm t}$. We obtain
\[
 \mathfrak p_{\rm t}\subseteq\mathfrak q_{\rm out}
       \subseteq\mathfrak a,\qquad \pi\in\mathfrak q_{\rm out}.
\]
The inclusion of the whole of $X_{\rm t}$ in the tame
support places this new prime in $\mathcal S_{\tau_1}$.
Membership of $\mathfrak q_{\rm in}$ alone would give
no information at $\mathfrak q_{\rm out}$.

Apply Lemma~\ref{lem:support-prime} now in the order
$\mathcal M_{\tau_1},\mathcal M_{\tau_0}$. The dimension
is still $n_0$. Uniqueness at the chosen special minimal
primes and the determinant test at $w_0$ leave precisely
the prescribed old components. Uniqueness through
$\mathfrak a$ gives
\[
   \mathfrak p_{\rm out}\subseteq\mathfrak q_{\rm out},
   \qquad X_{\rm out}\subseteq\mathcal S_{\tau_0}.
\]
This works for arbitrary $X_{\rm out}$ since we chose
$\mathfrak q_{\rm out}$ separately for each target.

Both batches of moving places are still present. In O
the finite ordered refinement maps its selected component
into the unrefined one by uniqueness at the arc. Pulling
back support gives the ordered assertion.
\end{proof}

\section{Four characters at a supersingular place}\label{sec:saturation}
\running{Four characters at a supersingular place}
Only S requires this section. In O and P the source
and target have compatible blocks. In S the support of
\S\ref{sec:matched} starts with a $2+2$ flag. At the
target we have no prescribed stable plane. We will pass
through a point where we can change the order of the
middle two characters on the full compact tower.

Two orders enter the argument. Read the four characters
in return-root order. Their algebraic parts \emph{specify}
four Hodge numbers after the common twist. The filtration
on the crystalline module \emph{induces} numbers on the
successive lines of the flag in that same root order.
At the crossing we change the first list while keeping
the filtered module and its flag fixed.
\begin{center}\small
\phantomsection\label{tab:crossing-orders}%
\begin{tabular}{@{}lcc@{}}
\toprule
Point & Specified by characters & Induced on the flag\\
\midrule
Two planes at $b=0$, before lifting & $(1,2,1,2)$ & $(1,2,1,2)$\\[3pt]
Crossing after lifting              & $(1,1,2,2)$ & $(1,2,1,2)$\\[3pt]
Transverse flag                     & $(1,1,2,2)$ & $(1,1,2,2)$\\
\bottomrule
\end{tabular}
\end{center}
Here $b$ separates the weights of the two planes. Sending
$b$ to zero gives the first row from the block ordinary
module. Lifting through the middle derivative gives the
second. The last two rows have the same specified order,
so we can compare their tangent conditions on the same
space of characters. Proposition~\ref{prop:saturation}
concerns support alone. We recover the highest-weight
relations over the original field in \S\ref{sec:original}.

\subsection{Ordering the roots at Iwahori level}
The parahoric operators of \S\ref{sec:definite} give
symmetric data within a pair. We will need to choose an
order of its roots, change the order and return to spherical
level, even at coincident roots.

At a completion $K$ above three let $q$ be the residue
cardinality, $\varpi$ a uniformizer and $N$ the norm to
$\mathbf Q_3^\times$. For $t_j=\operatorname{diag}(\varpi I_j,I_{4-j})$
put on smooth Iwahori invariants
\[
 T_j=[It_jI],\qquad B_j=q^{j(j-1)/2}T_j,\qquad
 x_j=B_{j-1}^{-1}B_j,\qquad B_0=1 .
\]
Then $B_j=x_1\cdots x_j$. For the adjacent reflection
sum $S_i$ we have
\[
 S_i x_i-x_{i+1}S_i=(q-1)x_i,\qquad
 S_i x_{i+1}-x_i S_i=-(q-1)x_i .
\]
By length additivity in the square,
$(S_i^{-1}T_i)^2=T_{i-1}T_{i+1}$, or in the normalized
operators $S_i^{-1}x_iS_i^{-1}=q^{-1}x_{i+1}$. Multiply
on the right and separately on the left by $qS_i$.
Using $qS_i^{-1}=S_i-(q-1)$ gives the two relations.

\stage{Parahoric and spherical averages}
Take a parahoric $J$ with blocks of size at most two
and averaging operator $e_J$. For a pair at $j,j+1$
multiply the first relation on both sides by $e_J$.
Since $S_j e_J=e_JS_j=q e_J$ we obtain
\[
 e_J x_j e_J=q e_Jx_{j+1}e_J
           =\frac{q}{1+q}\,e_J(x_j+x_{j+1})e_J .
\]
The $J$-coset sum replaces one residue parameter by a
projective line, a factor $(1+q)/q$. Thus on $J$-invariants
\[
 q^{j(j-1)/2}[Jt_jJ]=
 \begin{cases}
 B_j &\text{at a break},\\
 B_{j-1}(x_j+x_{j+1}) &\text{inside a pair}.
 \end{cases}
\]
These values determine the product and sum of the roots
in each pair.

With the full compact average, moving a single index one
step to the right costs $q^{-1}$. Thus for $i_1<\cdots<i_j$
the average of $x_{i_1}\cdots x_{i_j}$ is that of $B_j$
times $q^{-\sum_a(i_a-a)}$. Summing over subsets gives the
Gaussian binomial coefficient divided by $q^{j(4-j)}$,
cancelling the change of coset count. Hence the elementary
symmetric functions of the $x_i$ are the spherical sums
times $q^{j(j-1)/2}$.

\stage{Changing the order}
Assume that no root ratio is $q^{\pm1}$. Choose a simultaneous
$x_i$-eigenvector in the nonzero Iwahori part with the
specified block symmetric values. For $x=x_i,y=x_{i+1}$ put
\[
  A_i=(x-y)S_i-(q-1)x,\qquad
  L_i=(x-qy)^{-1}(q-S_i).
\]
The two relations give $A_ix=yA_i$, $A_iy=xA_i$ and
$A_i^2=(qx-y)(qy-x)$. The last product is a unit here.
Thus $A_i$ gives a nonzero vector in the transposed order.
This reaches every ordering by adjacent transpositions.

\stage{Finding a spherical vector without separating roots}
We use $L_i^2=0$ and the braids for $L_i$. To prove them
at $x=y$, first work in the rational crossed product in
which $s_i$ permutes the Laurent coefficients. Write
\[
 S_i=a_{xy}+(q-a_{xy})s_i,\qquad a_{xy}=\frac{(q-1)x}{x-y}.
\]
Substitution gives the quadratic relation, and the
three-letter braid follows from
\[
 a_{xy}a_{yz}=a_{xz}(a_{xy}+a_{yz}-q+1).
\]
The model is faithful. Moving Laurent coefficients to the
left gives spanning words $S_w$, independent by their
leading permutations. In this model $L_i=(x-y)^{-1}(1-s_i)$.
Its square is zero and both three-letter products equal
alternation divided by the Vandermonde. By faithfulness
the identities hold already in the algebra inverting only
the symmetric product of the norm-ratio denominators.
Thus they specialize when $x=y$.

Apply words in the $L_i$ to a nonzero vector, and choose
one of greatest length giving a nonzero value, allowing
the empty word. The square-zero and braid relations bound
its length by six, the longest length in $S_4$. Every
$L_i$ kills the result, so each $S_i$ acts by $q$.
The minimal parahorics fix this vector and generate the
full compact group. The symmetric values have stayed fixed.
We may do this independently at all places.

\stage{Evaluation on a highest vector}
To compare these formulas with the sums on the tower,
specialize its base at a finite extension point, retaining
the moving parameters. Write $V$ for the continuous dual
of the resulting compact module. For an algebraic
representation $W$ of dominant highest weight $\lambda$,
the coefficient vectors at level $K'$ at three form
\[
                       \operatorname{Hom}_{K'}(W^\vee,V).
\]
At any integral precision take a normal subgroup of $K'$
acting trivially on the coefficient lattice to this precision.
Duality turns the coinvariant formula in \S\ref{sec:matched}
into $K'$-equivariance modulo the chosen power of three.
The maps agree on common refinements. Take the inverse limit
and invert three to get the identification, with its word
operators.

On the union over $K'$ the smooth action is given by
$(gF)(w)=g F(g^{-1}w)$. A map $F$ in this union intertwines
the Lie actions, hence is determined by $F(v_\kappa)$ for a
highest vector $v_\kappa$ of $W^\vee$,
$\kappa=-w_{\rm long}\lambda$. For upper unipotent $u$,
\[
       (ut_j F)(v_\kappa)
          =\kappa(t_j)^{-1}ut_j F(v_\kappa).
\]
Thus evaluation converts the smooth formula into a formula
for the raw positive sum $U_j$ on the tower. With $U_0=1$,
\[
 U_j=\kappa(t_j)q^{-j(j-1)/2}\prod_{i\le j}d_i,
                     \qquad x_i\mapsto d_i.
\]
For separated block weights the parahoric calculation gives
the same break and interior slopes as in \S\ref{sec:definite}
on the marked module. This rules out norm ratios.

\stage{Identifying the roots}
On the open where the Gram determinant is nonzero, the $d_i$
are crystalline roots with Hodge numbers
\[
                   h_{\tau,i}=i-1-\kappa_{\tau,i}.
\]
To see this, pass to a spherical vector as above. Its four
spherical values are known symmetric functions of the $d_i$.
Scale the test coordinates by a single power of three sufficient
to clear the algebraic denominators on the finitely many coset
representatives and put the coordinates in the maximal ideal.
We can then use Lemma~\ref{lem:period-test}.

There is a point about the order of specialization. At each
finite stage multiply every test relation by the Gram
determinant. In characteristic zero split compatibility kills
the relation wherever the determinant is nonzero. Elsewhere
the factor just inserted kills the product. The spherical
and good coefficients act by scalars on the multiplicity spaces,
so the product vanishes on the entire module after inverting
three. The resulting integral identity precedes substitution
and passes through the norm image. We can now cancel on the
Gram open. The argument for a spherical vector works at every
dominant algebraic weight. A nontrivial discrete segment
would split into its norm twists in the semisimple Galois
realization, which excludes it from this open.

\subsection{Support in the space of four characters}\label{subsec:four-support}
The two pairs on the block ordinary module will separate
when we exchange their middle positions. We construct a
support on which all four characters can vary independently.
Two properties will be used below. Each component through
the points of interest has a known dimension, and occurrence
is a closed condition even along a family meeting several
slope ranges.

\stage{The full compact tower}
Remove the independent weight variables for now from
$\mathscr R_{\det}$ and $\mathcal B$. For the frame
parameters $\mathbf f$ of the preceding section put
$S=\mathcal O[[\mathbf f,Z]]$. Let $M_{\rm c}$ be the
compact dual of \S\ref{subsec:compact-tower}, now projective
over $S[[K_3]]$ after adjoining the frame variables. Choose a small
disc for each of four characters of the units at every
place, fixing the torsion components. On a closed polydisc
in their product with the open tube of $S$, let $A$ be
the function algebra and set
\[
 V_A=\operatorname{Hom}_{S,\mathrm{cts}}(M_{\rm c},A).
\]
Embed $M_{\rm c}$ as a summand of a finite free module.
On the translates of a free generator a functional gives
a continuous $A$-valued function on $K_3$. In the other
direction integrate against measures, starting with locally
constant approximations. Since $S$ maps to the integral
ball with uniformly topologically nilpotent maximal ideal,
the supremum norm bounds the integrals. The integral maps
of inclusion and retraction thus identify $V_A$ isometrically
with a summand of a finite sum of $C(K_3,A)$, with right
translation on arguments. We use the supremum on $M_{\rm c}$
as the norm on functionals.

In fact the full local groups act isometrically. Translation
between conjugate levels and its inverse are integral at
every finite precision. They commute with the operations
away from three, in particular with the substitutions
and the image of the sum in \S\ref{sec:matched}. Passing
to common deeper levels gives inverse maps on the tower
and on its dual, commuting with the determinant source.

\stage{Analytic vectors}
Impose covariance by $\kappa$ for the integral upper Borel,
trivial on its unipotent $N_0$. Require the orbits on
$K_r=1+3^r M_4$ at every place to be analytic for a fixed
large $r$. In the regular representation it suffices to
give the functions on sections $g\bar N_r$ for the deep
opposite unipotent. Gauss decomposition there uses minors
$1+3^r F$ with $F$ integral analytic. Inversion and evaluation
of the unit characters on these minors are analytic uniformly
in the weight. The six lower entries give a finite sum of
Tate algebras in $6s$ rational variables over all places.
The equivariant projection to our summand acts on orbit
expansions coefficient by coefficient, compatibly with
base change.

\stage{Improving the analytic radius}
For positive $t$ the commuting sums are
\[
        U(t)=\sum_{u\in N_0/tN_0t^{-1}}ut,\qquad U_j=U(t_j).
\]
Choose $t_*=(\prod_{v\mid 3}t_{1,v}t_{2,v}t_{3,v})^L$
with $L$ at least the largest absolute ramification index.
Only now fix $r$. For $a\in K_r$ write
$u^{-1}au=\bar n b$ with $\bar n$ deep lower unipotent
and $b$ upper triangular. We can take $r$ large enough
that $t^{-1}bt$ is integral for each $t_j$ and $t_*$.
Its diagonal agrees with that of $b$, giving
\[
                  autv=ut(t^{-1}\bar n t)\kappa(b)v.
\]
On rescaled orbit balls this bounds each $U_j$. For $t_*$
each lower entry gains at least a factor of three under
conjugation by $t_*^{-1}$. Hence $a\mapsto t_*^{-1}\bar n t_*$
maps analytically into the next deeper balls. In particular
$U_*=U(t_*)$ carries vectors analytic at depth $r+1$
back to depth $r$. Restriction from $r$ to $r+1$ is
completely continuous. The nonconstant coordinate increments
after rescaling are divisible by three, so truncation gives
finite-rank approximations. In either order the composite
is $U_*$ at the corresponding depth. As in
Lemma~\ref{lem:fixed-window}, this proves compactness and
identifies the nonzero spectral parts at different depths.

\stage{Choosing a finite projective summand}
We need the projection over the whole base near a given point.
Extend $U_*$ by zero to the free Tate model. Choose $a\ne0$
of modulus below the eigenvalue moduli to be retained and
different from every spectral modulus at the centre, extending
scalars if needed. Such a choice is possible because on any
bounded $z$-disc the tail rows of $zU_*$ have norm less than
one sufficiently far out, by finite-rank approximation.
Eliminating the invertible tail block of $1-zU_*$ gives a
finite determinant with constant term one, with only finitely
many zeros on the closed disc at the centre.

Rescale to $D=U_*/a$. Shrinking the base makes one term of
the determinant for $1-zD$ strictly dominant on an annulus
about the unit circle. Expand
\[
              R(z)=(1-zD)^{-1}=\sum_{j\in\mathbf Z}R_jz^j .
\]
For $|w|<|z|$ on this annulus compare $w^0z^j$ in
\[
         R(z)R(w)=\frac{zR(z)-wR(w)}{z-w}.
\]
We get $R_jR_0=R_j$ for $j\ge0$ and $R_jR_0=0$ for $j<0$.
In particular $R_0^2=R_0$. The constant term in
$(1-zD)R(z)=1$ gives the complementary projector
\[
                         P=1-R_0=-D R_{-1}.
\]
It is compact. Project a sufficiently close finite-rank
approximation back onto its image. The resulting endomorphism
of the image is invertible there, so the identity factors
through a finite free module. This gives finite projectivity.

On the image of $P$ the recursion for the negative coefficients
gives $D^{-j}\to0$, and on the complement the positive
coefficients give $D^j\to0$. Thus the window consists of the
full generalized parts of modulus greater than $|a|$ for
$U_*$. The construction commutes with base change and the
identifications across depths.

\stage{The graph of the eigenvalues}
Act on this window by $A$, the determinant source and
the $U_j^{\pm1}$. For $j\le3$ the $U_j$ are invertible
because a power of their product is invertible. The fourth
translation at each place is central, with inverse preserving
the analytic level and commuting with $P$. The image algebra
is finite and torsion-free over $A$, as a submodule of the
endomorphisms of a finite projective module.

To put the graph inside the open tube, we must bound the
determinant coordinates strictly inside the unit disc.
For a centred formal generator $z$, each $h$ and each
open normal $H\subset K_3$, we have
\[
 z^b M_{\rm c}\ \subset\
 \mathfrak m_S^h M_{\rm c}+I_H M_{\rm c}\qquad (b\gg_{h,H}0).
\]
Here $I_H$ is the augmentation ideal of $H$. The quotient
on the right is finite, with local continuous determinant
action by the integral construction. By projectivity these
submodules form a neighbourhood basis. Thus precomposition
by $z^b$ sends a continuous functional to zero in supremum
norm as $b$ grows. The coefficients of an analytic orbit
are such functionals with norms tending to zero. Treat a
finite initial set as above and bound the rest by their
original tail norm. This proves convergence on the analytic
vectors. Applying it to generators of the window and using
a splitting from a finite free module gives convergence in
operator norm on the window.

Take closed discs for the determinant coordinates and closed
annuli for the $U_j$ containing the spectra in their interiors.
The associated affinoid algebra maps onto the image algebra,
since it supplies the generators and finite submodules are
closed. Each geometric point of this closed graph gives a
nonzero simultaneous generalized part by Nakayama applied to
the faithful finite module. The converse follows by evaluation.
This criterion survives a kernel in the map from a fibre
of the image algebra to the specialized endomorphisms.
Spectral splitting identifies the reduced graphs on
overlapping ranges.

Pull back to actual matrices and denote the resulting support
by $\Sigma_4$. We retain the order of the four characters
and use the complete characters as coordinates,
\begin{equation}\label{eq:four}
 \delta_i|_{\mathcal O_K^\times}=\kappa_i N^{1-i},\qquad
 \delta_i(\varpi)=q^{i-1}N(\varpi)^{1-i}U_i/U_{i-1}.
\end{equation}
Starting at $U_0=1$ the uniformizer values recover the
$U_i$ successively. On the units we have a fixed norm twist.
This is an analytic change of coordinates in both directions.
At algebraic weights, substitution gives
\[
              \delta_i=\operatorname{unr}(d_i)
                              \prod_\tau\tau^{-h_{\tau,i}}.
\]
Only the complete character varies analytically in this
description. We separate its two factors at algebraic points.

\stage{Closedness across different windows}
Consider an affinoid with given analytic determinant
coordinates and invertible translation values. The affinoid
may itself map to the parameter space, as will happen on
the ordered covers below. Pass to a finite affinoid cover
so the unit characters have common analytic radii on each
piece. Write $\lambda_*$ for the prescribed value of the
product defining $U_*$. Its inverse is bounded, whereas a
single spectral gap on the affinoid need not be available.
We can eliminate the infinite tail directly at eigenvalue
one for $D_*=\lambda_*^{-1}U_*$, extended by zero as before.

Split off the first $b$ coordinates and write $D_{ij}$
for the resulting four blocks of $D_*$. For large $b$ both
tail blocks have norm less than one. To see this, approximate
by a finite-rank operator and use uniform decay of the tails
of its finitely many output vectors. The equation $D_*v=v$
becomes
\[
 \begin{split}
  v_2&=(1-D_{22})^{-1}D_{21}v_1,\\
  0&=\big(1-D_{11}-D_{12}(1-D_{22})^{-1}D_{21}\big)v_1 .
 \end{split}
\]
The inverse is the geometric series. Every solution lies
in the original summand, since the image of $D_*$ does.
Substitute $v_2$ into the eigenvalue equations for finitely
many topological generators of the determinant algebra and
for the four translations at each place. Together with the
second equation this gives a matrix over the affinoid
algebra with $b$ columns and possibly infinitely many rows.
A nonzero solution over a residue field exists exactly where
all $b$-rowed maximal minors vanish. Noetherianity makes
their ideal finitely generated.

At a geometric point any locally analytic eigenvector of
these values occurs at the chosen depth. Iterate $U_*$ to
improve its radius, observing that each iteration multiplies
the vector by a nonzero scalar. Conversely the socle of a
nonzero generalized part in a finite window contains a joint
eigenvector. The minors therefore give exactly the points of
the window construction. By the affinoid Nullstellensatz the
reduced loci agree on overlaps. This proves closedness on
the entire space and on the ordered covers.

\stage{Dimension at a point of the Gram open}
We claim that $\Sigma_4$ is locally pure of dimension
\[
       \underbrace{(16e_T-6+m)}_{\text{base before weights}}
       +\underbrace{4s}_{\text{unit characters}}
       +\underbrace{6}_{\text{matrix coordinates}}
                =16e_T+4s+m .
\]
We explain separately the last summand and the purity.

At every finite extension point with nonzero Gram determinant,
the proof of \eqref{eq:six} at $x'$ gives, after extending
scalars and suppressing the old weights, six relative formal
parameters over the determinant ring. To obtain a local
analytic product choose six linear combinations of analytic
matrix generators giving a basis of the relative cotangent
space. Complete these to coordinates in the ambient relative
polydisc. Eliminate the complementary directions using rows
of the equations with invertible Jacobian in those directions.
The six chosen coordinates have invertible linear part in
\eqref{eq:six}, so are formal parameters. All remaining
equations vanish on completion, hence as germs by faithful
flatness. The analytic product persists on pulling back
the finite graph.

To isolate a point of the finite graph lift the idempotents
of the central fibre on a smaller disc by iteration on
approximate idempotents. Each resulting direct factor is
still torsion-free over the base. Each of its components
dominates the base. Adjoining the six open coordinates gives
the displayed dimension on every component.

\stage{Density of weights with large gaps}
Near an algebraic centre prescribe lower bounds for all
$h_{\tau,i+1}-h_{\tau,i}$. Algebraic weights satisfying them
are Zariski dense on every component. First use the exponent
coordinates, independent by the embedding decomposition of
$K$. Vary by multiples of both a deep power of three and
the torsion order. Choose position four first, then work
back to position one. Each one-sided inequality leaves
infinitely many choices with an accumulation point in the disc.
Apply the identity theorem in one variable successively.

For a finite dominating component a nonzero function divides
a nonzero base element in its coordinate domain, by an
integral equation with nonzero constant term. If the
function vanished over every weight just constructed,
that base element would vanish there too, although the
other base coordinates vary freely. This proves density
on the component, also after isolating a factor over the
centre. Expanding in the six free coordinates extends the
assertion to each germ of the pulled-back graph.

\subsection{The two uses of a change of weight}
For a fixed embedding $\tau$ and adjacent positions $i,i+1$
we will use a differential in two directions. At the crossing
we lift a vector through the differential to prove that a
new ordering occurs. At a regular weight we rule out the image
of the differential to obtain a highest-weight relation.

\stage{The change in the characters}
Suppose $l=h_{\tau,i+1}-h_{\tau,i}>0$ is an integer, so
$l=1+\kappa_{\tau,i}-\kappa_{\tau,i+1}$. Put
\[
  D_i=E_{i+1,i,\tau}^{\,l}.
\]
This carries the highest weight $\kappa$ to
$\kappa(\tau\circ\alpha_i)^{-l}$ with $\alpha_i=e_i-e_{i+1}$.
For the simple raising operator at $i$ the commutator on a
highest vector has coefficient
\[
             l(\kappa_{\tau,i}-\kappa_{\tau,i+1}-l+1)=0 .
\]
The other simple raising operators commute with the chosen
lowering operator. The same calculation applies to $w=t_jv$,
which is still highest for the Lie action.

To pass through the sum over $u$, we need a group identity
even when $w$ has no $N_0$-invariance. For every positive
root vector $X$ we have $Xw=XD_iw=0$. Thus every positive
power of $\operatorname{ad}X$ applied to $D_i$ kills $w$.
The same holds for iterated commutators with different
positive root vectors, by expansion on $w$. The adjoint
action of a root subgroup on $D_i$ is polynomial in the
corresponding $\operatorname{ad}X$, so
\[
              (\operatorname{Ad}(u^{-1})D_i)w=D_iw
                         \qquad (u\in N_0).
\]
This gives $D_iut_jv=uD_it_jv$. Moving past the torus gives
\[
                  D_iU_j=\tau(\varpi)^{l[i=j]} U_jD_i .
\]
On a nonzero image the value of $U_i$ is divided by
$\tau(\varpi)^l$, exactly the change in $\kappa(t_i)$.
Thus all $d_j$ stay fixed. The new pair of numbers at
$\tau$ is $(h_{\tau,i}+l,h_{\tau,i+1}-l)$, the old pair
in reverse order.

\stage{Why the lift uses generalized vectors}
For $i=2$ and $l=1$ we know the target occurs and want a
preimage. The top arrow acts on vectors. The bottom arrow
is the implication for the specified orders in the first
two rows of the \hyperref[tab:crossing-orders]{opening table}.
\[
 \begin{array}{rcl}
  (1,1,2,2)&\xrightarrow{\ D_2\ }&(1,2,1,2)\\[2pt]
  \text{nonzero source}&\Longleftarrow&\text{nonzero target}.
 \end{array}
\]
Two features of the lift can already be seen in the example
\[
 U_*^{\rm s}=c\begin{pmatrix} b&1\\0&b\end{pmatrix},
 \qquad U_*^{\rm t}=(b),\qquad D=(0\ \ 1),\qquad b\ne0 .
\]
Here $DU_*^{\rm s}=cU_*^{\rm t}D$. The second basis vector
lifts $1$, yet every source eigenvector maps to zero. Also,
if $|cb|<|a|<|b|$, a common cutoff $a$ would lose the whole
source. We must lift in the generalized part and rescale the
cutoff.

\stage{A primitive on the tower}
First forget the eigenvalues. In a regular section take the
chosen lower root last in product coordinates. Its first-order
operator becomes a constant-coefficient directional derivative.
In rational coordinates on the root group, scale the direction
to an integral vector with a unit entry and complete it to a
basis over the coefficient integers. This change of series
variables and its inverse preserve the Gauss norm. We make no
change to the rational points of the ball.

On smaller clopen balls take a primitive of order $l$,
sending the monomial $x^b$ to
\[
                  \frac{x^{b+l}}{(b+1)\cdots(b+l)} .
\]
The reciprocal denominator has $3$-adic norm at most
$(b+l)^l$, absorbed by the exponential decay from subdivision.
Restoring the scale, extending by the source covariance and
applying the equivariant projection give surjectivity on
locally analytic vectors.

\stage{Projecting the primitive}
Take $v$ on the required target primary part and $w$ with
$D_iw=v$. At a common finer depth both vectors are analytic
and $D_i$ is bounded. On a rescaled ball a partial derivative
multiplies by an integer and the change of scale costs a fixed
constant. The factor $t_i$ occurs $L$ times at our place in
$t_*$. For $c=\tau(\varpi)^{lL}$ we therefore have
\[
     D_i\,\frac{U_*^{\rm s}}{ca}
       =\frac{U_*^{\rm t}}{a}\,D_i .
\]
Choose $|a|$ below the target modulus and outside the spectral
moduli of both $U_*^{\rm t}$ and $c^{-1}U_*^{\rm s}$. On a
common annulus intertwine the resolvents and take constant
Laurent coefficients. This gives
$D_iP_{\rm s}(ca)=P_{\rm t}(a)D_i$, so $P_{\rm s}(ca)w$
still maps to $v$.

On the direct sum of the two finite windows use the same
commuting operators, multiplying the source $U_i$ by
$\tau(\varpi)^{-l}$ and leaving the other translations and
determinant operators unchanged. In the image algebra the
primary idempotent for the target values fixes $v$ and
commutes with $D_i$. Applying it to the projected primitive
finishes the lift. Because this works on generalized parts
we can repeat one embedding at a time, obtaining the order
$(1,1,2,2)$ with the original smooth roots.

\stage{Algebraicity at large gaps}
Now fix the window first. Since the translation valuations
are bounded, a nonzero derivative for a sufficiently large
gap would yield a translation value of valuation
\[
                  v_3(U_i)-l\,v_3(\tau(\varpi))<0.
\]
Every raw translation sum preserves the continuous unit ball.
This rules out such an image. Hence the missing highest-weight
relations hold on the dense set of large-gap weights.

By the highest-weight presentation these vectors are evaluations
of Lie maps from the algebraic representation of highest weight
$\kappa$. The orbits of the maps under the conjugated group
action are locally analytic with zero derivative, hence smooth.
The maps are invariant under the upper integral Borel $B_0$,
and $U(t)$ acts by $\kappa(t)$ times the smooth sum.

For Iwahori invariance we still need the opposite subgroup.
Choose a common deep $\bar N_r$ fixing the maps on a finite
invertible summand. For a high enough power $t$ of $t_*$,
Gauss decomposition and contraction of the opposite subgroup
show that the Iwahori permutes the cosets $ut(B_0\bar N_r)$.
The sum therefore lands in the Iwahori invariants. Surjectivity
of $U(t)$ on the summand puts the whole summand there. The same
argument applies to a single simultaneous eigenline satisfying
all highest-weight relations.

\stage{The first $i$ lines}
Normalize by $v_q(q)=1$ and denote embedding averages by bars.
The translation formulas give
\[
 \begin{aligned}
       v_q(d_i)&=\overline h_i+v_q(U_i/U_{i-1}),\\
       v_q(d_1\cdots d_i)&=\sum_{a\le i}\overline h_a+v_q(U_i).
 \end{aligned}
\]
At large gaps the first equality excludes repeated roots and
norm ratios. The passage to spherical vectors therefore gives
a crystalline representation at every such point on the Gram
open.

In the second equality the minimum Hodge number on the span
of the first $i$ eigenlines is $\sum_{a\le i}\overline h_a$.
Choosing a different set of indices at even one embedding
raises this minimum by at least the smallest gap divided by
$[K:\mathbf Q_3]$. Take that quotient larger than the uniform
bound on $v_q(U_i)$. A change would put the Hodge number
above the Newton number, contradicting weak admissibility.
Thus the first $i$ lines have the prescribed induced filtration
for every $i$. The exact filtered module comparison
\cite[Thm.~A]{Berger}, with induced and quotient filtrations,
gives a saturated flag of Robba modules with parameters
\eqref{eq:four}. This conclusion concerns Robba modules.
The Galois representation need have no stable flag.

\stage{A closed test on each prefix}
Taking determinants of these submodules gives the condition
\begin{equation}\label{eq:prefix}
 \operatorname{Hom}\big(\mathcal R(\delta_1\cdots\delta_i),
            \textstyle\bigwedge^i D_{\rm rig}(V)\big)\ne0
               \qquad(1\le i\le4)
\end{equation}
at every place. The first kernel of the finite projective
Herr complex computes this Hom. Nonvanishing is a rank test
given by minors after arbitrary base change
\cite[Thms.~2.2.17, 4.4.2--3, 4.4.5]{KPX}.
By density it holds on $\Sigma_4$ near a Gram point in every
window centred at algebraic characters. This includes windows
centred at shifted characters.

In particular suppose the induced numbers are strictly
increasing and the $i$-th prefix product is a simple return
eigenvalue in the exterior power. A shift at $i$ raises the
source filtration sum at $\tau$ by $l$ without changing this
eigenvalue. The unique possible image line has the smaller,
original filtration number. No nonzero filtered map to that
line exists. Applying \eqref{eq:prefix} in the shifted window
therefore excludes the shift.

\stage{A closed test for an algebraic eigenvector}
At a fixed dominant weight we also need to detect a true
joint eigenvector killed by all $D_i$. For a window of rank
$r$, trivialize locally and form a matrix with $r$ columns.
Use the prescribed eigenvalue equations and every coefficient
of the analytic orbits of the derivatives as rows. Even for
infinitely many rows the common kernel is nonzero over a residue
field precisely when all $r$-rowed square minors vanish. If
the rows span the dual, some $r$ already do so.

This procedure specializes the equations before taking the
kernel. Multiplication by $u$ on $E[[u]]$ has zero kernel,
but at $u=0$ it has a one-dimensional kernel. Forming the
kernel first would lose a vector that need exist only at the
point in question.

For a whole fixed-weight fibre, repeat the elimination of
\S\ref{subsec:four-support} on an affinoid with prescribed
invertible translation values, using one sufficiently deep
level. On the free module $E_b$ of the first $b$ coordinates
set
\[
        J(v_1)=\big(v_1,(1-D_{22})^{-1}D_{21}v_1\big).
\]
Let $Q$ project the free Tate model to the given summand.
Append to the eigenvalue equations on $E_b$ the coefficient
rows of
\[
              D_{i,\tau} QJ(v_1)=0
                        \qquad\text{for every }i,\tau ,
\]
where we have made the embedding explicit. Since the weight
is fixed, each derivative has fixed order. These are bounded
maps on orbit expansions with coefficients commuting with
specialization.

The eigenvalue equations themselves give $QJ(v_1)=J(v_1)$.
Every locally analytic eigenvector occurs at this depth
because a power of $U_*$ improves its radius and scales it
by a nonzero scalar, preserving vanishing of all derivatives.
Thus the maximal minors of this $b$-column matrix test exactly
the required existence condition. They give a closed locus
independently of any common choice of spectral gap and agree
on a window with the reduced locus of the $r$-column test.

\subsection{Two filtrations with the same dimension bound}
We now refine \eqref{eq:prefix} around two crystalline
points. Let $n=[K:\mathbf Q_3]$. In both calculations
the $d_i$ are distinct, their ratios avoid $q^{\pm1}$
and the specified parameters are
\[
 \mathcal L(d_i,h_i)=
 \mathcal R\left(\operatorname{unr}(d_i)
                   \prod_\tau\tau^{-h_{\tau,i}}\right),
 \qquad h=(1,1,2,2).
\]
Recall the last two rows of the
\hyperref[tab:crossing-orders]{opening table}. For these
same specified numbers the filtration can induce two
different orders on the flag.
\[
\begin{array}{lcc}
 &\text{specified}&\text{induced}\\ \hline
 \text{crossing after lifting}&(1,1,2,2)&(1,2,1,2)\\
 \text{transverse flag}&(1,1,2,2)&(1,1,2,2).
\end{array}
\]
At the crossing the central representation is a direct
sum of two planes as in part~I of
Proposition~\ref{prop:saturation}. Each has numbers $(1,2)$,
and neither eigenline is a high line at any embedding.
Ordering by planes gives the indicated reversal in the middle.
We will bound the local framed tangent dimension, including
the four characters, by $16+10n$ in both rows.

\stage{Two common outer steps}
Put $D=D_{\rm rig}(V)$ and $L_i=\mathcal R(\delta_i)$.
Ask for nonzero maps
\[
                     L_1\xrightarrow{\ j\ }D
                         \xrightarrow{\ p\ }L_4 .
\]
At either centre distinct returns make the two Hom spaces
one-dimensional. The image of $j$ is saturated and $p$ is
onto. For each first Herr differential invert a minor of
size one less than the rank of the source. On the locus of
nonzero kernel we can solve for every coordinate but one,
and normalizing that coordinate gives a universal map.
Near the centre $\operatorname{Hom}(L_1,L_4)=0$, hence $pj=0$.
On the dense regular set the flag supplies both maps, so
their minor conditions hold on the reduced support. Shrink
using the fundamental annulus argument in
Lemma~\ref{lem:line-incidence} to preserve saturation and
surjectivity.

\stage{Three conditions on the middle quotient}
Form $M'=\ker(p)/j(L_1)$ of rank two. Impose
\[
 L_2\longrightarrow M'\text{ nonzero},\qquad
 L_2L_3\simeq\det M',\qquad
 \operatorname{Sen}_\tau(M')=\operatorname{Sen}_\tau(L_2\oplus L_3),
\]
where juxtaposition means tensor product and $\operatorname{Sen}_\tau$
denotes the characteristic polynomial. Requiring saturation
of the first map here would lose the two-plane point.

At either centre the middle Hom is one-dimensional. The only
possible image is in the $d_2$-line and the specified number
one is at most its induced number at each embedding. The
determinant Hom is also one-dimensional, generated by an
isomorphism. For each Hom the minor used above reduces the
first differential by row and column operations to an identity
block and a remaining column below the pivot rows. The maximal
minors set this column to zero. Thus we have a normalized map
even over the dual numbers, including when the middle image
fails to be saturated. The determinant map stays invertible
after shrinking.

The Sen condition is closed by
\cite[Def.~6.2.11, Lem.~6.2.12]{KPX}. The flag gives all
three conditions on the dense regular set of $\Sigma_4$,
hence on the reduced support nearby. They apply also to
nearby ordered crystalline points of this Hodge type with
strict outer steps. In particular the middle $d_2$-line has
induced number one or two at each embedding, either of which
admits a map from the specified number one.

\stage{The transverse flag}
For a transverse flag all steps remain saturated. The module of
endomorphisms preserving the flag has rank $4+3+2+1=10$.
The rank-one quotients and the exclusions on roots give
$H^2=0$ by \cite[Prop.~6.2.8]{KPX}, so the Herr Euler
characteristic gives $h^1=10n+h^0$.

To count the characters as well, split a deformation over
the dual numbers on the underlying modules, averaging to
respect finite torsion. The variations of the two actions
give a Herr cocycle in these endomorphisms. A new splitting
adds a coboundary. The diagonal classes recover the
character variations by reciprocity,
\[
       H^1(\mathcal R)=\operatorname{Hom}_{\rm cts}(K^\times,E).
\]
For a zero class full faithfulness leaves only a change
of frame, with stabilizer of dimension $h^0$. The framed
bound is therefore
\[
                (10n+h^0)+(16-h^0)=16+10n .
\]

\stage{The flag from two planes}
Keeping only the outer steps gives a block upper triangular
module $\mathfrak p$ with block sizes $1,2,1$ and rank
$1+4+1+2+1+2=11$. At the central point
\[
       M'=\mathcal E_2\oplus\mathcal E_3,\qquad
       \mathcal E_2=\mathcal L(d_2,2),\qquad
       \mathcal E_3=\mathcal L(d_3,1).
\]
The indices follow the roots. The actual filtration numbers
$2,1$ are in the opposite order from those prescribed for
the characters.

Apply the rank-one test using the actual filtration to
$\mathfrak p$ and to the kernel of its projection to
$\operatorname{End}(M')$. Both have vanishing $H^2$.
As above this gives a bound $16+11n$ before including the
middle characters. It also gives surjectivity on $H^1$ to
the middle endomorphisms. Their two diagonal summands split
at the centre, so we have a surjection onto
$H^1(\mathcal R)^2$. Denote its components by $c_2,c_3$.
We will show that the two middle characters add no dimensions
and that the Sen condition removes exactly $n$ from this
upper bound.

\stage{Recovering the character variations}
The central map to the middle quotient is $(f,0)^t$ with
$f:\mathcal L(d_2,1)\to\mathcal E_2$. Since its image is
unsaturated, we must check that composition with $f$ detects
a character variation. Twist by the inverse of the source
to get
\[
 0\longrightarrow\mathcal R\longrightarrow
 \mathcal R\bigl(\textstyle\prod\tau^{-1}\bigr)
 \longrightarrow D_f\longrightarrow0 .
\]
Write $D_-=\mathcal R(\prod_\tau\tau^{-1})$. The map takes
$1$ to a generator of $tD_-$ up to scalar. The ideals
$(t_\tau)$ are pairwise comaximal with product $(t)$
\cite[Ex.~6.2.6, Not.~6.2.7, Prop.~6.2.8]{KPX}, so
\[
                  D_f\simeq\bigoplus_\tau D_-/t_\tau D_- .
\]
On Frobenius invariants in the $\tau$-summand the Sen
operator acts by $-1$ \cite[Lem.~6.2.12]{KPX}. Joint
invariants have Sen weight zero. Thus $H^0(D_f)=0$,
and $f_*$ on $H^1$ is injective.

In a splitting over $E[\epsilon]/(\epsilon^2)$ write the
lift as $(f,0)^t+\epsilon(v_2,v_3)^t$. For either Herr
generator take the first row of the intertwining identity
to first order. The $(2,3)$ variation of the target acts on
zero. The source contributes $-\dot\delta_2$ composed with
$f$ and the $v_2$ term is a coboundary. In cohomology this
leaves
\[
                   f_*(c_2-\dot\delta_2)=0 .
\]
The other off-diagonal entry affects only the second row,
which can impose further restrictions. Injectivity gives
$\dot\delta_2=c_2$. The determinant gives $\dot\delta_3=c_3$,
including the unramified values. In particular a trivial
deformation of the partially flagged object has zero
character variations. The normalized maps are unique by the
minor calculation. Forgetting the two middle parameters is
therefore injective on tangents and the bound remains
$16+11n$.

\stage{One independent equation per embedding}
Let $b_2,b_3$ be the Sen derivatives of $c_2,c_3$ at one
embedding. The differential of the Sen polynomial on
$H^1(\operatorname{End}(M'))$ is invariant under the
diagonal torus of $\mathcal E_2\oplus\mathcal E_3$.
Both off-diagonal spaces have nontrivial torus character,
so their contributions are zero. On the diagonal use
direct sums of character deformations. The two variations are
\[
\begin{aligned}
 \text{middle matrix}\quad &-b_2(T+1)-b_3(T+2),\\
 \text{ordered characters}\quad &-b_2(T+2)-b_3(T+1).
\end{aligned}
\]
The coefficients of $T$ agree. Exchanging the two linear
factors changes the constant term, forcing $b_2=b_3$.

To test independence set $c_3=0$ and use the diagonal
surjection to prescribe $c_2$. On a sufficiently small
group of principal units, the logarithm identifies additive
character variations with $\mathbf Q_3$-linear maps $K\to E$.
Over the splitting field the $n$ embeddings form an $E$-basis
of these maps. We can thus vary one Sen derivative at a time.
There is no condition on the unramified directions from this
comparison. The bound is $(16+11n)-n=16+10n$, as required.

\stage{When the support fills a germ}
Take a point of $\Sigma_4$ in either row at which the relative
map and the remaining old conditions are smooth. Away from
three the scalar tests or a restriction to the chosen pure
germs impose those conditions on the support. Write $Z_{\rm test}$
for the pullback of all the closed tests. Sum the local
bounds and add the smooth relative dimension to get
\[
 \begin{aligned}
 16e_T+4s+m
  &=\dim\Sigma_4\\
  &\le\dim Z_{\rm test}\le\dim T Z_{\rm test}\\
  &\le 16e_T+10s+(m-6s)=16e_T+4s+m .
 \end{aligned}
\]
The first equality comes from the finite graph, independently
of the tangent calculation. Equality throughout makes the
local ring of $Z_{\rm test}$ regular. Every proper closed
subgerm would have smaller dimension. The reduced support
therefore fills the germ. We have used distinct roots here.
We will reach repeated roots by closedness.

\subsection{From two planes to a prescribed first character}
The two tangent calculations give local inclusions in the
support. To extend each inclusion we need an irreducible
generic fibre and a point at which the appropriate
calculation applies.

\stage{Generic fibres of the selected components}
Let $B$ be the ring of a flat integral component used here,
a complete local quotient of $\mathcal O[[X_1,\ldots,X_b]]$
with the maximal ideal topology. The formal scheme
$\operatorname{Spf} B$ is Noetherian, adic and flat over
$\mathcal O$, with reduced closed subscheme finite over
the residue field. Its finite normalization is local by
completeness and integrality. The single connected component
of the normalization gives a single irreducible component
of the rigid generic fibre by \cite[Thm.~2.3.1]{Conrad}.
A closed analytic locus containing a nonempty admissible
open therefore contains the fibre
\cite[Lem.~2.2.3]{Conrad}.

For each old condition we have flatness of the relative
map at the arc over a flat old base. Thus $\pi$ is regular
in the local domain there. The selected minimal prime omits
$\pi$, giving the flatness just used. This applies also to
the model of a normalized germ constructed below.

\stage{Varying the return and filtrations}
Adjoin a period frame at a framed crystalline point.
The period module and filtrations on the framed crystalline
ring are available by \cite[Thms.~6.1, 6.6]{WE}. Transport
the frames at the remaining unramified indices, leaving
one return matrix.

The map to that matrix and the labelled flags is smooth by
the Artin calculation in \S\ref{sec:labels}. For prescribed
lifts of the parameters the filtered modules are successive
strict extensions and hence weakly admissible. Strictness
makes the equivalence respect both the coefficient action
and quotients by every ideal. Length and Nakayama give a
free representation. It remains to lift its basis. With
symplectic frames one keeps the multiplier fixed.

Eliminate independent equations as for \eqref{eq:six} and
use faithful flatness of completion to obtain local analytic
sections of the map. Shrink to retain the marked lattice.
These sections will let us specify the variations directly
on period data.

\stage{The first component}
Away from three take the old conditions of
Proposition~\ref{prop:matched} through the surface. At
three use the unflagged $B_2$ twisted by $\varepsilon^{-1}$.
Call the selected component through the arc $C$. On the
generic fibre order all four roots of each crystalline
return, equivalently ordering them before the twist.
We enter this cover at the two-plane crossing and leave
it at a transverse point shared with the condition of
\S\ref{sec:incidence}. To pass between the two spaces we
will identify the marked global matrices at that point.

\begin{proposition}[From the two planes to the first character]\label{prop:saturation}
\resultbookmark{3}{Proposition}{From the two planes to the first character}
In S the entire ordered cover of $C$ lies in $\Sigma_4$, with
$h=(1,1,2,2)$ and the indicated twisted roots. Moreover let
$D^*$ denote the image of Lemma~\ref{lem:line-incidence} over
$k=L_v$ with data $(V,\delta,z)$. In the local construction
\eqref{eq:ordered-middle}, write $q_k$ for the residue
cardinality of $k$ and set
\[
              y^2-zy+q_k=0,\qquad
       (\eta_1,\eta_2,\eta_3,\eta_4)
       =(\delta,\operatorname{unr}(y),
                  \varepsilon^{-1}/\eta_2,\varepsilon^{-1}/\delta).
\]
Fix a normalization germ as there. On the selected relative component
for this old condition, restricted to the upper field, the entire
support assertion holds with
\[
 V|_{G_K}\varepsilon^{-1},\qquad
            \delta_i=(\eta_i\circ N_{K/k})\varepsilon^{-1}.
\]
Independent old comparison frames and smooth away-from-three
data through the indicated pure points are allowed.
\end{proposition}
\begin{proof}
Follow the right column of the diagram. At the top right
we have taken the limit $b=0$ but have yet to lift through
the derivative. The lift changes the specified order to
$(1,1,2,2)$ while the induced order stays $(1,2,1,2)$.
The first inclusion uses the two-plane tangent bound and
the second the transverse bound. The left column supplies
the points used in these steps.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\centering
\pdfbookmark[4]{Diagram. The crossing and the transverse point}{diagram-two-crossings}
\phantomsection\label{map:two-crossings}
\begin{tikzpicture}[x=1.06cm]
 \node[smallbox,text width=5.15cm] (ab) at (-3.65,0)
  {Two planes at separated weights\\
   $b=2\cdot 3^l$, \quad $z'\ne0$ fixed};
 \node[smallbox,text width=5.15cm] (cross) at (3.65,0)
  {Two planes at $b=0$\\
   both orders $(1,2,1,2)$};
 \node[smallbox,text width=5.15cm] (scalar) at (-3.65,-2.55)
  {Scalar return at $b=z'=0$\\
   one point in the ordering fibre};
 \node[focus,text width=5.15cm] (ord) at (3.65,-2.55)
  {Entire ordered cover of $C$\\
   prescribed $h=(1,1,2,2)$};
 \node[smallbox,text width=5.15cm] (line) at (-3.65,-5.1)
  {Normalized data $(V,\delta,z,y)$\\
   over the lower field $k$};
 \node[focus,text width=5.15cm] (final) at (3.65,-5.1)
  {Entire relative component\\
   for the first character};
 \draw[arr] (ab)--node[lbl]{$b\to0$}(cross);
  \draw[arr] (cross)--node[lbl]{lift to $(1,1,2,2)$\\two-plane tangent test}(ord);
 \draw[arr] (scalar)--node[lbl,above]{Part III}(ord);
 \draw[arr] (ord)--node[lbl]{common transverse point\\and transverse tangent test}(final);
 \draw[arr] (line)--node[lbl,above,fill=none,yshift=1pt]{Parts IV--VI}(final);
\end{tikzpicture}
\end{minipage}
\par\medskip

\proofpart{crossing-separation}{I. Separating roots and separating weights}
We will let a weight parameter $b$ tend to zero while
a parameter $z'$ separating the roots remains nonzero.
We will need the point where both vanish only to prove
irreducibility in part~III.

At each upper place start with $H^1(E_0)^{\oplus2}$.
The returns at the centre are scalar, so in each plane
choose a basis whose axes avoid all the high filtration
lines. Multiply the four return roots on the axes by
$1+c_i z'$ with distinct $c_i$. The period sections give
planes $W_1(z'),W_2(z')$ on a common small disc. Shrink
so that for $z'\ne0$ the four roots are distinct, with
no norm ratios, and each eigenline avoids the high lines
in its own plane.

On a small $3$-adic disc in $b$ form
\[
              W_1(z')\varepsilon^{b-1}\oplus
                     W_2(z')\varepsilon^{-b-1}.
\]
Triviality locally modulo three makes the powers analytic.
Fix the data away from three. Apply a single section of
Lemma~\ref{lem:arc-section} over the product of the discs,
keeping the Gram determinant and relative minor nonzero.
This chooses the marked global matrices simultaneously
for the two specializations.

\proofpart{crossing-limit}{II. Reaching the crossing}
For $b=2\cdot3^l$ with $l$ large we have the prescribed
$2+2$ condition, including the unramified correction to
the twists. The unit characters are $N^{b-1}$ and
$N^{-b-1}$ as in Lemma~\ref{lem:old-labels}.
By \eqref{eq:block-coordinate} the parallel exponents
are $\kappa=(b-1,b-1,1-b,1-b)$, a dominant weight.
Proposition~\ref{prop:matched} gives a nonzero block
fibre. Dualizing a nonzero scalar quotient and using the
algebraic comparison produces a parahoric vector. Take
simultaneous eigenvalues for the commuting block operators.

The calculation at Iwahori level recovers the four crystalline
roots on the Gram open. Since $1+c_i z'$ are units the two
slopes in the first block are $3/2-b$ and those in the
second $3/2+b$. The disjoint intervals at the break identify
the blocks themselves. The adjacent intertwiners give either
order within each pair, proving occurrence at these weights
in the required order.

Fix $z'\ne0$. The multipliers relative to $b=0$ are
\[
 \begin{array}{c|cc}
 &W_1&W_2\\ \hline
 \text{smooth roots}&q^{-b}&q^b\\
 \text{complete characters}&\varepsilon^b&\varepsilon^{-b}.
 \end{array}
\]
For the second row combine the smooth and algebraic parts
in \eqref{eq:four} using $\varepsilon(x)=N(x)|x|_K$.
At a uniformizer these two factors have opposite valuations.
Consequently the complete characters converge even on a
uniformizer, although the first row alone gives no such
limit. By our common section the global matrices and marked
data converge at the same time.

Closedness gives the two-plane point at $b=0$, with both
orders equal to $(1,2,1,2)$. Take a preimage under the middle
derivative on the generalized parts, one embedding at a time.
This puts the specified order $(1,1,2,2)$ in $\Sigma_4$ with
the same smooth roots and the same filtered module. The
induced order is still $(1,2,1,2)$. We can now apply the
tangent bound at the crossing.

\proofpart{crossing-cover}{III. The ordered cover}
The ordered crystalline cover satisfies the closed tests
near the point just obtained. The two-plane tangent bound
puts a neighbourhood on that cover in $\Sigma_4$. To extend
this inclusion we must show that different orderings cannot
lie on separate components over the irreducible base $C$.

The cover is finite free. Adjoin one root of the monic
return polynomial, divide by the corresponding monic linear
factor and repeat. At each stage powers below the current
degree give a basis. At $z'=b=0$ all returns are scalar,
so there is only one geometric point in the ordering fibre,
possibly with multiplicity.

\stage{The local ring over the scalar return}
The base is relatively smooth over the old conditions here.
After adding period frames, geometric integrality of the
completion reduces, up to smooth variables, to the product
of ordered matrix-root covers at scalar matrices. Translate
each matrix and its roots by the common scalar. Equating
the characteristic coefficients with the elementary symmetric
functions gives homogeneous equations in the new variables.

The distinct-root open is irreducible by diagonalization,
using ordered roots and a change of basis, and reduced
since ordering distinct roots is étale. Freeness over the
matrix coordinates makes restriction off the discriminant
injective. This makes the graded ring a domain, also on the
product over the places after scalar extension. In the
completion, the product of the first nonzero homogeneous
terms of two series is still nonzero. We thus have a domain
on completion and can descend from the period frame torsors.

\stage{Every component meets this fibre}
Take an affinoid of the base whose inverse image meets a
given component. Its intersection with that inverse image
contains an affinoid component by \cite[Cor.~2.2.9]{Conrad}.
Going down for the finite free algebra contracts a minimal
prime to a minimal prime. Thus the finite closed image of
the component has full dimension and is the entire base
by \cite[Cor.~2.2.7]{Conrad}. Every component passes through
the unique ordering over the scalar point. Local integrality
there leaves just one component. The analytic identity
principle extends the support inclusion to the whole ordered
cover, proving the first assertion.

\proofpart{crossing-model}{IV. A model for the second local condition}
Return to the chosen normalization germ in
\eqref{eq:ordered-middle}. Each such germ is finite and
dominant over $D^*$, also on completion. We need an
integral base for Proposition~\ref{prop:arc} on which
we can both lift nearby points of $D^*$ and pull back
$\Sigma_4$ on the entire generic fibre.

\stage{Lifting into a chosen neighbourhood}
Shrink the base and lift idempotents to separate the factors
over the centre. Each retained factor has closed image
containing the full germ. A centred coordinate on this factor
is nilpotent on the central fibre, a local Artin algebra.
Some power is thus a sum of base deviations times analytic
functions bounded on a fixed finite affinoid representative.
Shrinking the base makes these powers uniformly small.
Consequently all sufficiently near points lift into the
prescribed neighbourhood after finite extension, also when
the quadratic has a double root at the centre.

\stage{Defining the maps on the entire fibre}
Take the centre rational after finite extension and present
the normalized germ in centred coordinates $X$. Rescale to
make the equations and all the coordinate functions of the
maps converge on the closed unit polydisc. Take the radius
small enough that the old matrix deviations have Gauss norm
less than one. For a possibly nonunit uniformizer value $g$
of a character, impose this bound on $g/g(0)-1$ to keep $g$
invertible. Include the finitely many restrictions and twists
in these choices. Take a smaller normal integral affinoid
neighbourhood $U$ of the centre with all $|X_i|$ uniformly
less than one. For $A=\mathcal O(U)$ put
\[
        B=\operatorname{im}\bigl(\mathcal O[[X]]\longrightarrow A\bigr)
\]
with the quotient topology.

The ring $B$ is flat over the integers and geometrically
integral. Normality puts the algebraic constants of
$\operatorname{Frac}(A)$ in $A$. Evaluation at the centre
embeds them in the ground field. This gives linear disjointness
from any finite coefficient extension, and finite free scalar
extension preserves $B\hookrightarrow A$.

All series in the kernel converge on the open unit polydisc.
After clearing constant denominators the original equations
belong to the kernel. Conversely every additional relation
vanishes on $U$. The resulting generic fibre contains $U$
and has the specified germ. Its points all satisfy the
equations, and the bounds on the larger polydisc define the
required maps on the entire fibre. In particular the integral
matrix coordinates give a continuous map from the unrestricted
old ring to $B$. Include the other old coordinates in the
same way. This model can be fixed before the auxiliary cyclic
extension, in which the old places split and their values
are merely repeated.

\proofpart{crossing-common}{V. A common transverse point}
We seek a single system of global matrices with two local
descriptions, one on the ordered cover and one on this second
component. First choose the local period data.

In the original crystalline module choose a line in the first
eigenspace. By semisimplicity complete it to a symplectic
eigenbasis, even at a self-paired root. Multiply the roots by
\[
              1+t,\quad 1+2t,\quad(1+2t)^{-1},\quad(1+t)^{-1}.
\]
Paired products stay fixed. Perturb the Lagrangian filtration
at each embedding so that the planes spanned by the first
line and either middle line are both transverse to it. Each
requirement is dense open in a Grassmann chart. A general
line through the centre meets their intersection arbitrarily
near the centre.

We may take distinct roots with no norm ratios after all
the restrictions in use. For example the products of the
first and a middle factor have exponents $(1,1)$ and
$(1,-1)$ in $1+t,1+2t$. These remain different after any
common positive power. The excluded equalities thus cut
out proper conditions in $t$.

The perturbed first line has induced number zero by
transversality. Its orthogonal quotient has numbers $0,1$
and the two perturbed middle roots. The first return root
and induced filtration give the character of
Lemma~\ref{lem:line-incidence}, and the sum of the two
middle roots gives $z$. These are points of $D^*$ tending
to the specified point even if the original first eigenspace
had dimension greater than one. Lift a suitable point into
the neighbourhood in part~IV. Its restricted and twisted
data satisfy the unflagged crystalline condition as well.

\stage{Identifying the global matrices}
Use Lemma~\ref{lem:arc-section} with the same old matrices
in both descriptions. Keep the unrestricted Jacobian columns,
the free values and $t_0$ fixed. The common equations then
give identical global matrices, frames and moving parameters.
Only now impose the orderings. This puts a point on both
selected components with the Gram determinant and relative
minor nonzero. By part~III it lies in $\Sigma_4$. The
transverse tangent calculation therefore puts the entire
germ of the four-character tests there in the support.

\proofpart{crossing-propagate}{VI. Extending the second inclusion}
On the second component near this point the first Hom
remains a line, giving a saturated first step. By
Lemma~\ref{lem:line-incidence} the middle quotient varies
crystallinely. Its simple eigenlines vary analytically and
remain transverse to the high lines. The chosen middle
character gives a saturated second step and the determinant
gives the remaining character. Restriction to the upper field
and the common twist preserve the flag.

These nearby points satisfy the transverse tests, so part~V
puts a nonempty open of the second relative component in
$\Sigma_4$. Irreducibility of its generic fibre and analytic
closedness give the inclusion on the whole component.
The marked replacement may itself be noncrystalline.
Relative smoothness was used only at the comparison points,
leaving the original centre unrestricted in this respect.
\end{proof}

\section{Regular points over the original field}\label{sec:original}
\running{Regular points over the original field}
We can now return to $L$. The preceding sections give a
support over a larger field with auxiliary primes still
present. We need regular systems over $L$ with those primes
removed, whose local translations and good polynomials have
the specified limits. A final specialization will retain
the extreme projection.

Take $k=L_v$, $p=3$, $d=[L:\mathbf Q]=[k:\mathbf Q_3]$,
$\mu=\varepsilon^{-1}$ and $r_*=V_3(A)|_{G_L}$, with
the possible twist of \S\ref{sec:fields}. We use the full
arithmetic convention of \S\ref{sec:window}.

\begin{theorem}[Existence of the original summand]\label{thm:original-window}
\resultbookmark{2}{Theorem}{Existence of the original summand}
There is a fixed neat level away from three such that at $a_i=b_i=0$
the joint generalized part of the window with all similitude
copies has nonzero cohomology for the following data.
\begin{enumerate}
\item Take the geometric polynomials \eqref{eq:pospoly} of
$r_*$ at all good spherical places outside a fixed finite set.
\item Use the Borel pair $(U,U_2)=(\alpha,\alpha\beta)$ in O
and the Siegel pair $(U,T)=(\alpha,\alpha(\beta+q/\beta))$ in
P and S.
\item Apply the extreme projection of \S\ref{sec:early-extreme}.
In O the conclusion then holds also for the whole summand
with $e=1$.
\end{enumerate}
There are regular general-type systems at this same tame level
approaching the readings in the first two assertions, with
representations of bounded coefficient degree converging uniformly
in suitable bases to $r_*$. Their labelled weights can be taken
as $(2n_i,n_i)3^j$ in O and $(n_i,0)3^j$ in P and S, for suitable
distinct positive integers $n_i$.
\end{theorem}

These are the inputs to Theorem~\ref{thm:window-exit}.
The proof turns on the dimension of a component $\mathscr X$
of the marked problem over $L$. The same lower bound for
this dimension will be used twice.

\begin{itemize}
\item When $\xi=\chi$ it lets us move off the self-twist
and choose the point $y_0$ deferred in \S\ref{sec:axes}.
Only the early primes enter this argument. We can then finish
the common arc and pull back the upper support to $\mathscr X$.
\item After that pullback we construct a finite map from
$\mathscr X$ to a polydisc whose dimension equals the lower
bound. The map must be dominant. We can prescribe a regular
weight while setting every auxiliary parameter to zero.
\end{itemize}

The resulting points are actual representations of $G_L$.
We will verify algebraicity upstairs, descend the regular
packets to one tame level over $L$, and only there check
the projection in the third assertion.

\subsection{The dimension over the original field}\label{subsec:dimension-over-L}
Use the framed symplectic problem of \S\ref{sec:marks}.
Write $e_L$ for the number of old finite places of $L$,
including $v$ and all ramification, reserving $e_T$ of
\S\ref{sec:matched} for the larger field $T$. Away from
three take germs through the pure points. At $v$ take the
following images, with $w$ variable compact weights.
\begin{center}
\begin{tabular}{@{}cp{.74\linewidth}c@{}}
\toprule
 & Data retained at $v$ & $w$\\
\midrule
O & Ordinary flag with its ordered complete first two
characters $\psi_1,\psi_2$. & $2d$\\[3pt]
P & First line of complete character $\psi_1$ and crystalline
orthogonal quotient of numbers $0,1$. & $d$\\[3pt]
S & Normalization germ of \eqref{eq:ordered-middle}
with data $(\delta,z,y)$ and $y=\beta$ at the centre. & $d$\\
\bottomrule
\end{tabular}
\end{center}
In S the image remembers the character of the line and
forgets the line itself. Let $\mathbb D_{\rm wt}$ be the
disc of compact weights, with coordinates $L_a,L_b$ in O
and $L_a$ in P and S, evaluated on units. By
Lemmas~\ref{lem:target-germ}, \ref{lem:scalar-incidence}
and \ref{lem:line-incidence} the old base has dimension
$10e_L+4d+w$.

\stage{Selecting the component}
If $\xi=\chi$, take $a$ early marks as in
Lemma~\ref{lem:first-batch} with the choices in
\S\ref{sec:axes}. Otherwise take $a=0$. We are still
working with $K_{\rm CM,0}=T_0J_0$ of \S\ref{sec:axes},
before the last cyclic extension. Deletion of the marks
gives the central representation as a point.

Impose the old conditions first, then select a component
through the centre. The marked presentation defines an
analytic germ. Impose its equations on finitely many
generators in their integral residual discs and complete
locally in characteristic zero. On smaller discs the integral
formal model uniformly bounds the words and their limits,
so the evaluations converge.

After finite extension take a geometrically irreducible
reduced representative $\mathscr X$. To do this one can
normalize, isolate a point over the centre and shrink.
The algebraic constants in the fraction field of the normal
affinoid domain lie in that domain. Evaluation at the
rational point identifies them with the coefficient field.
The fraction field is then linearly disjoint from every
finite Galois extension of the coefficients. The affinoid
stays integral under finite coefficient extensions, for
which the tensor product is already complete.

By Lemma~\ref{lem:first-batch} the number of relative
variables minus the number of equations is at least $a-4d$.
Our order of base change and component selection lets us
apply the height bound to each component. Adding the old
dimension gives
\begin{equation}\label{eq:original-lower}
                  \dim \mathscr X\ \ge\ 10e_L+a+w .
\end{equation}
In S this uses only the local construction
\eqref{eq:ordered-middle}. We will use the support assertion
of Proposition~\ref{prop:saturation} in the proof of
Theorem~\ref{thm:original-window}, after fixing both axes.

To choose the replacement point of \S\ref{sec:axes} we
compare \eqref{eq:original-lower} with the dimension of
the locus on which the interchange persists.

\begin{lemma}[Moving off the self-twist]\label{lem:replacement}
\resultbookmark{3}{Lemma}{Moving off the self-twist}
If $\xi=\chi$, each such $\mathscr X$ admits points $y_0$ arbitrarily
close to its centre with connected derived image $\mathrm{Sp}_4$.
\end{lemma}
\begin{proof}
\stage{Isolating the interchange character}
Apply the Gram and commutator minors of
Lemma~\ref{lem:early-extreme} to the marked group. The
central representation factors through the quotient deleting
the marks, so the same argument leaves only the alternative
of two interchanged symplectic planes. Interchange gives a
self-twist by its sign. The group is finitely generated and
has only finitely many characters to $\{\pm1\}$. At the
centre the connected commutant is scalar on each plane.
An invertible intertwiner for a nontrivial self-twist must
then transform by $\chi$. For each other candidate a trace
violates the self-twist identity. Keep these finitely many
traces nonvanishing in the corresponding differences.

On the remaining locus record in each old frame the
self-adjoint involution $J$ with these planes as eigenspaces.
This adds no global dimension. Uniqueness up to scale lets
us solve for the intertwiner on a chart with a nonzero
cofactor. Its square is scalar. A local square root normalizes
the square to one, leaving only a finite choice. The adjoint
sign is locally constant.

\stage{The relative dimension and the places away from three}
Fix the old data including $J$ and take local sections
for the planes. The relative problem lands in the normalizer
with prescribed permutation character. Lemma~\ref{lem:first-batch}
bounds its relative tangent dimension by $a-3d$. A minor of
the relative cotangent presentation witnesses the required
rank and stays nonzero near the centre.

At each old place away from three, four parameters specify
the planes. With permutation and determinants fixed the
two special linear factors contribute six by local Euler,
since their Lie module is a summand of the unobstructed
adjoint. Thus the base including $J$ contributes at most ten
at each such place.

\stage{Reducing the count at three to one plane}
At $v$ the possibilities are O with distinct roots and S.
The interchange extension $k'/k$ is unramified quadratic.
Choose $s\notin G_{k'}$. For fixed planes let $D$ be the
action over $k'$ on the first plane and let $C$ be the
map from the first plane to the second given by $s$. Then
\[
 \det C=\mu(s),\qquad
 D_{\rm second}(g)=C D(s^{-1}gs)C^{-1},\qquad
 s|_{\rm second}=D(s^2)C^{-1}.
\]
Besides $D$ this costs seven parameters, four for $J$ and
three for $C$.

\stage{The ordinary case}
Deep inertia separates the ordinary front plane from the
back, so $J$ preserves the front plane. Project the first
ordinary line to both eigenspaces of $J$. A zero projection
would put this stable line inside one plane while $s$ takes
it to the other. Both projections are therefore nonzero and
span the front plane, with characters $\psi_1,\psi_1\chi$.

For $D$ choose a line, the $d+1$ parameters of $\psi_1$
and, in a fixed splitting, a cocycle in
$Z^1(G_{k'},E(\psi_1^2\varepsilon))$. Local Euler gives
cocycle dimension $2d+1+h^2$. Away from a jump we obtain
\[
                 7+1+(d+1)+(2d+1)=10+3d .
\]
A jump to $h^2=1$ forces $\psi_1^2|_{G_{k'}}=1$ and leaves
only finitely many choices for $\psi_1$, more than absorbing
the extra dimension. On a line chart the cocycles satisfy
linear equations on generator values, justifying these fibre
counts.

\stage{The supersingular case}
The saturated first line and crystalline middle quotient
meet the hypotheses of Lemma~\ref{lem:twist-codim}, with
inert sign and self-adjoint involution. The rank-one Hom
argument there makes $\delta$ unramified near the centre.
It uses only local data, so applies before any further
auxiliary primes are chosen. We claim that the whole
representation on this locus is crystalline.

\begin{enumerate}
\item Over $k'$ the flag gives Sen roots $0,0,-1,-1$ in
total at each embedding. Each plane has sum $-1$ by its
determinant and hence distinct roots $0,-1$. Semisimplicity
of the Sen operators gives the Hodge--Tate property over
$k'$ and then over $k$.
\item On the $\mathbf B_{\rm dR}^+$ lattices consider the
two successive extensions of the three blocks. Hodge--Tate
semisimplicity gives equivariant splittings modulo $t$.
The Hom from quotient to subobject modulo $t$ has constituents
$\mathbf C_3(0)$ and $\mathbf C_3(1)$ only. Lifting a section
from $t^m$ to $t^{m+1}$ twists this Hom by $m$. For $m\ge1$
the twists are positive, so Tate's vanishing of
$H^1(G_k,\mathbf C_3(j))$ for $j>0$ removes the obstruction.
Take a compatible limit and invert $t$ to obtain the de Rham
property.
\item After potential semistability, left exactness and
$1+2+1=4$ give exactness of semistable periods on the flag.
Finite inertia is trivial on the graded pieces, hence
unipotent of finite order and trivial. All slopes are $1/2$.
No two differ by one, so monodromy vanishes. This gives
crystallinity over $k$.
\end{enumerate}

For $D$ with fixed determinant the framed crystalline base
has dimension $3+2d$. There are three return parameters in
period frames and one filtration line at each of the $2d$
embeddings of $k'$. Passing to representation frames adds
and subtracts three. What remains is finite, since
$\delta(\varpi)$ is a return root and
\[
       z=\operatorname{tr}\Phi-\delta(\varpi)-q/\delta(\varpi).
\]
The crystalline locus is closed and the root equations
are finite, so these pointwise bounds apply on the reduction.
The seven parameters above bring the bound at $v$ to
$10+2d$.

\stage{The dimension difference}
Add $10(e_L-1)$ away from three and $a-3d$ in the relative
problem. Comparing with the lower bound gives
\[
\begin{array}{c|c|c}
  &\text{upper bound with interchange}
  &\text{lower bound for }\mathscr X\\ \hline
  \mathrm O &10e_L+a&10e_L+a+2d\\
  \mathrm S &10e_L+a-d&10e_L+a+d .
\end{array}
\]
In either case interchange costs at least $2d$ dimensions.
Every neighbourhood of the centre on each chosen component
therefore meets the complement. By the initial image test
the points there have the required derived group.
\end{proof}

\subsection{From upper support to the original complex}
\begin{proof}[Proof of Theorem~\ref{thm:original-window}]
\pdfbookmark[3]{Proof of the existence theorem}{original-proof}
The argument has three stages. Parts~I and II pull the
support back and prove finiteness over the weight, frame and
mark parameters. Parts~III and IV choose the points and
determine their filtered modules. Parts~V and VI produce
the regular packets and specialize their cohomology.

\proofpart{original-map}{I. Pulling back the upper support}
Use $y_0$ from Lemma~\ref{lem:replacement} if $\xi=\chi$,
and the centre otherwise. This completes the choices of
\S\ref{sec:axes}. The map from $\mathscr X$ to the upper
marked space has the following description.
\begin{enumerate}
\item Restrict to $K_{\rm CM}$ and twist by $\varepsilon^{-1}$.
Real conjugation gives the symmetric polarization. Bring it
to the fixed form by a near-identity basis change as in
Lemma~\ref{lem:axis-bases}. Use the old comparison frames
for the local bases.
\item Copy each early variable $Z$ to all places above its
prime. Set all later variables equal to zero.
\end{enumerate}

\stage{Restriction before augmentation}
To define the first operation on the germ, truncate the
integral matrix problem at a finite precision before imposing
the characteristic-zero conditions. By
Lemma~\ref{lem:marked-group} the original universal matrices
at that precision give representations at all sufficiently
late finite stages. Restrict there and record words for the
generators and local conjugations using residual quotients
large enough for both problems. The limiting words satisfy
the equations at our precision, and this works at every
precision.

At an early place complete splitting allows the same geometric
Frobenius and inertia lift. As the norms tend to one the twist
becomes trivial in the limit. On the conjugate side the
function in \eqref{eq:early-mark} satisfies
\[
 f_Z(T)=(1+ZT)(1+ZT^{-1})^{-1},\qquad
                    f_Z(T^{-1})=f_Z(T)^{-1},
\]
so copying respects the polarization. The later places are
unramified.

Deleting both batches gives actual restriction on each
element of $G_{K_{\rm CM}}$. Choose a word for its image
at each precision. A cluster point of these words in the
free profinite group realizes all the images at once.
At nonzero $Z$ we use only the finite-stage restrictions.

\stage{Local data and the upper weights}
For complete characters restriction means composition
with the norm, followed here by the common twist. The
local conditions retain the following information.
\begin{itemize}
\item In O keep the full order even when the two front
characters become equal. A deep inertia element with nonzero
cyclotomic logarithm separates the front characters from
the back ones. At the centre every ratio across the two
halves has nonzero logarithm on that element. Taking a
positive power multiplies this logarithm by a positive
integer. The finitely many inequalities persist nearby.
\item In P keep the crystalline middle quotient. The compact
characters stay on their original torsion branches. Shrink
until each ratio to its central value differs from one by
a quantity of valuation greater than $1/2$. On a torsion
input this ratio is torsion, and the ball contains no
nontrivial torsion value.
\item In S use the norm and twist of
Proposition~\ref{prop:saturation}, with the middle order
already fixed by the normalization germ.
\end{itemize}

Write $N=N_{K/\mathbf Q_3}$ and $\Psi_i$ for the pullback
on units of $\psi_i$ by $N_{K/k}$. In P put $\Psi_2=1$.
In S take $\Psi_1$ from $\delta$ and put $\Psi_2=1$.
In all three cases
\[
     (\kappa_1,\kappa_2,\kappa_3,\kappa_4)
      =(N^{-1}\Psi_1,\ \Psi_2,\ \Psi_2^{-1},\ N\Psi_1^{-1}).
\]
The common twist contributes $N^{-1}$, and passing from a
complete character on units to weight position $i$ contributes
$N^{i-1}$ by \eqref{eq:block-coordinate} or \eqref{eq:four}.
The pairing supplies the last two positions. Thus the lower
compact weights fix all the upper weights. Exponents
$(a_i,b_i)$ downstairs give $(a_i-1,b_i,-b_i,1-a_i)$
at each embedding above $i$, with $b_i=0$ in P and S.

Away from three Lemma~\ref{lem:target-germ} keeps the old
data on the chosen components. At extra old good places
only unramified matrices are needed. Choose these
neighbourhoods before the last enlargement, which splits
the old places.

\stage{Which component contains the image}
Take the representative small enough for these maps of
old spaces, choosing $y_0$ inside it before the last split
enlargement in the exceptional case. We will first work
near $y_0$ and then shrink at the centre. Include independent
old frames in each of the following upper bases.

In O use the finite refinement of Lemma~\ref{lem:old-labels}
retaining the position of each restricted complete character.
Separation between the halves gives integrality of the
completed refined germ even when two characters in one
half agree. By the last paragraph of
Proposition~\ref{prop:matched} its selected component maps
to the selected component recording only unit characters.
We pull back support under this map, so the unit characters
need not determine unique uniformizer values.

In P the restricted middle condition is smooth at the surface
by Lemma~\ref{lem:target-germ}. In S use the normalization
of \eqref{eq:ordered-middle} with the lower parameters
retained. Normality and excellence give integral local
completions even at nearby replacement points.

The other old factors are smooth near the pure points.
At the axis Proposition~\ref{prop:arc} gives membership
in the selected component and a relative Jacobian minor.
The completed germ is therefore a power series ring over
an integral ring. The image nearby lies on this component.
Its inverse image is closed in the irreducible representative
of $\mathscr X$, so contains all of $\mathscr X$.
Propositions~\ref{prop:matched} and \ref{prop:saturation}
give upper support everywhere, including at the centre.

\stage{A smooth open for the later perturbation in S}
In part~V we will need a function $h$ defined on a single
representative containing both the axis and the centre,
nonzero at the axis. On $h\ne0$ we require a nonvanishing
Gram determinant and smoothness of the unrestricted relative
map, with the later parameters still free upstairs.

Use the unrestricted power series presentation in part~IV
of Proposition~\ref{prop:arc} after removing the temporary
frames. Let $\mathfrak p$ be the kernel of evaluation at
the axis. By the conormal calculation the rows of the
nonvanishing relative minor generate the ideal of equations
after localization at $\mathfrak p$. A single element
outside $\mathfrak p$ thus multiplies all remaining equations
into the ideal of these rows in the power series ring.

Multiply this element by the minor and the Gram determinant
and pull back to $\mathscr X$ to obtain $h$. The integral
series converge on the entire residual tube. Where the
product is nonzero, the chosen rows suffice and analytic
implicit functions give relative smoothness. Imposing the
normalized first-character condition then gives a locally
unibranch space there.

\proofpart{original-finite}{II. Finiteness over the weight and auxiliary parameters}
To prescribe weights and set the early variables to zero
we first remove changes of frame. Take $10e_L$ functions
$\mathbf c$ vanishing at the centre. Use the $10(e_L-1)$
relative old frame coordinates and ten entries of global
matrix words cutting the simultaneous $\mathrm{Sp}_4$-orbit
transversally. The latter exist since the Lie centralizer
is zero. We claim that the map of germs
\[
     \pi_{\rm wt}\colon\mathscr X\longrightarrow
      \mathbb D_{\rm wt}\times\mathbb D_{\mathbf c}
                           \times\mathbb D_Z
\]
is finite and dominant. Here $Z$ consists of the $a$ early
variables over $L$. We will show in turn that on the reduced
completed central fibre the scalars, the matrices and the
remaining local characters are constant.

\stage{Scalar systems on a fixed space}
First work on the analytic central fibre. By
\S\ref{sec:matched} both batches are at spherical augmentation.
At each finite extension point our upper comparisons give
systems in one fixed space. In O and P this follows from
ordinary control. In S work near the chosen nonzero
translation values. Take a single cut for $U_*$ containing
them all and use the finite projective window of
\S\ref{sec:saturation}. Formula~\eqref{eq:four} recovers
the full upper characters. After augmentation the independent
upper frames only extend scalars. In particular the word
traces and translations on the actual space are independent
of these frame coordinates. The image algebra on this fixed
finite-dimensional space is Artin, so only finitely many
systems occur.

For each scalar generator form the product of $T-c$ over
its distinct possible values $c$, splitting them over a
finite extension. These relations hold at every finite
extension point of the analytic fibre, hence on its reduction.
They persist upon completion and reduction. On the chosen
local factor all but the central linear factor are units.
Each generator is therefore constant there. Apply this
also to the trace of any given word. After undoing the
twist all traces on $G_{K_{\rm CM}}$ are constant.

\stage{Absolute irreducibility at the centre}
Here we use the full group $G_{K_{\rm CM}}$, before passing
to a cyclotomic kernel. Its central image retains the
connected derived group and, in the two-plane case, an
element interchanging the planes. The real extensions
preserve interchange and the sign of $K_{\rm CM}/T$ is
independent of it by \S\S\ref{sec:definite} and~\ref{sec:axes}.
Even when $\xi=\chi$, the inclusion $\mu_3\subset K$ at
each completion above three only trivializes $\chi$ on
the corresponding local groups. Globally the two inequivalent
irreducible planes for the derived group are still interchanged.
This gives absolute irreducibility on $G_{K_{\rm CM}}$ at
the centre itself, including the case that required a
replacement axis in \S\ref{sec:axes}.

\stage{From traces to matrices}
Choose sixteen words whose values $B_1,\ldots,B_{16}$
form a basis of the matrix algebra at the centre. The Gram
matrix $G_{ij}=\operatorname{tr}(B_iB_j)$ is invertible
there and hence over the local fibre ring. Writing
$B_iB_j=\sum_k m_{ij}^k B_k$ gives
\[
             \sum_k m_{ij}^k G_{kl}
                   =\operatorname{tr}(B_iB_jB_l)
                    \qquad(1\le l\le16).
\]
Both $G$ and the right hand sides are constant, giving
constant structure coefficients. Pairing any word with
this basis likewise gives constant coordinates.

Transfer the matrix units using this multiplication table.
Lift a basis of the image of the first diagonal unit and
apply the units of the first column to it. This yields an
intertwiner $B_{\rm CM}$ over the fibre ring, the identity
at the centre, for the restriction to $G_{K_{\rm CM}}$.
For the family $r$ put
\[
      B_{\rm av}=[K_{\rm CM}:L]^{-1}
           \sum_{g\in G_L/G_{K_{\rm CM}}}r(g)B_{\rm CM}r_*(g)^{-1}.
\]
Replacing $g$ by $gu$ with $u\in G_{K_{\rm CM}}$ inserts
$r(u)B_{\rm CM}r_*(u)^{-1}=B_{\rm CM}$. Thus the sum is
well defined without normality. Left translation permutes
the cosets, giving $r(g)B_{\rm av}=B_{\rm av}r_*(g)$ for
$g\in G_L$. The average is invertible since it reduces
to the identity.

By the matrix basis the alternating form pulled back by
$B_{\rm av}$ is proportional to the original. Divide by
the near-one square root of the factor to get a symplectic
intertwiner. The last ten entries of $\mathbf c$ are fixed
and cut this orbit transversally. Formal inversion on the
orbit forces the intertwiner to be the identity. The other
entries of $\mathbf c$ fix the relative old frames.

\stage{Uniformizer values downstairs}
In O and P a remaining complete character takes $\varpi$
to an eigenvalue of a fixed local matrix, hence a constant
on the reduced local fibre. In S the first line belongs
to a Robba module. Instead choose an upper place of relative
residue degree $f$ and write for a uniformizer $\varpi_K$
\[
             N_{K/k}(\varpi_K)=u\varpi^f,\qquad
                       u\in\mathcal O_k^\times .
\]
Removing the common twist and known unit values from
\eqref{eq:four} gives the constants $\delta(\varpi)^f$
and $y^f$. There are finitely many root choices. Hence
$\delta(\varpi)$ and $y$ are fixed on the reduced local
fibre, as is $z=y+q/y$.

The normalizations are finite. This proves that the
reduced completed central fibre has dimension zero, so
the completed central fibre is Artin.

\stage{An analytic finite map}
For each additional centred coordinate some pure power
therefore belongs to the defining ideal modulo the maximal
ideal of the base. By faithful flatness this holds already
in the convergent rings. Lift these identities, fix small
convergence radii for the additional coordinates and then
shrink the base until the error in each identity has Gauss
norm strictly below that of the corresponding pure power.

Keep the finitely many monomials whose exponents are all
below the chosen powers. In each remaining monomial replace
one divisible power by its lifted expression. On the terms
still outside the span of the retained monomials this
contracts the norm by a uniform factor less than one,
since there are finitely many identities. Iteration shows
that the retained monomials generate the quotient as a
finite module. Isolate the central factor and shrink again.

The dimension $w+10e_L+a$ of the base equals the lower
bound \eqref{eq:original-lower}. Finiteness preserves
dimension on the image. A proper closed subgerm of the
polydisc has smaller dimension, proving dominance.

\proofpart{original-points}{III. A sequence with all marks removed}
Choose pairwise distinct positive integers $n_i$, sufficiently
divisible to stay on the compact branch, with no $n_i$ twice
another. In S we need one further property. At every sufficiently
late weight $3^j\mathbf n$, where $\mathbf n=(n_i)_i$, the
open $h\ne0$ must be dense on each component of the fixed-weight
fibre.

The point we will ultimately choose over $\mathbf c=Z=0$
may have $h=0$. For example, $h=u$ on a disc is nonzero
on a dense open missing $u=0$. But if maximal minors vanish
on that open they vanish at zero as well. In part~V we
will propagate the vanishing of minors in exactly this way.

\stage{One function for all the branches in S}
Our function $h$ was nonzero at the axis on the irreducible
representative of part~I. Even if the shrinking in part~II
lost the axis, $h$ vanishes identically on no remaining
branch near the centre. Such a branch contains an open of
the original representative, obtained by avoiding the
other branches. The identity principle would propagate
vanishing back to the axis.

Let $A_0$ be the algebra of the base polydisc and $B_0$ the
reduced finite algebra above it. On each component the lower
bound \eqref{eq:original-lower} and finiteness give dimension
$\dim A_0$ and dominance over the base. Over
$\operatorname{Frac}(A_0)$ we get a product of fields in
which $h$ is invertible. Since $B_0$ injects into this
product, clearing denominators gives
\[
                   0\ne F\in A_0,\qquad F=hG,\quad G\in B_0 .
\]
Use the exponents as local weight coordinates $w'$ and expand
\[
 F(w',\mathbf c,Z)
       =\sum_{\alpha,\beta} F_{\alpha,\beta}(w')
                            \mathbf c^\alpha Z^\beta.
\]
Choose a nonzero coefficient and let $P_r$ be its first
nonzero homogeneous term, of degree $r$. Require also
$P_r(\mathbf n)\ne0$. The grid of divisible positive
integers is Zariski dense, so all requirements can be met.
Then
\[
         3^{-jr}F_{\alpha,\beta}(3^j\mathbf n)
                        \longrightarrow P_r(\mathbf n)\ne0 .
\]
Thus for large $j$ the function $F$ remains nonzero as a
function of the other coordinates at this weight.

\stage{Density on every component of a weight fibre}
Let $I_j$ be the weight ideal in $A_0$ and $\mathfrak p$
a minimal prime over $I_jB_0$. Apply the height bound to
the $w$ equations on an irreducible component below
$\mathfrak p$ to obtain
\[
  \dim B_0/\mathfrak p\ \ge\ \dim A_0-w
          =10e_L+a=\dim A_0/I_j .
\]
Finiteness identifies the left side with
$\dim A_0/(\mathfrak p\cap A_0)$. Since $A_0/I_j$ is a
polydisc algebra, $\mathfrak p\cap A_0=I_j$. Our choice
$F\notin I_j$ thus works on every component. The pullback
of $F$ is divisible by $h$, proving the desired density.

\stage{The points over the origin of the other coordinates}
In every case take a point over $\mathbf c=Z=0$ at each
chosen weight, using dominance. If the finite algebra has
$b$ module generators over the base, each fibre has dimension
at most $b$ over the residue field of its base point.
Every residue extension in that fibre therefore has degree
at most $b$.

A local field has only finitely many extensions of bounded
degree inside a fixed algebraic closure. Put all points in
one finite extension. By compactness every subsequence has
a further subsequence converging to a point of the central
fibre. Since we isolated the central point in part~II, the
entire sequence converges to it.

All marks have now been removed. We have representations
$r_j$ of $G_L$ with convergent generator matrices in common
integral bases. At each precision the matrices eventually
agree with their limits on every generator simultaneously.
Agreement extends to all words and, by continuity, to the
whole group. The convergence is uniform.

\proofpart{original-crystalline}{IV. Crystallinity of the extensions}
We prove crystallinity at three on the entire fixed-weight
local image near the centre. Write $\bar a,\bar b$ for the
averages of the exponents and normalize by $v_q(q)=1$.
The successive crystalline blocks have slopes
\[
\begin{array}{c|c}
{\rm O}&-\bar a,\ -\bar b,\ 1+\bar b,\ 1+\bar a\\
{\rm P}&-\bar a,\ (1/2,1/2),\ 1+\bar a\\
{\rm S}&1/2-\bar a,\ (1/2,1/2),\ 1/2+\bar a .
\end{array}
\]
For example the complete first character has the form
$\operatorname{unr}(d_1)\prod_i\tau_i^{a_i}$, with $\tau_i$
the embeddings of $k$. Each $\tau_i(\varpi)$ has valuation
$1/d$, so the character takes $\varpi$ to a value of
valuation $v_q(d_1)+\bar a$. This is zero in O and P and
$1/2$ in S. Compute the second character in O likewise.
In P and S the middle determinant is $q$ and the trace
stays of valuation at least $1/2$ in a small neighbourhood,
so both middle slopes stay $1/2$. The pairing determines
the other slopes.

\stage{Counting extension classes by slopes}
Let $U'$ be a prefix already constructed, $T'$ the next
block and $D'=\operatorname{Hom}(T',U')$. For large $j$
successive blocks are separated by more than one in slope.
In P and S the two middle numbers occur within a single
block. All slopes of $D'$ are therefore below $-1$ and
those of $(D')^\vee(1)$ are positive. A map from the trivial
module to either crystalline object would give a return
eigenvector of value one. Full faithfulness
\cite[Thm.~A]{Berger} gives $H^0(D')=H^0((D')^\vee(1))=0$.
Duality and the Euler formula for Robba modules over a
coefficient field \cite[Thm.~2.3.11]{KPX} yield
\[
          \dim H^1(D')=d\,\operatorname{rk}(U')
                              \operatorname{rk}(T').
\]
The off-diagonal cocycle of a Robba extension defines its
class in this group. A change of splitting adds a boundary
and a zero class splits the extension.

\stage{Realizing every class by filtrations}
At each embedding $i$ every number of $U'_i$ is strictly
smaller than every number of $T'_i$. Here we use the
inequalities at individual embeddings in addition to the
average slope gaps above. Keep the direct sum return.
For arbitrary maps $A_i:T'_i\to U'_i$ take
\[
 \operatorname{Fil}^c E_i=
     (\operatorname{Fil}^c U'_i\oplus0)
       +\{(A_i v,v):v\in\operatorname{Fil}^c T'_i\}.
\]
Projection to $T'_i$ is strict with filtered kernel $U'_i$.
At the lowest number of $T'_i$ the step is exactly the
graph of $A_i$. Since the return spectra are disjoint, an
isomorphism fixing both ends has no off-diagonal term,
hence preserves each $A_i$. Pulling back by the diagonal
on $T'$ and pushing out by addition on $U'$ adds the graphs.
Pushing out by a scalar multiplies each $A_i$ by it.
This gives a linear parametrization of these classes.

The exact fully faithful functor of \cite[Thm.~A]{Berger}
preserves the strict sequences and reflects equivalence
of extensions. We have embedded a space of dimension
$d\,\operatorname{rk}(U')\operatorname{rk}(T')$ into
$H^1(D')$, exhausting it. Induction proves crystallinity
and identifies the induced filtrations at each step.
Only the final Robba module needs to be étale. It comes
from the given representation, so \cite[Thm.~B]{Berger}
gives admissibility of the filtered object. Its monodromy
is zero and its descent data trivial, which proves
crystallinity of the representation.

\proofpart{original-algebraic}{V. Highest-weight relations at fixed weight}
In O and P the comparison of \S\ref{sec:definite} on the
augmented module already gives algebraic systems at these
dominant weights. In S our vector in the four-character
window still has to satisfy the simple derivative equations.
The middle gap is always one, so the large-gap argument
alone cannot give this relation.

\stage{Perturbing the middle quotient}
Fix a weight in the sequence and a point of $\mathscr X$
with $h\ne0$. Work upstairs allowing the later parameters
to vary. We need distinct middle roots after each specified
restriction and neither eigenline high at any embedding.
We show that both conditions hold densely on every branch.

At fixed weight the incidence of Lemma~\ref{lem:line-incidence}
is smooth of dimension $10+4d$ near the central fibre.
For uniformity, first retain the $d$ compact character
coordinates. With graded frames, the map to the first
character, middle return and filtration lines is smooth
along the fibre. The two obstruction groups in that lemma
vanish, allowing arbitrary lifts of the parameters. By
the relative Jacobian criterion smoothness is open.
Equivalently, vanishing persists nearby by the perfect
Herr complexes and the lifting calculation applies there.
Properness of the incidence allows a single shrinking of
the base. Fixing the compact character now removes exactly
$d$ dimensions.

For fixed determinant the equation that a given positive
power of the root ratio is one cuts out a proper locus.
Only finitely many powers occur. After avoiding these,
move the filtration lines independently off the eigenlines.
The excluded locus in the incidence has dimension strictly
below $10+4d$. Its image is closed by properness with the
same strict bound, which persists under finite root
adjunction and normalization. Every branch of the normalized
condition at fixed weight has dimension at least $10+4d$,
since we imposed only $d$ equations. None is contained
in the excluded locus. The frame and away-from-three data
add the same dimension to both sides. By smoothness on the
open of part~I these perturbations lift to the selected
upper component. The later parameters may move in this lift.

\stage{Excluding all three shifts}
Part~IV applies to the perturbed points. Each ordered prefix
product is a simple return eigenvalue in its exterior power.
For lengths one and three this follows from the outer slope
gaps. For length two only the products of the first root
with either middle root have the required slope and we have
made them distinct.

Strictness of the extensions and middle transversality give
the increasing induced order. After restriction and the
common twist the numbers at an embedding above $i$ are
\[
                         1-a_i,\quad 1,\quad 2,\quad 2+a_i .
\]
A simple shift would raise the corresponding prefix sum
by $a_i$, $1$ or $a_i$, leaving the smooth product fixed.
The only possible image line has the smaller unshifted
filtration number. This contradicts \eqref{eq:prefix}
at the shifted point, even for the middle gap of one.
Take a nonzero joint eigenvector in the window. Its image
under each simple derivative would have the excluded
shifted values, so all the derivatives kill it.

\stage{Specializing existence through two augmentations}
Let $Z_A$ be the early parameters copied from $Z$ and
$Z_B$ the later parameters upstairs. Our original map has
$Z_B=0$. Its image need not contain the transverse points.
We use the following diagram at a single fixed weight.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\centering
\pdfbookmark[5]{Diagram. The two augmentations at fixed weight}{diagram-augmentations}
\phantomsection\label{map:augmentations}
\begin{tikzpicture}
 \node[smallbox,text width=5.45cm] (pert) at (-3.65,0)
  {Transverse points upstairs\\
   $Z_B$ allowed to vary};
 \node[box,text width=5.45cm] (upper) at (3.65,0)
  {Image of a point with $h\ne0$\\
   $Z_B=0$, \quad $Z_A$ retained};
 \node[box,text width=5.45cm] (open) at (3.65,-2.3)
  {On the original weight fibre\\
   open set $h\ne0$, \quad $Z$ retained};
 \node[box,text width=5.45cm] (chosen) at (-3.65,-2.3)
  {Point chosen in part~III\\
   $\mathbf c=Z=0$, \quad $h$ unrestricted};
 \node[focus,text width=5.45cm] (vec) at (-3.65,-4.6)
  {Algebraic Iwahori vector\\
   at the actual level upstairs};
 \draw[arr] (pert)--node[lbl,above]{minors}(upper);
 \draw[arr] (upper)--node[lbl]{augment the later batch}(open);
 \draw[arr] (open)--node[lbl,above]{minors}(chosen);
 \draw[arr] (chosen)--node[lbl]{augment the early batch}(vec);
 \node[note,text width=5.35cm] at (3.65,-4.6)
  {Horizontal arrows use closedness.\\
   Vertical arrows identify modules\\and their operators.};
\end{tikzpicture}
\end{minipage}
\par\medskip

The condition carried through the diagram is the existence
of a nonzero solution of the prescribed eigenvalue and
derivative equations.
\begin{enumerate}
\item The closed minor test following \eqref{eq:prefix}
extends existence from the transverse points to the
unperturbed upper point.
\item Augment the later batch keeping the early data.
This gives existence above $h\ne0$ on the original
fixed-weight fibre. Throughout that fibre the translation
values are invertible analytic functions of the complete
characters by \eqref{eq:four}. Use the affinoid minor test
including the derivative rows, which works across spectral
cuts. By part~III the minors vanish densely on each
component and hence on the entire reduced fibre.
\item The early variables vanish at the point of part~III.
Augmenting them recovers the actual level. If there are no
early parameters this step is the identity.
\end{enumerate}

Each augmentation identifies the compact modules and their
actions before passage to analytic functions. The minors
specialize existence even if the kernel is nonflat. Thus
\S\ref{sec:saturation} gives an algebraic Iwahori vector.

\proofpart{original-descent}{VI. Descent and specialization}
By their good polynomials the actual algebraic systems
have attached semisimple representations
$r_j|_{G_{K_{\rm CM}}}\varepsilon^{-1}$. Absolute
irreducibility on $G_{K_{\rm CM}}$ persists near the centre
by the Gram determinant. Thus the transfers are cuspidal
by \S\ref{sec:definite}. Downstairs the labelled numbers
are $-a_i,-b_i,1+b_i,1+a_i$ and the residual
semisimplification is fixed. Lemma~\ref{lem:regular-descent}
gives general-type packets over $L$ at one tame level.

\stage{The two translation values}
The crystalline roots at three have no norm ratios by
part~IV. In O take the first two roots in the original
order. In P and S take the first root and either middle
root. Local compatibility gives the required parameter for
the irreducible unramified principal series constructed
after \eqref{eq:arithmetic-pair}. Irreducibility of the
attached representation allows this member of the packet
by \cite[Thms.~2.7.1, 2.9.3]{BCGP21}.

The Jacquet calculation in \S\ref{sec:window} gives a
nonzero primary space even for coincident middle roots.
On an eigenvector with $U_2/U=y$, relation
\eqref{eq:levi-rel} gives $T/U=y+q/y$ in P and S. We obtain
\[
\begin{array}{c|c|c}
 & \text{arithmetic pair at a regular point}
 &\text{limit}\\ \hline
\mathrm O & (\psi_1(\varpi),(\psi_1\psi_2)(\varpi))
  &(\alpha,\alpha\beta)\\
\mathrm P & (\psi_1(\varpi),\psi_1(\varpi)z)
  &(\alpha,\alpha(\beta+q/\beta))\\
\mathrm S & (\delta(\varpi),\delta(\varpi)z)
  &(\alpha,\alpha(\beta+q/\beta))
\end{array}
\]
Here $z$ is the middle return trace. Keeping the whole
middle cluster makes the last two rows valid even at a
repeated root. Adjoining both roots costs at most a quadratic
extension. Using characters over $k$ itself avoids extracting
roots of powers over an extension or interpolating smooth
powers of $\varpi$.

\stage{The projection at the origin}
At a regular weight the discrete series give nonzero cuspidal
classes. They inject into full cohomology with the same
system by \S\ref{subsec:cuspidal-injection}. The table bounds
the slopes of strictly positive translations, so
Lemma~\ref{lem:large-eval} puts all late classes in one
fixed complex.

Apply Lemma~\ref{lem:early-extreme} to their full generalized
summand $V_j$. Lemma~\ref{lem:weak-spectrum} gives spectral
inclusion for every element, and part~III gives uniform
convergence. Fix an embedding of the normal closure. Since
the place above three is unique, all embeddings of $L$
occur here. The least Hodge--Tate number in position $i$
is $-a_i$, equal to $-2n_i3^j$ in O and $-n_i3^j$ in P
and S. The distinct $n_i$ thus distinguish the multisets.

For large $j$ the clusters approaching the selected values
of $g$ have total dimension $2^{-d}\dim V_j>0$. The table
gives convergence of the translations and the matrices give
convergence of each fixed good polynomial. Corollary~\ref{cor:early-nonzero}
on the bounded projective model of Lemma~\ref{lem:fixed-window}
now gives the nonzero summand required at the central weight
in Theorem~\ref{thm:window-exit}.
\end{proof}

\partmark{V}{Descent to the rational field}
\section{Descent and the classification by endomorphisms}\label{sec:descent}
\running{Descent and the classification by endomorphisms}

Theorem~\ref{thm:original-window} gives the input to
Theorem~\ref{thm:window-exit} over $L$. The next proposition
completes the passage from the cuspidal representation of
Lemma~\ref{lem:coherent} to the one over $\mathbf Q$. Two choices
are involved. The solvable normal closure $M$ gives us a chain
of cyclic steps even when $L/\mathbf Q$ is not normal. At each
step down the chain we use the given $G_{\mathbf Q}$-action
on cohomology to select a descent among several possible twists.

\subsection{Selecting the descent at a cyclic step}

\begin{proposition}[Specified descent]\label{prop:descent}
\resultbookmark{3}{Proposition}{Specified descent}
Let $X/\mathbf Q$ be an abelian surface and
$\mathbf Q\subset L\subset M$ totally real fields with $M/\mathbf Q$
Galois and solvable, and $\operatorname{End}_M^0(X)=\mathbf Q$.
If $\Pi_L^u$ as in Lemma~\ref{lem:coherent} exists for $X_L$, the
same conclusion holds over $\mathbf Q$, with a holomorphic weight
$(2,2)$ member of centre $|\cdot|^2$ and with \eqref{eq:allwd}.
\end{proposition}

\begin{proof}
We shall keep track of three data in unitary normalization,
the good Frobenius roots, the real parameter $I_1\oplus I_1$
and an untwisted exterior-square pole at one. The local assertion
at bad primes can then be recovered at the end.

\stage{The relevant self-twists}
Faltings and the endomorphism hypothesis give absolute
irreducibility of $V_\ell(X)|_{G_M}$. Over an intermediate
field $D$, suppose a cuspidal representation with the required
roots admits a self-twist by a character $\xi$ trivial on
$G_M$. Comparing traces and applying Chebotarev gives
\[
    V_\ell(X)|_{G_D}\simeq V_\ell(X)|_{G_D}\otimes\xi .
\]
The intertwiner commutes with $G_M$ and is therefore scalar.
The identity on $G_D$ then forces $\xi=1$. Self-twists
nontrivial on $G_M$, including a possible interchange character,
are harmless for this argument.

\stage{The pole under base change}
Solvability gives chains of prime cyclic extensions from $L$ to
$M$ and from $\mathbf Q$ to $M$. We follow the first upwards
and the second downwards, using \cite[Ch.~III, Thms.~4.2 and 5.1]{AC}.
For one step $E/D$ write $C=\operatorname{Gal}(E/D)$.
Whenever a unitary cuspidal $\Sigma_D$ has cuspidal base change
$\Sigma_E$, the partial exterior-square functions satisfy
\[
 L^{S_E}(s,\Sigma_E,\wedge^2)
  =\prod_{\eta\in\widehat C}
    L^{S_D}(s,\Sigma_D,\wedge^2\otimes\eta^{-1}).
\]
Take $S_D$ to contain the archimedean and ramified places and
$S_E$ to lie over it. At a split place there are $|C|$ copies of
the same factor. At an inert place, for each exterior-square root
$a$ and $Z=(Nv)^{-s}$, the identity is
\[
           \prod_{\zeta^{|C|}=1}(1-\zeta aZ)
                         =1-a^{|C|}Z^{|C|}.
\]
None of the partial functions in the product vanishes at one.
A pole in the $\eta$-factor implies
$\Sigma_D\simeq\Sigma_D^\vee\otimes\eta$
\cite[Lem.~5.3 and proof]{AS}.

Begin with $\Pi_L^u$. At each upward step the self-twist test
ensures cuspidality of the base change, since failure would give
a nontrivial twist through $C$. Taking powers of Frobenius gives
the correct roots and the trivial factor in the product transmits
the pole with multiplier one. All real places split, preserving
$I_1\oplus I_1$.

\stage{The character detected at inert places}
On the way down, the good polynomials over $E$ come from
$X/\mathbf Q$. Their $C$-invariance gives $C$-invariance of the
representation by strong multiplicity one. Choose a cuspidal descent
$\Sigma_D$. The real norm exponent of its central character
vanishes after base change, hence over $D$, so the descent is
unitary. The product has a pole at one. Take $\eta\in\widehat C$
for which the corresponding factor has a pole. It is trivial at
the real places.

Apply Lemma~\ref{lem:packet} with this multiplier and choose
$R_\ell$ for a sufficiently large $\ell$ in arithmetic
normalization. Clifford theory gives semisimplicity on $G_E$,
so comparison of good polynomials identifies $R_\ell|_{G_E}$
with $V_\ell(X)|_{G_E}$. Fix the identification and denote
the given action on $V_\ell(X)$ by $\rho$. For $g\in G_D$
and $h\in G_E$ normality gives
\[
 R_\ell(g)\rho(h)R_\ell(g)^{-1}
     =\rho(ghg^{-1})=\rho(g)\rho(h)\rho(g)^{-1}.
\]
Thus $\rho(g)^{-1}R_\ell(g)$ centralizes $\rho(G_E)$, hence
$\rho(G_M)$, and is a scalar $\kappa(g)$. The representation law
makes $\kappa$ a character of $C$. With geometric reciprocity
and $\iota_\ell$ it gives the correction
\[
 R_\ell=\rho\otimes\kappa,\qquad
                  \Sigma_D^{\,\prime}=\Sigma_D\otimes\kappa^{-1}.
\]
At a common good place the roots of $R_\ell(\mathrm{Fr}_v)$
are the Satake roots of $\Sigma_{D,v}$ multiplied by $\sqrt{Nv}$.
They are also the roots for $X$ multiplied by $\kappa(\mathrm{Fr}_v)$.
Division by this scalar gives the desired unitary roots at inert
places as well. At split places all the candidate twists would
give the same answer.

\stage{The multiplier of the corrected descent}
Polarization pairs the corrected roots with their inverses, so
$\Sigma_D^{\,\prime}\simeq(\Sigma_D^{\,\prime})^\vee$ by
strong multiplicity one. The twisted exterior-square pole gives
another duality, with multiplier $\eta\kappa^{-2}$ because both
arguments acquire $\kappa^{-1}$. Comparing the two dualities
exhibits $\eta\kappa^{-2}$ as a self-twist through $C$. The
initial test gives $\eta=\kappa^2$. Consequently
\[
 L^{S_D}(s,\Sigma_D^{\,\prime},\wedge^2)
   =L^{S_D}(s,\Sigma_D,\wedge^2\otimes\kappa^{-2})
   =L^{S_D}(s,\Sigma_D,\wedge^2\otimes\eta^{-1}).
\]
This is the untwisted pole needed for the next step.

Over $\mathbf Q$, Lemma~\ref{lem:packet} now supplies the
holomorphic member. Proposition~\ref{prop:places} recovers all the
finite parameters. If we began with a quadratic twist by $\theta$,
twist back on the two groups by $\theta\circ\det$ and
$\theta\circ\nu$, respectively. The multiplier is unchanged
and $\theta\circ\nu$ is trivial on the positive real similitude
group. In arithmetic normalization the twist by
$|\cdot|_{\mathbf R}^{-1/2}$ takes $z/|z|,\bar z/|z|$ on
$W_{\mathbf C}$ to $\bar z^{-1},z^{-1}$. Thus the real
parameter is two copies of
$\operatorname{Ind}_{W_{\mathbf C}}^{W_{\mathbf R}}z^{-1}$.
\end{proof}

\subsection{Completing the list of Galois types}

Recall the two cases to which the preceding descent applies.
In the classification of \cite[\S10.2, pp.~220--221]{BCGP25},
type $\mathrm A$ has geometric endomorphism algebra $\mathbf Q$.
In type $\mathrm B[C_2]$ that algebra is $\mathbf Q^2$ or a real
quadratic field and Galois interchanges the two embeddings.

For all 32 remaining types, Theorem~10.2.1 there applies over
$\mathbf Q$ without restrictions on reduction, polarization degree
or residual image. We need Definition~1.8.25 in the
\hyperlink{bcgp-guide}{241-page revision}, where (1.8.26)
compares the local Weil--Deligne parameters. The archived first
version gives an identity of $L$-functions in its definition.

\stage{Matching the finite normalizations}
Write $\pi_i$ for the cuspidal blocks in that definition, of
degrees $n_i$ with $\sum_i n_i=4$, and put
\[
 \Pi^u=\boxplus_i\pi_i|\det|^{(2-n_i)/2},\qquad
 \Pi=\Pi^u|\det|^{-1/2}.
\]
Each block of $\Pi^u$ has good roots of absolute value one.
The absolute value of its central character is a norm power,
so the exponent vanishes and the block is unitary. In $\Pi$
the exponent on the original block is
\[
                 (2-n_i)/2-1/2=(1-n_i)/2 .
\]
This is exactly the twist of (1.8.26). Strict compatibility
\cite[Prop.~2.8.1]{BCGP21} supplies every comparison embedding
for every $\ell$, including the comparison at $v\mid\ell$.

\stage{Recovering the parameter at infinity}
Write $G_\Pi(s)$ for the real gamma factor of $\Pi^u$.
Up to a constant the geometric factor in unitary normalization is
\[
             G_X(s)=\Gamma_{\mathbf C}(s+1/2)^2 .
\]
Use the functional equation of \cite[Thm.~9.3.1 and \S2.8]{BCGP21}
on the geometric side. On the automorphic side $\Pi^u$ is
self-dual by its good roots and strong multiplicity one.
Division of the functional equations cancels all finite factors.
Constants and conductor powers have empty divisor, so the divisor
of $G_\Pi/G_X$ is invariant under $s\mapsto1-s$.

Both gamma factors have empty divisor in $\operatorname{Re}s\ge1/2$.
For $G_\Pi$ this follows from \cite[Thm.~1]{BB} in degrees two
through four and from unitarity in degree one. Reflection gives
equality of the divisors on the whole plane. To read the shifts
of $\Gamma_{\mathbf R}$ from them, observe that a shift $b$
gives the pole sequence $-b,-b-2,-b-4,\ldots$. Subtracting the
pole multiset translated by $-2$ leaves exactly the first term
of each sequence, with multiplicity. The two real shifts of
$\Gamma_{\mathbf C}(s)$ are $0,1$. Hence the real shifts of
$G_\Pi$ are
\[
                        \tfrac12,\ \tfrac12,\ \tfrac32,\ \tfrac32 .
\]
A one-dimensional summand would give $t$ or $t+1$ with
$|\operatorname{Re}t|<1/2$, neither of which occurs.
A two-dimensional summand contributes $t+n/2,t+n/2+1$ for
some integer $n\ge1$. The only consecutive pair is $(1/2,3/2)$.
The same bound forces $n=1$ and $t=0$, giving $I_1\oplus I_1$
as before. The arithmetic twist yields the real parameter of
Theorem~\ref{thm:main}.

\subsection{The rational endomorphisms and the packet}

Put $D=\operatorname{End}_{\mathbf Q}^0 X$. To use
Lemma~\ref{lem:packet} with multiplier one when $D=\mathbf Q$,
we need both cuspidality and an exterior-square pole. For
$\mathrm A$ and $\mathrm B[C_2]$ these come from
Proposition~\ref{prop:descent}. In the remaining cases they
will follow from two different averages over the Sato--Tate
group.

The remaining irreducible cases in the proof of
\cite[Thm.~10.2.1]{BCGP25} have types $\mathrm D,\mathrm F$
or $\mathrm E[D_n]$. We use Sato--Tate equidistribution from
\cite[Prop.~16]{Joh} for the first two types and
\cite[Thm.~3.6]{NTay} for the last, where $n\in\{2,3,4,6\}$
and the base is totally real.

\stage{Computing the two averages}
Let $K$ be the Sato--Tate group and $V$ its four-dimensional
defining module. The calculation depends on the components
of $K$. Choose a finite Galois field $D_0/\mathbf Q$ defining
the geometric endomorphisms and a prime $\ell$ unramified in
$D_0$. The cyclotomic tower is totally ramified at $\ell$,
so $H=\ker\varepsilon_\ell$ in $G_{\mathbf Q}$ maps onto
$\operatorname{Gal}(D_0/\mathbf Q)$.

With algebraically closed coefficients, conjugation on
$B=\operatorname{End}_H(V_\ell(X))$ factors through an abelian
quotient. Faltings gives reductivity of algebraic monodromy,
hence semisimplicity of this action. It suffices to consider
a nonzero eigenvector $T\in B$ satisfying
\[
                 \rho(g)T\rho(g)^{-1}=\theta(g)T
\]
for a character $\theta$ of the quotient. The kernel of $T$ is
$G_{\mathbf Q}$-stable, so absolute irreducibility for $D=\mathbf Q$
makes $T$ invertible. Taking determinants gives $\theta^4=1$.
Thus $T$ commutes with an open subgroup. Applying Faltings over
the corresponding finite extension puts $T$ in the geometric
endomorphism algebra after extending scalars. Since $H$ acts
through the full group of $D_0/\mathbf Q$ on this algebra,
$T$ is scalar.

By \cite[\S2.1]{Joh} and \cite[\S2.1]{NTay}, $K$ is a maximal
compact in the complex similitude-one monodromy group. It is
Zariski dense, since it meets every component and its Lie
algebra complexifies to that of the identity component. Hence
a $K$-endomorphism commutes in particular with the image of $H$.
The form identifies the defining module with its dual on this
group, so the same calculation works in either realization.
It gives
\[
           (V\otimes V^\vee)^K=\operatorname{End}_K(V)
                                  =\mathbf C\,\mathrm{id}.
\]
The form also gives a nonzero invariant in $\wedge^2V$.
It accounts for the sole invariant in $V\otimes V$. Taking
traces of the two averaging projections now yields
\[
  \int_K|\operatorname{tr}g|^2\,dg
   =\int_K\operatorname{tr}(\wedge^2g)\,dg=1.
\]

\stage{From the averages to poles}
For either integrand $f$, write $L_f^S$ for the partial
$L$-function and $g_p$ for the normalized Frobenius class.
For real $s>1$ we have
\[
 \log|L_f^S(s)|
    =\sum_{p\notin S}\operatorname{Re} f(g_p)\,p^{-s}+O(1)
    =(1+o(1))\log\frac{1}{s-1}\qquad (s\downarrow1).
\]
The error from higher prime powers is bounded by absolute
summability using the good-root bounds. Equidistribution,
the averages above and partial summation give the last equality.
For a meromorphic function near one the coefficient of
$\log(1/(s-1))$ is the pole order. We use the first integral
to prove the cuspidality needed to apply this observation
to the second.
\begin{enumerate}
\item For $L^S(s,\Pi^u\times(\Pi^u)^\vee)$ the pole order is the
sum of the squares of the cuspidal multiplicities by Rankin--Selberg
theory. The first integral makes this sum one. Hence $\Pi^u$ has a
single cuspidal constituent of multiplicity one.
\item Cuspidality gives meromorphy of the exterior-square function
near one \cite[discussion after Prop.~5.2]{AS}. The second integral
gives a simple pole, as required in Lemma~\ref{lem:packet}.
\end{enumerate}

\stage{When $D\ne\mathbf Q$}
The reducible case in the proof of \cite[Thm.~10.2.1]{BCGP25}
supplies two weight-two cuspidal blocks counted with multiplicity.
Their relation to each other determines the holomorphic packet.

If $X$ is not simple over $\mathbf Q$, it is isogenous over
$\mathbf Q$ to a product of elliptic curves. Nonisogenous
factors give $D=\mathbf Q^2$ and distinct blocks. Isogenous
factors give $D=M_2(\mathbf Q)$ and a repeated block. All these
unitary blocks have trivial centre.

Otherwise $D$ is a division algebra acting on the two-dimensional
rational Betti plus-space. Its dimension over $\mathbf Q$ divides
two, hence is two. Thus $D$ is quadratic. Over algebraically
closed coefficients its idempotents split $V_\ell(X)$ into two
planes. The full commutant is the split algebra by Faltings,
so the planes are irreducible and distinct.
\begin{itemize}
\item For $D$ real quadratic the Rosati involution fixes both
idempotents. The planes are orthogonal and symplectic with
determinant $\varepsilon_\ell^{-1}$, giving trivial unitary centres.
\item For $D$ imaginary quadratic Rosati interchanges the
idempotents. If $U$ is the first plane, the second is
$U^\vee\varepsilon_\ell^{-1}$. The identity
$U^\vee\simeq U\otimes(\det U)^{-1}$ shows that
$\det U=\varepsilon_\ell^{-1}$ would make the planes isomorphic.
Thus the unitary blocks are dual with inverse nontrivial centres.
\end{itemize}

\stage{Counting holomorphic members}
Uniqueness of cuspidal support on $\mathrm{GL}_4$ excludes
general type for a sum of two degree-two cuspidal blocks.
In the list in the proof of \cite[Lem.~2.9.1]{BCGP21} each
of (d), (e) and (f) requires a character block. Case (c)
requires twists of a single cuspidal block by real exponents
differing by one, incompatible with unitarity of both blocks.
This leaves the Yoshida case (b). Its blocks must be distinct
and both centres must equal the unitary similitude centre,
which is trivial here. Thus only $D=\mathbf Q^2$ and the
real quadratic fields remain.

For these pairs, purity and the weight-two correspondence give
temperedness everywhere. The spin parameter with fixed multiplier
determines the symplectic parameter up to conjugacy, since the
polynomial square root in Proposition~\ref{prop:places} works
also with repeated local blocks. By \cite[\S4.1, Thms.~4--5]{Saha}
the holomorphic choice at infinity requires an odd number of
nongeneric choices at the common finite discrete-series places.
With no such place it is impossible. With $t>0$ such places we
choose freely at the first $t-1$ and parity fixes the last.
This gives $2^{t-1}$ representations. The isobaric transfer is
unique in every case by strong multiplicity one.

\subsection{Proof of the modularity theorem}\label{proof:modularity}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to put the constructions together for types $\mathrm A$
and $\mathrm B[C_2]$. Take $L$, its normal closure $M$ and the
markings of \S\ref{sec:fields}, making the preliminary quadratic
twist there if needed.

By Theorem~\ref{thm:original-window} we have regular systems over
$L$ approaching the data of the surface at a single tame level.
In particular the projection of Corollary~\ref{cor:early-nonzero}
is nonzero at the origin. Theorem~\ref{thm:window-exit} at $3$
therefore gives a coherent class at this level with the prescribed
individual good-place polynomials.

To apply Lemma~\ref{lem:coherent}, recall first that
$\operatorname{End}_M^0 A=\mathbf Q$. Hence $V_\ell(A)$ remains
absolutely irreducible even on $G_M$. In either type the standard
torus of the connected derived group contains a point with
$u,u^{-1},v,v^{-1}$ pairwise distinct. The discriminant is thus
nonzero on a nonempty open set of the identity component. Every
open subgroup has image whose Zariski closure contains that
component, so its image meets the indicated open set.

Lemma~\ref{lem:coherent} now gives the unitary cuspidal symplectic
transfer over $L$. Proposition~\ref{prop:descent} selects its descent
to $\mathbf Q$ and removes any preliminary twist. It gives the
holomorphic member of weight $(2,2)$ and the local comparison
\eqref{eq:allwd} with inertia and monodromy. Together with the
classification above this proves all the existence and counting
assertions. Strong multiplicity one gives uniqueness.
\end{proof}

\clearpage
\bookmarksetup{startatroot}
\phantomsection
\addcontentsline{toc}{section}{Concordance for the two versions of BCGP}
\hypertarget{bcgp-guide}{}
\renewcommand{\partheading}{Boxer, Calegari, Gee and Pilloni}
\running{Concordance}
\begingroup
\newcommand{\laterpage}[2]{%
  \href{https://www.imo.universite-paris-saclay.fr/~vincent.pilloni/modularityabeliansurfaces.pdf\#page=#1}{#2}}
\newcommand{\earlypage}[2]{\href{https://arxiv.org/pdf/2502.20645v1\#page=#1}{#2}}
\newcommand{\bcgphead}[1]{%
  \noindent{\large\scshape #1}\par
  \vspace{3pt}{\hrule height .6pt}\medskip}
\bcgphead{Concordance for the two versions of \cite{BCGP25}}
We use the \href{https://www.imo.universite-paris-saclay.fr/~vincent.pilloni/modularityabeliansurfaces.pdf}{241-page revision dated 28 October 2026}
on Vincent Pilloni's website at Universit\'e Paris-Saclay. The right column
locates the corresponding discussion in the archived 230-page
\href{https://arxiv.org/abs/2502.20645v1}{arXiv version of 28 February 2025}.
Each link opens the first relevant page. Equal numbers need not imply
equal hypotheses. A dash indicates that we rely on the revision.

\medskip\noindent{\bfseries Geometry and the action on cells}\par\smallskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.30}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Topic & 241 pages & arXiv v1\\
\midrule
Spherical sums & \laterpage{16}{\S1.8.28, pp.~16--17} & \earlypage{16}{\S1.8.27, pp.~16--17}\\
Lie calculation & \laterpage{28}{2.3.19, p.~28} & \earlypage{28}{2.3.19, p.~28}\\
Induction & \laterpage{46}{3.2.10, p.~46} & \earlypage{43}{3.2.10, p.~43}\\
Bruhat cells & \laterpage{52}{\S3.3, p.~52} & \earlypage{50}{\S3.3, p.~50}\\
Fibres on a cell & \laterpage{54}{3.3.10--14, pp.~54--55} & \earlypage{51}{3.3.10--14, pp.~51--52}\\
Coefficient functors & \laterpage{55}{\S3.4, p.~55} & \earlypage{52}{\S3.4, p.~52}\\
Weights and twists & \laterpage{57}{3.4.12--18, pp.~57--59} & \earlypage{55}{3.4.12--18, pp.~55--56}\\
Localization & \laterpage{59}{\S3.5, p.~59} & \earlypage{56}{\S3.5, p.~56}\\
Leading term & \laterpage{61}{3.5.11, p.~61} & \earlypage{58}{3.5.11, p.~58}\\
Corrections & \laterpage{62}{3.5.14, p.~62} & \earlypage{59}{3.5.14, p.~59}\\
Orbit calculation & \laterpage{63}{3.5.20, p.~63} & \earlypage{60}{3.5.20, p.~60}\\
Comparison of extensions & \laterpage{66}{3.6.9, p.~66} & \earlypage{64}{3.6.9, p.~64}\\
Cocycles and restriction & \laterpage{67}{3.6.12--14, pp.~67--68} & \earlypage{64}{3.6.12--14, pp.~64--65}\\
Overlap calculation & \laterpage{69}{3.6.15, p.~69} & \earlypage{66}{3.6.15, p.~66}\\
\midrule
Perfectoid tower & \laterpage{73}{\S4.2, p.~73} & \earlypage{70}{\S4.2, p.~70}\\
Completed cohomology & \laterpage{74}{4.4.1, p.~74} & \earlypage{72}{4.4.1, p.~72}\\
Bundle functor & \laterpage{75}{\S4.5, p.~75} & \earlypage{72}{\S4.5, p.~72}\\
Comparison & \laterpage{76}{4.5.4, p.~76} & \earlypage{73}{4.5.4, p.~73}\\
Derived functor & \laterpage{82}{4.5.14, p.~82} & \earlypage{78}{4.5.18, p.~78}\\
Exactness on cells & \laterpage{83}{4.5.16, p.~83} & \earlypage{79}{4.5.20, p.~79}\\
Smooth action & \laterpage{84}{4.5.18, p.~84} & \earlypage{80}{4.5.22, p.~80}\\
Arithmetic Sen operator & \laterpage{84}{4.5.19, p.~84} & \earlypage{81}{4.5.23, p.~81}\\
\bottomrule
\end{tabular*}
\end{minipage}

\stage{Locating the comparison on a single cell}
For the two maps in \S\ref{sec:wall}, parts (5) and (8) of
Theorem~4.5.16 correspond to parts (5) and (8) of
\earlypage{79}{Theorem~4.5.20 in v1}. For the logarithmic
primitive on the overlap, go to the proof of Proposition~3.6.15
in either version.

\clearpage
\pdfbookmark[2]{Finite slope, deformation rings and modularity}{bcgp-concordance-2}
\bcgphead{Finite slope, deformation rings and modularity}
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.30}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Topic & 241 pages & arXiv v1\\
\midrule
Higher Coleman theory & \laterpage{85}{\S4.6, p.~85} & \earlypage{81}{\S4.6, p.~81}\\
Compact action & \laterpage{86}{4.6.5, p.~86} & \earlypage{82}{4.6.4, p.~82}\\
Algebraic coefficients & \laterpage{86}{4.6.6, p.~86} & \earlypage{82}{4.6.5, p.~82}\\
Sen action on coefficients & \laterpage{86}{4.6.7, p.~86} & ---\\
Rational scalar extension & \laterpage{96}{4.6.46, p.~96} & ---\\
Amplitude & \laterpage{98}{4.6.49, p.~98} & \earlypage{93}{4.6.45, p.~93}\\
Finite-slope functor & \laterpage{99}{4.6.50--53, pp.~99--100} & \earlypage{93}{4.6.46--49, pp.~93--95}\\
Compact operator & \laterpage{100}{4.6.53, p.~100} & \earlypage{95}{4.6.49, p.~95}\\
Comparison at finite slope & \laterpage{103}{4.6.61, p.~103} & \earlypage{98}{4.6.57, p.~98}\\
Degree bound & \laterpage{104}{4.6.62, p.~104} & \earlypage{98}{4.6.58, p.~98}\\
Lie cohomology & \laterpage{105}{4.7.1, p.~105} & \earlypage{99}{4.7.1, p.~99}\\
Cell calculation & \laterpage{106}{4.7.2, p.~106} & \earlypage{99}{4.7.2, p.~99}\\
Hodge--Tate comparison & \laterpage{107}{\S4.8, p.~107} & \earlypage{101}{\S4.8, p.~101}\\
Smooth comparison & \laterpage{113}{(4.10.5), p.~113} & \earlypage{106}{(4.10.5), p.~106}\\
\midrule
Polarizations & \laterpage{122}{\S5.1, p.~122} & \earlypage{115}{\S5.1, p.~115}\\
Restriction & \laterpage{124}{5.1.6, p.~124} & \earlypage{116}{5.1.6, p.~116}\\
Ordinary local conditions & \laterpage{136}{5.6.7--8, pp.~136--137} & \earlypage{129}{5.6.6--7, p.~129}\\
Ordinary specialization & \laterpage{140}{(5.7.4), p.~140} & \earlypage{132}{(5.7.4), p.~132}\\
Depths and lifting & \laterpage{142}{5.7.13--14, p.~142} & \earlypage{134}{5.7.13--14, p.~134}\\
Bernstein presentation & \laterpage{179}{\S7.4, pp.~179--180} & \earlypage{171}{\S7.4, pp.~171--172}\\
Level and sign & \laterpage{183}{7.5.1, 7.5.3, p.~183} & \earlypage{174}{7.5.1, 7.5.3, pp.~174--175}\\
Geometric endomorphisms & \laterpage{190}{8.1.4, p.~190} & ---\\
Residual image & \laterpage{192}{8.2.5, p.~192} & \earlypage{183}{8.2.5, p.~183}\\
Residual automorphy & \laterpage{193}{8.3.1, p.~193} & \earlypage{184}{8.3.1, p.~184}\\
Complementary types & \laterpage{220}{10.2.1, p.~220} & \earlypage{211}{10.2.1, p.~211}\\
Meaning of modularity & \laterpage{16}{1.8.25, (1.8.26), p.~16} & \earlypage{16}{1.8.25, p.~16}\\
\bottomrule
\end{tabular*}
\end{minipage}

\stage{The local conclusion in the two versions}
Both texts contain Theorem~10.2.1. In v1, Definition~1.8.25
uses $L$-functions and 1.8.26 is a remark. Our use of the
theorem in \S\ref{sec:descent} requires the Weil--Deligne
comparison at every finite place. This appears as (1.8.26)
in Definition~1.8.25 of the revision.
\endgroup

\bookmarksetup{startatroot}
\section*{Statement on the use of AI}
GPT-6.3 Astra and other OpenAI models developed the proposed proof
and drafted the paper. Claude Opus commented on the exposition.
Codex helped revise the manuscript and check the arguments and
references. The full proof awaits independent human verification.

Boyang Hu organized the work and is responsible for the manuscript.

\clearpage
\bookmarksetup{startatroot}
\renewcommand{\partheading}{References}
\running{References}

\end{document}